\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hcentering,textwidth=154mm,textheight=238mm,headheight=13pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathrsfs,mathtools,microtype,enumitem,tikz-cd}
\usepackage[bookmarksnumbered,bookmarksdepth=2,hidelinks]{hyperref}
\hypersetup{pdftitle={Dynamical Manin--Mumford for polarized endomorphisms},pdfauthor={Zheng Zhu}}
\newcommand{\heading}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\numberwithin{equation}{section}
\setlist{itemsep=1pt,topsep=4pt,parsep=0pt}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\EE}{\mathscr E}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\ZZZ}{\mathcal Z}
\newcommand{\pre}{\operatorname{PrePer}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\req}{r_{\mathrm{eq}}}
\newcommand{\rpp}{r_{\mathrm{pp}}}
\newcommand{\ddc}{dd^c}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\zar}{\mathrm{Zar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\A}{\mathcal A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\R}{\mathbb R}

\newcommand{\proofpart}[1]{\part{#1}}

\title[Dynamical Manin--Mumford]{Dynamical Manin--Mumford for polarized endomorphisms}
\author{Zheng Zhu}
\address{Department of Mathematics and Statistics, University of Calgary, Calgary, Alberta, Canada}
\address{Pacific Institute for the Mathematical Sciences, Vancouver, British Columbia, Canada}
\email{zheng.zhu2@ucalgary.ca}
\begin{document}
\begin{abstract}
We give unconditional proofs of our reformulations of the absolute and
relative dynamical Manin--Mumford conjectures for polarized
endomorphisms \cite[Conjectures~A and~B]{Z}. In characteristic zero, an
irreducible subvariety contains a Zariski dense set of preperiodic
points if and only if it is equivariantly special. In a complex
family, fiberwise preperiodic points are Zariski dense in an
irreducible subvariety dominating the base if and only if its
Green rank equals the least dimension of an equivariantly special
subvariety containing a component of its geometric generic fiber.
\end{abstract}
\maketitle
\section{Introduction}

Let $f:X\to X$ be a polarized endomorphism of an integral projective
variety over an algebraically closed field of characteristic zero.
Thus $f^*L\simeq L^{\otimes d}$ for an ample line bundle $L$ and an
integer $d>1$, called the weight. In particular $f$ is finite and
surjective of degree $d^{\dim X}$. A point or subvariety is
\emph{preperiodic} if its forward orbit is finite. Write $\pre(f)$
for the set of preperiodic points. For which irreducible closed
$A\subseteq X$ is $A\cap\pre(f)$ Zariski dense in $A$?

The diagonal in $E^2$ for $E=\CC/(\ZZ+i\ZZ)$ illustrates the
difficulty. Take the isogeny $\alpha=([2+i],[2-i])$ of weight five
\cite[Theorem~2.2]{GTZ}. The diagonal contains a dense set of torsion
points, but its images are distinct elliptic subgroups since
$(2+i)/(2-i)$ is not a root of unity. Their union is dense in $E^2$.
The relation between the two coordinates becomes visible if we
replace $\alpha$ by multiplication by two. This map commutes with
$\alpha$, has the same preperiodic points and preserves the diagonal.

Goel \cite[Theorem~A and \S2.1]{Goel} constructed two
Latt\`es maps whose product on $(\PP^1)^2$ has a wandering
diagonal. At a Zariski dense set of preperiodic points on the
diagonal, the tangent line has finite forward orbit. This disproves the tangent-space
criterion of Ghioca, Tucker and Zhang \cite[Conjecture~2.4]{GTZ}.
In Goel's example multiplication by two on the elliptic curve
still descends to a commuting map preserving the diagonal.

Ghioca and Tucker \cite[Definition~1.1 and Conjecture~1.2]{GT}
asked whether density always makes $A$ preperiodic under a
polarized endomorphism of $X$ commuting with an iterate of $f$
on a common invariant subvariety containing $A$. Zhang and Yang
\cite[Theorem~1.1]{ZY} constructed a smooth quadric surface in
$\PP^4$ for which this fails. Its image after one iterate,
however, is preserved by a commuting map on an invariant hyperplane.

Density also pulls back under equidimensional equivariant
surjections, even when the commuting map does not lift. Let $\sigma:X\to Y$
be surjective with fibers of pure constant dimension and suppose
$\sigma f=g\sigma$. Since $f$ is finite, it maps each component
over $y$ onto a component over $g(y)$. For $y\in\pre(g)$ these
components are preperiodic and have dense preperiodic points by
\cite[Theorem~5.1]{Fak} on their periodic images and finite pullback.
Now suppose $W\cap\pre(g)$ is dense in $W\subseteq Y$. Any nonempty
open in a component of $\sigma^{-1}W$ dominating $W$ meets a fiber
over such a point away from the other components of $\sigma^{-1}W$.
It therefore contains a preperiodic point.

\subsection{Equivariantly special subvarieties}
Following \cite[Definition~12.1]{Z}, write $\EE(X,f)$ for the class of
irreducible closed subvarieties obtained by finitely many applications
of the following rules, allowing the polarized system to vary.
\begin{itemize}[leftmargin=3.2em,topsep=2pt,itemsep=1pt]
\item[(S1)] Every $f$-preperiodic subvariety belongs to $\EE(X,f)$.
\item[(S2)] If $f^k(Z)=Z$ for some $k>0$ and a polarized endomorphism
$h$ of $Z$ commutes with $f^k|_Z$, then $\EE(Z,h)\subseteq\EE(X,f)$.
\end{itemize}
For (S3) and (S4) consider a commutative diagram of polarized
systems with $\sigma$ a morphism
\[
\begin{tikzcd}[column sep=3.3em,row sep=1.4em]
X\arrow[r,"f"]\arrow[d,"\sigma"'] & X\arrow[d,"\sigma"]\\
Y\arrow[r,"g"'] & Y .
\end{tikzcd}
\]
\begin{itemize}[leftmargin=3.2em,topsep=2pt,itemsep=1pt]
\item[(S3)] If $V\in\EE(X,f)$, then $\sigma(V)\in\EE(Y,g)$.
\item[(S4)] Suppose $\sigma$ is surjective and all its fibers are
pure of the same dimension. For $W\in\EE(Y,g)$, each irreducible
component of $\sigma^{-1}W$ dominating $W$ belongs to $\EE(X,f)$.
\end{itemize}
We call the members of $\EE(X,f)$ \emph{equivariantly special}.
In particular (S2) applied on $X$ itself gives $\EE(X,f^k)=\EE(X,f)$
for every $k>0$.

To see how (S4) applies to the quadric $Z$ of Zhang and Yang,
write $F$ for their endomorphism of $\PP^4$. They show in
\cite[\S5]{ZY} that $F(Z)$ lies in an $F$-invariant hyperplane
$W$ and is preserved by a polarized endomorphism of $W$ commuting
with $F|_W$. Thus (S1) and (S2) give $F(Z)\in\EE(\PP^4,F)$.
Now apply (S4) to $\sigma=F$. Since $F$ is finite, $Z$ is a
component of $F^{-1}(F(Z))$ dominating $F(Z)$, so
$Z\in\EE(\PP^4,F)$.

\subsection{The rank criterion}
In a family, density on the total space and density on the generic
fiber can differ. For example, consider the section $z=s$ of the
constant family $z\mapsto z^2$ on $\PP^1$ over $\Gm$. Its generic
point has infinite orbit, yet the section is preperiodic at every
root of unity. For the polarization $\mathcal O(1)$ the Green
current pulls back to Haar probability on the unit circle. Its
rank is one, the dimension of the smallest equivariantly special
subvariety containing the generic point.

Let $\mathcal V\to S$ be a projective family over a smooth irreducible
complex quasi-projective variety. Let $\Phi$ be an endomorphism over
$S$. On a dense open of $S$ suppose we are given a relatively
ample line bundle $\mathcal L$ and an isomorphism
$\Phi^*\mathcal L\simeq\mathcal L^{\otimes d}$ with $d>1$.
Restrict to this open. Write $X$ for
the geometric generic fiber over $k=\overline{\CC(S)}$, assumed
integral, and $f$ for the induced endomorphism of $X$. A power of
the polarization gives a relative projective embedding. With
$\omega$ the resulting projective form, put
\[
                 T_\Phi=\lim_{n\to\infty}d^{-n}(\Phi^n)^*\omega .
\]
For an irreducible closed $\XX\subseteq\mathcal V$ dominating $S$,
let $A$ be an irreducible component of its geometric generic fiber.
We call $\XX$ a \emph{spread} of $A$. Density of preperiodic
points on a spread means Zariski density of the points that
are preperiodic in their own fibers. Define
\begin{align*}
 \rho(A)&=\max\{j:T_\Phi^j\wedge[\XX]\ne0\},\\
 \req(A)&=\min\{\dim W:A\subseteq W,\ W\in\EE(X,f)\},\\
 \rpp(A)&=\min\{\dim W:A\subseteq W\subseteq X,\
                   \overline{W\cap\pre(f)}^{\,\zar}=W\}.
\end{align*}
In both minima $W$ is irreducible and closed. The minima make sense
over any algebraically closed field of characteristic zero. In a
family they are independent of the choice of $A$ by Galois conjugacy.
The \emph{Green rank} $\rho(A)$ measures variation on the whole
spread. We compute current products on a resolution using continuous
local potentials. The rank is unchanged on shrinking the base or
passing to a component after a generically finite dominant base
change (Section~\ref{sec:currents}).
\begin{theorem}[Relative dynamical Manin--Mumford]\label{thm:relative}
For $\XX$ and $A$ as above one has
\[
                 \dim A\le \rho(A)\le\req(A)=\rpp(A).
\]
Writing $s(x)$ for the image of $x$ in $S$, one has
\[
  \overline{\{x\in\XX:x\in\pre(\Phi_{s(x)})\}}^{\,\zar}
        =\XX \quad\Longleftrightarrow\quad \rho(A)=\req(A).
\]
\end{theorem}

\begin{cor}[Absolute dynamical Manin--Mumford]\label{thm:absolute}
Let $f:X\to X$ be polarized over an algebraically closed field
of characteristic zero. For every irreducible closed $A\subseteq X$,
\[
           \overline{A\cap\pre(f)}^{\,\zar}=A
                  \quad\Longleftrightarrow\quad A\in\EE(X,f).
\]
\end{cor}

Restriction to a general fiber gives $\rho(A)\ge\dim A$ by ampleness.
Over a point equality holds, so the relative criterion with $\req$
gives the absolute statement over $\CC$. After descent to arbitrary
algebraically closed fields of characteristic zero, the absolute
statement identifies the two minima on the geometric generic fiber.

For families in projective space, DeMarco and Mavraki
\cite[Conjecture~1.1 and Theorem~1.5]{DM} compared the Green rank
with the minimum dimension obtained using preperiodicity and
commuting maps. They proved that equality implies density.
The converse fails even over a point. For the quadric $Z$ above,
Zhang and Yang \cite[Corollary~5.1]{ZY} computed the minimum
in the sense of DeMarco and Mavraki to be three, whereas
$\rho(Z)=\req(Z)=\dim Z=2$. For the moving lines in the
non-isotrivial families of \cite[\S10]{Z}, the DeMarco--Mavraki
minimum exceeds the Green rank by $2m$ for every $m\ge1$.

Theorem~\ref{thm:relative} proves Conjecture~B of \cite{Z}
and answers Question~11.2 there affirmatively.
Corollary~\ref{thm:absolute} proves Conjecture~A of \cite{Z}.
For products of projective lines with non-exceptional coordinate
maps of equal degree, Ghioca, Nguyen and Ye \cite[Theorem~1.2]{GNY} proved
the absolute statement with preperiodicity, and Ji and Xie
\cite[Theorem~1.4]{JX} proved the relative conjecture of
DeMarco and Mavraki. In that setting the relations can be
detected on pairs of coordinates.

\subsection{Where the rank can drop}
Suppose now that $X$ is normal and $\bigcup_{n\ge0} f^n(A)$ is dense
in $X$. We reduce to this case in Section~\ref{sec:conclusion}.
A \emph{factor} is a dominant equivariant rational map to a normal
polarized system. A \emph{return} replaces the endomorphism by a
positive iterate. Allow finite surjective equivariant covers of
returns by normal integral varieties. Among the factors $(M,F)$
of all these covers, consider those admitting an effective rational
Weil divisor $\Delta$ with
\begin{equation}\label{eq:invariant}
                         R_F+\Delta=F^*\Delta ,
\end{equation}
where $R_F$ is the ramification divisor. Such a factor always exists,
since a point qualifies. Choose one of largest dimension.

On an abelian variety an isogeny satisfies \eqref{eq:invariant}
with $\Delta=0$. For $z\mapsto z^d$ on $\PP^1$ one takes
$\Delta=[0]+[\infty]$. Theorem~\ref{intro:logatlas} combines these
models. After changing the cover we may choose a maximal factor
of the form
\[
 M=\PP(\mathcal O_L\oplus N_1)\times_L\cdots\times_L
          \PP(\mathcal O_L\oplus N_t),
\]
where $L$ is an abelian variety and the $N_i$ are symmetric line
bundles. Here $F$ acts by powers in the line coordinates over a
polarized isogeny of $L$. We allow $t=0$, in which case $M=L$.
Write $A_M$ for the closure of the image of a dominating lift of
$A$. The generic point of the lift lies in the domain of the projection by
Lemma~\ref{lem:birregular} applied to the normalized graph.
\begin{theorem}[Rank growth]\label{thm:gain}
Suppose $X$ is normal, the forward images of $A$ have dense
union in $X$, and the fiberwise preperiodic points are dense in
its spread. For every maximal projection of the above form,
including those with geometrically reducible generic fiber,
\begin{equation}\label{eq:gain}
                \dim X-\rho(A)=\dim M-\rho(A_M).
\end{equation}
\end{theorem}

Thus all of the difference between the ambient dimension and the
Green rank is already visible on $M$. When $M$ is a point, density
on the spread forces full rank.

To compute the minimum $\req(A)$, choose the projection with
geometrically integral generic fiber as in Section~\ref{sec:induction}.
Let $C$ be the smallest torsion coset containing the image of $A_M$
in $L$. On the complement of the zero and infinity sections, a
character $w^u=\prod_i w_i^{u_i}$ takes values in the line bundle
$\bigotimes_i N_i^{u_i}$. Let $s$ be the rank of the lattice of
characters for which some positive power trivializes over $C$ and
has constant root-of-unity value on $A_M$ in the normalization of
\eqref{eq:qcharacter}. Theorem~\ref{thm:smallest} gives
\[
                 \req(A)=\dim X-\operatorname{codim}_L C-s
\]
without assuming density on the spread. It also gives a unique
smallest equivariantly special subvariety containing $A$. The
dense union hypothesis matters here, as Example~\ref{ex:twolines}
shows. For the diagonal above, $M=L=E^2$ and the diagonal itself
is $C$. In the following example both terms contribute.

\begin{example}
On $E^2$ as above let $P=\mathcal O_E(2[0])$ and
$N=\pr_1^*P\otimes\pr_2^*P^{-1}$. Then
$\alpha^*N\simeq N^{\otimes 5}$, since the two isogenies
pull $P$ back to $P^{\otimes 5}$. Indeed each kernel
has order five and the sum of its elements is zero.
Take the projective line bundle $M=\PP(\mathcal O\oplus N)$
with the fifth power map $F$ over $\alpha$, using the same
rigidification of $P$ on each factor and the induced rigidified
isomorphism $N^{\otimes5}\simeq\alpha^*N$. On the diagonal
the two factors of $N$ cancel. Let $A$ be the section $w=1$
over the diagonal in this trivialization. Its preperiodic
points are dense, since the scalar map over $[2]$ preserves
the section and commutes with $F$.

The images of $A$ have dense union in the threefold $M$.
Otherwise a component of their stable tail closure would
be a periodic surface dominating $E^2$ and meeting the
punctured bundle. Normalize $E^2$ in the function field
of this surface, obtaining a finite cover $q:V\to E^2$.
A return $F^n$ induces a finite endomorphism $h$ of $V$
over $\alpha^n$. The vector gives a rational section
$v$ of $q^*N$ with
$h^*\operatorname{div}v=5^n\operatorname{div}v$.
Every prime in its support would be periodic, with
ramification index $5^{nj}$ for a return $h^j$ fixing
that prime. Comparing indices in $qh^j=\alpha^{nj}q$
gives index one since $\alpha$ is \'etale. Hence $q^*N$
is trivial. This contradicts the positive degree of $N$
on $E\times\{0\}$.
Here both $\operatorname{codim}_L C$ and $s$ equal one,
and the formula gives $\req(A)=3-1-1=1$.
\end{example}

\subsection{Outline of the proof}
\heading{From rank to density}
Take a resolution of $\XX$ as parameter space. The inclusion of
$\XX$ in $\mathcal V$ now gives a section $a$ of the pulled-back
family. Its Green current $\alpha_a=a^*T_\Phi$ has rank $\rho(A)$.
Suppose $A$ lies in an equivariantly special variety of dimension
$r$. Theorem~\ref{intro:general} says that if $\alpha_a^r\wedge R$
is a nonzero measure, every nonempty Zariski open contains a
subvariety on which two iterates of $a$ agree and $R$ remains
nonzero. The weight $R$ is a product of positive closed currents
with continuous potentials. A power of a K\"ahler form gives
density when $\rho(A)=r$. If $\rho(A)>r$, we can include a factor
$\alpha_a$ in $R$. An orbit equality would force that factor to
vanish, a contradiction. The use of weights also lets us apply
the assertion successively on the base and in a fiber in (S4).

\heading{From density to rank}
Assume density on the spread. On the maximal factor $M$,
Gao and Habegger's relative Manin--Mumford theorem \cite{GH}
accounts for the abelian coordinates. On a leaf with rational
Betti coordinates, two iterates of each vector lie in the same
line. Their ratio is an algebraic function. The resulting
character equations cut out, over $C$, a variety of dimension
$\rho(A_M)=\dim C+t-s$ (Section~\ref{sec:torusrank}).
The projection to $M$ can be rational. The Chow variety of its
fibers gives a model on which we can apply (S4), and (S3) brings
the resulting variety back to $X$. Its dimension is
$\dim X-\dim M+\rho(A_M)$. Thus \eqref{eq:gain} gives precisely
the missing inequality $\req(A)\le\rho(A)$.

\heading{Rank growth}
The induction in Section~\ref{sec:induction} reduces
\eqref{eq:gain} to a projection $Y\dashrightarrow Z$ with residual
ramification dominating $Z$ and no factor of strictly
intermediate dimension, even on covers of returns. There can also
be one relatively negative line bundle above $Y$.
For $p=\rho(A_Y)$, $r=\rho(A_Z)$ and $a=\dim Y-\dim Z$, we must
prove $p-r=a$.

The key is to measure both ranks on the same local graph.
After slicing the parameter space, the iterates of the section
give an invariant probability on $p$-dimensional germs. Its point
marginal is the equilibrium measure, and the projection of almost
every germ has rank $r$ (Proposition~\ref{intro:markedlimit}).
The arithmetic vanishing in Theorem~\ref{intro:null} supplies
simultaneous small points for the section and the slicing functions.
Equidistribution then allows us to change the currents used to
mark a graph while keeping the same probability.

If $0<p-r<a$, a fiber cuts out a germ of intermediate dimension.
If $p=r$, the germ is a local section over its projection.
In normal coordinates along an inverse orbit, both types of germs
are polynomial graphs. The main difficulty is to show that the
germ is independent of the inverse orbit, once its type and the
rotation on the abelian factor are fixed. Changing the past and
following the two graphs forward would otherwise give a continuous
family of translations of a transverse measure. The strict lower
bound for the smallest vertical Lyapunov exponent excludes these
translations. In the first case, independence contradicts the
density of vertical jets. In the second, it forces rank zero on a
positive-dimensional factor, contradicting Lemma~\ref{lem:zero}.
Sections~\ref{sec:factorproof} and~\ref{sec:lineproof} finish the
two steps of the induction, including the additional line bundle.
\clearpage\tableofcontents

\proofpart{Weighted intersections and the upper bound for the rank}

\section{Comparison of ranks}\label{sec:currents}

\subsection{Spreading out and restricting products}

We work with two related objects. A \emph{test subvariety} is an
irreducible subvariety $A$ of the geometric generic fiber. An
\emph{advance} replaces $A$ by $f^n(A)$. To study variation in a
family we use a \emph{mark}, a section $a$ after pullback to a smooth
irreducible parameter variety $B$, called a \emph{test}. In particular,
taking $B$ to be a resolution of a spread of $A$, the inclusion of the
spread gives a mark on $B$.

A finite derivation of $W\in\EE$ uses finitely many varieties, ample line
bundles, isomorphisms of their powers and morphisms. Choose a single
finite extension of $\CC(S)$ defining them and the chosen components.
After a finite \'etale change over a nonempty open of $S$, spread
everything over a smooth base $U$. Shrink $U$ so that the families
used as integral varieties are flat with geometrically integral fibers,
the polarizations and identities persist, and all the stated images,
dimensions and dominances hold on fibers. In (S4) the common upper bound
on all fiber dimensions follows by properness and upper semicontinuity,
and the matching lower bound by the fiber dimension theorem.
One may spread the finitely many components of each inverse image and
their inclusions before shrinking. These operations are justified by
generic flatness, openness of geometric integrality for proper flat
families and constructibility. In particular the data remain usable
after a further base change whose image is contained in a proper
subvariety of $U$. When a new component is chosen over such a base
later, we spread it over that base separately.

Let $F:\ZZZ\to\ZZZ$ be one of the resulting maps over $U$, polarized
by $L$ with weight $q$. Raise $L$ to a power and use a relative projective
embedding, with Fubini--Study form $\omega_L$. A smooth irreducible
algebraic variety $B\to U$ and a morphism $a:B\to\ZZZ$ over $U$
give a section of the pulled-back family. Write $a_n=F^n a$ and
\[
 \alpha_a=\lim_{n\to\infty}q^{-n}a_n^*\omega_L.
\]
We use $\ddc=(i/\pi)\partial\bar\partial$. In a nonvanishing
local frame $e$ the curvature is $-\ddc\log\|e\|$.

Locally over the base, $F^*\omega_L-q\omega_L=\ddc v$ for a continuous
function $v$, the logarithm of a ratio of metrics, bounded on the
preimage of each compact base box. Thus
the local potentials converge uniformly by the series
$\sum_{j\ge0}q^{-j-1}v\circ a_j$. The resulting positive closed
current satisfies $\alpha_{Fa}=q\alpha_a$ and is unchanged by passage
to an iterate with weight adjusted accordingly. Terms pulled back
from fixed smooth base forms disappear in the normalized limit.

We use products of positive closed $(1,1)$-currents with continuous
local potentials, including smooth semipositive forms and the empty
product $1$. Bedford--Taylor products commute with locally uniform
convergence of such potentials. Their trace measures give no mass to
proper analytic subsets \cite{BT,Dem}. Inequalities of positive
$(1,1)$-currents with continuous potentials may be wedged with these
products, since the positive difference also has continuous potentials.

\begin{lemma}[Restrictions]\label{lem:restrict}
If such a product $R$ on a smooth complex manifold vanishes, its
pullback, defined by the product of the pulled-back factors, vanishes
under every holomorphic map from a smooth manifold. Under a dominant
morphism between smooth irreducible algebraic varieties nonvanishing
also pulls back. One may therefore test nonvanishing on a resolution
of an irreducible algebraic subvariety.
\end{lemma}
\begin{proof}
For a submersion use product coordinates. For a coordinate slice,
approximate the local plurisubharmonic potentials by convolution.
The pairings on parallel slices with a fixed smooth compactly supported
test form vary continuously with the slice parameter, by uniform
convergence of potentials on compact sets. Fubini's formula for the
smooth approximants thus holds in the limit. If the original product
vanishes, the sliced pairings vanish almost everywhere and then
everywhere. Factor a general pullback through the graph and a projection.
Dominance gives submersions over a dense open in characteristic zero,
where nonzero products retain mass. To compare a smooth test in a
singular subvariety with a resolution, take a component of the fiber
product dominating the test and resolve it. The two smooth assertions
apply. The same argument shows that a product nonzero on a local
smooth analytic piece inside an algebraic set is nonzero on a resolution
of some irreducible component containing the piece. One can take a local
lift on a smaller open of the piece by properness and generic smoothness
on the reduced fiber product.
\end{proof}

In particular $\rho(A)$ can be computed on any such resolution
of the spread. Shrinking the base discards only a proper algebraic
subset. After a generically finite dominant change of base, each
component of the pulled-back spread dominating the new base
dominates the old spread. Applying Lemma~\ref{lem:restrict} on
resolutions gives the same rank on each. Density of fiberwise
preperiodic points is also unchanged. Indeed, preperiodicity can
be checked downstairs, and the image of a nonempty open under a
dominant morphism contains a nonempty open.

An orbit equality $F^u a=F^v a$ on a subvariety, $u>v$, implies that
$\alpha_a$ restricts to zero there, since $q^u\ne q^v$.

\subsection{Comparison of polarizations}

\begin{lemma}\label{lem:compare}
On the tests above the following comparisons hold locally over the base.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For an equivariant morphism $\pi:(\ZZZ,F)\to(\YY,G)$, put
$b=\pi a$. Then $\alpha_b\le C\alpha_a$.
\item Polarized commuting maps induce mutually bounded Green currents,
even for distinct polarizations and different weights. This applies to
the induced map on a periodic subvariety and the auxiliary map in (S2).
\end{enumerate}
\end{lemma}
\begin{proof}
If $\pi$ has positive-dimensional image on the generic fiber the
weights agree. Indeed if $M$ polarizes $G$ and the source has dimension
$l$ on that fiber, apply the projection formula to the positive number
$L^{l-1}\cdot\pi^*M$ and use $\deg F=q^l$. If the image is a point,
it is fixed on each fiber after shrinking and $\alpha_b=0$. In the
first case choose $C$ so $CL-\pi^*M$ in additive notation is relatively
ample. It is an eigenbundle of $F$ of weight $q$. Its limiting curvature
is $C\alpha_a-\alpha_b$, positive by taking a relatively very ample
power with a Fubini--Study metric. Independence of the starting metric
follows by division of the bounded difference of potentials by $q^n$.

For the second assertion write $F,H$ for the commuting maps, with
polarizations $(L,q),(M,p)$. Choose $c$ so that $cM-L$ and $cL-M$ are
relatively ample. Then
\[
 c^2p^j L-(H^j)^*L
 = cp^j(cL-M)+(H^j)^*(cM-L)
\]
is relatively ample and an eigenbundle for $F$. Hence the $F$-Green
current $T_{F,L}$ satisfies
$(H^j)^*T_{F,L}\le c^2p^jT_{F,L}$ on every test. Indeed one can
start the iteration on the ample eigenbundle with the difference
metric giving the two sides of this inequality. Its bounded
potential difference from a positive metric disappears in the limit.
Locally on compact base boxes the curvature forms of the two projective
embeddings are bounded by positive multiples of one another after
adding a base K\"ahler form. This follows by comparing ambient
Hermitian forms on the graph of the two embeddings. In particular
$\omega_M\le C(\omega_L+\omega_U)$.
The current $T_{F,L}$ differs from $\omega_L$ by $\ddc$ of a bounded
continuous function there. Pull back the last smooth inequality by
$H^j a$, divide by $p^j$ and let $j$ tend to infinity. The bounded
potential error and the base term disappear, giving
$T_{H,M}\le Cc^2 T_{F,L}$ on tests. Interchange the maps for the
reverse bound. On an invariant subvariety the restricted polarization
gives the restricted current directly from the defining limit.
\end{proof}

\subsection{Variation along a fiber}

\begin{lemma}[Mixed estimate]\label{lem:mixed}
Suppose $\pi$ is as in (S4) with fibers of dimension $k$. Put
$\alpha=\alpha_a$ and $\beta=\alpha_{\pi a}$. Locally on $B$, for a
product $R$ as in Lemma~\ref{lem:restrict} of complementary degree,
\begin{equation}\label{eq:mixed}
 \alpha^{k+1}\wedge R\ \le\ C\beta\wedge\alpha^k\wedge R.
\end{equation}
Here $C$ is independent of $R$. In particular for $r\ge1$,
$\alpha^{k+r}\wedge R\le C^r\beta^r\wedge\alpha^k\wedge R$
with the appropriate complementary degree.
\end{lemma}
\begin{proof}
Use the same weight $q$ by Lemma~\ref{lem:compare}. A point target
allows any weight, and its current is zero. Write $\Omega_X,\Omega_Y$
for the projective forms plus a fixed base K\"ahler form, and
$\omega_X$ for the projective form on the source. Work on the pullbacks
to $B$ over a compact coordinate box. At each target point choose
$k+1$ linear forms in the ambient projective coordinates of the source
having no common zero on its fiber. By properness they define a map
to $\PP^k$ on the preimage of a neighborhood $U_i$ of the point.
The resulting form $\theta_i$ satisfies
$\theta_i^{k+1}=0$ and $\omega_X-\theta_i=\ddc v_i$, where $v_i$ is
the logarithm of the ratio of the two Euclidean norms.
On this preimage
\[
 \omega_X^{k+1}=\ddc P_i,\qquad
 P_i=v_i\sum_{\ell=0}^k\omega_X^{k-\ell}\theta_i^\ell .
\]
Choose finitely many such neighborhoods and a smooth nonnegative
partition of unity $\chi_i$ on the target near the relevant compact
set. On the required supports the $v_i$ are bounded and
$\theta_i\le C\Omega_X$. All forms can be taken from ambient charts,
including at singular points.

Let $b_n=G^n\pi a=\pi a_n$ and let $\psi$ be a smooth nonnegative
compactly supported test function in the base box. Closedness of $R$
gives
\[
 \int\psi\, a_n^*\omega_X^{k+1}\wedge R
  =\sum_i\int a_n^*P_i\wedge\ddc\bigl(\psi\,\chi_i(b_n)\bigr)\wedge R.
\]
Put $A_n=a_n^*\Omega_X$, $D_n=b_n^*\Omega_Y$ and take
$\omega_B$ a fixed local K\"ahler form. On a slightly larger compact
set the masses of $A_n^k\wedge\omega_B\wedge R$ and
$A_n^k\wedge D_n\wedge R$ are $O(q^{nk})$ and $O(q^{n(k+1)})$ by
uniform convergence of normalized potentials. Terms with two
derivatives on $\psi$ are $O(q^{nk})$. Those with one derivative
on each factor are $O(q^{n(k+1/2)})$ by Cauchy--Schwarz for the
positive currents obtained from the summands of $P_i$ after omitting
$v_i$. Indeed $i\partial\chi_i\wedge\bar\partial\chi_i$ is bounded by
a constant times $\Omega_Y$. The remaining terms are bounded above by
\[
 C\int\psi\, A_n^k\wedge D_n\wedge R .
\]
Divide by $q^{n(k+1)}$ and pass to the limit to get
\eqref{eq:mixed}. Absorbing powers of $\alpha$ and then $\beta$ into
$R$ proves the iterated estimate.
\end{proof}

\subsection{Lifting a section through an image}

In (S3) a mark downstairs need not lift over its parameter
space. After enlarging the parameter space, the current of a lift
must account both for the original variation and for the dimension
of the fibers.

\begin{lemma}\label{lem:imagevariation}
Suppose $W=\pi(V)$ in (S3), with $V,W$ of relative
dimensions $l,r$ on a spread as above. Let $a$ be a
section in $W$ over a smooth test $B$ and let $R$ be a
product as in Lemma~\ref{lem:restrict}. If
$\alpha_a^j\wedge R$ is a nonzero measure on $B$, there
exist a smooth irreducible test $D$ proper and dominant
over $B$ by $p$, a lift $c$ of $ap$ to $V$ and a
K\"ahler form $\omega_D$ such that, for
$h=\dim D-\dim B\ge l-r$,
\begin{equation}\label{eq:imagevariation}
   \alpha_c^{j+l-r}\wedge p^*R\wedge\omega_D^{h-(l-r)}\ne0 .
\end{equation}
\end{lemma}
\begin{proof}
Take a projective resolution $D$ of a component of
$B\times_W V$ dominating $B$ and the tautological lift $c$.
Each component of a fiber of $V\to W$ has dimension at
least $l-r$ by the fiber dimension theorem applied over the
given parameter. Take $\omega_D$ from a quasi-projective
embedding. By Lemma~\ref{lem:compare} the left hand side of
\eqref{eq:imagevariation} dominates locally a positive multiple of
\[
       p^*(\alpha_a^j\wedge R)\wedge
             \alpha_c^{l-r}\wedge\omega_D^{h-(l-r)} .
\]
Over a dense open in $B$ the map $p$ is smooth and the last
$h$ factors have positive integral on a fiber. Indeed $c$
is generically finite there onto an $h$-dimensional image
on the components meeting the resolution open. The class of
$\alpha_c$ there is the pullback of an ample class on this
image, so its indicated mixed intersection with the ample
class of $\omega_D$ is positive. The pushforward of the last
$h$ factors on this open is a positive constant by closedness,
and the projection formula holds by successive multiplication
by continuous base potentials and application of $\ddc$.
The open has full measure for $\alpha_a^j\wedge R$.
\end{proof}

\section{Inverse branches and conditional measures}\label{sec:primitiveflat}

Let $f:Y\to Y$ be a polarized endomorphism of a normal complex
projective variety of dimension $m$, with very ample polarization
$L$ of weight $d>1$. Use the metric of the projective embedding.
Put $D=d^m$, $\lambda=\sqrt d$ and write
\[
        \mu=\frac{T_{f,L}^m}{\deg_L Y},\qquad J=\supp\mu
\]
for the equilibrium probability and its support. Continuous
potentials on a resolution show that $\mu$ gives no mass to proper
local analytic subsets. The identity $f^*T_{f,L}=dT_{f,L}$ gives
$f^*\mu=D\mu$ on the unramified locus, hence everywhere since
the omitted sets and their images are null. The same construction
applies to the return on the normalization of a periodic subvariety.
In the inverse branch argument we assume $m\ge1$.

\subsection{Inverse branches on a normal projective variety}

Choose a finite linear projection
$p:Y\to\PP^m$ from the embedding. For almost
every center $y$ for $\mu$, all fibers over
$p(y)$ for $pf^n$ are unramified and in the
smooth locus. For a general line $\ell$ through
$p(y)$ use the curve $C=p^{-1}\ell$ and its
inverse images by all $f^n$. They are smooth,
avoid the singular loci, and meet the prescribed
countable list of divisors on the respective
levels transversally at general points. Here
and below general choices allow countably
many proper algebraic exclusions. In particular
we can take $C$ irreducible. For $m=1$ use
$C=Y$ throughout.

Indeed, without specifying a center these
are the Bertini assertions for the base
point free systems, iterating down to dimension
one. For irreducibility the system on each
successive variety gives a finite morphism
onto a space of dimension at least two before
the last cut. The exclusions in the space
of lines remain proper in the family through
a general point, by the point-line incidence.
We impose this also for the images of the
centers. To prescribe transversality for
the inverse curves to a divisor it suffices
that the image line meet the image divisor
transversally in its smooth locus away from
the critical values of the finite map of
divisors.

Remove from $C$ the intersections with the
first $M$ forward images of $\supp R_f$,
where $R_f$ is the ramification divisor.
On the remaining curve the total ramification
of $f^{-n}C\to C$ is bounded by
\begin{equation}\label{eq:normalbranch}
                         c D^n d^{-M}.
\end{equation}
Intersect with $C$
the identity
\[
       D^{-n}(f^n)_*R_{f^n}
                 =\sum_{j=1}^n D^{-j}(f^j)_* R_f .
\]
The term of index $j$ has $L$-degree
$d^{-j}\deg_L R_f$. The same bound applies
to the sum of the contributions of steps
$j>M$ even over the points removed. The
total area of the source curves is
$d^{(m-1)n}\deg_L Y$.
On a simply connected disc of the remaining
curve we lose at most $2c D^n d^{-M}$ labels
to monodromy. Loops about the branch values
generate and move at most twice the total
ramification order in all. A fixed label
gives a univalent branch extending across
the punctures. On any fixed compact subdisc
we can further discard $o(D^n)$ labels and
have diameters tending to zero. Indeed use
the area bound with cutoff $d^{-n/2}$ and
\cite[Lemma~1.55]{DSinverse} in the ambient
space on a finite chain of discs.

For almost every $y$ the uniform measures on
the $n$th inverse points converge to $\mu$.
To see this take almost every pair $y,y'$
for $\mu\times\mu$. The line joining their
projections satisfies the above conditions
since all excluded conditions on pairs are
proper algebraic. Connect them on $C$ by
a simple arc avoiding the countably many
forward critical values on that curve.
A thin simply connected neighborhood avoids
the first $M$ images. The inverse averages
of a continuous test function at the two
endpoints differ in the limit superior by
at most $4c d^{-M}$ times its sup norm.
Let $M$ tend to infinity and integrate over
$y'$ using balance. A countable dense set
of test functions suffices. In particular
we have mixing, by integration against a
second test function.

Fix $0<\epsilon<1$. At almost every such center there are a
coordinate ball $B$ and a constant $C_B$ such that, for all
sufficiently large $n$, at least $(1-\epsilon)D^n$ inverse
branches $\sigma$ of $f^n$ satisfy
\begin{equation}\label{eq:flatshrink}
        \operatorname{diam}\sigma(B)+\sup_B\|D\sigma\|
                         \le C_B\lambda^{-n}
\end{equation}
in the ambient metrics. Choose $M$ so that $2c d^{-M}<\epsilon/4$
and take a small $p$-chart avoiding the first $M$ images. For each
general line direction the preceding argument gives univalent
branches on its disc. The sum of their areas divided by $D^n$ is
at most $(\deg_L Y)d^{-n}$. Discarding those with area greater
than $4(\deg_L Y)d^{-n}/\epsilon$ loses at most a further
$\epsilon/4$ of all labels. Averaging over directions, at most a
fraction $\epsilon$ of the labels fail on more than half the
directions. For each remaining label the disc and
extension estimates of
\cite[Theorem~1.54 and Lemma~1.55]{DSinverse}
give \eqref{eq:flatshrink}. In detail,
after shrinking each disc by a fixed factor
the diameter is $O(\lambda^{-n})$. The
germ at its center extends on a neighborhood
of the disc by the inverse theorem. On the
disc the map is unramified in the ambient
space since $C$ and its full inverse are
smooth and the restricted map is unramified.
For a compact subfamily of directions of
measure at least $1/3$ these germs give
holomorphic coordinates on a neighborhood
of the union of shorter discs. One can take
the maximal open set of radial segments
from the center admitting the specified
continuation with no critical points. The
germs along them depend holomorphically
on the endpoint by local uniqueness on
finitely many overlapping charts. Apply
the extension estimate in affine coordinates
about the inverse value in the ambient
projective space. The extension has image
in $Y$ and satisfies the inverse identity by
holomorphy, and Cauchy's estimate gives the
derivative bound on a smaller ball. The
measurability in the count over directions
also follows by continuation along compact
subdiscs.

\begin{lemma}[Returning inverse branches]\label{lem:returns}
Every nonempty Zariski open of $Y_{\rm reg}$ contains a coordinate
ball $B'$ with the following property. For some $c_0>0$ and
arbitrarily large $n$ there are at least $c_0D^n$ inverse branches
of $f^n$ defined near $\overline{B'}$. They send $\overline{B'}$
into pairwise disjoint compact subsets of $B'$ and have Lipschitz
constant at most $1/2$ in these coordinates.
\end{lemma}

\begin{proof}
Choose a typical center $y\in J$ and a ball $B$ as in
\eqref{eq:flatshrink} inside the given open. Along a subsequence
the measures placing mass $D^{-n}$ at each selected $\sigma(y)$
converge to a nonzero measure $\nu\le\mu$, by convergence of the
full inverse averages. Since $\mu(B)>0$, convergence of the inverse averages
against a continuous nonnegative function supported in $B$ of
positive integral gives an unramified inverse in $B$ for
$\mu$-almost every point. Choose such a point
$z\in\supp\nu$ and a local inverse $\tau$ of $f^\ell$ with
$\tau(z)\in B$.

Choose a concentric ball $B'\Subset B$ containing $\tau(z)$ and
neighborhoods $V_0\Subset V$ of $z$ with $\tau(\overline V)\subset
B'$. Since $\nu(V_0)>0$, at least $c_1D^n$ selected centers lie
in $V_0$ for all large $n$ in the subsequence, for some $c_1>0$.
By \eqref{eq:flatshrink} their branches send $\overline{B'}$ into
$V$ and the derivatives of $\tau\sigma$ tend uniformly to zero
there. The images of $\overline{B'}$ are disjoint. Indeed a common
image point would have the same argument under $f^{n+\ell}$,
and uniqueness of the inverse germ would identify the branches.
This gives the assertion with lengths $n+\ell$ and
$c_0=c_1D^{-\ell}$.
\end{proof}

Each of these contractions has a fixed point, so repelling periodic
points meet every nonempty Zariski open. For a periodic divisor of
positive dimension apply the lemma to the return on its normalization
over the smooth locus of the divisor. A periodic prime on a
curve is itself a periodic point.

\subsection{Disintegration for a factor}

Let $\pi:(Y,h)\to(X,f)$ be a dominant
equivariant morphism of normal polarized
systems of common weight $d$, of dimensions
$n$ and $b$. Write $a=n-b$, and let $S,T$
be their respective Green currents. For
any nonzero product of top degree in
$S,\pi^*T$, normalization to total mass
one gives the same equilibrium probability
$\mu_Y$. Indeed the normalized power of
$S+\pi^*T$ is ergodic by
Section~\ref{sec:primitiveflat}, since the
sum is the Green current of an ample
polarization. Each summand in the power
is invariant as a measure by the pullback
equation and degree, with no mass on proper
analytic sets. Thus every nonzero summand
gives the same probability. In particular
this argument with the identity proves
independence of the polarization.

On a good open of the base let
$c=\int_{Y_x} S^a$ be the constant positive
fiber degree. Then
\begin{equation}\label{eq:spandis}
        \pi_*\mu_Y=\mu_X,\qquad
        \mu_Y=\int \mu_{Y,x}\,d\mu_X(x),
             \qquad
        \mu_{Y,x}=c^{-1}(S|_{Y_x})^a .
\end{equation}
Indeed use the product $S^a\wedge\pi^*T^b$.
On the submersion locus this is Fubini in
local coordinates, first wedging with the
top base product and then multiplying
successively by continuous potentials and
applying $\ddc$. The omitted loci carry no
mass on $Y$ or on the general fibers,
using resolutions there. The fiber
degree gives the normalization. In
relative dimension zero these conditionals
are uniform on the general finite fiber.

If $Y_x$ is geometrically integral for
general $x$, then
\begin{equation}\label{eq:spanpush}
                          h_*\mu_{Y,x}=\mu_{Y,f x}
                                      \quad\text{almost surely}.
\end{equation}
Indeed $h$ gives a finite surjection of
general fibers, of degree $d^a$ by comparison
of fiber degrees. Apply projection formula
and $h^*S=dS$. The balance identity on each such fiber is
\[
                       (h|_{Y_x})^*\mu_{Y,f x}=d^a\mu_{Y,x}.
\]
For a rational factor take the normalization of its graph
and work off the exceptional sets. Under an equivariant
birational change the measures agree there by
\eqref{eq:spandis} with $a=0$. Thus the disintegration
and the identities on general fibers hold on the common
open. We write $J_x$ for the support of the conditional
measure, using its closure on the projective fiber.
\subsection{Continuation along curves}\label{sec:arcs}

We isolate the counting argument used to continue vertical jets
and, later, a local metric along a complete curve in a fiber.
Call a point ordinary if it is smooth and avoids the forward
branch divisors and the images of the singular locus. We may
exclude further countably many proper algebraic subsets.

\begin{lemma}\label{lem:arcs}
Let $K$ have equilibrium measure $\beta>0$. Use a general
curve $C$ as above, or any smooth curve with smooth full inverse
curves, transverse to the branch divisors, for which the late
ramification bound \eqref{eq:normalbranch} and the area bound
$O(D^nd^{-n})$ hold. Let $y_*$ be an ordinary point on $C$
such that the proportion of inverse points in $K$ tends to
$\beta$ along a subsequence at $y_*$ and every inverse point
of $y_*$. Fix $\epsilon>0$.
\begin{enumerate}
\item Along two simple arcs from $y_*$ to a common ordinary
endpoint, otherwise ordinary, there are lifts by the same
iterate with the same inverse germ at that endpoint. The first
lift starts in $K$ and both lie within distance $\epsilon$ of
its starting point. The second arc may also start at another
ordinary point on another such curve.
\item Let a simple arc from $y_*$ end at a general point of
a prime $E$, ordinary up to its endpoint. Prescribe a lift at
the endpoint through a prime $A$ outside all forward branch
divisors with $f^j A=E$ and index $e$. There is a lift by
a longer iterate starting in $K$, of diameter $<\epsilon$,
whose last $j$ steps follow the prescribed branch. The inverse
extends at the endpoint as a local isomorphism in an $e$th
root of a transverse coordinate.
\end{enumerate}
\end{lemma}
\begin{proof}
Take thin simply connected neighborhoods of the two arcs
avoiding the first $M$ branch sets, where $4cd^{-M}<\beta/4$
and $c$ works for both curves. Match labels at the endpoint.
Of at least $\beta D^n/2$ labels starting in $K$ along the
first arc for large $n$ in the subsequence, at most
$4cD^nd^{-M}$ are lost to monodromy. Discard $o(D^n)$
more to make both diameters $<\epsilon/2$ by the area
estimate. Unramified inverses with the same value at the
endpoint have the same ambient germ.

For the second assertion take $M\ge j$ with
$2cd^{-M}<\beta D^{-j}/4$. Use the disc of the prescribed
cycle over a thin neighborhood of the arc meeting no other
branch values through level $M$. At its endpoint there is
no further branching by the choice of $A$ and generality.
Over a chosen lift of $y_*$ at level $j$ at least
$\beta D^{n-j}/2$ further inverse points lie in $K$ for
large $n-j$ in the subsequence. Ramification of these
further sheets is bounded by the tail of
\eqref{eq:normalbranch}, since it enters the tower formula
with multiplicities. The same monodromy and area estimates
give a small univalent sheet on the lifted disc. At the
endpoint the first $j$ inverse steps have the local model
$(t,z)\mapsto(t^e,z)$ in the forward direction, which proves
the root coordinate assertion.
\end{proof}

For every measurable $K$ of positive measure the subsequence
in Lemma~\ref{lem:arcs} exists at almost every center and
simultaneously at all its inverse points. Indeed the inverse
averages of $\mathbf1_K$ converge in $L^1(\mu)$ by continuous
approximation and balance. Take an almost everywhere convergent
subsequence and use balance and countable intersection.
For an open ball $V$ meeting $J$ we may take $K$ compact in $V$
and $\epsilon$ smaller than its distance to the complement.
We may also choose the projection $p$ unramified at general
points of every prime in the countable list under consideration.

\section{Weighted intersections and special subvarieties}\label{sec:force}

Let $B$ be smooth irreducible of dimension $b$. Suppose
$\ZZZ\to B$ is projective flat with integral fibers of dimension
$r\le b$, equipped with a polarized endomorphism $F$ over $B$ of
weight $q$ and a section $a$. For a product $R$ of $b-r$ positive
closed $(1,1)$-currents with continuous potentials on $B$, consider
the measure $\alpha_a^r\wedge R$. The role of $R$ is to remember
variation needed for a later step of the derivation.

\begin{lemma}[Weighted intersections]\label{lem:force}
If $\alpha_a^r\wedge R\ne0$, inside any prescribed nonempty Zariski
open $B^\circ\subset B$ one can find an irreducible algebraic
subvariety $C$ closed in $B^\circ$ such that
\[
 F^u a|_C=F^v a|_C\quad\text{for some }u>v\ge0,\qquad
 R|_{\widetilde C}\ne0
\]
on a resolution of $C$.
\end{lemma}

\begin{proof}
Replace $B$ by $B^\circ$ using the no-mass property. For $r=0$ the
section is fixed. Assume $r>0$. We adapt the use of returning inverse
branches in the forced-intersection arguments of
\cite[Proposition~1.5 and Theorem~2.6]{Gau} and \cite{DM}. To keep track of $R$, we first intersect with smooth
forms on finitely many branches, and only then let their lengths grow.

\smallskip\noindent\emph{The limit of the forward graphs.}
Write $a_n=F^n a$, viewed as a graph over $B$ in $B\times\PP^M$
for a relative embedding. Let $\omega$ be the projective form and
$\lambda$ a K\"ahler form on a relatively compact base box. On
compact subsets, for $0\le j\le r$,
\begin{equation}\label{eq:graphmass}
 \int (a_n^*\omega)^j\wedge\lambda^{r-j}\wedge R=O(q^{nj}).
\end{equation}
This follows from convergence of the normalized potentials. The
positive closed currents $q^{-nr}(a_n)_*R$ have locally bounded mass
and any local cluster limit $T$ satisfies $T\wedge\lambda=0$.
If $p$ denotes the projection to the base, then
\[
 p_*(T\wedge\omega^r)=\alpha_a^r\wedge R=:\mu,\qquad
 T=\int_B \frac{[\ZZZ_s]}{\deg_L\ZZZ_s}\,d\mu(s).
\]
Here is the justification for the second equality. Positivity and
$T\wedge\lambda=0$ imply that all coefficients involving horizontal
test directions vanish by Cauchy--Schwarz. Disintegrate the remaining
coefficients against the projection of their trace measure, which
is $\mu$ up to the normalization of the trace. Testing closedness
against a base function times a vertical form, first for a countable
dense set of forms, gives closed currents of bidimension $(r,r)$
on almost every fiber. Their support is in $\ZZZ_s$. On its smooth
locus a closed current of this dimension supported there is a constant
multiple of integration. The singular locus has smaller dimension and
carries no closed order-zero current of this bidimension by the support
theorem \cite[Ch.~III, \S2.C]{Dem}. Irreducibility and the pairing with $\omega^r$
give the formula. In particular every cluster limit is the same. Here and below
one current is tested at a time on a relatively compact box, so a
locally bounded family gives the asserted convergence by exhaustion.

\smallskip\noindent\emph{Many branches in one chart.}
Fix $s_0\in\supp\mu$. Apply Lemma~\ref{lem:returns} to the
normalization of $\ZZZ_{s_0}$ with its induced map, in the open
over the smooth locus. The lifted map is polarized by the finite
pullback of $L$. For arbitrarily large $m$ there are at least
$c_0q^{mr}$ returning branches on a single ball $D$. Choose $m$
so large that their number $N$ satisfies
\begin{equation}\label{eq:Nbranch}
                         N>q^{m(r-1/2)}.
\end{equation}
The two ends of every branch lie in the smooth locus of the original
fiber. Flatness gives relative smoothness there. By the implicit
function theorem and compactness of $\overline D$ the branches extend
to inverse branches $b_i(s,z)=(s,b_{i,s}(z))$ of $F^m$ in a product
chart $U\times D$ over a polydisc about $s_0$. Shrinking $U$ keeps
their fiber images in one relatively compact subdomain of $D$,
with disjoint closures and a common Lipschitz constant less than one
in $z$. For a related construction on a resolution see
\cite[Proposition~3.1 and proof of Theorem~1.1]{DNT}.

\smallskip\noindent\emph{A positive intersection in the limit.}
For a word $w=i_1\cdots i_j$ let $b_w=b_{i_1}\cdots b_{i_j}$
denote composition in the displayed order. The empty word gives the
identity. Let $\kappa$ be a smooth nonnegative volume form of integral
one on $D$ with compact support, pulled back independently of $s$,
and $\kappa_w=(b_w)_*\kappa$, extended by zero. These forms are
closed and smooth. Choose a nonnegative smooth cutoff $\chi$ supported
in $U$, positive at $s_0$. For fixed $n$ set
\[
 I_w=\int_U\chi\, a_n^*\kappa_w\wedge R .
\]
The pullback is interpreted in the relative smooth
chart with extension by zero outside the fiber support. The graph limit gives
$q^{-nr}I_{\varnothing}\to\int\chi(s)(\deg_L\ZZZ_s)^{-1}d\mu(s)>0$.
Each $\kappa_i-\kappa$ has a smooth primitive $\eta_i$ for the real
exterior derivative, with support compact in the fiber direction
uniformly over $\supp\chi$. Indeed, contracting the base polydisc to
its center gives the homotopy primitive for the difference with the
central restriction. On $D$ the latter top form has integral zero and
therefore has a compactly supported primitive.

For each $i$ and $j$,
\begin{equation}\label{eq:increment}
 \sum_{|w|=j}|I_{wi}-I_w|
       \le C q^{(n+mj)(r-1/2)}.
\end{equation}
In fact $\kappa_{wi}-\kappa_w=d((b_w)_*\eta_i)$. Move $d$ to
$\chi$ by Stokes. On $a_n^{-1}(b_w(U\times D))$ the pulled-back
primitive equals $a_{n+mj}^*\eta_i$, and these open sets are disjoint
for words of length $j$. For $l=n+mj$ put $A_l=\lambda+a_l^*\omega$.
The relevant pieces of $\eta_i$ have type $(r,r-1)$ or $(r-1,r)$.
In product coordinates their coefficients are bounded on the fixed
supports. Cauchy--Schwarz bounds the absolute integral on each piece
by a constant times
\[
 \left(\int_{\rm piece} A_l^r\wedge R\right)^{1/2}
 \left(\int_{\rm piece} A_l^{r-1}\wedge\lambda\wedge R\right)^{1/2},
\]
where the pieces are cut down to $\supp d\chi$. This follows by
expanding the form in coordinate differentials, pairing $r$ of them
with $r-1$ and one derivative of $\chi$, and using positivity of $R$.
It also follows by smooth approximation of the factors of $R$.
Sum over the disjoint pieces and apply \eqref{eq:graphmass}.

Give infinite words $\xi$ the uniform Bernoulli measure and let
$\xi|j$ denote the first $j$ letters of $\xi$. From \eqref{eq:increment},
\[
 \mathbb E\sum_{j\ge0}|I_{\xi|(j+1)}-I_{\xi|j}|
 \le C q^{n(r-1/2)}
     \sum_{j\ge0}\left(\frac{q^{m(r-1/2)}}{N}\right)^j .
\]
For large fixed $n$ this is less than $I_{\varnothing}/2$ by
\eqref{eq:Nbranch} and the graph limit. Thus on a set of positive
measure the sum of the absolute increments is less than
$I_{\varnothing}$, and $I_{\xi|j}$ converges to a positive limit.
Uniform contraction gives holomorphic limits
$b_{\xi,s}=\lim_j b_{\xi|j,s}(z)$ independent of $z$. Periodic
words give periodic sections and approximate every such limit
locally uniformly.

\smallskip\noindent\emph{Excluding excess intersections.}
For this fixed $n$ and almost every $\xi$, the analytic incidence
$a_n(s)=b_{\xi,s}$ in $U$ is empty or has pure codimension $r$.
To see this, take an affine complex slice of dimension $r-1$ in
$U$ and a compact subbox in it. A word $w$ of length $j$ that
can produce a hit there must give a point of the graph
\[
   a_n(s)=(s,b_{w,s}(z)),\qquad z\in D_0\Subset D,
\]
where $D_0$ contains all the tail values. In the product of the slice
with $D$ the same equation with $z\in D$ defines a closed analytic
graph over an open subset of the slice. It is the graph of
$a_{n+mj}$ in this chart on that subset. Its dimension is $r-1$
and graphs for distinct $w$ are disjoint. Each hit costs a uniform
positive volume on a slightly larger compact box by local monotonicity
of volumes of analytic sets. Their total volume is
$O(q^{(n+mj)(r-1)})$ by uniform convergence of potentials restricted
to the fixed slice, as in \eqref{eq:graphmass}, now without $R$.
Dividing by $N^j$ and letting $j$ grow gives probability zero.
For $r=1$ this is simply counting on a point.

Take a countable dense family of such slices and compact exhaustions.
A component of dimension $\ge b-r+1$ would meet one of them, since a
transverse intersection at a regular point persists under a small
perturbation of the slice. The incidence is given locally by $r$
equations, hence no component has smaller dimension than $b-r$.
This proves the assertion.

\smallskip\noindent\emph{Passing to periodic sections.}
Choose a word with proper incidence $Z_\xi$ and positive limit.
We claim that
\begin{equation}\label{eq:limitinc}
 \lim_{j\to\infty}I_{\xi|j}
   =\int\chi\,[Z_\xi]\wedge R
\end{equation}
with the local complete-intersection multiplicities. For $z$ in
$\supp\kappa$ the equations
$a_n(s)=(s,b_{\xi|j,s}(z))$ converge uniformly on compact sets to
the limiting equations. Near each zero choose a small product of
polydiscs in which projection of the limiting zero set to $b-r$
coordinates is finite, with no zeros on the boundary in the other
$r$ coordinates. This remains true on smaller base polydiscs for
all large $j$, uniformly in $z$. The number of zeros on each vertical
slice, counted with multiplicity, is constant by the argument principle.
Thus these proper intersection cycles converge locally to $[Z_\xi]$,
with locally bounded masses. Equivalently, one may use convergence
of the finite multigraphs, taking finitely many generic projections
to control volume. Off the limiting incidence a compact set misses
all sufficiently late cycles.

Wedging with $R$ respects this convergence. For one factor $\ddc u$
use $\ddc(u[Z_j])$ and continuity of $u$ with the local mass bound.
Iterate this argument, using positivity to bound masses on smaller
compact sets. The estimates are uniform in $z$, as is also seen by
taking any sequence $z_j\in\supp\kappa$. Finally $I_{\xi|j}$ is the
average of the pairings with these cycles against $\kappa(z)$.
Indeed on the branch domain $b_{\xi|j}^{-1}a_n=a_{n+mj}$ in the chart,
so integration along the fibers of its vertical coordinate gives the
identity for smooth weights. The same local mass bounds and uniform
approximation of potentials give it for $R$. A partition of unity
near $\supp\chi$ proves \eqref{eq:limitinc}.

Now repeat the first $j$ letters of $\xi$ periodically and let
$j$ tend to infinity. The proper-cycle argument just given shows
that some periodic section has positive pairing with $R$ on
the support of $\chi$.
Let $\ell$ be a period of the word. The derivative of the
return inverse branch has norm less than one, so the vertical
derivative of $F^{m\ell}-\mathrm{id}$ at the periodic section is
invertible in the smooth chart. Thus the local incidence near a hit
agrees with the algebraic equality $F^{n+m\ell}a=F^n a$ by the
implicit function theorem. The product with the analytic cycle is
computed on its regular part, since it is the pushforward from a
resolution by the local potential formula and gives no mass to the
exceptional subset. Consequently an algebraic component of this
equality has nonzero restricted $R$. This gives $C$.
\end{proof}

\subsection{One intersection statement for the four rules}\label{sec:transfer}

\begin{theorem}\label{intro:general}
Fix a derivation of $W\in\EE(X,f)$ and a spread as in
Section~\ref{sec:currents}. Let $r=\dim W$.
For every smooth irreducible test $B\to U$ and section $a$
in the spread of $W$, suppose
\[
                       \alpha_a^r\wedge R\ne0 ,
\]
where $R$ is a product as in Lemma~\ref{lem:restrict} of degree
$\dim B-r$. Every nonempty Zariski open of $B$ contains an
irreducible subvariety $C$, closed in that open, on which
$a$ satisfies an orbit equality and $R$ restricts nontrivially
to a resolution.
\end{theorem}

\begin{proof}
We induct on the derivation. If the restricted product has
degree smaller than the dimension of the resolution, multiply
it by a complementary power of a K\"ahler form before applying
the theorem again. This preserves nonvanishing. A conclusion
for a dominant change of test descends by taking the closure
of the image inside the given open. Indeed the orbit equality
is closed and Lemma~\ref{lem:restrict} detects nonvanishing
on the image.

\smallskip\noindent\emph{(S1).} Move $W$ forward to a periodic image
and take a return iterate. The dimension stays the same, and
$\alpha_a$ is multiplied by a positive scalar. Restrict to the
invariant image and apply Lemma~\ref{lem:force}. An orbit equality
for the resulting section pulls back to one for the initial section.

\smallskip\noindent\emph{(S2).} By Lemma~\ref{lem:compare} the
nonvanishing persists for the auxiliary map $H$ on the periodic
ambient variety. Apply the assertion for $H$. At the generic point
of the resulting $C$, an $H$-preperiodic point is $F$-preperiodic
since $F^k$ preserves the finite equalizer of the two $H$-iterates. An
equality at the generic point holds on $C$.

\smallskip\noindent\emph{(S3).} Let $W=\pi(V)$ as in
Lemma~\ref{lem:imagevariation}. Use that lemma with $j=r$
and the given $R$. It gives a lifted section $c$ on $D$ with
$\alpha_c^l\wedge R_D\ne0$, where
$R_D=p^*R\wedge\omega_D^{h-(l-r)}$.
Applying the
assertion for $V$ and projecting the resulting subvariety gives
the desired equality for $a$. Nonvanishing of the restricted $R_D$
requires that of $p^*R$.

\smallskip\noindent\emph{(S4).} Let $W$ be a component above
$V$ as in (S4), let $k$ be the common fiber dimension and put
$v=\dim V=r-k$ on the geometric generic fiber. For $b=\pi a$,
Lemma~\ref{lem:mixed} gives
\[
                  \alpha_b^v\wedge\alpha_a^k\wedge R\ne0.
\]
Apply the assertion for $V$ with weight $\alpha_a^k\wedge R$.
On a resolution of the resulting subvariety the point $b$
satisfies a fixed orbit equality and $\alpha_a^k\wedge R$
is still nonzero. Choose a geometric generic component of the
fiber over $b$ containing $a$, after a finite extension of the
function field. It has dimension $k$ by purity and is preperiodic
since the finite maps send components to components. Spread it
and its periodic image over a smooth open of the new test.
Apply the argument of (S1) with weight $R$, multiplying by a
complementary power of an ample form if necessary. This gives an
orbit equality for $a$ with nonzero restricted $R$, which descends
to the original test.
\end{proof}

\begin{cor}\label{cor:intrinsic}
For a section $a$ as in Theorem~\ref{intro:general} one has
$\alpha_a^{r+1}=0$. Consequently $\rho(A)\le\req(A)$, and
equality implies density of preperiodic points on the spread.
\end{cor}
\begin{proof}
Write $b=\dim B$. If $\alpha_a^{r+1}\ne0$, then $b>r$ and the
theorem applies with $R=\alpha_a\wedge\omega_B^{b-r-1}$ for a
K\"ahler form $\omega_B$. On the resulting $C$ the equality
$F^u a=F^v a$, $u>v$, gives
$(q^u-q^v)\alpha_a|_{\widetilde C}=0$, contradicting the
choice of $C$.

Take a member of dimension $\req(A)$ containing $A$, and let
$B$ be a resolution of a spread of $A$ carrying the tautological
section. The vanishing just proved gives the upper bound.
At equality apply the theorem with $R=\omega_B^{b-r}$.
Each nonempty open meets an orbit equality. The image of
these points is dense in $\XX$ by dominance.
\end{proof}

\subsection{Extension of the field of constants}\label{sec:constants}

Let $k\subseteq K$ be algebraically closed fields of characteristic
zero and let $X,f,A$ be defined over $k$. Two properties of $A$ are
unchanged after extension to $K$.

First, each equalizer of distinct iterates is finite. A
positive-dimensional component would have positive-dimensional image
under the earlier iterate, fixed pointwise by a return. Restricting
the polarization to a curve in this image contradicts the degree
formula. Thus all preperiodic points over $K$ already lie in $X(k)$.
Their density in $A$ is unchanged, as one sees by expanding the
coefficients of a polynomial over $K$ in a basis over $k$.

Second, membership in $\EE(X,f)$ is unchanged. A finite derivation
over $k$ extends to $K$. Conversely, spread a derivation over $K$,
including the chosen components, over an integral variety of finite
type over $k$, keeping $X,f,A$ fixed. The argument of
Section~\ref{sec:currents} gives a nonempty open on which all the
rules used in the derivation hold on fibers. Specializing at a
$k$-point gives the required derivation.

Over $\CC$ every member of $\EE$ has dense preperiodic points by
Corollary~\ref{cor:intrinsic} over a point, since its Green rank
equals its dimension. The two observations extend this implication
to any algebraically closed field of characteristic zero by taking
a field of definition of finite transcendence degree, passing to
its algebraic closure and embedding it in $\CC$.

\proofpart{Reduction to rank growth}

\section{Rational factors and ramification}
To deduce the rank equality from density we will first construct
a factor by finding an invariant subfield. Rule (S4) needs a morphism
with fibers of pure constant dimension, whereas the factor map
can be rational. Also, passing to a model on which the map is
regular must preserve the rank of the test. We treat the first
issue with Chow varieties and the second with degrees of graphs.

\subsection{Rational factors of polarized systems}\label{sec:chowlift}

All fields of constants in this subsection are algebraically
closed of characteristic zero. For a rational factor $X\dashrightarrow Y$
we identify $k(Y)$ with its image by pullback. The normalization
of the graph carries a polarized morphism by restriction of the
product polarization, followed by finite pullback. The same
construction works for the graph of several factors. If a finite
field extension of $k(X)$ carries an endomorphism extending $f^*$,
normalization of $X$ in the extension gives a finite equivariant
cover. Indeed the local integral closures pull back into the
corresponding integral closures. Pullback of the polarization
of $X$ gives the new polarization.

Suppose $K\subset k(X)$ is a subfield preserved by $f^*$, meaning
$f^*K\subset K$. It is finitely generated over $k$ and finite
over $f^*K$. Its relative algebraic closure in $k(X)$ is finite
over $K$ and is again preserved. When $K$ is relatively algebraically
closed the generic fiber of the rational projection is
geometrically integral. We explain how to take a polarized model
of this field and at the same time make the projection
equidimensional.

\begin{lemma}\label{lem:chowmodel}
Let $\pi:(X,f)\to(Y,g)$ be an equivariant surjection
of normal polarized projective varieties with connected fibers.
There is a commutative equivariant diagram of polarized
systems
\[
\begin{tikzcd}
    X'\arrow[r]\arrow[d,"\pi'"] & X\arrow[d,"\pi"]\\
    Y'\arrow[r,"\tau"] & Y
\end{tikzcd}
\]
with normal varieties in the top and bottom left,
projective birational horizontal arrows and all
fibers of $\pi'$ pure of the same dimension.
\end{lemma}
\begin{proof}
Take positive dimensional $Y$, the other case being
immediate. Write $r=\dim X-\dim Y$, and choose a very
ample polarization $L$ for $f$ of weight $d$. The weight
of $g$ is also $d$, by applying the projection formula
to the product of $r$ copies of $L$ with $\dim Y$ copies
of a polarization from $Y$. The generic fiber is
geometrically integral by normality, connected fibers,
Stein factorization and characteristic zero. Over a
dense open the fibers are integral of common degree $m$
for $L$. Take the normalization $Y'$ of the graph of
the rational map from $Y$ to the Chow variety of such
$r$-cycles. For $a\in Y'$ write $C_a$ for the cycle
and let $P$ be the line bundle of the Chow coordinates
on $Y'$. On a dense open the rational lift $g'$ of $g$
satisfies
\[
                        f_* C_a=d^r C_{g'a}.
\]
Indeed the image is the entire next fiber by finiteness
and dimension, and degrees give the factor $d^r$.

This relation holds on the entire graph closure of
$g'$. One can specialize along curves, since taking
the cycle of a proper family over a discrete valuation
ring commutes with finite pushforward. Concretely,
take the closures of the generic components with their
multiplicities and intersect with the divisor of the
uniformizer. These intersections give the special
Chow cycles, and the projection formula gives the
claim. For a fixed $a$ there are only finitely many
choices of the second point of the graph since its
base point and cycle are prescribed and normalization
is finite. The graph is therefore finite birational
over the normal source, proving regularity of $g'$.

We detail the polarization. The Chow coordinates of
the cycles $C_a$ in the embedding by $dL$ give a
morphism from $Y'$ by the same specialization argument.
Its hyperplane bundle is $d^{r+1}P$ in additive notation.
Indeed, restrict the Chow forms in the new embedding
to $r+1$ sections that are each products of $d$
hyperplane sections in the old embedding. This is
a linear operation on the form coefficients with no
base point, since general such sections have empty
common intersection on the cycle. The result is the
product of the $d^{r+1}$ old Chow forms, one for each
choice of a factor from each section. This identity
follows by the incidence condition and the degrees
for an integral cycle and by multiplication for cycles
with multiplicities. Alternatively restrict to the
sections $f^*s_i$ for old hyperplanes $s_i$. This
linear operation is again free of base points and
gives the Chow form of $f_*C_a$, by the same incidence
formula with degrees of finite maps. That form is
the $d^r$-th power of the Chow form of $C_{g'a}$.
Consequently
\[
                         d^r (g')^*P=d^{r+1}P .
\]
For a polarization $B$ of $g$ the bundle $d^r(P+\tau^*B)$
is ample by the finite map to the graph and polarizes
$g'$.

Take $X'$ to be the normalization of the closure of
the generic family in $X\times Y'$. The product map
preserves this closure and is polarized by the external
product, hence the same is true on the normalization.
Every fiber before normalization is the support of
$C_a$. Indeed the incidence of a point with the cycle
is closed and contains the generic family. Conversely
all points of the limiting cycle belong to the closure
by specialization along curves. All its components have
dimension $r$. Normalization preserves purity here,
since the fiber dimension bound from below is $r$
on every component and the normalization is finite.
This proves the lemma.
\end{proof}

Now let $K$ be a relatively algebraically closed invariant
subfield as above. Start with any projective model of $K$ and
the rational projection from $X$. Normalize the closure of the
set of Chow points of the closures in $X$ of its general fibers.
This variety has field $K$, since general fibers have distinct
closures and we are in characteristic zero. The same proof of
Lemma~\ref{lem:chowmodel} gives a polarized endomorphism on it.
The degree formula is valid on a general fiber closure, since its
finite image contains a dense open in the next closure. The
cycle alone determines finitely many normalized points and the
Chow coordinates alone give an ample bundle up to multiple.
Use the normalization of the incidence as before. If a polarized
model of $K$ is already specified, use the normalized graph and
then the lemma to retain a morphism to that model.

We will compare systems by generically finite dominant equivariant
rational maps. A diagram of covers of a fixed system can be
refined to one cover by taking a common return, the fiber
product over the generic point and a periodic component. Indeed
the product map acts on the finite set of dominating components,
by finiteness and the dimension formula. Every such component
dominates the individual covers. In particular a cover of a factor
can be used after a cover of the source. The same construction
applies with normalized graphs if some of the maps are rational.
All comparisons can be made over a common factor when the
specified rational maps to that factor agree.

\begin{lemma}\label{lem:birregular}
Suppose $\pi:(Y,h)\to(X,f)$ is equivariant and projective
birational between normal polarized varieties. Then
$h(\pi^{-1}x)=\pi^{-1}(fx)$ for every $x\in X$. The locus of
isomorphism in $X$ is both forward and backward invariant.
\end{lemma}
\begin{proof}
The projection $X\times_{f,X,\pi}Y\to Y$ is open. Indeed
a finite surjection of normal integral varieties is universally
open. Dominate it by a finite Galois cover, obtained by
normalizing the target in a Galois closure. The cover is a
quotient by the Galois group and remains open under base change,
since an open set has open saturation under the group and the
quotient is closed. Openness descends by surjectivity.
Thus the inverse image of the dense isomorphism open in $Y$ is
dense in the fiber product. The proper map $(\pi,h)$ from $Y$
covers its closure. This proves the fiber assertion. Finiteness
of $h$ gives equality of the fiber dimensions, and a
zero-dimensional fiber is in the isomorphism locus by normality.
\end{proof}

\subsection{Ramification along inverse paths}\label{sec:branchab}

We next detect which factors admit a boundary satisfying
\eqref{eq:invariant}. The coefficient of a prime in such a boundary
is constrained by the ramification indices of all its inverse
images. The relevant indices are those that occur for infinitely
many distinct inverse primes.

We work first over an algebraically closed field of
characteristic zero. Write $f:X\to X$ for a polarized
endomorphism of a normal projective variety of dimension
$m>0$ and $d$ for its weight. For a prime divisor $E$ write $e_f(E)$ for
the ramification index at its generic point. For a prime $D$ put
\begin{equation}\label{eq:branchminimum}
 b_f(D)=\sup_{\mathcal S}\ \min
 \{e_{f^n}(E): n\ge0,\ f^n E=D,\ E\notin\mathcal S\},
\end{equation}
where $\mathcal S$ runs through finite sets of primes and
the minimum of the empty set is $\infty$. Thus we discard
finitely many \emph{sources}, including all paths from
a discarded source, however long. This matters when $D$
is periodic.

\begin{lemma}\label{lem:branchminimum}
The function $b_f$ is one outside a finite set and is unchanged
on replacing $f$ by an iterate. It is infinite precisely on
cycles of primes with no inverse prime outside the cycle.
We have $b_f(fD)\le e_f(D)b_f(D)$.
\end{lemma}
\begin{proof}
If there are infinitely many sources, use shortest paths
from them. No prime is repeated on such a path, so the
indices are at most the product of the finitely many
nontrivial indices of $f$. If there are finitely many
sources their union is closed under inverse image, hence
permuted, proving the assertion about infinity. Appending
one step proves the inequality. For $f^a$, restricting
the lengths to multiples of $a$ can only increase the
minimum. Given a sequence of paths with distinct sources
and the same finite minimal index in \eqref{eq:branchminimum},
extend them at the source by fewer than $a$ steps.
After excluding finitely many sources, these extra steps
are unramified, since otherwise the old source is among
the first $a$ images of a ramification prime. Sources of
the extended paths still escape all finite sets.

For finiteness of the support take degrees with a very ample
polarization. Suppose $b_f(D)>1$. All paths of index one
begin in a fixed finite set, so their contribution to
$\deg (f^n)^*D=d^n\deg D$ is bounded independently of $n$.
For the remaining paths group them by the first ramified
edge encountered on going backwards, say from a ramification
prime $P$ at distance $i$ from $D$. Their total degree
for this $P,i$ is at most $d^{n-i}e_f(P)\deg P$.
Consequently
\[
              \deg D\le
       \sum_{P:\ e_f(P)>1}\ \sum_{\substack{i\ge1\\f^iP=D}}
                                  d^{-i}e_f(P)\deg P .
\]
The tail in $i$ is uniformly less than one for a suitable
cutoff. Hence $D$ occurs on a fixed finite list.
\end{proof}

Put $b=b_f$ and $1/\infty=0$. The inequality in
Lemma~\ref{lem:branchminimum} gives an effective rational Weil
divisor
\[
         H_f=\sum_D\left(\frac{e_f(D)}{b(fD)}
                                       -\frac1{b(D)}\right)D .
\]

Call $H_f$ the residual ramification divisor. With
$\Delta_f=\sum_D(1-1/b_f(D))D$ we have
\begin{equation}\label{eq:reschain}
 H_f=R_f+\Delta_f-f^*\Delta_f,\qquad
 H_{f^n}=\sum_{j=0}^{n-1}(f^j)^* H_f.
\end{equation}
In particular $H_f=0$ gives \eqref{eq:invariant}. Conversely,
if \eqref{eq:invariant} holds, then at a prime $E$ mapping to
$D$ under $f^n$ we have
\[
            1-\Delta(E)=e_{f^n}(E)(1-\Delta(D)).
\]
When there are infinitely many inverse primes, use sources
outside the support to get $1-\Delta(D)=1/b_f(D)$. On a totally
invariant cycle the index of a return is its weight by the
projection formula, so $\Delta(D)=1$. Thus $\Delta=\Delta_f$.
No component of $H_f$ belongs to a totally invariant cycle.

A prime $D$ is horizontal over a factor field if its valuation
is trivial on the field, and vertical otherwise. For a
morphism this is the usual distinction by dominance. The
distinction is unchanged on taking a finite extension of
the factor field and is preserved in both directions under
the dynamics. In particular verticality of $H_f$ is unchanged
by a return. Under an equivariant birational morphism the
exceptional primes are permuted with no other inverse primes,
by finiteness of both endomorphisms. Their residual coefficients
are zero. All other primes correspond by strict transform with
unchanged indices along all inverse paths. This also allows
the use of birational maps via normalized graphs.

\subsubsection{Pullback of the vertical part}

For an equivariant surjection $\pi:(Y,h)\to(P,g)$ of normal
polarized systems consider
\[
 j_n=(\pi,h^n):Y\longrightarrow P\times_{g^n,P,\pi}Y .
\]
This map is finite since its second coordinate is finite.
We need it to reach all components dominating the first factor.
This holds if the generic fiber of $\pi$ is geometrically integral,
by dimension. It also holds when $\pi$ is finite and $h$ gives
bijections of general geometric fibers over $g$. In the latter
case $j_n$ is generically an isomorphism over the first factor.

\begin{lemma}\label{lem:verticalbranch}
Suppose $\pi$ is equidimensional and $j_n$ reaches every
dominating component for every $n\ge1$. For a prime $E$ over a
prime $D$ write $a(E)=\operatorname{ord}_E(\pi^*D)$. Then
\begin{equation}\label{eq:verticalresidual}
                a(E)b_h(E)=b_g(D),\qquad
                (H_h)_{\rm vert}=\pi^*H_g .
\end{equation}
The pullback is computed at the generic points of the divisors.
\end{lemma}
\begin{proof}
By equidimensionality every vertical prime lies over a prime.
If $h^nE'=E$ and $\pi E'=D'$, comparison of the two pullbacks
of a uniformizer at $D$ gives
\begin{equation}\label{eq:verticalbranch}
                  a(E)e_{h^n}(E')=e_{g^n}(D')a(E').
\end{equation}
Conversely, for every $D'$ with $g^nD'=D$ there is such an $E'$.
Indeed the fiber product is flat over the local ring at $D'$,
by base change from the discrete valuation ring at $D$.
Here flatness over the latter ring follows from torsion freeness.
Hence the points over $D'$ belong to the closure of the generic
fiber. A point over the two generic points of $D'$ and $E$
exists by tensoring their residue fields over $k(D)$. Its lift
under $j_n$ gives $E'$ by finiteness over $Y$.

Only finitely many $D'$ admit a component with $a(E')\ne1$,
by generic reducedness in characteristic zero and generic
flatness. Above each there are only finitely many vertical
primes. Thus in taking the two minima in \eqref{eq:branchminimum}
one may discard these sources on both sides. The path lifting
just proved and \eqref{eq:verticalbranch} give the first identity
in \eqref{eq:verticalresidual}, including infinite values.
Substitute it in the coefficient of $H_h$ at $E$ and apply
\eqref{eq:verticalbranch} for one step to obtain the second.
\end{proof}

For an arbitrary finite map the square need not be generically
surjective. The following argument separates the part on which
the fibers are permuted from the part absorbed by an iterate.

\begin{lemma}\label{lem:finitecore}
Suppose $\beta:(Y,v)\dashrightarrow (X,f)$ is a generically
finite dominant equivariant rational map of normal polarized
systems. For every factor field $K_0$ of $X$, all primes in
$H_v$ are vertical over $K_0$ if and only if the same holds
for $H_f$. In particular $H_v=0$ if and only if $H_f=0$.
\end{lemma}
\begin{proof}
By the graph and Stein factorization we need only treat a
finite morphism. At each prime $E$ set
\[
          D_\beta(E)=
           \frac{e_\beta(E)}{b_f(\beta E)}-\frac1{b_v(E)} .
\]
Project inverse paths and use the tower formula, discarding
the finitely many ramified sources for $\beta$. This gives
$b_f(\beta E)\le e_\beta(E)b_v(E)$. Thus $D_\beta$ is effective,
with finite support. The composition rule
$D_{\gamma\beta}=D_\beta+\beta^*D_\gamma$ and equivariance give
\[
             H_v=\beta^*H_f+D_\beta-v^*D_\beta.
\]
If $H_f$ is vertical, take horizontal parts and degrees
in a polarization. Pullback by $v$ multiplies divisor degree by
the weight, so the horizontal parts of $D_\beta$ and $H_v$
both vanish.

For the converse write $K=k(X)$, $L=k(Y)$ and $\eta=v^*$.
The fields $K\eta^nL$ decrease and stabilize at a field $I$
finite over $K$. Normalize $X$ in $I$ with induced map $u$.
The equality $K\eta I=I$ and $[\eta I:\eta K]=[I:K]$ show
that $K\otimes_{\eta K}\eta I\to I$ is an isomorphism. Thus
$u$ gives bijections between general fibers of the finite
projection. By Lemma~\ref{lem:verticalbranch} its residual divisor
is exactly the pullback of $H_f$. Since $\eta^n L\subset I$
for large $n$, there is a reverse finite morphism from this
normalization to $Y$ over $f^n$, commuting with the dynamics.
Its pullback takes $K_0$ to $(f^n)^*K_0$. These fields give
the same notion of verticality. Apply the first implication
to the reverse morphism and use the pullback identity on
the normalization.
\end{proof}

\subsection{Graphs of marked iterates}

Let $a$ be a mark on a smooth irreducible quasi-projective
test $D$ of dimension $n$ as in Section~\ref{sec:currents}.
The degrees of its iterates give a way to compare Green ranks
even for a rational map. After shrinking $D$ use a relative
projective embedding and write $P=\alpha_a$. Let $\omega$ be
the form of a very ample class $H$ on a smooth compactification
of $D$. Then
\begin{equation}\label{eq:rankheight}
           \int_D P^j\omega^{n-j}
                =\lim_{i\to\infty}d^{-ij} H_i^j H^{n-j},
\end{equation}
where $H_i$ is the hyperplane bundle of $a_i=f^i a$ on its
projective graph. Indeed the normalized graph bundles
$d^{-i}H_i$ with their projective metrics converge to the
pullback by $a$ of the canonical adelic line bundle
\cite[Theorem~6.1.1]{YZ}.
The equality is Guo's formula \cite[Theorem~1.2]{Guo} and
continuity of geometric adelic intersections. The same holds
for mixed products using common graphs. In particular, the
rank is determined by geometric degrees. It is unchanged by an
extension of algebraically closed fields of definition, with
complex realizations for the currents.

\begin{lemma}\label{lem:ratrank}
Let $a$ be a mark with dense orbit on the normal geometric
generic fiber. For an equivariant rational projection of weight
$d$ let $b$ be
its image at an iterate of $a$ in the domain of the map. After
this advance, adjoining $b$ does not increase Green rank. A
generically finite dominant equivariant rational comparison
preserves the rank.
\end{lemma}
\begin{proof}
The advance multiplies $P$ by a positive scalar. After the
advance write $Q=\alpha_b$. Infinitely many iterates of $a$
meet the open where a fixed tuple of homogeneous forms gives
the projection. We may take the initial point in the graph
isomorphism open of Lemma~\ref{lem:birregular} on a normal
source. The images there are the corresponding iterates of $b$.
On a common projective graph denote their bundles by $H_i,G_i$.
Clearing the coefficients of the tuple by one fixed line bundle
gives
\[
                         G_i\le cH_i+cH
\]
in the effective order for a fixed $c$. Indeed resolving the
linear system removes a common effective base divisor. All
classes on the two sides are nef. Factoring a difference of
powers therefore gives
\[
         (H_i+G_i)^j H^{n-j}
                  \le ((1+c)H_i+cH)^j H^{n-j}.
\]
Divide by $d^{ij}$ and apply \eqref{eq:rankheight}. Every term
containing an extra factor $H/d^i$ tends to zero. Thus $P^j=0$
implies $(P+Q)^j=0$. This proves invariance for a birational
map by applying the result twice. A finite equivariant morphism
preserves the rank by the pullback polarization and
Lemma~\ref{lem:compare}. Use the graph and Stein factorization
for the general comparison.
\end{proof}

\begin{lemma}\label{lem:late}
Let the forward images of $A$ have dense union in a normal
system $X$. The tautological point of $A$ has dense orbit even
over an algebraic closure of its function field. We can take
any return and advance, and use a dominating lift through a
generically finite equivariant comparison after advancing to
the good open. The lifts still have dense union of images.
These operations preserve the rank and density of preperiodic
points on the spread. Under a rational projection both kinds
of density pass to the projected test.
\end{lemma}

\begin{proof}
For a return, one residue class has dense union by irreducibility.
All do by surjectivity. A preperiodic subvariety over an
algebraically closed extension descends to the original
algebraically closed field. Indeed it has dense preperiodic
points, by \cite[Theorem~5.1]{Fak} on its periodic image and
finite pullback, and these points descend by
Section~\ref{sec:constants}. The stable tail closure of a
point orbit has periodic components. Applied to
the generic point of $A$, after extension of constants, these
components would give a proper periodic closed set containing
a late image of $A$ if the point orbit were not dense.

A finite equivariant cover preserves pointwise preperiodicity
in both directions. The same holds on the isomorphism open
of a projective birational morphism by Lemma~\ref{lem:birregular}.
We can spread the graphs with normal integral fibers and the
prescribed isomorphism opens after shrinking the base.
In each case a dominating lift on the good open has the same
dimension as the test, and the inverse image of a dense set is
dense there by constructibility. Its images have dense union
by generic finiteness. The rank comparison is
Lemma~\ref{lem:ratrank}. For a projection, lift to the graph
and use the morphism from the graph to the target. In using
the projected mark we may work over the original test, by
dominant pullback in Lemma~\ref{lem:restrict}.
\end{proof}

All advances can be made on a common graph for any fixed
finite list of maps. A compatible choice on a later test can
also be obtained by advancing all the earlier tests with it.
On a fixed factor $M$ such choices only advance its mark as
long as the comparisons are made over $M$.

\section{Power maps over an abelian variety}\label{sec:explicitQ}

On the factors used below, abelian and multiplicative relations
can occur together. We first describe the maps that preserve these
relations and lift to the models of Section~\ref{sec:chowlift}.
We then give the equations of a subvariety containing the test
and explain how to pull it back to the original system.

Let $L$ be an abelian variety with polarized isogeny $\alpha$
of weight $d$. Let $N_i$, $1\le i\le t$, be symmetric rigidified
line bundles with rigidified isomorphisms
$N_i^{\otimes d}\simeq\alpha^*N_i$. Denote by $M$ the product
over $L$ of the completions $\PP(\mathcal O\oplus N_i)$, by
$M^\circ$ the product of the nonzero parts of the lines, and
by $F$ the induced map over $\alpha$. Thus the vector $w_i$
is taken to the image of $w_i^{\otimes d}$ under the specified
isomorphism. For $t=0$ take $M=M^\circ=L$ and $F=\alpha$.
For $l>1$ the rigidified identifications
$N_i^{\otimes l^2}\simeq[l]^*N_i$ give another such map $G_l$
over $[l]$. They commute with $F$ and one another by uniqueness
of rigidified isomorphisms. All are polarized by a common
bundle. Take the sum of the coordinate hyperplane classes
with a sufficiently large multiple of the pullback of a symmetric
polarization for $\alpha$, using additive notation. They have
the same preperiodic points by the argument for (S2).

\begin{lemma}\label{lem:scalarblow}
Let $\tau:M'\to M$ be a projective birational morphism with
$M'$ normal, carrying a polarized lift of $F$. Then $\tau$ is
an isomorphism over $M^\circ$. Every $G_l$ has a polarized lift
to $M'$ commuting with the lift of $F$.
\end{lemma}
\begin{proof}
The exceptional primes are permuted with no other inverse
primes. On a return an exceptional order is multiplied by the
weight, by the projection formula. Every such prime dominates
$L$. Otherwise its restriction to $k(L)$ would be a nontrivial
valuation scaled by the same weight under an \'etale isogeny.
The ideal of its center on $L$ has unchanged positive value,
since at the generic point of this center the inverse ideal
is reduced and has the center as one component. This is
impossible.

In rational frames over $L$ all exceptional orders are monomial
in the torus coordinates. Indeed translations by $\mu_{d^j}^t$
lift to automorphisms of $M'$ since they fix the pullback
field of the $j$th iterate and $M'$ is the normalization of
its target in that extension. The lifts commute with $\tau$
over the corresponding translations of $M$ by agreement at the
generic point. They permute the finite set of exceptional primes.
The union of these groups is divisible abelian, so all these
permutations are trivial. Applied to a Laurent polynomial, finite
Fourier inversion with $j$ large separates its terms. The order
of the polynomial is consequently the least order of its terms.
Changes of rational frames on $L$ do not affect this calculation.

Choose a $\tau$-ample Cartier divisor $A$ and put
$D=A-\tau^*(\tau_*A)$, which is Cartier since $M$ is smooth.
This exceptional divisor is relatively ample. After taking a
multiple we can use
\[
           \mathcal I=\tau_*\mathcal O_{M'}(D)\subseteq
           \mathcal O_M,\qquad
           \mathcal I\mathcal O_{M'}=\mathcal O_{M'}(D),
              \qquad M'=\operatorname{Bl}_{\mathcal I} M.
\]
Here the inclusion follows by normality away from the centers
in codimension one. Take a relatively generated multiple whose
relative section ring is generated in degree one and use
relative Proj.

On the product of a trivializing affine open in $L$ and a standard
affine toric chart, $\mathcal I$ is generated by monomials.
Indeed each exceptional order of a regular function is the
minimum of the orders of its monomials, since every nonzero
coefficient from the base has order zero. Thus the inequalities
defining $\mathcal I$ hold exactly when they hold for each
monomial. The same lists of exponents work on all
trivializations of that toric chart, since the centers dominate
$L$ and the changes of frames are by units. In particular the
ideal is a unit on $M^\circ$.

Under $G_l$ these generators pull back, locally on smaller base
opens, to their $l^2$-th powers times units. The ideal they
generate on $M'$ is $\mathcal O_{M'}(l^2D)$, since locally
one of the original generators generates the invertible
transform. The universal property of the blowup lifts $G_l$
and gives the stated scaling of $D$. Adding to $D$ a sufficiently
large pullback of a polarization of $G_l$ gives a polarization
of the lift. Commutation holds on the dense open, hence everywhere.
\end{proof}

\subsection{Equations on a torsion coset}

Let $D$ be an irreducible test on $M$ meeting $M^\circ$.
Let $C=\zeta+B$ be the smallest torsion
coset containing the projection of $D$.
It exists since every component of a
nonempty intersection of torsion cosets is
a torsion coset. Choose $l>1$ fixing $\zeta$.
For $u\in\ZZ^t$ use the notation
$N^u=\bigotimes_i N_i^{u_i}$ and $w^u$ for
the corresponding tensor product of vectors.
If $N^u|_C$ is trivial, choose an isomorphism
to $\mathcal O_C$ in which the action of
$G_l$ on the resulting coordinate is
$z\mapsto z^{l^2}$. Indeed the multiplier
before rescaling is a global unit on $C$,
so is constant. The choices differ by
roots of unity. This convention is compatible
up to roots of unity with products, tensor
powers and restriction to smaller torsion
cosets. To see independence of $l$, take
any other $l'$ preserving $C$. Its constant
multiplier $a$ in the chosen coordinate
satisfies $a=a^{l^2}$ by commutation.
For restrictions take $l$ fixing both
representatives.

Let $s$ be the rank of the group of $u\in\ZZ^t$ satisfying
\begin{equation}\label{eq:qcharacter}
 \text{for some }j>0,\quad N^{ju}|_C\simeq
 \mathcal O_C,\qquad w^{ju}|_{D\cap M^\circ}
                              =\xi,\quad \xi\in\mu_\infty .
\end{equation}
The scalar is taken in the preceding trivialization. Compatibility
with tensor products gives closure under addition after taking a
common multiple of the exponents. The group is saturated, since
an equation for $mu$ with $m>0$ is an equation for $u$ with $j$
replaced by $mj$.
Take $s$ independent equations. Over $C$
their solution locus in $M^\circ$ is pure
of dimension $\dim C+t-s$, by the character
map of split tori in local frames. Its
components have preperiodic closures for
$G_l$, since powering the constants gives
only finitely many systems of equations and
the maps are finite on the open. Thus $D$
is contained in such a preperiodic variety.

There is a unique component through $D\cap M^\circ$.
It is the same for any choice of $s$ independent equations.
Indeed the equations define a smooth variety over $C$, since
a homomorphism of split tori given by independent characters
is smooth in characteristic zero. Its components are disjoint.
On the component through $D\cap M^\circ$ any other equation
in \eqref{eq:qcharacter} holds with its prescribed value.
Some power of its left hand side is a product of integral
powers of the chosen characters, up to a nonzero constant,
and the value is determined on $D$. Write $T_D$ for that
component in $M^\circ$. If $D\subseteq E$, then
\begin{equation}\label{eq:toricnested}
                               T_D\subseteq T_E .
\end{equation}
The torsion coset for $D$ is contained in the one for $E$,
and all equations for $E$ restrict to equations for $D$.
The component is determined by their common points on $D$.

\subsection{Fibers over an \'etale open}

\begin{lemma}\label{lem:etalenormal}
Let $p:(P,h)\to(Q,F)$ be a surjection of normal polarized
systems with geometrically integral generic fiber. Let $O$
be a smooth nonempty open with $F^{-1}O\subseteq O$ and
$F^{-1}O\to O$ \'etale. All geometric fibers over $O$ are
integral of dimension $\dim P-\dim Q$. For every irreducible
closed $V\subset O$, the inverse image $p^{-1}V$ is irreducible.
\end{lemma}
\begin{proof}
Work over any algebraically closed extension. The backward
orbit of $y\in O$ is dense in $O$. Otherwise its closure $B$
there satisfies $F^{-1}B\subseteq B$ by openness. Take a
component $B_0$ of maximum dimension $b$. For fixed $n$ all
$d^{n\dim Q}$ inverse points of a general point of $B_0$ must
lie on components $B_i$ of dimension $b$ dominating $B_0$.
On each, the degree of $F^n$ is
$d^{nb}\deg\overline B_i/\deg\overline B_0$ by polarization.
Summing and letting $n$ grow contradicts $b<\dim Q$.

Choose $F^n x=y$ with $P_x$ integral of the generic dimension.
The target of the finite map
\[
             (p,h^n):P_{F^{-n}O}\longrightarrow
                        F^{-n}O\times_{F^n,O,p}P_O
\]
is normal since it is \'etale over $P_O$. Every component
dominates the first factor by openness over $P_O$ and finiteness
of $F^n$. The generic fiber is integral, so the target is integral
and the map surjective. Its normalized trace splits the inclusion
of structure sheaves. This splitting persists after tensoring
with the residue field at $x$ on the first factor. Thus $P_y$,
a finite image of $P_x$ of the same dimension, is also reduced.
The integral generic fiber over $V$ gives a unique component
of $p^{-1}V$ dominating $V$. By properness this component meets
every fiber over $V$, and each of its fibers has dimension at
least $\dim P-\dim Q$. It therefore contains the entire fiber,
since that fiber is irreducible of this dimension.
\end{proof}

\subsection{The rank on the factor and the inverse image of the equations}

\begin{prop}\label{prop:torichull}
For a test $D$ as above with dense preperiodic points on its
spread we have
\begin{equation}\label{eq:torichull}
                     \rho(D)=\dim C+t-s.
\end{equation}
\end{prop}

The upper bound follows from the preperiodicity of the closure
of $T_D$ under $G_l$, (S2) and Corollary~\ref{cor:intrinsic}.
We prove the lower bound in Section~\ref{sec:torusrank}.

Let $X$ be normal and suppose the forward images of $A$ have
dense union in $X$. Consider a projection $\widetilde X
\dashrightarrow M$ with geometrically integral generic fiber,
where $\widetilde X\to X$ is a normal finite equivariant cover
of a return, possibly the identity. Apply Lemma~\ref{lem:chowmodel}
to the normalized graph of the projection. We obtain
\[
\begin{tikzcd}[column sep=large]
X'\arrow[r]\arrow[d,"p"'] & \widetilde X\arrow[r]\arrow[d,dashed] & X\\
M'\arrow[r,"\tau"'] & M .
\end{tikzcd}
\]
Here $X'\to\widetilde X$ and $\tau$ are birational and $p$ has
fibers of pure constant dimension. Choose a dominating lift of
$A$ to $\widetilde X$. Its forward images have dense union by
finiteness, so its generic point lies in the isomorphism open of
$X'\to\widetilde X$ by Lemma~\ref{lem:birregular}. Let $D$ be the
image on $M$ of its strict transform. Then $D$ meets $M^\circ$
because the complement is forward invariant. We identify this
open with its inverse image on $M'$ by Lemma~\ref{lem:scalarblow}.

\begin{prop}\label{prop:transferM}
With these choices the image in $X$ of the closure in $X'$ of
$p^{-1}T_D$ is equivariantly special, contains $A$ and has
dimension $\dim X-\dim M+\dim C+t-s$. In particular
\begin{equation}\label{eq:explicitupper}
             \req(A)\le \dim X-\dim M+\dim C+t-s.
\end{equation}
If the spread of $A$ has dense preperiodic points, the
right hand side is $\dim X-\dim M+\rho(D)$.
\end{prop}

\begin{proof}
Lemma~\ref{lem:scalarblow} lifts $G_l$ to $M'$ compatibly with
the dynamics. The closure of $T_D$ in $M'$ is preperiodic for
this lift. By (S1) and (S2) it is equivariantly special and
has dimension $\dim C+t-s$.

By Lemma~\ref{lem:etalenormal} the closure of $p^{-1}T_D$
is a component over this member which dominates it, contains
the strict transform of the test and has dimension
$\dim C+t-s+\dim X-\dim M$. Apply (S4), then project by
(S3) to $X$. The dimension is unchanged since the component
meets the isomorphism open and $\widetilde X\to X$ is finite.
Rule (S2) permits the change between a map and any return in
both directions. The last assertion follows from
Lemma~\ref{lem:late} and Proposition~\ref{prop:torichull}.
\end{proof}

\section{Induction on the ambient dimension}\label{sec:induction}

To prove Theorem~\ref{thm:gain}, we first choose an
intermediate factor $Z'$ of smaller dimension to which induction
applies. We then have to recover the full relative dimension in
the rank as we pass from $Z'$ back to $X$. The residual
ramification divisor determines which projections occur.

The geometric statements below are over an algebraically closed
field of characteristic zero and are proved in
Sections~\ref{sec:logatlas} and~\ref{sec:rlog}. A comparison over
$P$ means a generically finite dominant equivariant rational map
in either direction compatible with the projections to $P$.
We allow a common return and write $d$ for its weight.

\begin{theorem}\label{intro:logatlas}
If $H_f=0$, after a return there is a generically finite
dominant equivariant rational map from a system $M$ of
Section~\ref{sec:explicitQ} to $X$.
\end{theorem}

\begin{theorem}\label{intro:rlog}
Suppose $X\dashrightarrow P$ is a rational factor with
geometrically integral generic fiber and all components of
$H_f$ are vertical over $P$. After a return and finite
equivariant covers $X',P'$ of $X,P$ respectively, at least
one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item There is a dominant equivariant rational map
$X'\dashrightarrow P'\times B$ over $P'$, with $B$ a
positive-dimensional abelian variety carrying a polarized
isogeny of the same weight.
\item We have $k(X')=k(P')(t_1,\ldots,t_m)$, purely
transcendental, with
\[
                 t_i\longmapsto c_i t_i^d,
                               \qquad c_i\in k(P')^* .
\]
There is a generically finite comparison over $P'$ with a
product of completed line bundles $N_i$ on a polarized
birational model of $P'$, with the maps given by
$N_i^{\otimes d}\simeq g^*N_i$, where $g$ acts on the model.
\end{enumerate}
\end{theorem}

For $Y\dashrightarrow Z$ a rational factor with geometrically
integral generic fiber of dimension $a>0$, consider the
following conditions.
\begin{enumerate}[label=(\roman*)]
\item A prime of $H_f$ on $Y$ dominates $Z$.
\item For every return and every finite equivariant extension
$E$ of $k(Y)$ there is no invariant field between $k(Z)$ and
$E$ of transcendence degree strictly between $\dim Z$ and
$\dim Y$.
\end{enumerate}
We refer to (ii) as relative primitivity. The base is allowed
to be a point. Both conditions are invariant under equivariant
birational changes, and pass to returns.

\begin{lemma}\label{lem:realization}
Conditions \textup{(i)} and \textup{(ii)} and geometric
integrality of the generic fiber are unchanged by extension of
algebraically closed constants. Consequently they hold for a
complex fiber at a parameter generic over a countable field of
definition whenever they hold on the geometric generic fiber.
\end{lemma}
\begin{proof}
Geometric integrality is preserved in both directions. The
ramification divisors of all iterates, their multiplicities
and the images of their components commute with extension of
constants. To compute $b_f(D)$ at a prime appearing in
\eqref{eq:reschain}, use the components and multiplicities of
$(f^n)^*D$ at all levels. They too are unchanged. Every prime
with $b_f(D)>1$ is a forward image of a ramification prime by
Lemma~\ref{lem:branchminimum}, so this accounts for the entire
support. Dominance over $Z$ is preserved as well.

A failure of \textup{(ii)} is witnessed by a finite extension
of $k(Y)$, a lift of a return to this field and a finite tuple
of functions generating the intermediate field. Include
generators of $k(Z)$ in the tuple. The pullbacks of the entries
are rational expressions in the tuple and the differential
rank of the tuple is strictly between $\dim Z$ and $\dim Y$.
These data persist on extension. Conversely, spread out a
primitive element for the extension and the rational expressions
for the lift and the tuple. On a nonempty open the finite cover
remains integral, by geometric integrality of the generic
cover, and has the prescribed degree. Preserve the identities,
the nonzero denominators and the rank by shrinking again.
Specializing at a closed point gives the same witness over
the original constants. The lift induces a morphism on the
normalization by integral closure.

For the last assertion, a parameter generic over the field of
definition realizes its function field in $\CC$. The resulting
complex fiber and the geometric generic fiber are both obtained
by extending algebraically closed constants from that model.
\end{proof}

\begin{theorem}\label{intro:stepgain}
In the geometric generic system of a complex family let
$Y\dashrightarrow Z$ satisfy (i) and (ii). Suppose
$Z\dashrightarrow M$ is a rational factor of the form in
Section~\ref{sec:explicitQ}. Let the iterates of $A$ have dense
union in $Y$ and suppose the spread has dense preperiodic
points. If
\[
                  \rho(A_Z)=\dim Z-\dim M+\rho(A_M),
\]
then $\rho(A)=\rho(A_Z)+a$.
\end{theorem}

\begin{prop}\label{prop:powerrank}
In the geometric generic fiber of a complex family, let
$Y'\to Z'$ be a morphism as in (i) and (ii), with geometrically
integral generic fiber of dimension $a>0$. Assume no prime on
$Y'$ dominating $Z'$ is totally invariant under a return.
Let $f$ act on $Y'$ with weight $d$. On the completion $X$ of
a relatively anti-ample line bundle $N$ on $Y'$ take the power
map given by an isomorphism $N^{\otimes d}\simeq f^*N$. Let the iterates of
$A$ have dense union in $X$ and its spread have dense
preperiodic points. Then
\[
       \rho(A_{Y'})=\rho(A_{Z'})+a
           \quad\Longrightarrow\quad \rho(A)=\rho(A_{Y'})+1 .
\]
\end{prop}

Theorem~\ref{intro:stepgain} concerns a projection with
horizontal residual ramification. Proposition~\ref{prop:powerrank}
concerns a line above that projection. In the diagram
\[
                  X\longrightarrow Y'\longrightarrow Z'
                        \dashrightarrow M
\]
the first equality of ranks to prove is the one for $Z'$ over
$M$. Only this equality uses induction. The two results just
stated apply successively to the arrows on its left. Their proofs
are in Sections~\ref{sec:factorproof} and~\ref{sec:lineproof}, respectively.

\subsection{Choosing the factors}

A factor satisfying \eqref{eq:invariant} will be taken of largest
possible dimension among factors of finite equivariant covers of
all returns. The maximum is attained since dimensions are bounded
integers. Take the relative algebraic closure of its field in the
cover, normalizing the factor in this field. This preserves
\eqref{eq:invariant} by Lemma~\ref{lem:finitecore}. Apply
Theorem~\ref{intro:logatlas} and make the base change by $M$
on the level of function fields. The new source has geometrically
integral generic fiber over $M$, since regular field extensions
remain regular on base change. Normalize the original $X$ in
the new field. The map to $M$ can still be rational. On $M$
the reduced coordinate boundary satisfies \eqref{eq:invariant}.

We prove \eqref{eq:gain} allowing any such projection to $M$,
even if the relative algebraic closure of $k(M)$ on a later
source is larger. Maximality of its dimension persists on every
comparison over $M$, and on every further factor carrying the
projection to $M$. Indeed a larger factor with zero residual
divisor on any cover there would pull back to a factor of a
cover of $X$, by taking a common cover as in
Section~\ref{sec:chowlift}. This uses only dominance to the
larger factor. In particular, if $B$ is an abelian factor
independent of $M$ in the sense of dominance onto $M\times B$,
then $B$ is a point. The product satisfies
\eqref{eq:invariant} by pulling back the boundary of $M$.

\subsection{Proof of rank growth}

\begin{proof}[Proof of Theorem~\ref{thm:gain}]
Induct on $\dim X$, allowing all projections to a maximal $M$
of the indicated form. We may take returns, compare over $M$,
and lift a sufficiently late image of $A$ by Lemma~\ref{lem:late}.
These operations preserve both sides of \eqref{eq:gain}.
If $H_f=0$, maximality gives $\dim X=\dim M$, and the result
is Lemma~\ref{lem:ratrank}. This includes dimension zero.

Suppose $H_f\ne0$. We make two choices, minimizing the dimension
of $Y$ and then maximizing that of a proper factor $Z$ of $Y$.
First, among finite equivariant covers of returns, choose a
relatively algebraically closed invariant field $k(Y)\supseteq k(M)$
of least transcendence degree for which the residual divisor
upstairs is vertical over $Y$. The whole field is allowed.
If $\dim Y=\dim M$, Lemma~\ref{lem:finitecore} gives $H_Y=0$,
where we use the subscript $Y$ for its endomorphism.
On the equidimensional model, \eqref{eq:verticalresidual}
then gives zero residual divisor upstairs, contradicting
Lemma~\ref{lem:finitecore}. Hence $\dim Y>\dim M$.

Apply Theorem~\ref{intro:rlog} over $Y$. Its abelian alternative
would give a larger factor $M\times B$ satisfying
\eqref{eq:invariant}. We may therefore take $X$ to be a product
of $l=\dim X-\dim Y$ completed power bundles over $Y$, replacing
$Y$ by the indicated cover. This includes $l=0$. On further
covers of returns of $Y$ we pull back these bundles.

On any such cover consider a proper relatively algebraically
closed invariant subfield $k(Z)\supseteq k(M)$. Some prime
of $H_Y$ dominates $Z$. Indeed the residual divisor of the
product is precisely the pullback of $H_Y$ by
\eqref{eq:verticalresidual}, since the horizontal ramification
is confined to the totally invariant coordinate boundary.
Verticality over $Z$ would pass to a common cover of the product
and our original system by Lemma~\ref{lem:finitecore}. Taking
the relative algebraic closure of $k(Z)$ there would contradict
minimality of $\dim Y$.

Choose such a $Z$ of largest dimension. The relative algebraic
closure of $k(M)$ is one candidate. Maximality excludes an
intermediate field as in (ii), since its relative algebraic
closure on a further cover would give a larger candidate.
Thus $Y\dashrightarrow Z$ has properties (i) and (ii).

Apply Proposition~\ref{prop:lineMori} of Section~\ref{sec:lineMori}.
After comparisons $Y\to Z$ is a Mori fiber space and $j$ of
the lines descend to $Z$, with $l-j\in\{0,1\}$. Form their
completed product $Z'$ over $Z$ and set $Y'=Y\times_Z Z'$.
In local bundle charts these varieties are normal and $Y'\to Z'$
has geometrically integral generic fiber of dimension
$a=\dim Y-\dim Z$. The horizontal residual prime on $Y$ pulls
back to one dominating $Z'$ by \eqref{eq:verticalresidual}
for $Y'\to Y$. Relative primitivity follows from
Lemma~\ref{lem:powervariables}.

Now $\dim Z'=\dim X-a-(l-j)<\dim X$. The factor $M$ remains
maximal for $Z'$ and both density hypotheses descend by
Lemma~\ref{lem:late}. Induction gives the first equality below.
It is exactly the rank hypothesis in Theorem~\ref{intro:stepgain}
for $Y'\to Z'$, which gives the second,
\[
 \rho(A_{Z'})=\dim Z'-\dim M+\rho(A_M),\qquad
 \rho(A_{Y'})=\rho(A_{Z'})+a .
\]
If $j=l$, this proves the claim. Otherwise $X$ is the completion
of one relatively anti-ample line on $Y'$. No horizontal prime
of $Y'$ over $Z'$ is totally invariant under a return. Such a
prime would ramify with index the return weight. Over the generic
point of $Z'$ the relative differential is pulled back from
$Y/Z$, so the prime would be the pullback of a horizontal
ramification prime of $Y$. Each such pullback is irreducible
by the bundle description. Total invariance would descend to $Y$,
contrary to Proposition~\ref{prop:lineMori}. Consequently
Proposition~\ref{prop:powerrank} gives the remaining unit of rank.
\end{proof}

\section{Proof of the criterion and the minimum dimension}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:relative} and Corollary~\ref{thm:absolute}]
The lower bound $\rho(A)\ge\dim A$ follows by restriction
to a general fiber and ampleness. Corollary~\ref{cor:intrinsic}
gives the upper bound by $\req(A)$ and density in case of
equality. For the converse we construct a member of dimension
$\rho(A)$ through $A$ under the density hypothesis. We then
identify the two minima.

Assume density on the spread. Let $\nu:X^\nu\to X$ be the
normalization, $g$ the lift of $f$, and $A^\nu$ a component
above $A$ dominating it. The pullback polarization gives the
same rank. Preperiodicity lifts along $\nu$ since its fibers
are finite, and density lifts by dominance and generic finiteness.

The closures of $\bigcup_{n\ge m}g^n A^\nu$ stabilize as $m$
increases. The map $g$ permutes the components of the stable
closure. Choose $e>0$ fixing them all. There is a component
$V$ and an $n$ such that $g^n A^\nu\subseteq V$ and
$\bigcup_{j\ge0}g^{n+ej} A^\nu$ is dense in $V$. Indeed, for
each residue class modulo $e$ the stable tail lies in a single
component, since the first sufficiently late image lies in one
and $g^e$ preserves it. The finitely many closed tails cover
the stable closure.

Let $\bar V$ be the normalization of $V$ with the lift of
$g^e|_V$, and take a dominating lift of $g^n A^\nu$ to $\bar V$.
Its images have dense union by finiteness. Rank and density on
the spread are preserved under the advance, restriction to $V$
and normalization. Use Section~\ref{sec:induction} on $\bar V$
to choose the cover and the projection to $M$ with geometrically
integral generic fiber. Write $D$ for the projected test.
Theorem~\ref{thm:gain} and Proposition~\ref{prop:torichull} give
\[
       \rho(A)=\dim V-\dim M+\rho(D)
              =\dim V-\operatorname{codim}_L C-s .
\]
Proposition~\ref{prop:transferM} gives a member of this dimension
on $\bar V$ containing the lift. By (S3) and (S2) its image
$W$ on $V$ belongs to $\EE(X^\nu,g)$. Choose a component of
$(g^n)^{-1}W$ containing $A^\nu$. It dominates $W$ by going
down for the finite map $g^n$ with normal target. By (S4) it
belongs to $\EE(X^\nu,g)$, and (S3) maps it to a member on
$X$ containing $A$. Both finite maps preserve dimension.

This proves $\req(A)\le\rho(A)$ under the density assumption.
Taking $S$ to be a point gives Corollary~\ref{thm:absolute} over
$\CC$, since $\rho(A)=\dim A$ and a closed irreducible subvariety
of the same dimension as $A$ containing $A$ equals $A$.
Section~\ref{sec:constants} gives the corollary over arbitrary
algebraically closed fields of characteristic zero. In particular,
over $\overline{\CC(S)}$ the two minima $\rpp$ and $\req$ agree.
\end{proof}

\subsection{The smallest equivariantly special subvariety}

\begin{theorem}\label{thm:smallest}
Let $X$ be normal and let $\bigcup_{n\ge0}f^nA$ be dense in
$X$. Choose a projection of maximal dimension to $M$ as in
Theorem~\ref{thm:gain}, with geometrically integral generic
fiber on the chosen cover. With the notation of
Proposition~\ref{prop:transferM}, the image in $X$ of the
closure of $p^{-1}T_D$ is the smallest irreducible closed
subvariety containing $A$ with dense preperiodic points.
In particular
\begin{equation}\label{eq:smallest}
           \rpp(A)=\req(A)=\dim X-\operatorname{codim}_L C-s .
\end{equation}
Here the minima are taken in $X$.
\end{theorem}

\begin{proof}
Fix the lift of $A$ used to define $D$. Let $W$ be any
irreducible closed subvariety containing $A$ with dense
preperiodic points. By going down there is a component
$\widetilde W$ above $W$ in $\widetilde X$ containing this
lift and dominating $W$. It has dense preperiodic points
by finiteness. Its forward images have dense union since
it contains the lift of $A$. Write $W'$ for its strict
transform on $X'$ and $E$ for the image of $W'$ on $M$.
In particular $D\subseteq E$.

First work over $\CC$. Apply Theorem~\ref{thm:gain} to
$\widetilde W$ over a point, using the same maximal factor,
and Proposition~\ref{prop:torichull} to $E$. The ranks over a
point are dimensions. Thus
\begin{equation}\label{eq:fullabove}
             \dim W'=\dim X-\dim M+\dim E,\qquad
             \dim E=\dim T_E .
\end{equation}
These dimension equalities hold over every algebraically
closed field of characteristic zero. To see this, define the
varieties, maps, cosets and equations over an algebraically
closed subfield of finite transcendence degree and embed it in
$\CC$. Preperiodic points descend by finiteness of equalizers.
A smaller torsion coset, further independent character equations
or a larger factor on a cover of a return would specialize
back to the subfield. For the last assertion one can use
Theorem~\ref{intro:logatlas} to take the larger factor in
the form of Section~\ref{sec:explicitQ}. Spread the finite
cover, the abelian variety with its isogeny, the rigidified
bundles and the graph of the dominant rational map. Finiteness,
dominance, dimensions and birationality of the graph to the
source persist over a dense open, as do the identities of
the maps and the polarizations. For the cosets and characters
spread the abelian subvariety, the torsion point of fixed
order and the specified trivializations. This proves the
claim by specialization at a closed point.

Since $E\cap M^\circ\subseteq T_E$, the second equality
in \eqref{eq:fullabove} gives $E\cap M^\circ=T_E$.
By the first equality and Lemma~\ref{lem:etalenormal},
\[
                  W'\cap p^{-1}(M^\circ)=p^{-1}T_E .
\]
By \eqref{eq:toricnested} this contains $p^{-1}T_D$.
Its closure thus maps into $W$. The image of the closure
of $p^{-1}T_D$ is itself equivariantly special and has the
dimension in \eqref{eq:smallest} by
Proposition~\ref{prop:transferM}. This proves minimality
and uniqueness.
\end{proof}

\begin{cor}\label{cor:explicit}
With these choices, $A$ has dense preperiodic points if
and only if
\[
               \operatorname{codim}_X A
                       =\operatorname{codim}_L C+s .
\]
Equivalently, the strict transform of the chosen lift of $A$
in $X'$ agrees with $p^{-1}T_D$ over $M^\circ$. For a test in a
complex polarized family the spread has dense preperiodic
points if and only if
\[
                     \rho(A)=\dim X-\operatorname{codim}_L C-s .
\]
For a general test the two density criteria apply after
passing to the normalization of a periodic component and
lifting an advance as in the proof of Theorem~\ref{thm:relative}.
\end{cor}
\begin{proof}
The codimension condition says precisely that $A$ has the
dimension of the smallest member containing it. Over $M^\circ$
its lift lies in $p^{-1}T_D$, irreducible by
Lemma~\ref{lem:etalenormal} and of the same dimension as that
member. Equality of dimensions is therefore equivalent to
equality on this open. For the family combine
Theorem~\ref{thm:relative} with \eqref{eq:smallest}. Normalizations
and advances preserve both kinds of density by finiteness.
\end{proof}

\begin{cor}\label{cor:intersection}
Let $A$ be an irreducible component of the intersection of
finitely many equivariantly special subvarieties of a normal
system $X$. If the union of the forward images of $A$ is
dense in $X$, then $A$ is equivariantly special.
\end{cor}
\begin{proof}
The smallest member containing $A$ lies in the intersection
and is irreducible, so equals $A$.
\end{proof}

\begin{example}\label{ex:twolines}
Without the hypothesis on the union of images, even two
preperiodic lines need not have a preperiodic intersection.
Consider the endomorphism of $\PP^2$ given by
\[
                [x:y:z]\longmapsto
                   [x^2+2y^2+3z^2:y^2+z^2:xz].
\]
The forms have no common projective zero. Indeed if $z=0$
the first two equations force $x=y=0$, and if $x=0$ they
force $y=z=0$. The line $z=0$ is invariant and the line
$x=0$ maps onto it. Their intersection $[0:1:0]$ has
infinite orbit, since on the first line its coordinate
$x/y$ starts at zero and is iterated by $t\mapsto t^2+2$.
Thus the minimum dimension for this point is one and it
is attained by two different lines.
\end{example}

\proofpart{Small points and limits of iterated graphs}

\section{Small points on the parameter space}\label{sec:null}

We will need two consequences of density of preperiodic
parameters. First, a mark with dense orbit on a positive-dimensional
geometric generic fiber must have positive Green rank. Second,
when a linear slice preserves the rank, we need small points on
the slice itself. The first assertion follows by bounding degrees
of iterates. The second requires an arithmetic intersection
calculation.

\begin{lemma}\label{lem:zero}
Let $b$ be a mark in a complex polarized projective family with
dense preperiodic parameters. If $\alpha_b=0$, the mark is
persistently preperiodic.
\end{lemma}
\begin{proof}
For a zero-dimensional parameter space the assertion is immediate.
Otherwise use a smooth projective model $B$ of dimension $n$,
very ample $H$ and a fixed relative embedding on an open.
The degrees of $b_i=f^i b$ with respect to $H$ are bounded
independently of $i$. Indeed write $H_i$ for their hyperplane
bundles on the projective graphs. The polarizing isomorphism
bounds $|H_{i+1}H^{n-1}-dH_iH^{n-1}|$ by a constant. To see
this on a common graph, compare the two bundles first on the
projective graph of one step in the free coordinate. The divisor
of the isomorphism there is bounded in both directions by a fixed
multiple of the pullback of a boundary hypersurface, since it
is supported over that hypersurface. Restrict the inequalities
to the marked graphs. Since $d^{-i} H_i H^{n-1}\to0$ by
\eqref{eq:rankheight}, summing the geometric series from $i$
on proves the bound.

Thus all $b_i$ are represented by tuples of sections of $mH$
for one fixed $m$, allowing common base points. In fact take
the divisor of poles on $B$ of the affine coordinates using a
nonzero projective coordinate as denominator. Its degree is
bounded by the preceding intersection, using the union with
maximum pole orders. Each prime of degree $e$ is contained
in a section of $eH$ by a general linear projection to
$\PP^n$. Multiplying the equations with multiplicities and completing
to degree $m$ clears the poles.

Choose finitely many preperiodic parameters on the good open at
which evaluation of sections of $2mH$ is injective, possible by
density. Some $i>j$ give the same value of $b_i,b_j$ at all
these parameters. The cross products of the two tuples vanish
there, including where a tuple vanishes, since the marks are
regular on the open. They are identically zero by injectivity,
so $b_i=b_j$.
\end{proof}

\subsection{The height when the geometric top intersection vanishes}

A fixed linear slice can miss a given generic sequence of small
points. To find a new sequence on the slice, we prove a vanishing
for a mixed arithmetic intersection and restrict that vanishing
to the slice in Lemma~\ref{lem:keepsmall}. The same vanishing will
also allow us to spread out the coefficients without increasing
the rank.

We use the conventions of \cite{YZ} for adelic line bundles. The
geometric bundle associated with $\overline N$ is denoted by $N$.
A sequence is \emph{generic} if it is eventually outside each
proper closed subset over the algebraic closure.

\begin{theorem}\label{intro:null}
Let $B$ be an integral variety of dimension $n$ over
a number field or a one-variable function field over a
countable algebraically closed field of characteristic zero. Let $\overline N$ be the canonical
nef adelic bundle of a mark of a polarized projective
family over $B$. Let $\overline H$ come from a
projective embedding of the parameter space with the
standard max metrics. Put
\[
                  r=\max\{j:N^jH^{n-j}>0\}.
\]
Suppose that for every $\epsilon>0$ the points of canonical
height below $\epsilon$ are Zariski dense. Then
\[
                      \overline N^{r+1}\overline H^{n-r}=0.
\]
\end{theorem}

We work on a good open
where a power of the polarization gives a projective
presentation and we have the polarizing isomorphism.
Allow finite extensions of the global field and
normalize arithmetic intersections by the extension
degree. We include in this terminology the intersection
with one extra factor over a function field. We may
work on one geometric component by conjugacy.

Let $\overline H$ be the max bundle from a projective
closure in $\PP^l$. We may shrink to the complement
of a hypersurface section on this closure. For the
$i$th image $a_i$ of the mark use the nef bundles
on the projective graphs
\[
          \overline N_i=q^{-i}a_i^*\overline{\mathcal O}(1)
\]
with the max metrics and weight $q$, using the same
power of the polarization for $\overline N$. We
recall two properties.
\begin{enumerate}[label=(\alph*)]
\item On a common graph for $i\ge j$ the difference
$N_i-N_j$ under the given isomorphism is bounded
in both directions in divisor order by $Cq^{-j}$
times the pullback of the omitted hypersurface section.
\item In a frame near a fixed smooth rational point
$P$ the weights converge uniformly on sufficiently
small closed analytic coordinate polydiscs at any
given finite set of places. Outside a fixed finite
set there are integral coordinates on the open unit
polydisc at $P$ with all these weights identically
zero there.
\end{enumerate}
For (a) compare the two presentations of the same
bundle on the projective graph of the map in the
free coordinate. The polarizing isomorphism gives
a rational section with divisor supported over the
boundary and bounded in both directions by a fixed
multiple of its pullback. Restrict to the marked
graphs and sum the geometric series. The analogous
one-step bound on the projective family over a
compact polydisc gives uniform convergence. For (b)
spread the presentation, frame, isomorphism and
\'etale coordinates at $P$ integrally away from
finitely many places. The inverse formal coordinates
converge on the open unit polydisc and the integral
frame has norm one by the polarizing isomorphism.
These arguments apply also to subvarieties and
their resolutions over the open, using projective
models dominating the original closure.

For irreducible $V$ meeting the open write $k=\dim V$,
\[
 s=\max\{j:N^j H^{k-j}\cdot V>0\},\qquad
 b(V)=\frac{\overline N^{s+1}\overline H^{k-s}\cdot V}
               {(s+1)N^sH^{k-s}\cdot V}.
\]
On resolutions use the pullback of the original $H$.
We have
\begin{align}
 \overline N^{j}\overline H^{k+1-j}\cdot V&=0
                       &&(s+2\le j\le k+1), \label{eq:aboveb}\\
 \lim_{t\downarrow0}
   \frac{(\overline N+t\overline H)^{k+1}\cdot V}
        {(k+1)(N+tH)^k\cdot V}&=b(V).
                                      \label{eq:limitb}
\end{align}
Indeed $h_{\overline N}\le C(h_{\overline H}+1)$
on the good open by the one-step height estimates.
There are dense points of bounded $H$-height by
finite linear projection, comparison of the two
metrics and the use of roots of unity on the target.
Thus the quotient stays bounded for $0<t\le1$
by the fundamental inequality
\cite[Theorem~5.3.3]{YZ}. Compare orders in $t$
using nonnegativity. This gives both formulas,
and the other half of the same inequality bounds
the essential minimum for $\overline N$ on $V$
by $(k+1)b(V)$.

Over a number field read the geometric intersections
as integrals of products of the Green current and
a very ample form by \cite{Guo}, using the smooth
metric on $H$ at the chosen embedding. This identifies
$s$ with the Green rank. We can make this geometric
calculation also for function fields after embedding
a field of definition into $\CC$, since the geometric
graph degrees are unchanged. A countably generated
field suffices, including any given finite list of
subvarieties. In particular restriction cannot
increase rank, by Lemma~\ref{lem:restrict}.

\subsection{A subvariety through a point of small height}

For $s=k$ the fundamental inequality already relates the top
arithmetic intersection to the essential minimum. For $s<k$ we
use the following lemma to pass through a point of small height
to a smaller variety on which the geometric top intersection
still vanishes. Iterating this step will let us add a rational
coordinate that increases the rank by one.

\begin{lemma}\label{lem:nullpoint}
Suppose $s<k$ and $P\in V$ is in the good open with
$h_{\overline N}(P)<b(V)$. There is a proper
irreducible $W\subset V$ through $P$ with
\[
                     w=\dim W>0,\qquad N^w\cdot W=0 .
\]
\end{lemma}
\begin{proof}
Normalize $V$ and lift $P$, using a finite extension.
We can push a positive-dimensional $W$ down by the
finite map. Work on a fixed smooth resolution $X$
over this normal open with a point $P'$ over $P$.
Write $h=h_{\overline N}(P)$ and choose rational
$\lambda$ with $h<\lambda<b(V)$.

\smallskip\noindent\emph{Vanishing orders.}
Choose positive rational $t_i\to0$ and graph indices
$l_i\to\infty$, strictly increasing, such that
with $\overline A_i=\overline N_{l_i}+t_i\overline H$
\[
          \overline A_i^{k+1}>(k+1)\lambda A_i^k .
\]
This follows from \eqref{eq:limitb} by taking each
$l_i$ large for the chosen $t_i$. Work on projective
graphs isomorphic to $X$ over the good open.
Subtract from $\overline A_i$ a constant bundle of
degree $\lambda$ from the ground field. The volume
is positive by \cite[Theorem~5.2.2 and Proposition~5.2.3]{YZ}. Take a nonzero small section $S_i$
in a positive multiple $m_i$ of the difference.

Viewed geometrically on $X$, these sections satisfy
\begin{equation}\label{eq:tallorders}
              \operatorname{ord}_{P'} S_i\ge c m_i
                             \qquad (i\gg1)
\end{equation}
for a fixed $c>0$. To see this use a common frame
around $P'$ after clearing powers and an \'etale
coordinate system over the ground field. Write
$\phi_{i,v}$ for the weight of $\overline A_i$
there and $\lambda_v$ for that of the constant,
using the usual place weights in sums. For every
$\eta>0$ we can fix coordinate radii $0<R_v\le1$,
equal to one off a finite set, on which the weights
are bounded above by $\phi_{i,v}(P')+\eta_v$ with
$\sum_v\eta_v<\eta$, for all large $i$. This follows
from (b). Use open unit discs at the good finite
places. A nonzero coefficient of the first nonzero
homogeneous part, of order $u_i$, has log absolute
value bounded by
\[
         m_i\big(\phi_{i,v}(P')+\eta_v-\lambda_v\big)
                               +u_i\log R_v^{-1}.
\]
Use Cauchy's inequality or the Gauss norm on
concentric polydiscs. The product formula for this
coefficient, with $h_{\overline A_i}(P')\to h$ and
$\eta<(\lambda-h)/2$, gives \eqref{eq:tallorders}.
We may decrease one radius to make the sum of the
logarithms positive. Discard a finite initial part.

\smallskip\noindent\emph{A common component.}
For rational $0<a<c$ and $J\ge1$ let
\[
              B_{a,J}=\bigcap_{i\ge J}
           \{x\in X:\operatorname{ord}_x S_i\ge a m_i\}
\]
on the smooth resolution over the good open. This
is algebraic by the jet criterion. Its image under
the proper resolution contains $P$. In the images
choose an irreducible component $W$ through $P$
of maximum dimension among all these choices,
attained at $a_0>0$ and $J_0$. Every image is proper since
the resolution is birational. For $0<a<a_0$ and $J\ge J_0$ the
same $W$ is a component, by inclusion and maximality.
Let $p=k-w$.

We explain how to bound $N^w\cdot W$, including
when the components over $W$ on $X$ contract.
On a projective modification of $X$ principalize
the ideal of $W$ pulled back from the normal base,
writing its divisor as $Z$. Near the generic point
of $W$ we can take the modification smooth with
normal crossings divisor and with a divisor over
a component of $B_{a_0,J_0}$ dominating $W$. This
last divisor can be obtained first by blowing up
the component at its smooth generic point. For
every prime $F$ of $Z$ above the generic point of
$W$ there is a common $c_1>0$ with the following property
for $i\ge J_0$.
\begin{equation}\label{eq:allbranches}
       \operatorname{ord}_F S_i
                \ \ge\ c_1 m_i\operatorname{ord}_F Z .
\end{equation}
Indeed this holds first at the divisor just selected.
The components above the generic point are connected
by normality and proper birationality. For $p\ge2$
intersect the principal divisor of the local equation
of $S_i$ with an ample complete intersection curve
on each such component over the generic point,
using $p-2$ hyperplanes. The degree is zero since
$S_i$ comes from a line bundle trivialized on the
base there. A different component meeting it has
strictly positive degree on this curve. All residual
effective terms have nonnegative degree, by general
choice of the curve. Thus a lower bound for one
coefficient gives a positive lower bound proportional
to it for every adjacent coefficient. This proves
\eqref{eq:allbranches} along the connected graph.
For $p=1$ there is just the ordinary prime on the
normal base at its generic point.

\smallskip\noindent\emph{Differentiating on a fixed model.}
Fix $j$. On a smooth projective model $X_j$ extending
$X$ and dominating the $j$th graph, take
\[
                    M_j=N_j+\epsilon_j H,
                      \qquad \epsilon_j\downarrow0 .
\]
For $\epsilon_j$ large enough compared to $q^{-j}$,
and $i\ge J$ for a sufficiently large $J=J(j)$,
we can regard $S_i$ as a section of $m_iM_j$.
Indeed use (a) on the common graph, adding a rational
multiple of the boundary, with $t_i$ small enough
to fit in $\epsilon_j H$. Fill any remaining degree
with the same boundary. Descend by normality. Here
and below one can raise each section to a power and
multiply its $m_i$ by that power to clear all
denominators. The normalized orders are unchanged.
Take $J\ge J_0$.

For small rational $a>0$ there is a linear system
in a common multiple $m$ of
\[
                           M_j+a A_j
\]
with $A_j$ fixed very ample up to a positive integral
multiple, whose base set over the good open equals
$B_{a,J}$. Its base ideal has order at least
$c_2 m\operatorname{ord}_F Z$ at every $F$ in
\eqref{eq:allbranches}, where $c_2>0$ is independent
of $j$ and $a$. To construct it take a finite
subcollection defining the closed set $B_{a,J}$.
For each member take all local derivatives of order
$u<a m_i$, including order zero. On a finite cover
by smooth coordinate charts trivializing an integral
multiple of $M_j$, extend the derivatives as sections
by adding at most $u$ times a fixed sufficiently
ample bundle. More explicitly, use rational vector
fields regular on the chart and act on coefficients
in powers of the fixed rational frame. In any other
frame a derivative of a coefficient is replaced
by the derivative and a multiple of the logarithmic
derivative of the transition function. At every
boundary prime of the chart the added pole order
per derivation is bounded independently of the
power of the frame. Use charts complementary to
divisors, multiplying by defining sections of
sufficient multiples of those divisors. The charts
can be taken principal in projective affine charts,
so the divisors may all be taken in multiples of the
same very ample class. The resulting differential
operators can also be made regular on the entire
model by this multiplication, using the same bound
on their local coefficients. Indeed in local smooth
coordinates differentiation raises the order of
a pole by at most one in addition to the poles
of the vector field, and the product rule gives
the stated linear bound. Thus the resulting sections
vanish everywhere the corresponding jets vanish.
Increase $A_j$ and fill the remaining degree by a
base point free system. Raise to common powers
and span. One can arrange $a m_i$ integral before
taking derivatives.

On the model defining $Z$ a rational vector field
can lower the order at any one of the finitely many
primes $F$ by at most a fixed integer, by writing
it in smooth coordinates there. Changes of local
frame give the same bound, independent of the power,
by the logarithmic derivative formula. Use frames
regular and nonvanishing over the generic point
of $W$ to measure the undifferentiated sections.
The regular differential operators just constructed
are combinations of derivatives in these frames
with regular coefficients on $X_j$ locally at the
centers. Hence for each $j$, taking $a$ sufficiently
small, \eqref{eq:allbranches} gives the claimed
bound with $c_2=c_1/2$.

\smallskip\noindent\emph{The intersection above the generic point.}
Resolve the base ideal of this system on a model
also dominating the principalization of $Z$.
Write the pullback $M=M_j+a A_j=L+E$, with $L$
the base point free part and $E$ the fixed divisor,
both divided by $m$. Over the generic point of $W$,
$E$ is supported above $W$ by maximality of $W$.
There $E\ge c_2 Z$, since the ideal is divisible
by the corresponding multiple of $Z$ already on
the principalization, by normality and the orders
just proved. Now
\begin{equation}\label{eq:excessnull}
         M^p N_j^w\ \ge\ E L^{p-1} N_j^w
                       \ \ge\ c_2^p (N_j^w\cdot W).
\end{equation}
For the first inequality expand $M^p-L^p$ and use
nefness. For the second retain just the components of $E$ whose
generic points map to the generic point of $W$. All discarded
terms are nonnegative by nefness. Push the retained terms of
$EL^{p-1}$ to the $j$th projective graph, on which $N_j$
is defined. Each is supported on the closure of $W$ there
since that graph is the original base over the good open.
Its coefficient in dimension $w$ is computed over the
generic point of $W$. The projection formula now gives the
second inequality once we bound the sum of these coefficients.
Over this generic point we have
\[
            E L^{p-1}\ \ge\ c_2 Z L^{p-1}
                     \ \ge\ c_2 Z(-c_2 Z)^{p-1}
                     \ \ge\ c_2^p .
\]
Indeed $-Z$ is relatively nef. In the middle comparison
expand the difference of powers using
$L+c_2 Z=M-(E-c_2 Z)$. The part with $M$ is
nonnegative on $Z$ by nefness. In the other part
intersect the effective $E-c_2 Z$ with $-Z$ and
the remaining relatively nef factors. All these
computations are degrees on proper fibers. The
last inequality follows on the blowup of the ideal
of $W$, where the tautological bundle $-Z$ is
relatively ample and the exceptional Cartier
divisor has a nonempty fiber of dimension $p-1$
over the generic point, with its multiplicities.
For a prime divisor the comparison simply reads
off its coefficient.

First let $a$ tend to zero in \eqref{eq:excessnull}
with $j$ fixed. Then let $j$ tend to infinity.
The left side tends to $N^k\cdot V=0$ by convergence
on the graphs. Thus $N^w\cdot W=0$. This also rules
out $w=0$, since the degree of a point is positive.
\end{proof}

\subsection{Adding a rational function}

\begin{proof}[Proof of Theorem~\ref{intro:null}]
We argue by induction on $n-r$,
with the case $n=r$ given by the fundamental
inequality. Assume $n>r$ and $b(B)>0$. Work on
the affine chart $X_0\ne0$ of the chosen closure
in $\PP^l$. For a linear form $D$ let $\overline T_D$
denote the max bundle of the rational function
$D/X_0$, computed on its graph. For any $l$ forms
$D_i$ giving a basis together with $X_0$,
\begin{equation}\label{eq:basisbounds}
        \overline T_{D_i}\le\overline H+\overline c,
         \qquad
        \overline H\le\sum_{i=1}^l\overline T_{D_i}
                                         +\overline c .
\end{equation}
Here $\overline c$ is a constant of sufficiently
large degree, adjustable at the finitely many
places of comparison. The inequalities mean that
the differences have small sections in rational
powers nonvanishing on the chart. Indeed use the
coordinate frames there and bound the maximum of
the affine coordinates by a place constant times
$\prod_i\max(1,|D_i/X_0|)$. The reverse individual
bounds are immediate. The sections extend on the
normalized graphs by the same comparisons for
divisorial valuations. We have $T_D^2=0$ and also
$\overline T_D^2=0$ in all mixed intersections,
by pullback from the line with its power map.
For the latter identity one may project with the
other factors, or use that two power-map coordinate
sections have disjoint divisors and that the first
has norm one on the support of the max measure
on the line. In the mixed product the measure
with one such factor is supported over $|D/X_0|=1$
by locality, since the other regions have a local
frame of constant norm.

Choose $l$ bases of this kind with any selection
of one of the $l$ forms from each basis again giving
a basis together with $X_0$. Require also, for
every form used,
\begin{equation}\label{eq:goodD}
                  N^r T_D H^{n-r-1}\cdot B>0 .
\end{equation}
These choices exist over a finite extension. Indeed
at least one form satisfies the inequality by
\eqref{eq:basisbounds}. In the complex realization
of the geometric intersection, a positive integral
is detected on a compact subset of the chart using
a smooth metric on the line. It stays positive
under ordinary small changes of the linear form.
Thus one can choose all the forms there, avoiding
the finitely many determinant equations by density
of algebraic coefficients. We can enlarge the
countable field of definition before taking this
embedding so that the choices made over its algebraic
closure are available.

Take a generic sequence $P_i$ in the chart with
$h_{\overline N}(P_i)\to0$. For each sufficiently
large $i$, apply Lemma~\ref{lem:nullpoint} first on
$B$ and then on the resulting variety as long as
$b(V)>h_{\overline N}(P_i)$. Dimension decreases
strictly and the lemma always gives positive
dimension and rank strictly smaller than dimension.
Thus we obtain an irreducible $V_i$ through $P_i$
with
\[
             b(V_i)\le h_{\overline N}(P_i),
                  \qquad s_i<k_i=\dim V_i ,
\]
where $s_i$ denotes the rank on $V_i$.

Fix one of the bases. For each $i$, abbreviate
$V_i,k_i,s_i$ by $V,k,s$. By the second inequality
of \eqref{eq:basisbounds} some member $D$ of the
basis satisfies
\[
            N^s T_D H^{k-s-1}\cdot V
                      \ \ge\ l^{-1}N^s H^{k-s}\cdot V .
\]
Consequently $\overline N+\overline T_D$ has rank
$s+1$ on $V$. Its number in \eqref{eq:limitb} is
\[
 \frac{\overline N^{s+1}\overline T_D\overline H^{k-s-1}
                    \cdot V}
      {(s+1)N^s T_D H^{k-s-1}\cdot V}
                         \ \le\ l\, b(V).
\]
Use \eqref{eq:aboveb}, the vanishing of the squares
and the first bound in \eqref{eq:basisbounds}.
The constant term vanishes since $N^{s+1}H^{k-s-1}
\cdot V=0$. Thus the essential minimum for the sum
on $V_i$ is at most $(n+1)l\, h_{\overline N}(P_i)$.

Pass to an infinite subsequence with the same $D$.
The sum now has a generic small sequence on $B$.
Indeed each nonempty open contains $P_i$ for all
large indices and so meets the corresponding $V_i$,
where the bound on the essential minimum applies.
The sum is the canonical bundle of the mark with
additional coordinate $D/X_0$ under $z\mapsto z^q$.
By \eqref{eq:goodD} its rank is $r+1$. Apply the
induction hypothesis and expand using nefness to
obtain
\[
            \overline N^{r+1}\overline T_D
                       \overline H^{n-r-1}\cdot B=0 .
\]
Do this separately for each of the $l$ bases. The
chosen forms again give a basis. The second bound
in \eqref{eq:basisbounds}, now on $B$, gives $\overline N^{r+1}\overline H^{n-r}=0$,
contradicting $b(B)>0$.
\end{proof}

\begin{cor}\label{intro:spreadnull}
Let a mark over a complex variety have dense preperiodic
parameters. Spread all the data over a smooth coefficient
variety over a number field. The Green rank on the total
spread is the original rank. The same conclusion holds
simultaneously for any finite list of projections.
\end{cor}
\begin{proof}[Proof of Corollary~\ref{intro:spreadnull}]
Over a number field dense preperiodic parameters
give a generic sequence of algebraic points of
height zero. Indeed each orbit equation is algebraic,
and density of a union of subvarieties descends
to an algebraically closed field of definition,
by expansion of coefficients in a basis. We need
to see that spreading the coefficients does not
increase the rank.

Add the parameters of a transcendence basis one
at a time to the original test, in reverse order.
At one step use a function field of one variable
over the algebraic closure of the field of the
remaining coefficients. Finite extensions,
normalizations and shrinking to smooth opens are
allowed. The preperiodic parameters of the test
over the geometric generic point are still dense
over this algebraic closure of the function field,
by the same descent. They have height zero over
the function field. Choose $H$ on the test by
restriction of a very ample bundle from a projective
completion of the total space over the parameter
curve, with the model metrics so obtained. We can
take the completion to be a closed graph in the
product with the curve and use an embedding of the
total projective variety over the constants. The
model of its restricted max bundle over the curve
is then precisely the pullback of the hyperplane
bundle on that graph. Apply Theorem~\ref{intro:null}
over this field with $n$ the current test dimension.
The vanishing
\[
                  \overline N^{r+1}\overline H^{n-r}=0
\]
says that the \emph{geometric} intersection
$N^{r+1}H^{n-r}$ on the total space of dimension
$n+1$ is zero. Indeed on each projective graph of
the marked iterates the two degrees agree by the
definition of an intersection over a function
field, as in \eqref{eq:rankheight}. Both sides
are obtained by taking limits. This gives the upper
bound $r$ on the new rank, and restriction gives
the lower bound. Preperiodic parameters on the new
test are dense by taking the closures of the
generic ones.

This proves the rank assertion successively over
a transcendence basis. Finite covers used to make
the steps do not affect it, by the projection
formula. The projections still have dense preperiodic
parameters, so we can use the same coefficient variety for
all of them.
\end{proof}

\subsection{Restriction to a subvariety of the same rank}

\begin{lemma}\label{lem:keepsmall}
Suppose $\overline N$ is as in Theorem~\ref{intro:null}
over a number field, with a generic sequence of small
points, and $r$ is its Green rank. On every irreducible
subvariety $W$ of the good open on which the rank is
still $r$ there is a generic sequence of small points.
In particular if $r=0$, the mark is persistently
preperiodic.
\end{lemma}
\begin{proof}
Work over a finite extension defining $W$, and put
$w=\dim W$. We claim in fact that
\[
               \overline N^{r+1}\overline H^{w-r}\cdot W=0
\]
for every $W$ of dimension $w\ge r$. With $H$ very ample,
take $n-w$ hypersurfaces of a common degree $a$ through $W$
cutting out $W$ as a component on the open. For instance
take general members after a twist generating its ideal.
Choose a constant adelic bundle $\overline c$ of sufficiently
large positive degree so that each defining section is small
for $a\overline H+\overline c$. Then
\[
 0\le\overline N^{r+1}\overline H^{w-r}\cdot W
    \le\overline N^{r+1}\overline H^{w-r}
                (a\overline H+\overline c)^{n-w}\cdot B=0.
\]
For the last equality use Theorem~\ref{intro:null} and
$N^{r+1}H^{n-r-1}=0$ if $r<n$. For the inequality work on
the projective graphs with $\overline N_i$ and pass to the
limit. At each step cut the closure of the component through
$W$ selected on the open and keep just the next component
through $W$. The section does not vanish identically there
on the variety being cut, by proper intersection at the
generic point of $W$. Its local negative log norms are
nonnegative, and all discarded cycle contributions are
nonnegative by nefness. This is the arithmetic intersection
formula for a small section, applied before passage to the
limit \cite[\S4.1]{YZ}. The retained closure on each graph
is the graph for the restricted mark. This proves the claim.
If the rank on $W$ is $r$, apply \eqref{eq:limitb} and
the upper bound on the essential minimum there. For $r=0$
the claim applied to points gives height zero at every
algebraic parameter on the good open. Northcott's theorem
on each fiber gives preperiodicity, and Lemma~\ref{lem:zero}
finishes the proof.
\end{proof}

\section{The rank on a product of punctured lines}\label{sec:torusrank}

We prove Proposition~\ref{prop:torichull} by cutting the
parameter space down to the rank of the mark. The main
calculation takes place on a leaf of the Betti map with
rational Betti coordinates. On this leaf the vectors of
two iterates belong to the same line, so their ratios are
ordinary algebraic functions.

In the following lemma $\omega$ is a K\"ahler form on a smooth
projective compactification, and $R$ is a product of positive
closed currents with continuous local potentials.
\begin{lemma}\label{lem:mass}
On a smooth quasi-projective test take a smooth projective
compactification with boundary an effective divisor. Let
$g\ge1$ be minus the log norm of its defining section for a smooth
metric, up to an additive constant. Suppose $U,V$ are positive
closed $(1,1)$-currents with continuous local potentials and
\[
                   U-V=\ddc w,\qquad 0\le w\le Cg .
\]
For a product $R$ of complementary degree with
$\int\omega\wedge R<\infty$ one has
$\int V\wedge R\le\int U\wedge R$.
For bounded $w$ of either sign the masses agree.
\end{lemma}
\begin{proof}
Take a smooth decreasing convex cutoff $\chi$ on $[0,\infty)$,
zero for arguments at least one, with $\chi(0)=1$.
Then $\ddc\chi(g/j)\ge-C'\omega/j$, since $\ddc g$ is smooth
up to the boundary on the open test. Integration by parts gives
\[
 \int\chi(g/j)(U-V)\wedge R
   =\int w\,\ddc\chi(g/j)\wedge R
   \ \ge\ -C''\int_{\{g\le j\}}\frac gj\,\omega\wedge R .
\]
The right side tends to zero by dominated convergence. Apply
monotone convergence separately to the two positive measures.
For a bounded difference add a constant and argue in both directions.
\end{proof}

The same proof permits successive replacements in mixed products.
Initial trace masses for canonical currents are finite by Guo's
formula. When replacing by bounded differences, finiteness for the
new products follows inductively, testing lower powers against
complementary powers of $\omega$. In particular bounded changes
of potentials preserving positivity preserve rank.

\subsection{Torsion directions}
Let $\A\to S$ be an abelian scheme. In a marking let $b$ denote
the real Betti coordinates modulo the period lattice. For a
rigidified symmetric line bundle $M$ let
\[
 \beta_M=\sum_{i<j} E_{ij}\,db_i\wedge db_j
\]
where $E$ is its integral alternating form in the marking, normalized
to represent $c_1(M)$ on each fiber. The leaves $b=\theta$ are
holomorphic sections. Their tangent spaces give complex complements
to the vertical tangent spaces. Thus $\beta_M$ has type $(1,1)$
and for $M$ relatively ample it is positive on the vertical space
and has kernel $\ker db$.

The canonical metric normalized by the rigidification has curvature
$\beta_M$ on the total space. Indeed take the limit of the normalized
pullbacks of a smooth metric under multiplication by $m>1$ using
$[m]^*M=M^{m^2}$. The metric converges locally uniformly by the
geometric series estimate. The limiting current is invariant under
translation by every $m$-power torsion Betti section, hence by every
constant Betti section. Average the initial curvature over these
real torus translations with Haar measure. Averaging commutes with
pullback by $[m]$ since multiplication preserves Haar measure.
The vertical part of the average is the invariant representative
of the Chern class, and terms with one or two base differentials
tend to zero under normalized pullback in the real marking.
This also proves the assertion for differences of ample bundles.
The log norm of a nonvanishing holomorphic section is real analytic
by analytic regularity for the ordinary Laplacian, since its
$\ddc$ is real analytic in local coordinates.

\subsection{The rank in Betti coordinates}

Return to the spread of $D$ in Proposition~\ref{prop:torichull}.
Use a smooth open $U$ of dimension $n$ on which the mark lies
in $M^\circ$. Choose $l>1$ fixing the torsion representative
$\zeta$ of $C=\zeta+B$. We can work with $G_l$ and its
weight $q=l^2$, by Lemma~\ref{lem:compare}. Let $b=\dim B$,
write $v$ for the Betti coordinates of the abelian projection,
and $P$ for the pullback of an ample Betti form. Write $W$
for the closure of the image of $D$ in $B$ after subtracting
$\zeta$. Under the hypothesis of Proposition~\ref{prop:torichull},
fiberwise torsion points are dense in the spread of $W$.
Indeed the projection of a preperiodic point is torsion and
translation by $\zeta$ preserves torsion. Moreover, the union
of the multiples of $W$ is dense in $B$. Otherwise the generating
criterion following \cite[Theorem~1.1]{GH} would put $W$ in a
finite union of proper algebraic subgroups. By irreducibility
it would lie in one component of one of these groups, contrary
to minimality of $C$. Thus Gao and Habegger
\cite[Theorem~1.3]{GH} give maximum real Betti rank $2b$ on
the spread of $W$. The same is true of $dv$ on $U$ by generic
smoothness and local constancy of the Betti coordinates of
$\zeta$. For $b=0$ this holds directly.

We also use the following arithmetic form of the calculation.

\begin{prop}\label{prop:toricsmall}
Suppose the family and test are defined over a number field
and on the spread of $D$ there is a generic sequence of
algebraic points of fiberwise canonical height tending to zero.
If the maximum real rank of $dv$ is $2b$, then
$\rho(D)=b+t-s$.
\end{prop}

To deduce Proposition~\ref{prop:torichull}, spread the data, including
the torsion coset and its representative, over a coefficient
variety over a number field, as in
Corollary~\ref{intro:spreadnull}. The rank of the
total mark is unchanged by that corollary, and the new spread
has dense algebraic preperiodic points. The rank of the
abelian projection is still $2b$ in real Betti coordinates,
by restriction to the original complex test and the upper
bound from the coset. Character equations on the enlarged
spread persist after extension to the original geometric generic
field. If their rank is $s'$, then $s'\le s$, so the arithmetic
statement gives $\rho(D)=b+t-s'\ge b+t-s$. The opposite inequality
follows from the preperiodic closure of $T_D$ for $G_l$.

Write
\[
                   r_i=\log\|w_i\|,\qquad r_c=\sum_i c_i r_i
                                      \quad(c\in\ZZ^t)
\]
for the normalized metrics above. The $r_i$ are real analytic
with $\ddc r_i=-\beta_{N_i}$ pulled back to $U$. They are
multiplied by $q$ under $G_l$, hence vanish at preperiodic
points.

For $c\in\ZZ^t$ consider the projected mark $w^c$ in the
completion of $N^c$ with the power map. For $m_c$ sufficiently
large its polarized current is
\[
                 Q_c=m_c P+\ddc\max(0,r_c).
\]
Indeed on the tautological line use the maximum norm of
$(1,w^c)$, which has the power identity, and twist the dual
line by the indicated ample base bundle. For the basis
vectors $e_i$, $P+\sum_i Q_{e_i}$ computes the rank on the
original product. For every $c$ we choose $m_c$ so that
$m_c P+\ddc r_c\ge P$, possible by the fixed matrices in Betti
coordinates. Replacing $\max(0,r_c)$ by
$\frac12\log(1+e^{2r_c})$ does not change the mass of any
top product, also with a smooth complementary power, by
Lemma~\ref{lem:mass}. The resulting form is a convex combination
of $m_c P$ and $m_c P+\ddc r_c$ plus a strictly positive
multiple of $dr_c\wedge d^c r_c$. Both terms in the convex
combination are bounded above and below by positive multiples
of $P$.

Consequently for any finite set $I$ of characters,
\begin{equation}\label{eq:bettiincrease}
 \rk\big(P+\textstyle\sum_{c\in I}Q_c\big)
  = b+\max_{\rk_{\R}dv=2b}
       \rk_\CC\big(\partial r_c|_{\ker dv}\big)_{c\in I}.
\end{equation}
The restriction uses $(1,0)$ tangent vectors in the complex
kernel. The maximum can be computed on the regular locus of
$v$ by real analyticity. The same calculation shows that
\begin{equation}\label{eq:bettiwedge}
        P^b Q_{c_1}\cdots Q_{c_j}\ne0
\end{equation}
if and only if the $j$ restricted differentials are independent
somewhere on that locus. In fact in the smoothed product the
terms bounded by $P$ disappear after multiplication by $P^b$.

\subsection{Small points on sections}

On a fixed algebraic fiber the canonical heights for
$F$ and $G_l$ with a common polarization coincide. Indeed,
if $F$ has weight $d$, commutation implies that $d^{-1}$
times the $G_l$-height evaluated at $Fx$ satisfies the
same functional equation for $G_l$ and differs from a height
for the same line bundle by a bounded function. Uniqueness
gives the assertion. For different ample polarizations the
heights are comparable with constants independent of the
parameter after shrinking. As in Lemma~\ref{lem:compare}
take ample differences with a common integer coefficient.
The canonical height for an ample difference is nonnegative,
by normalized iteration of a bounded-below height on each
fixed fiber.

Write $h_P,h_c$ for the canonical heights giving $P,Q_c$.
At any algebraic parameter one has
\begin{equation}\label{eq:charheight}
         h_c=m_c h_P+\sum_v n_v\max(0,\log\|w^c\|_v),
\end{equation}
with the usual normalized place weights of a field of
definition of the point. Here $v$ in the sum denotes a
place. The norms are obtained on the fixed abelian fiber by
the normalized power equation at that place, with the
rigidification. The max metric on the tautological line
and the twist giving $Q_c$ satisfy the same equation, proving
the identity by evaluating the height in the vector
$(1,w^c)$. The norms are multiplicative in the tensor
coordinates by uniqueness. Both $h_{e_i}$ and $h_{-e_i}$
are bounded by multiples of the original height. For the
negative coordinate use the isomorphism of the completed
bundles given by interchanging zero and infinity and
dualizing. Thus smallness for the original mark implies
smallness for $P$ and every $Q_c$, by the triangle inequality
in \eqref{eq:charheight}.

Let $p$ be the rank of $P+\sum_i Q_{e_i}$. Take a $p$-dimensional
linear slice of $U$ defined over $\overline\QQ$ retaining this rank.
By a slice we mean a smooth open of an irreducible component of a
linear section in a quasi-projective embedding. By
Lemma~\ref{lem:keepsmall} the slice admits a generic sequence of
small points. We apply the lemma to the product mark with
the scalar map $G_l$. For any finite list of $Q_c$ we can
add arbitrary positive integer multiples of the corresponding
bundles and of the original summands. The sequence stays small.
The fundamental inequality and equidistribution
\cite[Theorems~5.3.3 and~5.4.3]{YZ} give the same normalized
top measure for all these sums. Comparing coefficients shows
that every nonzero mixed top product of these currents on the
slice is proportional to this measure. Moreover every $r_i$
vanishes on its support. Indeed at the chosen archimedean place
the Galois averages of $|r_i|$ tend to zero by
\eqref{eq:charheight} for both signs. Test first with compact
cutoffs and use equidistribution.

The same assertions apply to the product mark with just the
abelian coordinate and one character $w^u$, using its own
rank, with the support assertion for $r_u$. In this case the
negative character height is controlled by the same bundle
isomorphism applied to $N^u$.

\subsection{From a rank defect to characters}

Write $p=b+k$. After renumbering, the first $k$ characters
give independent restricted differentials at some point of
full Betti rank by \eqref{eq:bettiincrease}. If $k=t$ the
lower bound follows. Suppose first $0<k<t$. Take a smooth
slice over $\overline\QQ$ of dimension $b+k$ on which
\[
                    \nu=P^b Q_{e_1}\cdots Q_{e_k}
\]
is nonzero. Such slices exist. Indeed at a point of
independence take a transverse linear slice retaining that
independence and full Betti rank. These are open conditions
on nearby slices and points, so we can use algebraic
coefficients by density and Bertini. Now apply
\eqref{eq:bettiwedge} on the slice. By the preceding argument
all $r_i$ vanish on $\supp\nu$ and the product obtained by
replacing a single $Q_{e_j}$ by $Q_c$ is a nonnegative
constant multiple of $\nu$ for every $c$.

On the slice $\nu$ gives positive mass to the open of Betti
rank $2b$, since the smooth form $P^b$ vanishes at every other
point. Locally there it is the integral of the restrictions of
$\prod_{i=1}^k Q_{e_i}$ to the leaves $v=\theta$ against constant
positive volume in Betti coordinates of $B$. This follows for
smooth potentials by Fubini and then for continuous potentials
by local uniform approximation. The restrictions vary weakly
continuously since the leaves are holomorphic and vary smoothly
in a submersion chart. Thus the replacement identities and
support conditions hold on every such leaf after dropping
$P^b$, by testing against compactly supported functions.
Choose a rational value of $\theta$ for which the restricted
product is nonzero on a box, using continuity. For $b=0$
take the slice itself.

The chosen leaf is locally an open of an algebraic variety of
dimension $k$, since a rational Betti value is a local branch
of a torsion subscheme. Work on an irreducible component and
choose common indices $a>j_0$ of an abelian equality there. Put
$h=q^a-q^{j_0}$. For each $c$ form the ratio $z_c$ of the vectors
obtained from $w^c$ by the $a$th and $j_0$th iterates. They
now belong to the same line. These are algebraic functions
on the component satisfying
\begin{equation}\label{eq:zratio}
   \log |z_c|=h r_c,\qquad z_{c+c'}=z_c z_{c'},\qquad
             h Q_c=\ddc\log^+ |z_c|
\end{equation}
on the leaf, since the abelian form restricts to zero there.
The first $k$ ratios $z_{e_i}$ give a dominant map to
$\Gm^k$, since the pullback of the product of the angular
probabilities on the unit circles is nonzero. If the image
had smaller dimension, factor through its smooth locus and
apply Lemma~\ref{lem:restrict} and the no-mass property.
Choose a regular point of this map on the support and use
$z_{e_i}=e^{\xi_i}$ as local coordinates in a box. The
restricted measure is a positive constant times Lebesgue
measure on the patch $\Re\xi_i=0$.

For each $c$, a branch of $\log z_c$ is imaginary on the patch.
Therefore $\partial_{\xi_j}\log z_c$ is real there. Wherever
this derivative is nonzero, the measure obtained by replacement
at $j$ has density $|\partial_{\xi_j}\log z_c|$ relative to the
original measure. Indeed fix the remaining imaginary coordinates
and change the one complex coordinate $\xi_j$ to $\log z_c$.
The replacement identity implies the absolute value is constant
on this patch of nonvanishing. The derivative is then constant
on a smaller patch with fixed sign, hence constant on the box
by holomorphic uniqueness on the totally real patch. If it
vanishes on the patch, the same uniqueness applies. Thus on the
algebraic component we have
\[
                       d\log z_c=\sum_{i=1}^k
                                   a_i\,d\log z_{e_i}.
\]
The $a_i$ are rational. On a normal projective model the divisor
vectors of the $z_{e_i}$ are integrally independent by dominance.
Taking residues on $k$ primes with invertible order matrix gives
the assertion.

For each $c=e_j$ with $j>k$ clear denominators in
$c-\sum_i a_i e_i$ to obtain an integral character $u$.
Its ratio $z_u$ is constant on the component. By
\eqref{eq:zratio} all replacement products with $Q_u$ vanish
on the leaf. Their constants
of proportionality are zero since the original product there is
nonzero. Consequently all these products vanish on the slice.
By \eqref{eq:bettiwedge} on the slice, $\partial r_u$
vanishes on the kernel of the restricted Betti differential
where the first $k$ rows are independent and the Betti rank
is full. The $t-k$ rows $u$ obtained in this way are
independent by their last $t-k$ entries.

To pass back to $U$ let $U_0$ be the ordinary open where
the Betti rank is $2b$ and the first $k$ restricted rows
are independent. Consider there the real analytic map
\[
       x\longmapsto
       \ker\left(\CC^t\longrightarrow(\ker dv_x)^{1,0\,*},
        \quad c\longmapsto\sum_i c_i\partial r_i|_{\ker dv_x}\right)
\]
to the Grassmannian of $(t-k)$-planes. Along each slice just
used, on the open retaining both ranks, this map is constant.
Indeed the restricted kernel has dimension $t-k$ there and
contains the original kernel, so they coincide. The integral
rows just obtained span it.

At any point of $U_0$ take an arbitrary linear slice through
the point transverse there and retaining both ranks. Its
tangent space is annihilated by the differential of the
Grassmannian map. To see this, approximate its defining
linear forms by ones over $\overline\QQ$ and the point by
nearby points on the resulting slices, using transversality.
Both ranks persist, and the tangent spaces converge. The
tangent spaces of the slices through the original point
satisfying these open conditions span the tangent space of
$U$, since they include an open set of complex $(b+k)$-planes.
Thus the map is locally constant. Choose one of the slices
over $\overline\QQ$ to obtain $t-k$ independent integral rows
$u$ annihilating the restricted differentials on an ordinary
open of $U$. By real analyticity the corresponding rank bounds
hold on all of $U$, using the minors with the Betti rows.
We obtain
\begin{equation}\label{eq:norank}
                          \rk(P+Q_u)=b
\end{equation}
for each of these rows. When $k=0$ take the coordinate
characters themselves.

\begin{proof}[Conclusion of Proposition~\ref{prop:toricsmall}]
For each $u$ in \eqref{eq:norank}, take the mark with the
abelian coordinate and $w^u$. The preceding support assertion
gives $r_u=0$ on the support of $P^b$ on every smooth
slice of dimension $b$ over $\overline\QQ$ retaining this
rank. If $r_u$ were nonzero on an ordinary open we could
choose such a slice meeting this open at a point where
$P^b$ is positive, by the same transversality and approximation.
For $b=0$ use algebraic points, which are dense in the ordinary
topology, as the slices. Thus $r_u=0$ on $U$.

Consequently the alternating form of $N^u$ on the Betti space
of $B$ vanishes. Its pullback is $-\ddc r_u$ and $dv$ is
surjective onto that space on the full rank open. Hence
$N^u|_C$ is algebraically trivial over the geometric generic
field by the fiberwise first Chern class criterion and the
relative Picard scheme. It is torsion in $\operatorname{Pic}^0(C)$.
Indeed after identifying $C$ with $B$ by translation by $\zeta$,
the map $[l]$ acts on this group as multiplication by $l$, and on
this line as multiplication by $l^2$. Take a trivializing power
and use the normalization of Section~\ref{sec:explicitQ}. The
resulting scalar $w^{ju}$ has modulus one on the spread. In
fact the normalized metric on the trivial bundle is constant
one by the power equation on the compact abelian fibers. This
can also be seen by iterating that equation for its bounded
logarithm. The scalar is holomorphic and hence constant on a
connected smooth open. This constant is algebraic, and
is a root of unity. Indeed the norm of the trivialization
is one at every place by the same power equation. Thus
\eqref{eq:charheight} for $ju$ bounds the ordinary height of
the scalar on the original small sequence, forcing height
zero. This proves \eqref{eq:qcharacter} for each of the $t-k$ characters.
Thus $s\ge t-k$ and $\rho(D)=b+k\ge b+t-s$, as required.
\end{proof}

\section{Limits of iterated graphs}

Let a mark have Green rank $p$ and its projection rank $r$.
The argument for rank growth needs a $p$-dimensional germ in a
single fiber whose projection has rank $r$. A limit of the points
of the iterated graphs alone would lose this information. We
therefore record the local graph through each point and prove
that, after slicing the base to dimension $p$, the limiting
measure is carried by smooth germs
(Proposition~\ref{intro:markedlimit}). We first give the geometric
estimate that prevents the domains of these graphs from shrinking
to points.
\subsection{Local graphs and marks}\label{sec:graphic}

We record a smooth $p$-dimensional germ $C$ at a point $x$ of a
complex manifold by $x$ and all the jets of $C$. For the jet
of order $h$ we use the dual of the restriction
\[
 \mathcal O_x/\mathfrak m_x^{h+1}\longrightarrow
 \mathcal O_{C,x}/\mathfrak m_{C,x}^{h+1}.
\]
Its image is a subspace of dimension $\binom{p+h}h$ in the
dual of the ambient jet space. In projective space the bundle of
the resulting sequences of Grassmannians over the point is compact
and metrizable. The set of smooth germs in this space is Borel.
Indeed in countably many charts where the tangent projects
isomorphically onto a coordinate plane, recover the Taylor
coefficients, test compatibility with the jets of the formal
graph and require a positive radius of convergence.

Let $T_1,\ldots,T_p$ be positive closed $(1,1)$-currents with
continuous local potentials. By a \emph{local marking} we mean the
following measure on pointed germs. Take a finite measure $\gamma$
on bounded holomorphic graphs $C$ over a polydisc. Choose a box
$B$ relatively compact in the chart whose projection is relatively
compact in the polydisc. The measure acts on a bounded Borel
function $\varphi$ by
\[
 \int\!\left(\int_{C\cap B}\varphi(x,C_x)
                    \,T_1|_C\wedge\cdots\wedge T_p|_C\right)d\gamma(C),
\]
where $C_x$ denotes the germ of $C$ at $x$. We may also record a
point of a compact metric space, constant on each graph.
A probability is \emph{approximable from below} by these markings
if for every $\epsilon>0$ some finite sum of them is dominated by
the probability and has mass greater than $1-\epsilon$.

\begin{theorem}\label{intro:graphic}
Let $a_i:Y_i\to\PP^m$ be morphisms from
smooth projective varieties of dimension
$p\ge1$, generically finite onto their
images. Set $L_i=a_i^*\mathcal O(1)$ and
$b_i=L_i^p$. Assume
\[
            K_{Y_i}\cdot L_i^{p-1}\le C b_i,
               \qquad b_i^{-1}(a_i)_*[Y_i]\longrightarrow R .
\]
Let $T$ be a positive closed current of
bidegree $(1,1)$ with continuous potentials.
For every $\epsilon>0$ there are finitely many
disjoint open boxes $B$ with positive closed
currents $R_B\le R$ on them, each a finite
measure integral of graphs over a fixed
$p$-plane in local coordinates, such that
\[
       \sum_B\int_B R_B\wedge T^p
                         \ge\int R\wedge T^p-\epsilon .
\]
The graphs extend with a uniform bound
over a larger projected box. The same
assertion holds for limits of convex
combinations with the same bound $C$.
Record the smooth image germ almost everywhere for
$b_i^{-1}(a_i)_*[Y_i]\wedge T^p$, allowing an extra constant
mark per image. If these measures converge with their marks,
the graph measures giving $R_B$ may be chosen with the extra
marks so that their local markings are dominated by the marked
limit. Each retained graph with its extra mark is a local smooth
limit of graphs with marks from the approximating images.
\end{theorem}

A volume estimate for the graphs need not control the mass of
$R\wedge T^p$ when $T$ is singular. We estimate the radius of a
graph from its Taylor coefficients. The logarithmic quantity in
\eqref{eq:radiusdd} has complex Hessian bounded below by minus
twice the ramification divisor of a projection. This bound allows
us to replace the volume form by $T^p$ one factor at a time. For
related graph constructions by slicing see \cite{ThelinGraph}.

\begin{proof}[Proof of Theorem~\ref{intro:graphic}]
For $p=m$ each normalized image current is $[\PP^m]$, so the
claim follows by covering all but arbitrarily small mass by
disjoint coordinate boxes. Assume $p<m$. We work in the affine
chart $\CC^m$ and on concentric balls of
fixed finite radii. Denote the Fubini--Study
form by $\omega$. Omit $i$ in the notation
for a single map $a:Y\to\PP^m$. Choose a
unitary splitting into coordinates $(z,w)$
of dimensions $p,m-p$. For almost every
choice the projection $P=z\circ a$ extends
to a morphism to $\PP^p$ with
$P^*\mathcal O(1)=L$. Indeed the center
misses the image provided that image is
not contained at infinity. Components at
infinity can be omitted throughout the
affine chart. Write $D$ for the divisor
of the Jacobian of $P$. Then
\begin{equation}\label{eq:ramgraph}
         D\cdot L^{p-1}
          =K_Y\cdot L^{p-1}+(p+1)b\le (C+p+1)b .
\end{equation}

\subsubsection{The radius and the projection}

Off $D$ in the affine chart, write the
coordinates $w$ of the map locally as
functions $w_j(z)$ using $P$. For $N\ge1$
put
\[
 u_N=\max\left(0,\ \frac1k\log
    \left|\frac{\partial^\beta w_j}{\beta!}\right|
           :\,1\le k=|\beta|\le N,\ 1\le j\le m-p\right),
                 \qquad u=\lim_N u_N .
\]
At a point with $u\le M$, each Taylor
coefficient of order $k$ has absolute value
at most $e^{kM}$. The graph therefore
continues over a polydisc of radius
$c_m e^{-M}$ with changes in its coordinates
bounded by one, for a suitable $c_m>0$.
The continued graph lies in the image by
the identity theorem.

Write $J_P$ for a local Jacobian in source
coordinates. A first derivative in $z$ has
denominator $J_P$ and each further derivative
increases its exponent by at most two,
by the cofactor formula and differentiation.
Thus $u_N+2\log|J_P|$ extends as a
plurisubharmonic function, by writing the
maximum with the denominators cleared.
In particular
\begin{equation}\label{eq:radiusdd}
                          \ddc u_N\ge -2[D].
\end{equation}

Fix an ambient affine ball $B$.
For ordinary volume $dV_p$ in the projection
plane we claim
\begin{equation}\label{eq:radiusprob}
          \int_{a^{-1}B\cap\{u>M\}} P^*dV_p
                               \le C_B b e^{-2M}
                      \qquad (M\ge0).
\end{equation}
We first test Taylor coefficients on lines.
Let $Q$ be a homogeneous polynomial of
degree $k\ge1$ with maximum coefficient
modulus $A>0$. For $\lambda$ sampled by
ordinary normalized volume on
$1/2<|\lambda_j|<1$ in each coordinate,
\[
                  |Q(\lambda)|\ge c^k A
\]
with probability at least one half, for
a constant $c>0$ depending only on $p$.
In fact on each torus of those radii the
mean log modulus is at least
$\log A-(p+1)k\log 2$. In one variable
each coefficient is bounded by $2^k$
times the exponential of the mean log
modulus on the unit circle by factoring,
and we apply this successively to coefficient
polynomials, allowing also for the radii.
The maximum is at most $(k+1)^p A$, so
the probability assertion follows by
Markov's inequality for the difference of
the upper bound for the logarithm and
the logarithm itself.

At $u>M$ take a homogeneous Taylor part of
a coordinate $w_j$ with $A>e^{kM}$.
With at least the stated probability the
one-variable coefficient along
$z+t\lambda$ is larger than $c^k e^{kM}$.
By Cauchy's estimate this is impossible
if the inverse sheet continues over
$|t|<D_0e^{-M}$ with all $w_j$ bounded
by a fixed constant greater than their
bounds on $B$, for $D_0$ sufficiently
large depending only on $B,m$.

Slice the projection space by parallel lines
of such a direction, using ordinary Fubini
integration. For almost every direction
and translate the inverse image of the
projective line is a smooth curve, possibly
disconnected, finite of degree $b$ over
that line. Indeed use Bertini and avoid
the locus of positive dimensional fibers,
of codimension at least two. Its total
ramification is $D\cdot L^{p-1}$ by
adjunction and Riemann--Hurwitz. The
meromorphic functions $w_j$ on the curve
each have total spherical area at most
$b$ in the normalization with unit sphere
area, by the degree of the pencil. These
facts include $p=1$ directly.

Over a disc of radius $2D_0e^{-M}$ in
the line, the number of sheets at its
center in components of degree greater
than one is bounded by twice the total
ramification over the disc. This is
Riemann--Hurwitz on a connected bordered
surface of Euler characteristic at most
one, ignoring the null set of centers with
branch values on the boundary. Among
the single sheets meeting $B$ at the
center, failure of the bound on $w_j$
on the half disc costs at least a fixed
positive spherical area on the larger
disc, by the small area diameter estimate
\cite[Lemma~1.55]{DSinverse}, applied along a bounded chain
of smaller discs covering any radius of the half disc. Here the
bound can be chosen so that the compact
range at the center is a positive spherical
distance from its complement.

Integrating in the center therefore gives
$O_B(be^{-2M})$ along each such line,
by Fubini and \eqref{eq:ramgraph}. Each
point of ramification or spherical area is
counted over a disc of centers, the single
sheets at each center being disjoint. The
transverse parameters of lines meeting the
projected ball have bounded volume and
$\|\lambda\|$ is bounded above and below.
Averaging in the directions now proves
\eqref{eq:radiusprob}.

Average next over all unitary splittings,
including the choices of bases. Then
\begin{equation}\label{eq:radiusordinary}
           \mathbb E\int_{a^{-1}B} u\,a^*\omega^p\le C'_B b.
\end{equation}
Indeed at a regular immersed point let $J_0$
be the real volume factor of orthogonal
projection on its complex tangent $p$-plane.
It lies in $[0,1]$ and
$\mathbb E|\log J_0|$ is finite independently
of the tangent plane, by unitary invariance
and local integrability of the log modulus
of a nonzero real analytic function on the
unitary group. On $u>M$ either $J_0<e^{-M}$
or the volume induced by the immersion is
bounded by $e^M$ times projected volume.
Integrate in $M\ge0$ and use
\eqref{eq:radiusprob} for the second term,
comparing Euclidean and projective volume
on $B$. The locus of rank loss has zero
induced volume.

\subsubsection{Passing to continuous potentials}

We claim the same estimate with $a^*T^p$
in place of $a^*\omega^p$ on any smaller
ball $B'$. We give the local integration
by parts since a bound on ordinary volume
alone would lose mass on successive
intersections.

First replace $T$ by its smoothings $T_j$
using unitary averaging. These have the
same cohomology class and locally uniformly
convergent potentials, by continuity.
Work on nested balls and denote pullbacks
by $a$ implicitly. Let $\Omega$ be a
product of $p-1$ factors from $\omega,T_j$,
and let $\chi$ be a smooth nonnegative
cutoff in the larger ball, one on the
smaller one. Write $T_j=\ddc v$ locally,
where $1\le v\le C_0$ with a uniform
constant. Use the bounded nonpositive
function $\psi=v^2-C_0^2$, so
\[
                \ddc\psi=2vT_j+2dv\wedge d^c v .
\]
Put $I=\int\chi^2 u_N\ddc\psi\wedge\Omega$
and $L_0=b+\int_{a^{-1}B}u_N\omega\wedge\Omega$
with $B$ the larger ball. Then
\[
                        I\le C_1 L_0+C_1\sqrt{I L_0}.
\]
Indeed integrate twice, writing
$\chi^2\ddc\psi$ as $\ddc(\chi^2\psi)$
minus the cutoff and mixed terms.
The first contribution is bounded above by
$2\|\psi\|_\infty\int_D\Omega=O(b)$
by \eqref{eq:radiusdd} and \eqref{eq:ramgraph}.
The pure cutoff term costs $O(L_0)$.
Each mixed term has a factor $\chi\,d\chi$
or its conjugate and a first derivative
of $\psi$, so Cauchy--Schwarz gives the
last term. The functions $u_N$ are locally
integrable and all tests here are smooth.

Thus $I\le C_2 L_0$. Iterating between
nested balls, averaging and using
\eqref{eq:radiusordinary} gives a uniform
bound $O(b)$ for the averaged integral
of $u_N T_j^p$ on the inner ball.
Pass first to continuous potentials on
the complement of $D$, where $u_N$ is
continuous, using compact cutoffs and
Fatou's lemma. The measure of $D$ for
the pullback power is zero by local
boundedness of potentials. Monotone
convergence in $N$ gives
\begin{equation}\label{eq:radiusT}
              \mathbb E\int_{a^{-1}B'}u\,a^*T^p
                                        \le C_{B'} b .
\end{equation}

\subsubsection{Retaining the graphs}

Choose an affine chart whose complement
has zero $R\wedge T^p$ mass and contains
none of the image varieties in the sequence,
by averaging hyperplanes. Choose an affine
ball accounting for all but $\epsilon/3$
of the mass, and apply \eqref{eq:radiusT}
on a larger ball. Fatou's lemma gives a
single splitting and a subsequence with
the normalized integrals bounded by a
common constant. For finite convex
combinations apply Fatou to the convex
averages of the normalized integrals.
All exceptional sets for the splittings
are null for the countable collection
of maps. Take $M$ so large that the loss
from $u>M$ on the larger ball is less
than $\epsilon/3$ after normalization.

Use a finite grid of open boxes in the
chosen coordinates covering the inner ball
up to boundaries of zero $R\wedge T^p$
mass, with closures in the larger ball.
Take the mesh so small that the graph
through any regular point with $u\le M$
extends over a polydisc about its projected
box center of radius ten times the mesh
with a fixed bound.

Retain in each box all distinct such graphs
of each image on that polydisc, giving each
the generic degree of the parametrization,
and restrict their currents to the open
box. Distinct graphs meet only over proper
analytic subsets. There are at most $b$
graphs with multiplicities by intersecting
over a generic projected point, and their
sum on the box is dominated by $a_*[Y]$.
After wedging with $T^p$ the omitted
mass, summed over the boxes, is bounded
by the loss just estimated. Indeed the
proper analytic exceptions on the source
have zero mass, and locally on the smooth
part of the image the measure of a retained
graph is the restriction of the same
power of the potential with the indicated
multiplicity.

Take a further subsequence passing to weak
limits of the normalized graph measures,
using compactness on smaller polydiscs.
For convex combinations take the weighted
graph measures. The integral of the
limiting graphs gives $R_B\le R$ in each
box, by testing on compact subsets there.
The same passage holds after wedging with
$T^p$. Locally this follows successively
by writing $T=\ddc v$ with $v$ continuous,
multiplying by $v$ and applying $\ddc$.
The masses on compact subsets are locally
bounded at each step by positivity and
weak convergence. The original normalized
measures also converge on the boxes up
to their boundaries since those have
zero limiting mass. Equivalently one can
first test the loss on compact subsets and
exhaust each open box, using positivity
of the difference. This gives the claimed inequality.

Retain the extra marks in the graph measures on passing to the
limit. At the finite stages the retained part with its germs is a
submeasure of the marked measure since the analytic exceptions
are null. On smaller polydiscs graph convergence implies convergence
of every derivative and locally uniform convergence of the restricted
potentials. Thus for a continuous test on finitely many jets and the
extra mark with compact point support in a box, the integral on a
graph is continuous by continuity of the products. This proves
domination on the open box, by uniform approximation. The support
of the limit graph measure consists of limits of the graphs used,
with convergence on smaller polydiscs.
\end{proof}

\subsection{The limiting measure on germs of iterated graphs}
\label{sec:markedlimit}\label{sec:rankstep}

Consider a normal polarized family of relative dimension $m>0$
with a mark $b$ over a smooth base of dimension $n$. Assume
that the mark has dense preperiodic parameters and dense orbit
on the geometric generic fiber. Consider also finitely many
equivariant projections to polarized families of the same
weight, given by morphisms. We work on a good open. For rational
projections one first uses Lemma~\ref{lem:late} on a common
graph. Use a polarization upstairs containing the pullbacks of
the chosen polarizations as summands, taking a positive multiple
as needed. Denote its Green current by $T$ and any of these
pullbacks by $S$. Let $P=b^*T$, $P_0=b^*S$ and $p,r$ their
respective ranks. We have $p>0$ by Lemma~\ref{lem:zero}, and
$p\le m$ by Corollary~\ref{cor:intrinsic} on the whole family.
Write $\mu_s=T_s^m/D$ on the fiber over $s$, with
$D$ the degree of the fiber.

By Corollary~\ref{intro:spreadnull} we can spread the coefficients
over a number field, retaining the ranks and the two density
hypotheses. From now on $n$ denotes the dimension of this enlarged
base. We fix a complex embedding of the number field.

\begin{prop}\label{intro:markedlimit}
There is a nonzero finite measure $\alpha$ on the new base
giving no mass to proper algebraic subsets, with the following
properties for almost every $s$. There is an invariant probability
on pointed smooth $p$-dimensional germs in the fiber over $s$,
with point marginal $\mu_s$. Invariance refers to the image of
the germ at an unramified point. It is approximable from below
by markings with $T_s^p$. For each projection $\pi$ the following
hold for the same probability.
\begin{enumerate}
\item The germ projects with constant local rank $r$ at almost
every mark.
\item The probability admits approximation from below also
with $T_s^{p-r}S_s^r$. More generally one can use any prescribed
finite list of products of length $p$ in the chosen currents
whose pullbacks by $b$ are nonzero on the base.
\item If $p>r$, intersecting the germ with the fiber of $\pi$
through its center yields an invariant probability on smooth
$(p-r)$-dimensional germs inside these fibers with the same
point marginal, approximable from below with $T_s^{p-r}$.
\end{enumerate}
The approximating graphs in the first two assertions may be
taken to be local smooth limits of pieces of the iterated
graphs in the total family. If $U$ generates a dense cyclic
subgroup of a compact metrizable group $K$, one may also mark
the $i$th graph by $U^i$. The resulting probability is invariant
under the simultaneous action on germs and rotation by $U$.
Its projection to the center and the rotation coordinate is
the product of $\mu_s$ and Haar probability on $K$.
\end{prop}

To realize both ranks on the same germ we use two measures
on each iterated graph. The one defined by ordinary projective
volume bounds the rank of the projection from above. The one
defined by $T^{p-r}S^r$ gives zero mass to any germ projecting
with smaller rank. Equidistribution identifies this second measure,
after normalization and slicing, with the one defined by $T^p$.

\subsubsection{Auxiliary pencils}\label{sec:graphlaw}

\begin{lemma}\label{lem:exchange}
On a smooth test let $P,A_1,\ldots,A_j$ be Green currents
of marks. Suppose $P$ has rank $p$ and $j\le p$. Then
\[
           A_1\cdots A_j\ne0\quad\Longrightarrow\quad
                      A_1\cdots A_j P^{p-j}\ne0 .
\]
\end{lemma}
\begin{proof}
Test products against the complementary power of a very ample
form $\omega$ as in \eqref{eq:rankheight}. Pairing any two of
these classes against a fixed product of $n-2$ of them, allowing
also $\omega$, gives a form with at most one positive eigenvalue.
Indeed on smooth common projective graphs this follows by
approximation of nef classes by ample rational classes, cutting
down to a surface and applying the Hodge index theorem. Pass to
the limit of the matrices.

Adjoin the $A_i$ successively. Put $M=A_1\cdots A_{i-1}$
and assume $MP^{p-i+1}\ne0$. If $MA_iP^{p-i}=0$, let $e$ be
the least integer with $MA_iP^e=0$. Since $MA_i\ne0$, we have
$1\le e\le p-i$. For the pairing against
$MP^{e-1}\omega^{n-i-e}$, $P$ has positive square since
$e+1\le p-i+1$. The class $A_i$ is orthogonal to $P$ and has
nonnegative square. The pairing is negative semidefinite on
$P^\perp$, so $A_i$ belongs to its radical and pairs trivially
with every class. Its pairing with $\omega$ is positive by
minimality of $e$, a contradiction.
\end{proof}

In particular $P^{p-r}P_0^r\ne0$ for each projection.
Let $B$ be a smooth projective completion of the base and $H$
very ample there. On an open $B^0$ embed the family in
$B^0\times\PP^M$ using the chosen polarization, multiplied so
that its generic embedding is projectively normal. Lift the
generating sections of $f$ to homogeneous forms of degree $d$.
After shrinking the open they have no common zero on the
family. The formulas for $b_i=f^ib$ in the base embedding
can thus be chosen homogeneous of degrees $O(d^i)$ with no
common zero on one fixed open. Indeed choose polynomial
representatives over an affine chart and clear the finitely
many denominators before composing. The degrees satisfy a
recursion $e_{i+1}\le de_i+O(1)$.

We use $\overline A$ for the canonical
bundle at $b$ and $\overline L$ for the
canonical bundle of the free point.
On normalized projective graphs of all
the maps being used put
\[
       \overline A_i=d^{-i} b_i^*\overline{\mathcal O}(1),
     \quad b_i=f^i b,\qquad
       \overline L_i=d^{-i}(f^i)^*\overline{\mathcal O}(1).
\]
The maps in the second formula take values
in the fixed projective space. Use
Fubini--Study metrics at infinity for
these approximants, and max metrics at
finite places.

Set $q=n-p$.
Use $q$ general ratios $u_l=D_l/D_0$ of
sections of $H$, and write
$\overline U_l=u_l^*\overline{\mathcal O}(1)$
for the bundles with max metrics from
$\PP^1$ on the projective graph. Put
$\overline U=\sum_l\overline U_l$. Choose
the sections over a finite extension so
the generic fiber $B_t$ of
$u=(u_1,\ldots,u_q)$ is geometrically
integral and
\[
               a=A^p U_1\cdots U_q>0.
\]
For $q=0$ take the base itself for the
only fiber and $Q=1$.

Write $Q=\bigwedge_l\ddc\log^+|u_l|$ on the open chart.
We require positivity as well for each of the chosen products
in place of $A^p$.

To make this choice fix $D_0$ general. The affine coordinates
on $D_0\ne0$ give an embedding. Each nonzero product of degree
$p$ on our list has positive integral with a nonnegative
compactly supported cutoff against the $q$th power of the
Euclidean form there, so also against a wedge of $q$ distinct
coordinate forms. Replace these forms by
$\sqrt{-1}\,du_l\wedge d\bar u_l$ with arbitrary linear
combinations of the coordinates. The integral with cutoff
is a nonzero polynomial in the real and imaginary parts of the
coefficients. Choose coefficients over a number field in
the simultaneous positivity open. By Bertini we can also
require that $D_l-t_lD_0=0$ cut out a smooth integral complete
intersection of dimension $p$ for general $t$, meeting the
good open. Now use smooth positive metrics on the target lines
to compute the geometric intersections, and then the max
metrics in \cite[Theorem~1.2]{Guo}. Thus, in particular,
\[
                        \alpha=P^p Q,\qquad \int\alpha=a .
\]
All measures here give zero mass to proper algebraic subsets.
The bundle $\overline A+\overline U$
has geometric top degree
\[
                          \frac{n!}{p!}\,a
\]
and arithmetic top intersection zero. In
fact squares of the $\overline U_l$ vanish
in mixed intersections as in
Section~\ref{sec:null}, and
$\overline A^{p+1}\overline H^q=0$ for the
max embedding bundle by Theorem~\ref{intro:null}.
One can replace any of those $q$ copies
of $\overline H$ by $\overline U_l$, using
\eqref{eq:basisbounds}, nefness and
$A^{p+1}H^{q-1}=0$ when $q>0$. Higher powers
of $\overline A$ give zero by \eqref{eq:aboveb} and the same
replacement. Thus $\overline A+\overline U$ admits a generic
small sequence by \cite[Theorem~5.3.3]{YZ}.

This sequence is still small after adding any positive integer
multiples of the summands from the projections. Indeed the
canonical heights of the summands are nonnegative and additive,
and the height of the base for each such sum vanishes by the
same fundamental inequality. The geometric top degrees are
positive. Equidistribution \cite[Theorem~5.4.3]{YZ} gives the
same normalized top measure for all these bundles. Each $U_l$
occurs exactly once in every nonzero term by the rank bound
and vanishing of its square. Comparing coefficients gives, for
any of the specified products $W$ of length $p$,
\begin{equation}\label{eq:mixedmark}
                        b^*W\wedge Q=c_W\,\alpha,\qquad c_W>0
\end{equation}
where $b^*W$ denotes the product of pullbacks.

\subsubsection{The current and its point marginal}

Let $\Gamma_i$ be the graph of $b_i$, and use
\[
       \mathcal R_i=a^{-1}d^{-ip}[\Gamma_i]\wedge Q,\qquad
       \nu_i=\mathcal R_i\wedge T^p
                       =a^{-1}(\mathrm{id},b_i)_*\alpha .
\]
Here $\mathcal R_i$ on the compact product is computed on the
projective graph of all the maps involved and pushed down. The
equality for $\nu_i$ holds on the open, by the polarization.
In the Segre embedding every limit $\mathcal R$ of Ces\`aro
averages of $\mathcal R_i$ is vertical with ordinary trace of
mass one projecting to $\alpha/a$. To see this, write $\omega$
for the Fubini--Study form on the second factor. Over the good
open the pushforward to the base of $a\mathcal R_i\wedge\omega^p$
is
\[
      (d^{-i}b_i^*\omega)^p\wedge Q
                               \longrightarrow\alpha
\]
locally by continuous convergence of
potentials. Its total mass is
$A_i^p U_1\cdots U_q\to a$ by the
projective graph calculation. Indeed on
that graph the $U_l$ have continuous
potentials, and the omitted algebraic
subsets have zero mass. Mixed traces with
$h\ge1$ base forms in place of $h$ copies
of $\omega$ are $O(d^{-ih})$ for a fixed
base K\"ahler form, by the same calculation
with $A_i^{p-h}H^h$. Thus all compact
product limits exist along subsequences,
are supported over the good open up to
measure zero, and have only fiber components
by positivity and Cauchy--Schwarz.

For the probabilities we claim
\begin{equation}\label{eq:markedlimit}
       \frac1N\sum_{i=0}^{N-1}\nu_i
               \longrightarrow a^{-1}d\mu_s\,d\alpha(s).
\end{equation}
On a graph, the restriction of
$\overline L+\overline A+\overline U$
is $(d^i+1)\overline A+\overline U$.
It has a generic small sequence and normalized
top measure $\alpha/a$ under the projection
to the base. On the total family the same
bundle has normalized top measure
$d\mu_s\,d\alpha(s)/a$. In fact the curvature
of $\overline L$ has zero $(m+1)$st power by Corollary~\ref{cor:intrinsic}
on the whole family, and the only contribution uses $T^m$
over the base measure $\alpha$, of fiber integral $D$. This
fiber formula follows first for smooth potentials and then
for continuous ones by slicing, as in Lemma~\ref{lem:restrict}.
Since the union of the graphs is dense and each carries a generic
small sequence, the total family also has a generic small sequence,
and hence height zero. We claim that along any generic sequence of
graphs their probability measures converge to the displayed
fiber integral. To see this, fix a continuous compactly supported
test function and enumerate the proper closed subsets defined over
$\overline\QQ$. On each graph choose a Galois orbit of small points
whose average approximates the graph integral, with error and
ambient height tending to zero. This is possible by
\cite[Theorem~5.4.3]{YZ} on each graph. The orbits can be chosen
to avoid an increasing initial segment of the enumeration, since
the graphs are generic and the small points on each graph form a
generic sequence. Applying the same theorem to these orbits on
the total family proves the claim.

It remains to pass from generic subsequences to the full
Ces\`aro averages. Each proper closed subset contains graphs
only at indices of zero upper Banach density. Otherwise, on
the geometric generic fiber take a minimal closed subset with
visits of positive upper Banach density. It is irreducible.
In arbitrarily long intervals with at least a fraction $\delta>0$
of visits, a positive fraction of the consecutive visits have
gap at most $2/\delta$. Thus some fixed positive gap $h$ occurs
with positive upper Banach density. Intersection with the inverse
image under $f^h$ shows by minimality that the subset is periodic.
An orbit visiting it cannot be dense. Now a set of deviations of
positive upper density for our fixed test function would contain
a generic subsequence, by avoiding successively the closed subsets
of the enumeration. This proves \eqref{eq:markedlimit}.
Continuity of potentials on the
smooth open gives $\mathcal R\wedge T^p$ there equal to the
right hand side. That open carries the entire probability
since the fiber measures do not charge proper analytic subsets.

At a smooth point of $\Gamma_i$ with $u$ submersive mark the
germ cut on the graph by fixing $u$ and record $U^i\in K$.
Taking $K$ trivial omits the rotation coordinate. On a simply connected
parameter box
the choice of $U$ may be made separately, by restricting the
point marginal there with null boundary. Equivalently take
countably many disjoint boxes up to a null set and use the
description in each of them. Take a limit $\nu$ of Ces\`aro
averages of the probabilities with their marks in the compact
space of Section~\ref{sec:graphic}, along the same subsequence
as for the currents. For a product $W$ as in \eqref{eq:mixedmark}
using $\mathcal R_i\wedge c_W^{-1}W$ gives exactly the same
marked probability at each index.
\subsubsection{Sectional genera}
Use the Segre embedding of $B\times\PP^M$
for the fixed embedding by $H$. For general
$t$ take a resolution $Y$ of the graph
over $B_t$ of $b_i$, isomorphic over the
good open. In this paragraph denote by $D$ the pullback to
$Y$ of the Segre bundle. We have uniformly
for large $i$ and general $t$
\begin{equation}\label{eq:graphgenus}
               D^p\sim a d^{ip},\qquad
               K_Y D^{p-1}\le C d^{ip}.
\end{equation}
The first assertion uses the mixed degree
calculation just made
with $D=H+d^i A_i$ on the graph, since at each fixed $i$ the
intersection against $U_1\cdots U_q$ is the degree on a
general fiber.
We can use as original domain the smooth
complete intersection in $B$ given by
$D_l-t_lD_0=0$, $1\le l\le q$. The forms
were chosen generally so this holds on a
nonempty open in $t$, by Bertini. In this
paragraph denote that smooth domain by $V$.
The graph map into the Segre space is given
on $V$ by sections of $N_i H$ with
$N_i=O(d^i)$ and with no common zeros off
a fixed boundary hypersurface, by composition
of the homogeneous forms. The boundary can
be enlarged to the zero divisor of a single
section $w$ of $bH$, for a fixed positive
$b$. Take $p-1$ general hyperplanes in
the Segre space. Their inverse image on
$Y$ is a smooth integral curve $C$ birational
to its image $C_0$ on $V$. For $p=1$ take
$Y$ itself. By nefness
\[
                  H\cdot C_0=H D^{p-1}
                               \le N_i^{p-1} H^p|_V ,
\]
using a resolution carrying the projection
to $V$ and the effective fixed part.

Project the normalization $C$ by $v/w$
for a section $v$ of $bH$ avoiding the
finite set $C_0\cap\{w=0\}$. The map is
nonconstant and the ramification over the
boundary costs at most $b H\cdot C_0$,
since all those points lie over infinity.
On the remaining open $C_0$ is smooth and
cut transversely by the $p-1$ sections
$s_1,\ldots,s_{p-1}$ of $N_i H$. The
Jacobian
\[
         ds_1\wedge\cdots\wedge ds_{p-1}
                                  \wedge(w\,dv-v\,dw)
\]
along $C_0$ is a regular section of
$(K_V+((p-1)N_i+2b)H)|_{C_0}$, including
at its boundary. Indeed changes of frames
for the $s_j$ introduce terms divisible
by $s_j$ and the last factor transforms
quadratically. This section is not identically
zero and counts the ramification on the open
with its multiplicities. On normalization
its degree is $O(d^{ip})$ by adjunction on
$V$ and the degree bound on $C_0$. Thus
$2g(C)-2\le C' d^{ip}$ by Riemann--Hurwitz.
Adjunction on $Y$ gives \eqref{eq:graphgenus}.

\subsubsection{Passage to the marks}

\begin{proof}[Proof of Proposition~\ref{intro:markedlimit}]
For each $i$ the current $[\Gamma_i]\wedge Q$
on the compact product is the Haar integral
of the graph cycles above the general
$B_t$. This follows by submersion coordinates
on the open, and both sides have zero trace
on its complement by continuity of potentials
on the graph resolution and genericity of
the slices. In fact the max measures are
the circle Haar probabilities, and Haar measure on the product
of circles gives zero mass to the exceptional algebraic set of
values. The statement with a marking and any of the products
$T^p,W$ on the open follows by Fubini in submersion charts,
using continuous potentials.

Approximate those integrals by finite averages over general $t$
for increasing finite lists of current tests and tests on the
compact space of marks. Take countable dense sets, including
tests supported on smaller open sets for all the chosen products.
Make the errors after normalization tend to zero. The degree
in \eqref{eq:graphgenus} is constant for general $t$ at each
$i$. Hence $\mathcal R$ is a limit of finite convex combinations
as in Theorem~\ref{intro:graphic}. Normalizing by the ordinary
Segre degree instead of $a d^{ip}$ changes the weights by
factors tending uniformly to one after omitting a negligible
initial segment. The marked measures on the good open converge
to $\nu$ by the same choice of tests.

Work in the smooth locus of the total family.
On a relatively compact chart in
the good open let $T$ be the curvature of
$\overline L$. Apply Theorem~\ref{intro:graphic}
locally with $T$, viewed in the Segre
space. To do so extend a continuous local
plurisubharmonic potential by a holomorphic
projection in a submanifold chart. On
a smaller ball glue this function by a
maximum to a large multiple of a local
Fubini--Study potential with an additive
constant, using a concentric annulus
in a unitary affine chart. The latter
potential is radial and strictly increasing,
so the maximum is the given function near
the center and the smooth potential on
the outer collar. This gives the global
current for use in the theorem.

Take finitely many disjoint compact pieces inside these charts
of combined mass greater than $1-\epsilon$ for the point
marginal in \eqref{eq:markedlimit}. Use disjoint open
neighborhoods with null boundaries there. Apply the graph
theorem for each global extension, taking a further subsequence
for its marked measures on the compact ambient space, and
restrict to these neighborhoods. All limiting measures on
the neighborhoods are the ones just computed. Indeed the
finite approximations there used the same potentials. We can
use smaller boxes and exhaust their open intersections to
lose less than another $\epsilon$.

Thus $\nu$ dominates local markings of mass arbitrarily close
to one. We can keep the same graph measures for
$c_W^{-1}W$ in place of $T^p$. On graphs in these charts the
products of restricted currents converge by local convergence
of potentials. This proves domination with the marks for the
new product, exactly as in Theorem~\ref{intro:graphic}. The
lost mass is at most $c_W^{-1}$ times the loss for $T^p$.
Indeed the same estimate holds on the original graphs by the
summand condition, and passes to the limit on compact tests
in each box. The normalizing constant may be absorbed in the
measure on graphs.

\heading{Disintegration over the base}
Almost every retained graph meeting a box lies in one fiber.
Indeed the integral of the graph currents is bounded by the
vertical current $\mathcal R$. Its trace vanishes off the family,
and wedging with one positive base form and $p-1$ ambient
K\"ahler forms gives zero. Positivity forces the differential
of the base projection to vanish on almost every graph. The
ordinary trace projects to a measure bounded by $\alpha/a$.
Since each graph meeting an open box has positive ordinary volume
there, the projection of the graph measure is absolutely continuous
with respect to $\alpha$. We can thus disintegrate the markings
and their domination over the base.

On the smooth fiber one can still use the
projected coordinates of the graphs as part
of a coordinate system, since their differential
has rank $p$ on each graph. Restricting to
smaller open sets if needed gives the local
markings of Section~\ref{sec:graphic}.
One may partition the parameter
space of graphs into countably many Borel
sets on which fixed smaller source discs and
fixed fiber charts work, and exhaust the marked
mass by finite subcollections. Within each set
use disjoint smaller boxes with null boundaries
for the integral measure. The graph extensions
over slightly larger projected discs in the
fiber charts follow by compact containment and
the uniform derivative bound, subdividing the
sets of graphs as needed. Taking summable losses
before disintegration proves approximability
on almost every fiber. In particular the limit
is carried by genuine smooth vertical germs.

\heading{Invariance}
Pushing the original marked measures forward by
$(s,x)\mapsto(s,f_s x)$ on germs increases the index by one.
Indeed the point in the base is unchanged,
so the map on the graphs over the slice is
an isomorphism of germs. For any fixed finite
order the pushforward is continuous at the
limiting marks over smooth unramified fiber
points. Locally extend the map from the smooth
total space by a holomorphic retraction. The
linear pushforward on functionals has full
rank on the marked subspace at such a germ,
an open condition, hence induces a continuous
map to the Grassmannian there. These points
have full measure by \eqref{eq:markedlimit}.
Consequently the limit is invariant, first on
finite jet tests and then on germs. The map
fixes the base, giving invariance in the
disintegration.

On almost every fiber the point and rotation coordinate thus
have joint law invariant under $(x,\kappa)\mapsto(f_s x,U\kappa)$.
The rotation marginal is Haar probability by density of the powers
of $U$. To prove independence, let $h(x)$ be the conditional
expectation of a nontrivial character $\gamma(\kappa)$ given $x$.
It has mean zero. For every continuous $\phi$, invariance gives
\[
 \int h(x)\phi(f_s^n x)\,d\mu_s(x)
       =\gamma(U)^{-n}\int h(x)\phi(x)\,d\mu_s(x).
\]
The left side tends to zero by mixing
(Section~\ref{sec:primitiveflat}), while the right side has
constant modulus. Thus $h=0$ almost everywhere. Since $K$ is
abelian and metrizable, a countable set of characters determines
the conditional law.

\heading{Projection rank and intersection with fibers}

For the upper bound on projection rank use
a Fubini--Study form $\omega_0$ from the
projected embedding and the Segre form
$\Omega$ upstairs. For $r<p$ the current
limit $\mathcal R$ satisfies on the good open
\[
                    \mathcal R\wedge
                \pi^*\omega_0^{r+1}\wedge\Omega^{p-r-1}=0 .
\]

Indeed integrate first on the graphs and
project to the original parameter space.
Each of the $p$ form factors is divided
by $d^i$. The local limits are computed
by convergence of continuous potentials,
and contain $P_0^{r+1}=0$. The additional
base form in the Segre form tends to zero
after division. This proves the vanishing
by positivity. The ordinary graph
subcurrents obtained above thus
have projection rank at most $r$ everywhere
on almost every retained graph. A smooth
test can be used here in local embeddings,
by holomorphically extending the components
of the morphism on the regular open.
The mixed marking gives zero mass to graphs
of smaller rank and to the proper rank drop
loci on the others, by continuous potentials.
This proves the first two properties.

On such a graph choose local coordinates
$(v,w)$ with $v$ coordinates on the projected
image of dimension $r$ and $w$ on the fibers.
Then $T^{p-r}S^r$ disintegrates as $T^{p-r}$
on these fibers integrated against the top
power of the target current on the projected
image. Indeed for smooth potentials the top degree on the
projected image forces all the remaining factors to restrict
to the fibers. Pass to the limit by continuous convergence on
relatively compact boxes, first for $T$ and then for the current
on the image as in Lemma~\ref{lem:restrict}. These are
local graph markings in the sense of
Section~\ref{sec:graphic}. Indeed
away from the lower rank loci use nonzero
projection minors and smaller polydiscs
with margins to write the slices as bounded
graphs in submersion coordinates. One can
partition the graphs measurably according
to countably many such choices, using
rational subboxes, lower bounds on the
minors and inverse domains with margins.

For example first subdivide the ambient boxes
into disjoint open boxes up to null boundaries.
On each graph keep only boxes on which larger
product charts for this calculation are
available. Repeat on the remaining boxes at
finer and finer scales. Almost every marked
point is eventually retained. The measures on
the sliced graphs are measurable by the
implicit functions and continuous potentials,
and may be restricted to finite measures
by disintegration on positive plaque masses
and exhaustion. Thus finite sums give
arbitrarily small losses. The fiber germ is
determined measurably by the original germ
at every point of constant rank and the
operation commutes with the map at unramified
points of both systems. This gives the third
property, including invariance.

\end{proof}

\proofpart{The geometry of the ramification divisor}

\section{Valuations and ramification on a resolution}
\subsection{Valuations under a polarized endomorphism}
\label{sec:commval}

To construct the Mori contraction in Section~\ref{sec:lineMori}
we need a model of klt type carrying the dynamics. A resolution
alone need not admit a lift of the endomorphism. We will extract
divisors whose valuations are periodic under normalized pushforward.

\begin{theorem}\label{thm:kltmodel}
Let $f$ be a polarized endomorphism of a normal projective
variety $X$ in characteristic zero. There is a projective
birational morphism $X_0\to X$ with $X_0$ of klt type on
which a return of $f$ lifts to a polarized endomorphism. If
\eqref{eq:invariant} holds, the crepant transform of the
boundary on $X_0$ gives a partially dlt log Calabi--Yau pair.
\end{theorem}

A variety is of \emph{klt type} if some effective rational
boundary makes the pair klt. A log canonical pair $(Y,B)$ is
\emph{partially dlt} if there is an effective divisor $S$ supported
precisely on $\lfloor B\rfloor$ such that $(Y,B-\epsilon S)$ is klt
for all sufficiently small $\epsilon>0$
\cite[Definition~2.5]{MYY}.

The proof of Theorem~\ref{thm:kltmodel} ends in
Section~\ref{sec:klt}. We begin with the normalized pushforwards
of the ramification divisor, following Yoshikawa \cite{Yos}.
Working on a resolution lets us treat the case where $K_X$ is
only a Weil divisor. A finite approximation to the resulting
series puts its valuations of discrepancy zero on a single
monomial complex. Sections~\ref{sec:logatlas} and~\ref{sec:rlog}
use this construction to prove the two structure theorems in
Section~\ref{sec:induction}. We then use the relative structure
theorem to prove periodicity on the complex and complete the
construction of the model.

Our ground field $k$ is algebraically closed, $l=\dim X>0$,
and $L$ is a very ample polarization of weight $d$. All valuations
of $k(X)$ are real and trivial on $k$.
The trivial valuation is included. For a model $M$
write $c_M(v)$ for the center and $v(D)$ for the
value of a local equation at the center for a Cartier divisor.
For divisorial $v=c\,\operatorname{ord}_E$ on a smooth model
$\tau:M'\to M$ of a smooth variety use
$A_M(v)=c(1+\operatorname{ord}_E K_{M'/M})$.
Here $c>0$ and $E$ is a prime divisor. Every divisorial valuation
has this form on a suitable model.

Fix a nonzero rational top differential $\Omega$. For a finite
self-map $u$ put $J_u=u^*\Omega/\Omega$. To compare discrepancies
without choosing a canonical divisor on a singular model, set
\[
    A_\Omega(v)=\sup_{P_1,\ldots,P_l}
        -v\left(\frac{d\log P_1\wedge\cdots\wedge
                            d\log P_l}{\Omega}\right)
\]
over nonzero rational functions with nonzero wedge.
On a smooth projective model $M$ this equals
$A_M(v)+v(\operatorname{div}_M\Omega)$, where $A_M$ denotes
log discrepancy. Indeed, take a common log resolution of the
functions, the differential and
the model. The wedge in logarithmic coordinates has
regular coefficient, so its negative order relative
to $\Omega$ is at most the sum of the parameter values
plus the value of the local coefficient of $\Omega$.
Conversely take the parameters cutting out the local
boundary, completing them by units whose differentials
give the complementary directions at the center.
Their log differentials attain this sum. The supremum
over the models gives the assertion by the retraction
description of discrepancy \cite[\S5]{JM}.

\subsubsection{Discrepancy and finite maps}
We have
\begin{equation}\label{eq:topjac}
              A_\Omega(u_*v)=A_\Omega(v)+v(J_u).
\end{equation}
The inequality $\le$ follows immediately by pulling
back logarithmic differentials. Equality holds for
divisorial valuations by the ramification formula for
discrete valuations. To see the reverse inequality for
finite $A_\Omega(u_*v)$, approximate $u_*v$ pointwise
by divisorial valuations with convergent discrepancies.
Here and below one can use nets. Take the monomial
retractions on log resolutions of any prescribed finite
lists of functions, including the differential, and
approximate their positive weights by positive rational
numbers. The definition by the supremum shows that the
discrepancies can be made to converge as well, by including
tuples of functions realizing the supremum to within any
prescribed error. For the trivial valuation the formula
is immediate.

The approximants admit lifts tending to $v$ after
refining the net. In fact, for a target valuation take one
extension to a normal closure and the list of its values
on the conjugates of a source function. This is the
multiset of values at the lifts with multiplicities. It is
independent of the extension by transitivity, and depends
continuously on the target valuation by the Newton polygon
of the characteristic polynomial. Here the root orders are
the negatives of the slopes, with horizontal lengths as
multiplicities, as follows by multiplying the linear
factors with the Gauss valuation of variable weight.
The joint multiset for any finite list of functions is
continuous as well. Each coordinate multiset is bounded,
and the multisets for all integral linear combinations
are obtained by using products of powers. They determine
the joint multiset, by choosing one integral linear
combination separating any two proposed finite lists
of tuples. This proves the lifting assertion. The lifts
of divisorial valuations are divisorial, by normalizing
the model carrying the target divisor in the source field.
Now apply lower semicontinuity of $A_\Omega$ to these
lifts. It follows from its expression as a supremum of
values on rational functions. This proves \eqref{eq:topjac}.

\subsubsection{Uniformity on linear systems}
For a very ample line bundle $L$ set
\[
       \|v-w\|_L=\sup_{j\ge1,\ 0\ne s\in H^0(X,jL)}
                                \frac{|v(s)-w(s)|}{j},
       \qquad \|v\|_L=\|v-0\|_L .
\]
We evaluate in regular local frames. Linear boundedness
means $\|v\|_L<\infty$. For such valuations this is a metric.
The values on ratios of sections determine the valuation.
For a globally generated bundle, the value on a section
is continuous in the pointwise topology on the function
field since one takes the maximum of the values of its ratios
to a set of generating sections.

The value of any Cartier divisor is therefore continuous by
writing it as a difference of divisors in generated systems.
The same applies to coherent ideal values by twisting.

\begin{lemma}\label{lem:uniformvaluation}
On a smooth projective model $M$ an effective divisor $D$
satisfies
\[
                  w(D)\le A_M(w)\operatorname{ord}_{c_M(w)}D .
\]
In particular finite discrepancy implies linear boundedness,
and $\{w:A_M(w)\le1\}$ is pointwise compact. On a fixed
closed monomial cone for a simple normal crossing divisor on
$M$ the weights give continuous coordinates for the metric of
$L$ if $M$ dominates $X$.
\end{lemma}

\begin{proof}
The inequality follows by differentiating in smooth
coordinates, as in \cite[\S5]{JM}. A coordinate derivation
costs at most $A_M(w)$ by the definition with logarithmic
differentials, completing the wedge by differentials of the
other coordinates. At most the indicated order of differentiation
gives a unit. The order at a point is bounded by the degree
for a very ample divisor, by general cuts. Pullback to a
resolution changes discrepancy by evaluation of the relative
canonical divisor. Thus on the given model we have pointwise
bounds for each rational function under the discrepancy bound,
by clearing its poles. Compactness follows by the product
theorem and lower semicontinuity. For $M$ over $X$, pullbacks
of sections of $jL$ have divisors of degree $O(j)$, giving the
linear bound.

For the last assertion fix weights $a$ and let nearby weights
$a'$ vary in the cone. At $a=0$ use the linear bound since
the discrepancy on $M$ is the sum of the weights. Otherwise
let $S$ be the stratum for the positive weights of $a$,
using the closed irreducible component containing the stratum
of the cone. For any nonzero section of $jL$ a minimizing
exponent $\beta$ in the parameters $x_i$ of these components
$E_i$ has size $O_a(j)$ by the same bound. Its coefficient
along $S$ is a nonzero section of
\[
                  (jL-\textstyle\sum_i\beta_iE_i)|_S ,
\]
using pullback notation. Indeed in the filtration by powers
of the $x_i$ of given $a$-weight the initial part is the sum
of its individual monomials, transforming separately by units.
All lower terms vanish along the whole of $S$ since they do
at its generic point. This argument allows ties. The coefficient
has divisor of degree $O_a(j)$ for a fixed ample bundle on $S$,
so its order along the smaller stratum of the cone is $O_a(j)$
as well. Expanding at that stratum therefore gives a minimizing
exponent for $a$ of total size $O_a(j)$ including all directions
of zero weight. Its $a'$-weight bounds the new minimum above.
For the reverse bound use $a'_i\ge(1-C_a|a'-a|)a_i$ on every
coordinate. These estimates are uniform in the section and
degree after division by $j$, proving continuity.
\end{proof}

\subsubsection{Uniqueness of inverse valuations}

Write $U=f_*/d$, so that $(Uv)(P)=v(f^*P)/d$ for
$P\in k(X)^*$. We call a valuation $w$ with $U^nw=v$ a
\emph{lift} of $v$ through $U^n$. Give the finite set of
lifts the probability obtained by extending $v$
through $f^n$ to a normal closure, using all conjugates with
multiplicities and scaling by $d^n$. These probabilities are
consistent in towers. For a section $s$ of $jL$,
\begin{equation}\label{eq:meannorm}
        \mathbb E w(s)=
        \frac{v(\operatorname{Nm}_{f^n}s^{d^n})}{(\deg f)^n}
                     \le j\|v\|_L .
\end{equation}
Indeed the norm is regular by normality and is a section of
$j(\deg f)^n L$ by the polarizing isomorphism. In particular
the mean of $|w(P)|$ for a fixed rational function $P$ is
bounded independently of $n$, by taking a ratio of sections.
Pullback of sections shows that $U$ is nonexpanding. If $v,w$
are each the unique lift of their respective images, taking
norms as in \eqref{eq:meannorm} for one step gives
\begin{equation}\label{eq:iso}
                    \|Uv-Uw\|_L=\|v-w\|_L .
\end{equation}

For a recurrent valuation the averaging in \eqref{eq:meannorm}
simplifies. A second lift would force a strict drop in the
asymptotic sum of vanishing orders along the forward orbit.

\begin{lemma}\label{lem:uniquelift}
If a linearly bounded $v$ is recurrent for $U$ in the metric
of $L$, then $v$ is the unique lift of $u=Uv$. In particular
$f^{-1}(Z_u)=Z_v$ for the closures of the centers on $X$.
\end{lemma}
\begin{proof}
Put $R_j=H^0(X,jL)$ and choose a bound $C\ge\|v\|_L$.
For $j>0$ put
\[
   B_j(v)=\int_0^\infty \dim\{s\in R_j:v(s)\ge t\}\,dt .
\]

Then $B_j(v)=O(j^{l+1})$. The function
\[
                B(v)=\liminf_{a\to\infty}
                   \frac{B_{d^a}(v)}{(d^a)^{l+1}}
\]
is Lipschitz, since changing each threshold by
$j\|v-w\|_L$ changes the integral by at most that amount
times $\dim R_j$.
Choose $d^l$ sections $A_i$ of $adL$, for some $a$, giving
a basis over the generic point of the target in a pulled
back frame. Such sections exist by clearing denominators
of a field basis with a pullback from the target. Then
\[
          \sum_i A_i f^*R_{j-a}\ \subset R_{dj}
\]
is a direct sum. Using the filtered spaces for $u$ on
the left gives
\begin{equation}\label{eq:volmon}
     B_{dj}(v)\ge d^{l+1}B_{j-a}(u)
                      \ge d^{l+1} B_j(u)-O(j^l).
\end{equation}
For the second inequality, multiply $R_{j-a}$ into $R_j$
by a fixed nonzero section of $aL$. This raises all values
by the same bounded number and omits a space of dimension
$O(j^{l-1})$ by the Hilbert polynomial.

Suppose there is another extension $w$, normalized so
$f_*w=du$. First $w(s)\le d^l C j$ for $s\in R_j$
nonzero. Indeed take the field norm of $s^d$ as a section
of the pullback of $jL$. It is a regular section of $d^l jL$
on the target by normality. Its $u$-value is at least
$w(s)$, by taking a prolongation of $u$ to a normal closure
restricting to $w/d$ on the given sheet. The values on
the remaining conjugates are nonnegative.

Take $P\in R_b$ with $v(P)>w(P)$. To see that this is
possible choose a rational function with different values,
inverting if necessary. Clear its poles by multiplying by
a pullback section, which adds the same value to both.
For each large $j$ choose $m$ so that
$i=dj-mb=\epsilon j+O(1)$ with $\epsilon>0$ small and fixed.
All nonzero members of
\[
                              P^m R_i
\]
have $v$-value at least $m v(P)$ and $w$-value at most
$m w(P)+d^l C i$. The two endpoints have a gap bounded
below by a positive multiple of $j$ if $\epsilon$ is small.
For every $t$ in the gap, the space used on the left of
\eqref{eq:volmon} at threshold $t$, namely
$\sum_i A_i f^*\{s\in R_{j-a}:u(s)\ge t/d\}$,
has $w$-value at least $t$. We can therefore add the
whole space $P^m R_{dj-mb}$ directly at this threshold.
Its dimension is bounded below by a positive multiple
of $j^l$. Thus
\[
 \liminf_{j\to\infty}
 \left(\frac{B_{dj}(v)}{(dj)^{l+1}}-
             \frac{B_j(u)}{j^{l+1}}\right)>0 .
\]

Consequently $B(v)\ge B(Uv)$ by \eqref{eq:volmon}, with strict
inequality if there are two distinct lifts. Recurrence rules
out strict inequality.

Every generic point over the generic point of $Z_u$
is a center of some extension. One way to see this is to
take a normal closure of the field extension and the
normalization of the target there. The conjugates of one
extension have centers above all these points by transitivity
on primes over a fixed prime. Normality and going down
now give the assertion about inverse images.
\end{proof}

\subsection{Log discrepancies for a summable boundary}\label{sec:summable}

The ramification construction will give an infinite series on
a resolution. We need a finite rational divisor that preserves
each equality in the log discrepancy inequalities. Truncation
alone can destroy such equalities.

Fix a very ample divisor on a smooth projective variety $M$
in characteristic zero and use it to compute degrees. Write
\[
                  B=B_0+\sum_{i\ge1} c_i D_i ,
             \qquad c_i\ge0,\qquad
                  \sum_{i\ge1} c_i\deg D_i<\infty ,
\]
where $B_0$ is a finite real divisor of either sign and
the $D_i$ are effective integral divisors. The values
$w(B)$ are defined at all real valuations of finite log
discrepancy, by the derivative estimate of
Lemma~\ref{lem:uniformvaluation}. By a sub-lc condition on this
series we mean
\begin{equation}\label{eq:sublcseries}
               A_M(w)-w(B)\ge0
\end{equation}
at all these valuations. The ground field is algebraically
closed, and valuations are trivial on it. We first prove that
every valuation giving equality is quasi-monomial.

\subsubsection{Changing one coordinate}

Let $v$ be nontrivial with $A_M(v)<\infty$, and write
$K=k(M)$, $l=\dim M$. Suppose that
\[
     \operatorname{rat.rk}v+\operatorname{trdeg}_k\kappa(v)<l .
\]
Choose a rational function subfield $H$ of transcendence
degree $l-1$ containing functions whose values form a rational
basis of the value group tensored with $\QQ$, and units whose
residues form a transcendence basis of the residue field.
Indeed these two lists together are algebraically independent,
by taking initial terms. Complete the lists to a transcendence
basis of $K$ and let $x$ be its last member, so that $K/H(x)$
is finite. Fix an extension of $v$ to $K\overline H$ and set
\[
                      s_*=\sup_{\alpha\in\overline H} v(x-\alpha).
\]
The supremum is not attained. Otherwise at a best approximation
$\alpha$ divide $x-\alpha$ by a member of $\overline H$ of
the same value. This is possible by the choice of the functions
in $H$ and divisibility. The residue belongs to the algebraically
closed residue field of $\overline H$, giving a better
approximation.

Let $\eta$ be a nonzero rational top differential on $H$,
and take $\Omega=\eta\wedge dx$ on $K$. We have
\begin{equation}\label{eq:gausslower}
          A_\Omega(v)\ge A_\eta(v|_H)+s_* .
\end{equation}
In fact on a finite extension containing a given $\alpha$
use the defining wedges over $H$ followed by $d\log(x-\alpha)$.
Invariance for the pulled-back top form under finite field
extension follows from \eqref{eq:topjac} and its proof, which
works for different source and target fields. Thus $s_*$
is finite. For $a<s_*$ choose $\alpha$ with $v(x-\alpha)>a$
and take the Gauss valuation $u_a$ of weight $a$ on $x-\alpha$
over $\overline H$, restricted to $H(x)$. This is independent
of the choice. On $x-\beta$ it gives
$\min(a,v(x-\beta))$, so on each fixed element of $H(x)^*$
it agrees with $v$ for all $a$ sufficiently near $s_*$.
On ratios of polynomials of degree at most $h$ over $H$
it varies with Lipschitz constant at most $2h$ in $a$.
Furthermore
\begin{equation}\label{eq:gaussupper}
           A_{\Omega}(u_a)=A_\eta(v|_H)+a .
\end{equation}
Here one may work over the finite extension $H(\alpha)$
of $H$ with the induced valuation and the independent
coordinate $x-\alpha$. To check the upper bound, approximate
the base valuation by divisorial valuations with convergent
discrepancies and the weight by rational multiples of their
value generators. The Gauss valuations converge pointwise,
their discrepancies being the indicated sum by the monomial
calculation on a product model, using infinity for a negative
weight. Apply lower semicontinuity. The lower bound follows
from the wedges just used. The trivial base valuation gives
the same formula directly.

We use the following form of the approximation after passage
to $K$. There are extensions $w_a$ to $K$ for $a$ sufficiently
near $s_*$ with the properties
\begin{align}
 w_a(P)&=v(P)\quad\text{eventually for every fixed }P\in K^*,
                                                     \label{eq:agreek}\\
 \|w_a-v\|_L&\le C(s_*-a)                          \label{eq:boundk}
\end{align}
for a fixed very ample $L$ on $M$. To see this, include
$u_{s_*}=v|_{H(x)}$ at the endpoint. For any $P\in K^*$
the multiset of values on extensions is given by the Newton
polygon as in Section~\ref{sec:commval}. The joint multisets
for finitely many functions are continuous, and constant
on a sufficiently short interval ending at $s_*$ because
one needs only finitely many coefficients to determine them.
Indeed, after fixing the single-coordinate multisets, use
one integral linear combination separating all possible
tuples.

Choose finitely many functions separating the extensions
at $s_*$. On a fixed interval ending at $s_*$ take any
extension with the prescribed tuple of values of $v$ on
these functions. This gives \eqref{eq:agreek} by applying
the argument to one more function. For \eqref{eq:boundk}
take $L$ normally generated and use sections of $jL$ divided
by a fixed frame to the $j$th power. In a fixed $H(x)$-basis
of $K$ the multiplication matrices of the finitely many
degree-one generators have entries of bounded $x$-degree
with a common denominator. Thus the characteristic
coefficients for one of the indicated functions have
$x$-degree $O(j)$ in numerator and denominator. The ordered
slopes of the Newton polygon have Lipschitz constants $O(j)$
on the whole interval. Indeed their negatives are continuous
piecewise linear functions given by differences of two
coefficient values divided by a positive integer, with
zero coefficients omitted. The multiset of root values
conditioned on the separating tuple is continuous as well,
by continuity of the joint multisets and separation. Its
ordered entries have the same Lipschitz bound because a continuous
selection among finitely many Lipschitz functions of the
same bound has that bound. At $s_*$ each such entry is
$v(P)$. Choose the frame nonvanishing at the center of
$v$. It also gives a frame at the centers of $w_a$ by
\eqref{eq:agreek} applied to ratios of the degree-one
generators. This proves \eqref{eq:boundk}.

For every effective integral divisor $D$ we deduce the uniform bound
\begin{equation}\label{eq:bounddiv}
       |w_a(D)-v(D)|\le C'\deg D\,(s_*-a).
\end{equation}
On the smooth $M$ there
is a uniform $C_0$ such that $C_0(\deg D)L-D$ is globally
generated. Indeed the numerical classes $[D]/\deg D$
are bounded by the Hodge index theorem. To see this, intersect
with $L^{l-2}$ and a basis of ample divisors, comparing each of
the latter with a multiple of $L$. In dimension one
use the degree. By openness of the ample cone we can
take $C_0$ large enough that
$C_0(\deg D)L-D-iL-K_M$ is ample for $1\le i\le l$.
Use Kodaira vanishing and regularity. Choose a section
of the residual system nonvanishing at both centers and
apply \eqref{eq:boundk} to its product with the section
of $D$. This proves \eqref{eq:bounddiv}.

\begin{lemma}\label{lem:qmsum}
Under \eqref{eq:sublcseries} every valuation of finite
discrepancy giving equality is quasi-monomial.
\end{lemma}
\begin{proof}
Suppose $v$ is not quasi-monomial. By the Abhyankar
criterion \cite[\S3]{JM}, the preceding construction
applies. For any fixed Cartier divisor $D$ we have
$w_a(D)=v(D)$ eventually, by writing it as a difference
of divisors of sections of globally generated bundles and
using \eqref{eq:agreek}. Apply this also to
$\operatorname{div}\Omega$. By \eqref{eq:gausslower}
and \eqref{eq:gaussupper},
\[
                 A_M(v)-A_M(w_a)\ge s_*-a.
\]
But $v(B)-w_a(B)=o(s_*-a)$ by \eqref{eq:bounddiv},
summability and eventual equality for each term.
This contradicts \eqref{eq:sublcseries} at $w_a$.
\end{proof}

\subsubsection{Replacing the series by a finite divisor}
To impose rational linear equivalence later, we allow extra
linear conditions on the coefficients. Write
$B_0=\sum b_j F_j$ with the $F_j$ fixed integral
divisors. Give the coefficients the norm
\[
                 \sum |b_j|+\sum c_i\deg D_i,
\]
using absolute values also for differences. Omit zero
$D_i$ and set $c_i=0$ permanently for the indices
where it is initially zero.

\begin{prop}\label{prop:finiteboundary}
Suppose \eqref{eq:sublcseries} holds. There are
finitely many continuous rational affine equations
on the coefficients, holding at $B$, such that for
all sufficiently close coefficient lists satisfying
these equations and $c'_i\ge0$, the new series $B'$
is sub-lc. Every finite-discrepancy zero for $B$ is
still a zero for $B'$. Here rational means that the
individual entries of each row and its constant
are rational. In particular one can choose $B'$ of finite
support with rational coefficients arbitrarily close to $B$.
In this last assertion one may impose any further finite list
of rational affine equations whose series converge at $B$ and
which hold there.
\end{prop}

We argue by induction on $\dim M$. Near a zero of the discrepancy
we will separate the directions normal to its center from those
along the center. The first give linear equations on $B'$. The
second lead to the same problem in smaller dimension.

Choose one nontrivial zero $v$. On a higher smooth
projective model, still denoted by $M$ for this comparison,
write it as a monomial valuation at the generic point
of a smooth stratum $S$ of a simple normal crossing
divisor, with rationally independent positive weights
$b=(b_1^*,\ldots,b_r^*)$. This is possible by
Lemma~\ref{lem:qmsum} and \cite[Proposition~3.7]{JM}. Resolve the
finite signed part first and use a monomial chart
compatible with it, by further resolution and toroidal
subdivision. In particular all the fixed signed
divisors, including the relative canonical correction,
are supported on the normal crossing divisor. On
this model we use the crepant transform of the series,
pulling back the effective terms as Cartier divisors
and putting the canonical correction into the finite
part. Summability persists since the degrees of
pullbacks are bounded by a constant times the original
degrees, by \eqref{eq:bounddiv}'s global generation
argument. All coefficient operations here are rational
affine and continuous in the indicated norms.

Write $E_1,\ldots,E_r$ for the components cutting
out $S$ and $x_i$ for their local equations. For any
effective integral divisor $D$ let $\alpha(D)$ be the
unique exponent of smallest $b$-weight in a local
equation expanded at the generic point of $S$.
The corresponding initial coefficient defines an
effective divisor $D_S$ on $S$. More precisely, it is
a nonzero section of
\[
             \left.\mathcal O_M\big(D-\sum_i
                            \alpha_i(D)E_i\big)\right|_S .
\]
For a verification, filter regular functions near $S$
by the ideals generated by the $x$-monomials of weight
at least a given bound. The term of a given weight,
modulo larger weights, transforms by the indicated
unit factors since that exponent is unique. Lower
terms vanishing at the generic point of $S$ vanish
on $S$, successively in the finitely many smaller
weights. This gives the section on all of $S$.
We have
\begin{equation}\label{eq:initialsize}
                |\alpha(D)|+\deg D_S\le C\deg D .
\end{equation}
The first term is bounded using
$v(D)=b\cdot\alpha(D)$ and the derivative estimate.
For the second use the displayed bundle and boundedness
of the numerical classes divided by degree. In dimension
zero take $D_S=0$. Extend these two operations additively
to the series. For the finite signed part use its
normal crossing components with signed coefficients.

For weights $a$ near $b$ take a valuation $w$ whose
center belongs to $S$ and $w(x_i)=a_i$. Cover $S$ by
finitely many open charts with \'etale coordinates
$(x,y)$, where $y$ restricts to \'etale coordinates on
$S$. On a chart at the center take a valued extension
containing a copy of $k(S)$ by setting $x=0$ with $y$
unchanged, taking the branch of the \'etale equations
with the same reduction as the given point. More
explicitly the coordinates $y$ of the generic point of
$M$ define a map from its henselian valuation ring to
the $y$-space. The center defines the residual point
of $S$ over the reduction of $y$. Lift this point by
the \'etale property. Its generic point on $S$ has
independent $y$ coordinates and thus induces a field
embedding. Denote by $u$ the restriction of this
valuation to $k(S)$. Here $k(M)k(S)$ is finite over $k(M)$, since $k(S)$ is finite over $k(y)$. We have
\begin{equation}\label{eq:reldefect}
                e=A_M(w)-\sum a_i-A_S(u)\ge0 .
\end{equation}
Indeed use $d\log x_i$ followed by the pullbacks of
any logarithmic wedge on $S$, with the common
differential $dx\wedge dy$. The coordinate wedges
are frames at the two centers. This proves also
finiteness of the discrepancy on $S$ for finite
$A_M(w)$.

For an effective $D$ write $P$ for its local equation.
In the formal expansion
\[
                        P=\sum_\beta p_\beta x^\beta
\]
the coefficients are regular at the center on $S$,
using the specified \'etale coordinates. The expansion
can be evaluated in the completion of the valued
extension, since the $a_i$ are positive. Indeed lift
the inverse \'etale equations in successive powers of
$(x)$ starting at the point of $S$ just chosen.
All denominators used in the implicit expansion are
units there and uniqueness in the henselian ring
identifies the result. Set
\[
          W(P)=\min_\beta\big(a\cdot\beta+u(p_\beta)\big).
\]
For $a$ near $b$ and $A_S(u)$ bounded we claim
\begin{equation}\label{eq:vertloss}
          W(P)\le w(P)\le W(P)+C(\deg D)e .
\end{equation}
Here and below the constants are uniform on the
finite chart cover. The first inequality follows
from the expansion. We have
\[
           W(P)\le a\cdot\alpha(D)+u(D_S)\le C_1\deg D
\]
by \eqref{eq:initialsize}. Thus each exponent realizing
$W(P)$ has size at most $C_2\deg D$. For each logarithmic
derivation $\partial_i=x_i\partial/\partial x_i$
with $y$ fixed we have
\[
                    w(\partial_i Q)\ge w(Q)-e
\]
for rational $Q$. Replace $d\log x_i$ by $d\log Q$
in the wedge for \eqref{eq:reldefect} and take a
supremum in the remaining base directions. This proves
the estimate, including the case of a zero derivative.
A polynomial in the commuting $\partial_i$ of degree
at most $C_3\deg D$ separates one minimizing exponent
from the other minimizing exponents. Use the product
of univariate interpolation polynomials in the integer
box just obtained. Its action on the expansion is
termwise, since the coefficients are algebraic over
$k(y)$. Its value on $P$ therefore has precisely the
order $W(P)$. This proves \eqref{eq:vertloss}.

For each fixed $D$ there is the sharper equality
\begin{equation}\label{eq:earlysmooth}
                w(D)=a\cdot\alpha(D)+u(D_S)
\end{equation}
for $a$ sufficiently close to $b$ and $A_S(u)$
sufficiently small. Indeed the strict gap to all
other exponents at $b$ persists with a uniform
positive lower bound, since only bounded exponents
can compete. The initial coefficient has $u$-value
at most $A_S(u)$ times a fixed degree. The same
formula applies simultaneously to the finite signed
part.

\begin{proof}[Proof of Proposition~\ref{prop:finiteboundary}]
Dimension zero is immediate. At the chosen zero we have
\begin{equation}\label{eq:initialone}
                     \alpha_i(B)=1\qquad(1\le i\le r).
\end{equation}
In fact on the monomial cone the discrepancy is
$\sum a_i$, and $w_a(B)$ has derivative $\alpha(B)$
at $b$. For each term the derivative is the indicated
exponent, by independence. On a fixed small neighborhood
the competing exponents for $D$ have size $O(\deg D)$
as in \eqref{eq:vertloss}, so one may differentiate
the sum at $b$. Apply the minimum condition at $b$.

The series $B_S$ satisfies \eqref{eq:sublcseries} on
$S$. To see this take any valuation $u_0$ on $S$
of finite discrepancy and in the chart at its center
take Gauss weights $b$ over $t u_0$, for $t>0$ small.
This gives a valuation on $k(M)$ by the same
\'etale expansions. Its discrepancy on $M$ is
$\sum b_i^*+t A_S(u_0)$, by the product formula
for Gauss extensions in \eqref{eq:gaussupper}
and finite extension invariance. In detail the
expanded field and $k(S)(x)$ are finite extensions
of $k(y,x)$ in their compositum, and both coordinate
wedges are frames. The change in value for each
effective term from $t=0$ is between zero and
$t u_0(D_S)$, with the upper bound attained for
all sufficiently small $t$ by \eqref{eq:earlysmooth}.
Divide \eqref{eq:sublcseries} by $t$ after subtracting
the equality at the chosen zero and use summability
and \eqref{eq:initialsize}. The result is
$A_S(u_0)\ge u_0(B_S)$.

Impose \eqref{eq:initialone} on the replacement
and the equations given by induction for $B_S$.
Use \eqref{eq:initialsize} for continuity, ignoring
zero terms on $S$. Take $N$ so large that
$C\sum_{i>N}c_i\deg D_i<1/4$ for the constant in
\eqref{eq:vertloss} with $A_S(u)\le1$. For nearby lists the
same sum with $c'_i$ is less than $1/2$. Use
\eqref{eq:earlysmooth} simultaneously on the signed part and
the first $N$ terms. For $i>N$, \eqref{eq:vertloss} gives
\[
  w(D_i)-a\cdot\alpha(D_i)-u((D_i)_S)\le C e\deg D_i .
\]
Since $\alpha_i(B')=1$ in every normal direction,
\begin{equation}\label{eq:localseries}
\begin{aligned}
 A_M(w)-w(B')&\ge A_S(u)-u(B'_S)
                 +e\left(1-C\sum_{i>N}c'_i\deg D_i\right)\\
             &\ge A_S(u)-u(B'_S)+e/2\ge0 .
\end{aligned}
\end{equation}
Apply \eqref{eq:localseries} first to $B$ itself. At a zero
in this neighborhood it gives $e=0$ and $A_S(u)=u(B_S)$.
Each displayed tail difference is now
nonpositive. Their sum with the original coefficients is
zero, so each one with $c_i>0$ vanishes. These are the only
tail terms allowed in $B'$. Induction on $S$ gives
$A_S(u)=u(B'_S)$, and summing the termwise equalities gives
$A_M(w)=w(B')$.

Return to the original smooth projective model $M_0$.
The set $A_{M_0}\le1$ is pointwise compact by
Lemma~\ref{lem:uniformvaluation}, and the series of values
on it is continuous by uniform convergence.
The set of zeros normalized by $A_{M_0}=1$ is
compact since it is precisely the subset where the
series has value one. The conditions for the
preceding local proof hold on a neighborhood of
each such zero relative to $A_{M_0}\le1$. Indeed,
on the higher model the value of the ideal of $S$
stays positive, by continuity of ideal values
using twisted generators. The weights on the
components are continuous. For $\tau:M\to M_0$
the discrepancy satisfies
\[
        A_M(w)=A_{M_0}(w)-w(K_M-\tau^*K_{M_0})
                       \le 1-w(K_M-\tau^*K_{M_0}).
\]
At the chosen normalized zero this upper bound
equals the sum of the weights. Thus
both $e$ and $A_S(u)$ are small by \eqref{eq:reldefect}.
Use a finite cover and impose the combined equations.
On the remaining compact set the supremum of the
original series is strictly less than one. Uniform
closeness then suffices, testing the new inequality
on valuations normalized by discrepancy one.
This proves the assertion for nearby coefficient
lists.

Finally include the additional rows. Only convergence at the
original list is needed here. Use as adjustable columns the
fixed signed part and finitely many columns with positive coefficients
spanning the space of the columns used. Truncate the series
at large index, retaining these columns. The missing contribution
belongs to their span, a closed finite-dimensional space, and
tends to zero. A fixed right inverse on this span gives
corrections tending to zero on the adjustable columns. The retained positive
coefficients stay positive. The resulting finite
rational linear system has rational solutions
arbitrarily close to this real solution. This
proves the last assertion.
\end{proof}

\subsection{A ramification boundary on a normal variety}\label{sec:calabiyau}
Return to the normal projective variety $X$, its very ample
polarization $f^*L=dL$ and $U=f_*/d$. We now construct the series
to which we will apply Proposition~\ref{prop:finiteboundary}.
Write $K=\operatorname{div}_X\Omega$, $J=f^*\Omega/\Omega$,
$R$ for the ramification divisor and
\[
                 P=(\deg f)^{-1} f_*
\]
on Weil divisors. Thus $P f^*=1$ by the prime divisor
formula for a finite map, and $P$ multiplies degrees by
$d^{-1}$ by the projection formula. For $i\ge1$ put
\[
            T_i=\frac{1}{(\deg f)^i}
                            \operatorname{div}(\operatorname{Nm}_{f^i}J).
\]
These rational principal divisors satisfy
\begin{equation}\label{eq:traceseries}
            \sum_{i=1}^n T_i
                   =K+\sum_{i=1}^n P^iR-P^nK .
\end{equation}
Indeed $\operatorname{div} J=f^*K+R-K$ with pullback
of Weil divisors.

Take a fixed smooth projective resolution $\pi:M\to X$,
and use $K_M=\operatorname{div}_M\Omega$. We claim that
\[
                    B=\sum_{i\ge1}\pi^* T_i-K_M
\]
has the form of Section~\ref{sec:summable}, with positive
part off the exceptional set the series of strict
transforms of $P^i R$. To see convergence in the degree
norm, a prime divisor of degree $h$ on $X$ is contained
in a section of $hL$, by taking the image under general
linear projection to $\PP^l$ and pulling back its equation.
Thus its strict transform on $M$ has degree $O(h)$.
For a principal divisor with positive and negative parts
of degree $h$, the orders along the finitely many
exceptional divisors of its pullback are $O(h)$ as
well. Multiply the function by a section of $hL$
containing its poles. The product is regular by
normality and the two sections have pullbacks of
degree $O(h)$. Apply this with denominators cleared
to $T_i=P^i\operatorname{div}J$. This proves the claim
by \eqref{eq:traceseries}. There is one variable
coefficient for each exceptional prime, and for
each $i$ we may group the terms of $P^i R$ together,
taking $D_i$ to be the strict transform of $(f^i)_*R$ and
$c_i=(\deg f)^{-i}$. We keep this indexing even when a prime
occurs at several indices.

\subsubsection{The discrepancy of the series}
Write
\[
                 b(w)=A_M(w)-w(B)
                     =A_\Omega(w)-\sum_{i\ge1} w(T_i).
\]
Define $\mathcal Z=\{w:b(w)=0\}$ among the valuations of
finite discrepancy. The formula in terms of $\Omega$ makes
$\mathcal Z$ independent of the resolution.

\begin{prop}\label{prop:traceboundary}
There is an effective rational divisor $\Theta$ on $X$ such
that $(X,\Theta)$ is log canonical, $K+\Theta\sim_\QQ0$ and
every $w\in\mathcal Z$ has log discrepancy zero for this pair.
The map $U$ acts on $\mathcal Z$ by a surjective isometry for
$\|\,\cdot\,\|_L$. A valuation belongs to $\mathcal Z$ precisely
when it lies on a two-sided $U$-orbit of monomial valuations for
one simple normal crossing divisor on a smooth model over $X$,
with uniformly bounded weights.
\end{prop}

\begin{proof}
For a valuation $w$ of finite discrepancy let $w_{-n}$ be its
random lift through $U^n$ with the probabilities of
Section~\ref{sec:commval}. The norm formula gives
$d^{-i}\mathbb E w_{-i}(J)=w(T_i)$. Sum \eqref{eq:topjac}
over consecutive lifts, using homogeneity of $A_\Omega$ and
consistency of the probabilities, to get
\begin{equation}\label{eq:serieslim}
    d^{-n}\mathbb E A_\Omega(w_{-n})
           =A_\Omega(w)-\sum_{i=1}^n w(T_i).
\end{equation}
In particular $b$ is nonnegative. Indeed
$A_\Omega(w_{-n})\ge w_{-n}(K_M)$ and the expected
absolute value on the right of this inequality is
bounded independently of $n$. Cover $M$ by finitely
many charts with local equations from the function
field and use \eqref{eq:meannorm}, whose norm argument
requires only a linear bound for $w$. Such a bound
follows on $M$ from the derivative estimate. Thus
\eqref{eq:sublcseries} holds, and
\begin{equation}\label{eq:zeroback}
                     b(w)=d^{-1}\mathbb E b(w_{-1}).
\end{equation}

Suppose $w$ belongs to a two-sided orbit with the stated
monomial description. Its closure for $\|\,\cdot\,\|_L$ is compact
by Lemma~\ref{lem:uniformvaluation}. On this closure $U$ is onto
and nonexpanding. By Arzel\`a--Ascoli the powers have a uniformly
Cauchy subsequence. For $j>i$, surjectivity gives
\[
 \sup_x\|U^{j-i}x-x\|_L=\sup_y\|U^jy-U^iy\|_L
\]
on the closure. Thus a sequence of positive powers tends uniformly
to the identity, so every point is recurrent. Each inverse
valuation is therefore unique by Lemma~\ref{lem:uniquelift}.
The left hand side of \eqref{eq:serieslim} tends to zero since
$A_\Omega$ is bounded on the complex with these weight bounds.
This applies in particular to every periodic divisorial valuation,
since the finite list can be realized on a common log resolution.

\subsubsection{The linear equivalence condition}
We will include $K_M+B'\sim_\QQ 0$ when making the
finite approximation of Proposition~\ref{prop:finiteboundary}.
The issue is that the group of classes modulo rational
linear equivalence need not be finite dimensional over
$\QQ$. We give the details of the reduction to finitely
many rows.

Write $\mathrm{Cl}(X)_\QQ$ for the group of Weil classes
tensored with $\QQ$. It is the quotient of
$\operatorname{Pic}(M)_\QQ$ by the span of the exceptional
primes, by strict transform and pushforward. The exceptional
classes are independent even numerically, by the negativity
lemma applied to a numerically trivial exceptional divisor
and its negative. Thus the image $V$ of
$\operatorname{Pic}^0(M)_\QQ$ is isomorphic to this group,
and the quotient by $V$ is finite dimensional. On the
quotient the operator $P$ has powers of norm $O(d^{-n})$
at exponent $n$. Indeed choose a finite basis represented
by differences of effective Weil divisors. The bound
on strict transform degrees and the numerical degree
bound in the proof of \eqref{eq:bounddiv} give the
assertion.

We justify invariance of $V$ and the assertion about
the other part of the operator. Pullback by the
dominant rational self-map of $M$ induced by $f$
acts on $\operatorname{Pic}^0(M)$, using a resolution
of its graph and birational invariance of
$\operatorname{Pic}^0$. Modulo the exceptional primes
this is exactly finite pullback on $X$, as can be
checked off codimension two. This pullback is an
isogeny on $\operatorname{Pic}^0(M)$ and satisfies
a rational polynomial whose complex roots have modulus
$\sqrt d$. Here is a direct verification. Work over
$\CC$ by spreading the maps and models over a finitely
generated subfield. The Hermitian norm on holomorphic
one-forms given by
\[
             \int_M \sqrt{-1}\,\eta\wedge\overline\eta
                                \wedge(\pi^*\omega_L)^{l-1}
\]
is positive definite since $\pi$ is birational.
On a graph resolution with source and target maps
$p,q$ we have $q^*\pi^*L=d p^*\pi^*L$, $\deg q=d^l$.
The pullback one-form by $q$ descends under $p$.
The projection formula for the integral therefore
multiplies squared norms by $d$. Use the conjugate
action on $H^1(M,\mathcal O_M)$ and the integral
characteristic polynomial on $H^1(M,\ZZ)$.
The resulting polynomial identity on the abelian
variety descends and holds after any extension of
algebraically closed fields. Since $P f^*=1$,
$P$ acts on $V$ by the inverse isogeny in rational
coefficients. It satisfies a polynomial all of
whose roots have modulus $d^{-1/2}$.

Consequently the iterates $P^n[K]$ span a finite-dimensional
rational space and tend to zero in its real extension.
Indeed multiply the polynomial on $V$ by the characteristic
polynomial on the finite-dimensional quotient. By
\eqref{eq:traceseries} the $[P^iR]$ are differences of
successive classes in that space. Their strict transforms
lie in its finite-dimensional inverse image upstairs.
The images of the strict transforms of $P^nK$ downstairs
tend to zero, as do their numerical classes by the degree
bound. Since the exceptional subspace injects into numerical
classes, the strict transforms tend to zero upstairs as well. Thus
\eqref{eq:traceseries} on $M$, with the exceptional
coefficients included, gives
\[
                      [K_M]+[B]=0
\]
as a convergent sum in this finite-dimensional space.
Choose a rational basis and impose the coordinate equations
of this identity in the finite-support assertion of
Proposition~\ref{prop:finiteboundary}. The convergence just
proved is exactly what the truncation step requires.

We have obtained a finite rational sub-lc divisor $B'$
on $M$ with $K_M+B'\sim_\QQ0$, effective away from
the exceptional divisors. Its pushforward $\Theta$
is effective and $K+\Theta\sim_\QQ0$. In fact
$K_M+B'=\pi^*(K+\Theta)$ by taking the same principal
multiple. It follows that $(X,\Theta)$ is log canonical.
All the zeros of $b$ are log canonical places for this
pair, in the sense of vanishing log discrepancy for
real valuations.

\subsubsection{The zero set}
On a log resolution of $(X,\Theta)$ the set $\mathcal Z$ is
contained in a finite union of closed cones of monomial valuations.
Indeed zero log discrepancy forces the monomial
retraction to be the valuation itself, with positive
weights only on zero log discrepancy primes
\cite[Corollary~5.4]{JM}. On each closed cone
$\mathcal Z$ is a closed convex cone. To see this,
use \eqref{eq:traceseries} on this new resolution.
The exceptional terms have finitely many supports,
which we can take to be normal crossing components.
Their values are linear. Values of the effective
horizontal terms are concave by the monomial formula,
and their sum converges uniformly on compact subsets
by the degree estimate. Thus $b$ is convex and
continuous on the cone. Its zero set is convex since
it is nonnegative.

Every $\|\,\cdot\,\|_L$-bounded part of $\mathcal Z$
is relatively compact in that metric. Indeed on each
cone convergence of weights gives pointwise convergence
and convergence of discrepancies on the log resolution.
Use Lemma~\ref{lem:uniformvaluation}. The norm is
strictly positive on each simplex where the sum of the
weights is one. By compactness on this finite union of
simplices it is bounded below by a positive constant
there.

All lifts of $v\in\mathcal Z$ belong to $\mathcal Z$
by \eqref{eq:zeroback}. On a random path of lifts
the expected norm at each step is bounded. In fact
finitely many values on rational functions suffice
to bound the norm on this finite union of cones, by
taking a finite open cover on the simplices. Use
\eqref{eq:meannorm}. Almost surely a subsequence of
the path is therefore bounded by Fatou's lemma.

By relative compactness we may choose a convergent subsequence
with gaps tending to infinity. For two of its members
$w_{-i},w_{-j}$, $j>i$, applying $U^j$ gives
\[
                 \|U^{j-i}v-v\|_L\le
                    \|w_{-i}-w_{-j}\|_L .
\]
Thus $v$ is recurrent, and Lemma~\ref{lem:uniquelift} gives
uniqueness of the lift of $Uv$. It follows from
\eqref{eq:zeroback} that $Uv\in\mathcal Z$.
By \eqref{eq:iso} the restriction of $U$ to $\mathcal Z$ is
a surjective isometry. Since it fixes the trivial valuation,
every two-sided orbit in $\mathcal Z$ is bounded in norm. The
lower bound on the unit simplices then bounds all its weights
on the fixed log resolution.
\end{proof}

\subsubsection{Extracting a divisor}

\begin{lemma}\label{lem:extract}
Let $E$ be a prime divisor over $X$ with $\operatorname{ord}_E
\in\mathcal Z$. There is a projective birational morphism
$\pi_E:X_E\to X$ on which $E$ is $\QQ$-Cartier, $-E$ is
relatively ample and no other prime is exceptional. The inverse
image of the center is $\supp E$ and $\pi_E$ is an isomorphism
off the center. If $U^n$ fixes $\operatorname{ord}_E$, then
$f^n$ lifts to a polarized endomorphism of $X_E$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:traceboundary}, $E$ is a log canonical
place of $(X,\Theta)$. We follow the extraction argument of
\cite[Proposition~6.4]{Yos}. Take a crepant $\QQ$-factorial
dlt model of $(X,\Theta)$ containing
$E$ with coefficient one. On this model subtract
$\epsilon E$ from the crepant boundary for rational
$0<\epsilon<1$. The relative good minimal model
theorem \cite[Theorem~1.6]{HX} applies since adding
$\epsilon E$ back gives a dlt pair with relatively
trivial log canonical class. The generic fiber
over $X$ is a point, so the output is a good minimal
model. Pass to the ample model over $X$. Pushing forward
the full crepant equality to this model gives the pullback
of $K_X+\Theta$, by using the same principal multiple.
If $E$ disappeared, the smaller boundary would have the
same pushforward, giving log discrepancy zero at $E$
instead of at least $\epsilon$ by monotonicity. Thus
$E$ remains and $-\epsilon E$ on the ample model is
relatively ample and $\QQ$-Cartier.
Every positive-dimensional fiber is contained in its
support, by intersecting with curves, and there
is no other exceptional divisor. For a sufficiently
divisible $l_E>0$ use the ideal
\begin{equation}\label{eq:idealratio}
                   I_E=(\pi_E)_*\mathcal O(-l_E E).
\end{equation}
Over opens meeting the center, the sections of $I_E$ are
the regular functions of order at least $l_E$ along $E$.
Relative ampleness gives
$I_E\mathcal O_{X_E}=\mathcal O_{X_E}(-l_E E)$ for $l_E$
sufficiently divisible. Thus the inverse image of the center is
$\supp E$. Off the center the morphism is finite birational
with normal target, hence an isomorphism. Taking high multiples
also identifies $X_E$ with the normalized blowup of $I_E$.

If a return of weight $q$ fixes the normalized valuation,
normalize $X_E$ in the source field of this return. The result
$X'_E$ has a projective birational morphism to the source $X$
by normalized base change and a finite map $\gamma:X'_E\to X_E$.
The inverse divisor $\gamma^*E$ consists of the same valuation
with multiplicity $q$, by uniqueness of lifts. There is no
other exceptional prime. Since $-\gamma^*E$ is relatively ample,
the two models coincide over the source. Indeed for the
identification of the section algebras, the pushforwards of
$\mathcal O(-j l_E\gamma^*E)$ and $\mathcal O(-j q l_E E)$
are both given by regular functions with the same prescribed
order along $E$. Take relative Proj. The lift is thus finite
and polarized by $a\pi_E^*L-l_E E$ for $a$ sufficiently large.
This includes the case that $E$ already appears on $X$.

\end{proof}

\section{The structure of factors with an invariant boundary}\label{sec:logatlas}
\subsection{A torus action on the generic fiber}

We prove Theorem~\ref{intro:logatlas} by induction on $\dim X$.
Write $R_f+B=f^*B$ with $B=\Delta$ as in \eqref{eq:invariant}.
After passing to a cover we obtain a morphism to an abelian
variety with rationally connected general fiber. If the fiber
has positive dimension, we construct a nonzero vector field
on the geometric generic fiber preserving its boundary. The
connected automorphism group of this pair is then a
positive-dimensional torus. Its invariant field has smaller
transcendence degree, so induction applies.

The construction also gives the following description of the open
set needed for the relative theorem. For partially dlt log
Calabi--Yau pairs a toric fibration theorem is due to Moraga,
Y\'a\~nez and Yeong \cite[Theorem~5.1]{MYY}. Here we work on the
normal variety before constructing the model of
Theorem~\ref{thm:kltmodel}.

\begin{prop}\label{prop:opentorsor}
The pair $(X,B)$ is log canonical. The complement of its log
canonical centers admits a finite surjective cover by a torsor
under a split torus over an abelian variety. Over each prime
with coefficient $1-1/b<1$ in $B$, every ramification index of
this cover is $b$.
\end{prop}

\heading{Reduction to a reduced boundary}

If $R_f+B=f^*B$ with $B$ effective rational, the class of
$K_X+B$ in $\mathrm{Cl}(X)_\QQ$ is fixed by $P$ of
Section~\ref{sec:calabiyau}. It is zero by the computation
on the two parts of the class group there. Take
$\operatorname{div} u=m(K_X+B)$. The formula for $J$ gives
$f^*u=c u J^m$ with $c$ constant. Hence the series on the
resolution is exactly the crepant transform of $B$. Indeed
\[
          \sum_{i=1}^n T_i=\tfrac1m
                (\operatorname{div}u-P^n\operatorname{div}u),
\]
and the pullback of the last term tends to zero by the degree
bound in Section~\ref{sec:calabiyau}. Thus the function $b(w)$
of Proposition~\ref{prop:traceboundary} is the log discrepancy
of $(X,B)$. It is nonnegative and its zero set is exactly
$\mathcal Z$. By Section~\ref{sec:branchab} the coefficients
are standard. Take the index-one cover, with $m$ minimal,
by adjoining $t$ with $t^m=u$ and normalizing. The lift sends
$t$ under pullback to $c^{1/m}tJ$ and is regular by integral
closure. At a prime the ramification index is the denominator
of its boundary coefficient by the Kummer formula. The
crepant boundary upstairs is therefore reduced, and the
log canonical class is linearly trivial.

Throughout the induction the varieties may be replaced
by normal finite equivariant covers and by normal projective
equivariant birational models with a polarized lift. On each,
the residual divisor is zero by Lemma~\ref{lem:finitecore}.
On a finite cover the new boundary is the crepant pullback,
by the vanishing of $D_\beta$ in the proof of that lemma.
On an equivariant birational morphism, the new boundary
is the strict transform with coefficient one added at every
exceptional prime by Section~\ref{sec:branchab}. It too is
the crepant pullback. Indeed the difference is exceptional and
rationally principal since both log canonical classes are
rationally trivial. A rational function with divisor supported
only on exceptional primes is constant by normality downstairs.

Work over $\CC$, with descent at the end. The claim is
immediate in dimension zero. In dimension one the index-one
pair is either an elliptic curve with empty boundary or a
projective line with two points. Translation to a fixed origin
or a return and rescaling of the coordinate gives the required
maps. We take $n=\dim X\ge2$ and assume the result in all
smaller dimensions.

\subsubsection{Monodromy on a cover}

The surface calculation below gives unitary representations on
the smooth locus. To relate them to the Albanese variety, we need
them to extend to a smooth compactification after a single finite
cover. A meridian of an exceptional divisor is a small positively
oriented circle about a general point, joined to a base point by
a path.
\begin{lemma}\label{lem:meridian}
Let $X$ be normal and projective, $U=X_{\rm reg}$.
For any integer $r$ there is a connected finite \'etale
cover of $U$ such that every unitary representation
of $\pi_1(U)$ of rank at most $r$ pulls back to a
representation of the fundamental group of a smooth
projective compactification of the cover.
\end{lemma}
\begin{proof}
Take a projective log resolution $M$ isomorphic over
$U$, with reduced exceptional divisor $\sum E_i$.
We first bound the orders of the images of the
meridians of the $E_i$ in all these representations.
Use descending induction on the dimension $s$ of
their centers. Intersect $M$ with pullbacks of $s$
general very ample divisors on $X$ and then with
general very ample divisors on $M$ down to a surface.
The exceptional curves $C_i$ arising from centers of
dimension $s$, with separate indices for their
components, have negative definite intersection matrix.
Indeed the pullback of an ample class from $X$ has
positive square on the surface and is orthogonal to
all these curves. A numerical relation between the
curves is impossible, by separating positive and
negative parts, intersecting them and applying the
Hodge index theorem. Divisors with smaller centers
are missed. The other boundary curves on the surface
have meridian orders already bounded. All intersections
are normal crossings by Bertini on the strata.

Let $V_{ia}$ be the eigenspaces of the meridian of
$C_i$, with eigenvalues $\exp(2\pi\sqrt{-1}\,x_{ia})$,
$x_{ia}\in\R/\ZZ$. Parallel transport over the punctured
curve preserves this decomposition since the fiber
circle of the normal circle bundle is central.
At a crossing $p$ with $C_j$ transport both
decompositions to a common point of the punctured
bidisk and write
\[
                 n_{ia,jb}(p)=\dim(V_{ia}\cap V_{jb}).
\]
The two meridians commute, so the row and column sums
are the respective dimensions. On each $V_{ia}$ take
determinants in the circle bundle relation. It gives
\[
      (-C_i^2)\dim V_{ia}\,x_{ia}
           -\sum_{j\ne i}\sum_{p\in C_i\cap C_j}\sum_b
                      n_{ia,jb}(p)x_{jb}=0\pmod{\ZZ}.
\]
Here the sum includes the other boundary curves too.
Indeed on deleting disks about the crossings, the
product of the positive boundary meridians, up to
commutators, is the normal circle to the power
$-C_i^2$. This follows by taking a meromorphic
trivialization of the normal bundle and including
the circles at its zeros and poles, whose orders
sum to $C_i^2$.

Move the known terms to the right. The remaining
matrix is positive definite. For a real vector
$t_{ia}$ put $u_i^2=\sum_a\dim V_{ia}\,t_{ia}^2$ with
$u_i\ge0$. By Cauchy--Schwarz the quadratic form
is bounded below by $-\sum(C_i\cdot C_j)u_i u_j$.
There are only finitely many possible integral
matrices. Their determinants and the bounds already
obtained therefore give a uniform denominator for
all the $x_{ia}$. This proves the induction.

Fix a common order multiple $b$. At each of the
finitely many connected strata include the products
of commuting local meridians with exponents between
$0$ and $b-1$. For every product on this finite
list detected by any of the representations, select
one detecting it. Its image group is finitely generated
and linear, hence residually finite. Intersect the
kernels of finite quotients detecting the selected
images to obtain a finite-index normal subgroup.
For the corresponding cover every local meridian
on a smooth compactification dominating $M$ has
trivial image in all the restricted representations.
In fact its projection is conjugate to a product
of commuting local meridians. Reducing the exponents
modulo $b$ does not change its image in any of the
representations or the chosen finite quotients.
The kernel on passing to the compactification is
normally generated by these meridians, by transversality
of disks. This proves the lemma. Further finite covers
may be used, by resolving the map of compactifications
and using birational invariance of the fundamental group.
\end{proof}

\subsubsection{Equivariant covers and Albanese graphs}

For a normal projective variety we use the Albanese variety of
a resolution, so the Albanese map is rational. By
\cite[Theorem~1.3 and Corollary~1.4]{MZpolar} this map is
dominant and the induced endomorphism is polarized of weight
$d$ if the target has positive dimension. Thus the normalized
graph is polarized by the pullback of the product polarization.
Choose the Albanese dimension as large as possible on
polarized systems with a generically finite dominant equivariant
rational map to $X$, allowing returns. It is bounded by $n$.
First take the normalized graph of the comparison with
the original $X$, and then that of the Albanese map.
Both preserve the rational Albanese variety. On any further finite equivariant cover the rational
Albanese map is still a morphism. Indeed the homomorphism to
the earlier Albanese is surjective, hence an isogeny by
maximality. The composite is a morphism, so the assertion
follows from normality and finiteness of the isogeny.
Taking an index-one cover again, denote the resulting variety
by $X$, the boundary by $D$, and the map by $f$. We now have
\[
 K_X+D\sim0,\qquad D\text{ reduced},\qquad
                   f^{-1}D=D\ \text{on supports}.
\]
The map is quasi-\'etale off $D$.

A finite cover unramified in codimension one off $D$ can
be dominated by such a cover to which $f$ lifts. Put
$U_0=X_{\rm reg}\setminus D$. By purity $f^{-1}U_0\subset U_0$
and $f^{-1}U_0\to U_0$ is \'etale. The complement in $U_0$
has codimension at least two, so the two opens have the
same fundamental group. The resulting endomorphism on
$\pi_1(U_0)$ preserves the intersection of all subgroups of
index at most a given integer since taking inverse images
does not increase index. The intersection has finite index
by finite generation. Use a bound at least the degree of the
cover, apply the lifting criterion, and normalize in the new
field. The lift extends by integral closure, with the
pullback polarization. When the given cover is quasi-\'etale
over all of $X$, the same argument with $U=X_{\rm reg}$
and $U\cap f^{-1}U$ gives a quasi-\'etale cover over all of
$X$ with a lift. Here we only need the morphism on these
opens to induce a homomorphism on fundamental groups.

We can arrange that singular points of codimension two
off $D$ are non-klt. Consider the generic points
of the finitely many codimension two singular components
off $D$ which are klt. At each general complex point of such
a component the transversal singularity is a quotient
surface singularity, with finite local fundamental group
of the smooth part. One can equally use the geometric
generic transversal germ and its finite local \'etale
fundamental group. For a fixed target component the
local degrees of connected branches of any $f^k$ there
are therefore bounded independently of $k$, by purity
on the regular part and normality. Only klt points
occur over it, by the discrepancy formula. If the whole
inverse image were singular generically then all its
components would be among the finitely many singular
components of codimension two. A component $W$
over $Z$ has degree
\[
                     d^{(n-2)k}\frac{\deg_L W}{\deg_L Z}
\]
over $Z$ by polarization. Summing the local degrees
above a general point of $Z$ would give $O(d^{(n-2)k})$
instead of $d^{nk}$. Thus for large $k$ a smooth
branch exists over each of these generic points.
Take the Galois closure of $f^k$. It is quasi-\'etale
off $D$, and all its points over those generic
points are smooth, by purity above the smooth branch
and transitivity of the Galois group. This remains
true after dominating the cover as above. Non-klt
points cannot turn klt in these covers.
All crepant pairs still have reduced boundary and
linearly trivial log canonical class.

Keep this variety $X$, put $U=X_{\rm reg}$ and
$U_0=U\setminus D$, and choose one further equivariant finite
quasi-\'etale cover $Y\to X$. First take an intermediate
equivariant cover dominating the one in Lemma~\ref{lem:meridian}
for rank $n$. By \cite[Proposition~1.6]{MZpolar}, the normalized
graph of its special maximal rationally connected fibration maps
equidimensionally to a quasi-\'etale quotient of an abelian
variety $B$. The general fiber is rationally connected and the
polarized base map lifts to $B$.
Take the dominating component after base change to
$B$ and normalize the intermediate variety in this
field. Geometric integrality of the generic fiber gives
uniqueness of the component. The branch locus on the base
has codimension at least two, as does its inverse image by
the equidimensional graph fibration. Since every prime
downstairs has a strict transform on the graph, the new
finite cover is quasi-\'etale.
Equivariance on the function fields gives the lift
to the normalization.

Consequently on a smooth projective resolution of
$Y$ the map to $B$ has rationally connected general
fiber and induces an isomorphism of fundamental
groups by \cite[Theorem~4.1]{BCfund}. Indeed the
map is a morphism by the extension property of
abelian varieties on smooth sources, and its
general fiber is a smooth projective model of the
rationally connected fiber, hence simply connected with
no higher coherent cohomology of the structure sheaf.
The fibers are connected by Stein factorization.
The map factors through
the Albanese and thus is already a morphism
$p:Y\to B$ by our choice of the initial cover.
In particular every unitary representation of
$\pi_1(U)$ of rank at most $n$ pulls back on this
cover to a sum of characters from $B$. Here and
below we use the open inverse image of $U$, which
is smooth. The associated holomorphic line bundles
on $B$ belong to $\operatorname{Pic}^0(B)$.

Use $\alpha$ for the induced endomorphism of $B$. We
translate a fixed point to the origin. Its weight is $d$
in positive dimension by \cite[Theorem~1.3]{MZpolar}.
Write $D_Y$ for the reduced boundary on $Y$.

\subsubsection{A surface calculation}
Use the variety $X$ just before the last cover $Y$.
There is a smooth projective model $\pi:M\to X$,
isomorphic over the smooth locus where $D$ is empty or
smooth, with simple normal crossing divisor $E$ the reduced
union of the exceptional primes and the strict transform
of $D$, such that
\[
              K_M+E=\pi^*(K_X+D)
             \quad\text{over an open subset containing
                       all codimension two points}.
\]
At a generic surface singularity take the minimal resolution.
For its exceptional curves $C_i$ the canonical degrees
are nonnegative by adjunction and minimality. Thus the
exceptional coefficients in the crepant transform of $D$
are nonnegative by negativity, applied also to the
intersection with its strict transform. They are integers
at most one by the Cartier and log canonical properties.
A curve with coefficient zero cannot meet a component
with coefficient one, including a strict transform, by
the same canonical degree inequality. Above a point on
$D$ the strict transform meets the exceptional fiber.
Off $D$ some coefficient is one since the singularity
is non-klt. Connectedness therefore gives coefficient one
on every exceptional curve. On this smooth surface the
reduced crepant boundary
is log canonical, so has only ordinary nodes as
singularities. Blow up the nodes as needed for simple
normal crossings, retaining the identity. These
constructions work over the generic points by
uniqueness of the minimal resolution and blowing up
the node locus. They spread out after shrinking each
stratum. More explicitly the projective models over
the local rings extend over neighborhoods by finite
presentation. Blow up the node locus also over the smooth
part of $X$ where needed, so the models agree there. Relative
projectivity follows also by using a negative
exceptional divisor of positive degree on every
contracted curve, available by negative definiteness
and averaging over conjugates. Take a projective
closure over $X$ and resolve the complement preserving
this normal crossing locus.

Put $\mathcal V=\Omega^1_M(\log E)$ and $H=\pi^* L$,
where $L$ is a very ample polarization on $X$. Then
\begin{equation}\label{eq:logc2}
                  \int_M c_2(\mathcal V) H^{n-2}=0 .
\end{equation}
In fact take a general surface $S$ cut on $X$ by
$n-2$ divisors of classes $m_i L$, and write $S_M$
for its inverse surface on $M$. It is smooth,
transverse to all the strata, and avoids the remaining
bad locus by Bertini. The logarithmic conormal sequence
has first term $\bigoplus_i\mathcal O(-m_iH)|_{S_M}$,
middle term $\mathcal V|_{S_M}$ and quotient
$\Omega^1_{S_M}(\log E|_{S_M})$. As
$c_1(\mathcal V)|_{S_M}=0$ numerically, logarithmic
Gauss--Bonnet gives
\[
 \begin{split}
 \chi_{\rm top}(S\cap U_0)
  =\Big(\prod_i m_i\Big)\left(
       \int_M c_2(\mathcal V)H^{n-2}
            +\Big(\sum_{i\le j}m_i m_j\Big)\int_M H^n
                         \right).
 \end{split}
\]
The identical computation works for $f^{-1}S$ with
$m_i$ replaced by $dm_i$, using the base point free
systems pulled back by $f$. On this surface
purity gives $f^{-1}U_0\subset U_0$. Conversely the points
of $S$ off $U_0$ belong to $D$ or are non-klt singularities
off $D$. Every point above them lies on $D$ or is non-klt
off $D$ by finite crepant pullback. Hence $f^{-1}U_0$ agrees
with $U_0$ on the inverse surface. The Euler characteristic is
therefore multiplied by $d^n$. In the displayed formula the term
in $H^n$ scales by $d^n$ and the term in $c_2$ by $d^{n-2}$.
Since $d>1$, comparison gives \eqref{eq:logc2}.

We next check semistability on $S_M$ for $H|_{S_M}$.
Take a very general further ample cut $C$ in $S$, avoiding
the singularities and meeting $D$ transversely. We can
require that $C$ and its full inverse curves under every
$f^k$ avoid any prescribed countable collection of sets
of codimension at least two in $X$, by finiteness. In
particular use the smooth locus with smooth or empty
boundary, and the open where
\[
           (f^k)^*\Omega^1_X(\log D)\ \simeq\ \Omega^1_X(\log D).
\]
This identity holds at generic points of all divisors
by the local form of a finite map along the ramification
divisor in characteristic zero and by total invariance of
the boundary. We may take all inverse curves smooth by
Bertini. Choose $b$ such that the reflexive extension of
$\Omega^1_X(\log D)$ twisted by $bL$ is generated.
For a bundle quotient of the log cotangent on $C$ of rank
$r$ and degree $a$, pull back to a connected component
of $f^{-k}C$ of degree $h$ over $C$. Its twist by $bL$
is generated, giving
\[
                    ha+rbh d^{-k}\deg_C L\ge0.
\]
This implies $a\ge0$. Taking general further cuts of
$S_M$ avoiding the exceptional curves proves the
semistability asserted, by restricting any saturated
subsheaf.

It follows that $\mathcal V|_{S_M}$ has a filtration
by subbundles with unitary flat quotients. For detail,
take a slope Jordan--H\"older filtration for the nef
and big integral class $H|_{S_M}$ with torsion-free
quotients $F_i$ of slope zero. Each stable quotient
is stable for $H|_{S_M}+\epsilon A$ for a fixed ample
integral $A$ and sufficiently small positive rational
$\epsilon$ since the negative slope gaps are discrete and
the slopes for $A$ are bounded above. Write $r_i$
for its rank. Since $\sum c_1(F_i)$ is numerically zero,
\[
 0=\int_{S_M}c_2(\mathcal V|_{S_M})
   =\sum_i\int_{S_M}
      \left(\frac{2r_i c_2(F_i)-(r_i-1)c_1(F_i)^2}{2r_i}
                         -\frac{c_1(F_i)^2}{2r_i}\right).
\]
The two terms in parentheses are nonnegative by
Bogomolov's inequality and the Hodge index theorem.
Equality gives numerical triviality of each $c_1(F_i)$. The
quotient $F_i^{**}/F_i$ has length zero, since a positive
length would give negative discriminant for the double dual.
Thus each $F_i$ is locally free. Its Hermitian--Einstein
connection for the nearby ample class is projectively flat by
equality in Bogomolov's inequality and flat since its determinant
has numerically trivial first Chern class. Here we use the
Donaldson--Uhlenbeck--Yau theorem.
Let $U_1\subset U$ be the open where $D$ is empty or
smooth. Its fundamental group equals that of $U$ since
the complement has codimension at least two. The inclusion
$S\cap U_1\to U_1$ induces an isomorphism
on fundamental groups by the Lefschetz theorem for
smooth quasi-projective varieties
\cite[Theorem~1.1.3]{HL}. Indeed each successive general
very ample section down to dimension two attaches only
cells of real dimension at least three in the reverse direction. Thus on $S\cap U_1$ the
unitary representations just obtained come from $U$.
On the inverse image $C_Y$ in $Y$ of the general curve
$C\subset S\cap U_1$, the restricted logarithmic cotangent
bundle for $D_Y$ therefore has a filtration by subbundles
with line bundle quotients from $p^*\operatorname{Pic}^0(B)$
by Lemma~\ref{lem:meridian} and the choice of $Y$. Indeed
the cover is \'etale there and the unitary representations
of the quotients split on it.

\subsubsection{A vector field in the fiber}

If $\dim B=n$, then $p$ is birational by connectedness
and gives the required comparison with an abelian variety.
In this case one can use the normalized graph of the inverse
map to the original variety. It has no exceptional prime
over $B$, by the argument for Lemma~\ref{lem:scalarblow},
and a small projective birational morphism to a smooth
variety is an isomorphism. The map to the original variety
is finite since a big and nef bundle on an abelian variety
is ample.

Suppose $\dim B<n$. On $Y$ let $\mathcal H$ be the reflexive
extension of the kernel of
\[
               T_Y(-\log D_Y)\ \xrightarrow{dp}\ p^*T_B
\]
from the smooth open with smooth or empty boundary. This
open contains all codimension one points, and the kernel
is reflexive there. On the general curve $C_Y$ of the
preceding calculation, the restriction of the kernel
agrees with the kernel of the restriction. Indeed the
bundle map on the curve is generically surjective, from a
semistable bundle of degree zero to a trivial bundle.
Its image has nonnegative degree, so the quotient of the
target by the image is zero. Consequently the map is
surjective near the curve.

Thus $\mathcal H|_{C_Y}$ is a nonzero semistable bundle
of degree zero. It has a line subbundle from
$p^*\operatorname{Pic}^0(B)$. Indeed the dual of the
filtration above has all factors of this form, and the
Jordan--H\"older factors of the kernel occur among them.
Equivalently intersect the kernel with the successive
subbundles. Every successive nonzero quotient injects
into a line of degree zero, so all these injections
are isomorphisms by additivity of degree.

We claim that for some $P\in\operatorname{Pic}^0(B)$ we have
\begin{equation}\label{eq:relfield}
             H^0(Y,\mathcal H\otimes p^*P)\ne0 .
\end{equation}

Choose the cuts defining $S$ and then $C$ in order with
sufficiently large degrees. Restriction is surjective on
these spaces of sections for every $P$ down to $C_Y$, the
inverse curve on $Y$. Here are details to include
the uniformity in $P$. On a normal projective
variety of dimension at least two with a reflexive
sheaf $\mathcal H$, we have
\[
                H^1(\mathcal H\otimes p^*P(-mL'))=0
                            \qquad(m\gg1)
\]
uniformly in $P$, for $L'$ ample. Embed using a
multiple of $L'$, treating the finitely many residue
classes separately. On the ambient projective space
of dimension $N$ the sheaf Ext of degree $N-1$ into
the canonical sheaf vanishes by depth at least two
at closed points. Apply Serre duality, the local to
global Ext sequence and uniform Serre vanishing
for the other sheaf Ext groups. They form bounded
families, since on $Y$ the twist factors out as
$p^*P^{-1}$ by local triviality. The same argument
applies at each step. Normality and reflexivity are
preserved by a general member of the pulled-back
system. For the sheaf assertion one may take the
universal hyperplane family over the variety, a
projective bundle on which the pullback is reflexive.
Restrict to the generic fiber over the dual
space and use openness of the depth conditions.
The linear systems on $Y$ are the pullbacks of the
systems on $X$ by a finite map, so their classes
are ample. We may take all cuts general for these
requirements and for Lefschetz and Bertini above.
Thus the inclusion of the line subbundle on $C_Y$ gives
\eqref{eq:relfield} by using its inverse as twist.

On the geometric generic fiber $G$ over $B$ this is a
nonzero vector field preserving the reduced boundary
$D_G$. Indeed over this field the twist is trivial and
the map to the base is smooth at the generic points of
all divisors of the fiber. The field is a regular derivation
on $G$ by normality, and preserves each prime ideal of the
boundary since it does at the generic point. We have
$K_G+D_G\sim0$, and the pair is log canonical by restriction
from a log resolution over the generic point. The variety
$G$ is normal and a resolution is rationally connected.

\subsubsection{The torus generated by automorphisms}

The connected automorphism group $T$ of $(G,D_G)$ is a
positive-dimensional torus. To verify this, note first that
$\operatorname{Pic}^0(G)=0$ since it injects into the Picard
variety of a resolution. Thus the connected group preserves
a very ample line bundle. In the resulting projective
embedding we use the identity component of the linear
projective stabilizer of the variety and its boundary.
Its Lie algebra consists of global vector fields tangent
to the boundary. Indeed these derivations give precisely
the automorphisms over the dual numbers reducing to the
identity and preserving the boundary. The very ample bundle
is preserved also to first order since $H^1(G,\mathcal O_G)=0$
by pullback to the resolution. Embedding by its complete
linear system gives the assertion. Thus $T$ is a smooth
connected linear algebraic group of positive dimension.

If it contains an additive subgroup, take a smooth
locally closed subvariety $Z_0$ of codimension one in the
smooth open off $D_G$, transverse to a general orbit of this
subgroup. The action gives a dominant generically finite map
$\mathbb A^1\times Z_0\to G$. The top form $\omega$ with
$\operatorname{div}\omega=-D_G$ is invariant under the
additive group, since its line is preserved and the group
has no nontrivial characters. Its pullback is therefore
$dt\wedge\omega_0$, with $\omega_0$ a nonzero rational form
on $Z_0$. It has a pole of order two at infinity, impossible
by log canonicity. In fact the order at infinity restricts
to a positive multiple of a divisorial valuation on $G$.
For that valuation $A_\omega\ge0$, and this inequality
persists on pulling back the differential by
\eqref{eq:topjac}. It excludes poles of order greater than
one. Hence $T$ contains no additive subgroup and is a
torus by the structure of connected linear algebraic groups.

Write $K=k(B)$, $k=\CC$, and extend the pullback of
$\alpha$ to an automorphism $\sigma$ of $\bar K$. On
geometric generic fibers we have a finite map
\[
                          u:G\longrightarrow\sigma G .
\]
The inverse image of the target boundary is the source
boundary on supports, and the map is unramified in
codimension one off that boundary. Pulling back vector
fields by the inverse differential gives an injection
\[
               \operatorname{Lie}(\sigma T)
                            \longrightarrow\operatorname{Lie}(T).
\]
Indeed the logarithmic differential is an isomorphism at
generic points of divisors, as in the surface calculation.
The two dimensions agree, so this is an isomorphism.

A rational eigenfunction for $\sigma T$ pulls back to a
rational eigenfunction for $T$. Its logarithmic derivatives
in the directions of $\operatorname{Lie}(T)$ are the
constants obtained by transport using this isomorphism.
To see the assertion for the group, translate the function
by the variable element of the split torus over $\bar K$.
A rational function of the torus variables with constant
logarithmic derivatives for the Euler fields is a scalar
times a single Laurent monomial. This follows in each
variable by considering its zeros and poles.

Recall why the characters occurring on the rational
function field form the entire character lattice. Use the
projective representation above. A torus in the projective
linear group is diagonal in some coordinates. The ratios
of its coordinate functions generate the field, and their
characters generate the lattice by faithfulness, since
otherwise a nontrivial subgroup would act trivially.
Thus pullback gives an injective homomorphism with finite
cokernel from the character lattice of $\sigma T$ to that
of $T$, since the differentials of the characters are
identified by the above Lie algebra isomorphism.

The torus with its action is defined over $K$, by using the
stabilizer of a complete embedding over $K$. Let $K'/K$ be
the finite Galois extension cut out by the action on its
characters. Then $\sigma K'\subset K'$. In fact $u$ is
defined over $K$ with target the base change by $\alpha^*$,
so the injective lattice map is Galois equivariant.
Every automorphism fixing $K'$ fixes the target torus
characters, whose splitting field over $\sigma K$ is
$\sigma K'$. Thus the normalization of $B$ in $K'$ has a
finite polarized map lifting $\alpha$. Normalize $Y$ in the
compositum with $K'$ and use the resulting lift there.
Geometric integrality ensures the fields form a regular
base change.

Choose rational eigenfunctions $t_1,\ldots,t_s$ for a basis
of the characters over $K'$, with $s=\dim T>0$. They exist
over $K'$ by diagonalizing over $K'$, or by taking constant
linear combinations of Galois conjugates of functions of
a given character. For the latter use a finite Galois
splitting field of the functions and the nondegenerate
trace pairing. Write $I$ for the invariant field under the
split torus. Then
\begin{equation}\label{eq:towerfields}
   k(Y)K'=I(t_1,\ldots,t_s),\qquad
   f^* I\subset I,\qquad f^*t_i=c_i\prod_j t_j^{a_{ij}},
                \qquad c_i\in I^*,\quad \det(a_{ij})\ne0 .
\end{equation}
The variables are independent by their characters. Over
$\bar K$ generation follows from the ratios in the projective
embedding, since the quotient of two eigenfunctions with
the same character is invariant. For descent, the invariant
field after extending $K'$ to $\bar K$ is the compositum with $\bar K$, by expanding in a
basis of any finite extension of $K'$. Field generation
then descends by regularity.

\subsection{Lifting the torus coordinates through a projection}
\label{sec:toruslift}

We will use the following observation both for the invariant
field just constructed and for the descent in
Section~\ref{sec:rlog}.

\begin{lemma}\label{lem:scalarexponents}
Suppose a normal polarized system of weight $d$ has function
field $I(t_1,\ldots,t_s)$ with algebraically independent $t_i$
and pullback as in \eqref{eq:towerfields}. Then for some $a>0$
the exponent matrix $A=(a_{ij})$ satisfies $A^a=d^a\,\mathrm{Id}$.
\end{lemma}
\begin{proof}
Use a normal polarized model of $I$ as in
Section~\ref{sec:chowlift} and the normalized graph to realize
the projection. For a prime $E$ dominating this model put
\[
             v_E=(\operatorname{ord}_E t_j)_j .
\]
Only finitely many of these column vectors are nonzero.
They span $\QQ^s$, since the generic fiber is normal
projective with constant field $I$, and no nontrivial
monomial is constant. The matrix $A=(a_{ij})$ satisfies
\[
                  A v_E=e_f(E)v_{fE}.
\]
Since $A$ is invertible over $\QQ$, the finite set of primes
with nonzero vector is permuted with no other inverse primes.
Take $a>0$ fixing all of them. The projection formula gives
$e_{f^a}(E)=d^a$ for each of these primes. Thus $A^av_E=d^av_E$
on a spanning set.
\end{proof}

Returning to the induction, take this iterate and again write
$d$ for the weight. The system on $I$ has zero residual divisor by
Lemma~\ref{lem:verticalbranch} on the equidimensional
Chow model. By induction there is a generically finite
dominant equivariant rational map to this system from a
product $M$ of completed lines over an abelian variety
$A_0$, with power maps over a polarized isogeny.
Pull \eqref{eq:towerfields} back to its field. This gives
a finite extension of the total field with its lifted
dynamics, since the extension in \eqref{eq:towerfields}
is purely transcendental. We may normalize the original
variety in this final field, and then take normalized
graphs with the projections to $M$ and $A_0$. Write
$W$ for the resulting normal projective model, $h$
for its polarized map, $g$ for the map on $M$ and
$\alpha$ for the isogeny of $A_0$. We have
\[
      k(W)=k(M)(t_1,\ldots,t_s),\qquad
                    h^*t_i=c_i t_i^d,\quad c_i\in k(M)^* .
\]

The extension of $k(M)$ is purely transcendental. Hence
Lemma~\ref{lem:etalenormal} applies over the punctured bundle
$M^\circ$, where $g$ is \'etale. In particular over each prime
$D$ meeting $M^\circ$ there is exactly one prime $E_D$ dominating
it and the multiplicity is one.

On $M^\circ$ put $Q_i=\sum_D\operatorname{ord}_{E_D}(t_i)D$.
Then $g^*Q_i=d Q_i+\operatorname{div}c_i$. Up to replacing
each $t_i$ by a rational function of $M$ times $t_i$,
each $Q_i$ comes from $A_0$. In fact its restriction to
the generic torus over $A_0$ is principal since a Laurent
ring is factorial, and the remaining primes are pullbacks.
The divisor of the new $c_i$ is now vertical over $A_0$.
In rational frames $w_j$ of the original punctured lines
we therefore have
\[
               c_i=b_i\prod_j w_j^{m_{ij}},\qquad
               b_i\in k(A_0)^*,
\]
by the description of units in a Laurent polynomial ring.
Apply Lemma~\ref{lem:scalarexponents} to the combined variables
$w,t$ over $A_0$. After a return the whole matrix is scalar.
Thus we have a single system of power coordinates over
the abelian variety.

\subsubsection{The projective toric bundle}

Write $A=A_0$ and rename the combined coordinates as
$t_1,\ldots,t_s$. Write $p:W\to A$ and let $D_W$ be
the boundary given by \eqref{eq:branchminimum}, with
coefficients $1-1/b_h$. Now $k(W)$ is purely transcendental
over $k(A)$ and $\alpha$ is \'etale on all of $A$. Thus
Lemma~\ref{lem:etalenormal} gives equidimensionality, with
a unique prime $E_D$ of multiplicity one above each prime $D$.
There is no vertical component of $D_W$, since
$b_h(E_D)=b_\alpha(D)=1$ by \eqref{eq:verticalresidual}.

We check that the generic fiber contains its coordinate
torus as an open. On the open where all $t_i$ are units
we have a birational morphism to that torus. Translations
by $\mu_{d^j}^s$ on the field extend to automorphisms of
$W$ since they fix $(h^j)^*k(W)$ and $h^j$ is finite with
normal source. They preserve this open on the generic fiber.
The domain of the rational inverse on the torus where the
values belong to this open is therefore invariant under
a Zariski dense group of translations. It is the whole
torus. The two morphisms are inverse by density.
Write the equations over $A$ as
\begin{equation}\label{eq:atmap}
               h^*t_i=c_i t_i^d,\qquad c_i\in k(A)^* .
\end{equation}
For each $i$ put
\[
             Q_i=\sum_D\operatorname{ord}_{E_D}(t_i)D .
\]
Then $\alpha^*Q_i=dQ_i+\operatorname{div}c_i$ by
\eqref{eq:atmap}. At $E_D$ the order of any Laurent
polynomial is the minimum of the orders of its terms.
The translations just used fix $E_D$ by uniqueness.
The same minimum rule holds on each horizontal prime
of the complement of the generic open torus. The
translations permute these finitely many primes, and
their union group over $j$ is divisible abelian, hence
has no nontrivial finite quotient. To see the rule,
isolate each term by taking linear combinations of
translates for $j$ sufficiently large to separate the
characters. The orders of the coefficients in these
combinations are zero whenever the coefficients are
nonzero.

Choose a relatively very ample Cartier divisor $M$
for $p$. Adjust it by a principal divisor so it is
supported on the horizontal boundary and vertical
primes. This is possible since the generic torus has
trivial Picard group. The section algebra of the generic
fiber for $M$ now has the monomial basis
\[
 \left\{t^u:\ \langle u,v_P\rangle+jM_P\ge0
                    \text{ for each horizontal boundary prime }P
                                                      \right\}
                   \qquad\text{in degree }j,
\]
where $v_P=(\operatorname{ord}_P t_i)_i$. Indeed on the
open torus the sections are Laurent polynomials and
the minimum rule tests them term by term. Its Proj
is the fixed projective toric variety for these
inequalities, with dense torus of character group
$\ZZ^s$ since the generic embedding is very ample.

Over any base open, for a coefficient $a_u$ of the term
$t^u$ we have the additional requirements
\[
       \operatorname{div}a_u+\sum_i u_iQ_i+
                           j\sum_D M_{E_D}D\ \ge\ 0 .
\]
These suffice by normality and the absence of other
vertical primes. The last common twist does not affect
relative Proj. Trivializing the $Q_i$ locally leaves
the constant toric section algebra. On overlaps these
trivializations differ by translations of the torus.
Thus $W$ is the associated projective toric bundle.
In the resulting open torsor the vector of index $i$
is the coefficient $t_i$ times a rational frame with
divisor $-Q_i$. Accordingly \eqref{eq:atmap} is induced
by isomorphisms
\[
             \mathcal O(-Q_i)^{\otimes d}
                              \simeq\alpha^*\mathcal O(-Q_i).
\]
The action preserves every torus orbit stratum.

The boundary $D_W$ is reduced and has support
$W\setminus W^\circ$, where $W^\circ$ is the open torsor.
Each toric boundary prime is totally invariant. A prime
meeting the torsor has only unramified inverse paths,
since $h^{-1}W^\circ=W^\circ$ and $h$ is \'etale there.
It has infinitely many inverse primes, as the index of a
totally invariant return would be its weight. Thus its
coefficient is zero by \eqref{eq:branchminimum}.

We verify the open on the original variety covered by
this torsor. Factor $W\to X$ through the normalization
$X'$ of the original $X$ in $k(W)$. The birational map
$W\to X'$ is an isomorphism at all points of $W^\circ$.
In fact its isomorphism locus is totally invariant by
Lemma~\ref{lem:birregular}. Every point of $W^\circ$ has
Zariski dense union of inverse images. The closure of this
union is invariant under the translations by
$\bigcup_j\mu_{d^j}^s$ since one can discard any finite
number of levels when taking the stable tail closure.
On the abelian base the inverse images are dense, for
they are translates of the kernels of $\alpha^j$, which
become dense uniformly in the translate. Over $\CC$ use
a Hermitian norm in which the linear lift of $\alpha$ is
$\sqrt d$ times an isometry, so the kernel lattices have
mesh $O(d^{-j/2})$. Thus the stable tail closure on the
torsor is the whole torsor.

By crepancy, the union of the log canonical centers on
$X'$ is exactly the image of $D_W$. Every component is
a zero discrepancy place and their complement in $W$ is
smooth with empty boundary. Since the morphism is an
isomorphism over the image of $W^\circ$, that image is
the complement of this union. Under $X'\to X$ the union
of the log canonical centers upstairs is the inverse
image of that downstairs. Indeed finite crepant pullback
multiplies divisorial discrepancies by ramification
indices, and every component over a center is a center
of a lift, by the normal closure argument in
Lemma~\ref{lem:uniquelift}. Hence $W^\circ$ maps finitely
onto the complement in $X$ of the union of log canonical
centers. At a prime with boundary coefficient $1-1/b<1$, the
coefficient on the torsor is zero. Crepancy gives $0=1-e/b$ for
every branch of ramification index $e$, proving
Proposition~\ref{prop:opentorsor} over $\CC$.

Replace the compactification of each torus by the product
of the projective lines of the coordinates. This gives an
equivariant birational map with the action \eqref{eq:atmap}.
For a line $N=\mathcal O(-Q_i)$ the class
$[-1]^*N-N$ in $\operatorname{Pic}^0(A)$ is killed by
$\alpha^*-[d]$, an isogeny since the eigenvalues of
$\alpha^*$ on the tangent space of the dual have modulus
$\sqrt d$. Pull back all lines by a common multiplication
isogeny annihilating these classes. They are now symmetric.
Choose rigidifications so the isomorphisms defining $h$ agree
with them at zero, possible by extracting $(d-1)$st roots.
This gives the required system of Section~\ref{sec:explicitQ}
and its generically finite rational map to $X$.

All the resulting data descend from the complex case
to any algebraically closed field of characteristic zero.
One may first choose a common algebraically
closed field of definition of finite transcendence degree
for the starting data and embed it in $\CC$. Spread the
abelian variety, its polarization and isogeny, the finitely
many line bundles and their identifications, the toric
bundle with its fixed fan and the projective morphism to
$X$ over an integral finite type base. Surjectivity,
generic finiteness, the equivariance equations and the
finite restriction onto the specified open hold after
shrinking. For the latter one can spread a finite affine
presentation over a finite affine cover of the open.
Take a closed point over the common field and extend
scalars. This proves Theorem~\ref{intro:logatlas} and
Proposition~\ref{prop:opentorsor}.
\hfill$\square$

\section{A ramification equation on the generic fiber}
\label{sec:rlog}

The difficulty in Theorem~\ref{intro:rlog} is that on the
geometric generic fiber the map goes from $X$ to a conjugate
$\sigma X$. On a periodic fiber a return is a self-map, so
Proposition~\ref{prop:opentorsor} applies there. We will bound
the degree of a suitable cover independently of the period.
This lets us choose a single cover on the geometric generic
fiber and descend it together with the dynamics.

We work over an algebraically closed field $k$ of characteristic
zero, using complex realizations for the geometric constructions
and descending at the end. Two opens are \emph{isomorphic in
codimension one} if they have isomorphic open subsets whose
complements have codimension at least two in each.

Write $Y$ for the source, $F$ for its map and $g$ for the map
of $P$. Replace $Y$ by the normalized graph of $Y\dashrightarrow P$.
This preserves the hypothesis on the residual divisor by
Section~\ref{sec:branchab}.
For the geometric generic fiber $X$ over
$K=k(P)$, write $\sigma$ for an extension of
$g^*$ to an automorphism of $\bar K$. We have a
finite map $f:X\to\sigma X$ of degree $d^m$,
where $d$ denotes the weight and $m$ the fiber
dimension. If $m=0$ the assertion follows by birationality, so take $m>0$. Denote by
$\Delta$ the restriction of the horizontal part
of $\sum_D(1-1/b_F(D))D$ and put
$D_\infty=\lfloor\Delta\rfloor$. Thus
\begin{equation}\label{eq:rlog}
                    R_f+\Delta=f^*\sigma\Delta .
\end{equation}
The index at a horizontal prime is the same
on geometric generic fibers, by separability
of the constant extensions.

There is a nonempty open in $P$ such that for
every periodic $p$ in this open the corresponding
return on $X_p$ satisfies the same ramification
equation. Here we do not have to keep all
intermediate base points in the open. To see
this use normal integral fibers and spread
$\Delta$ with its prime components, splitting
them after an \'etale base change. For any fixed
$n$ the equation for $F^n$ holds on the geometric
generic fiber by telescoping. On the intersection
of the open with its inverse image by $g^n$,
the map of families is finite into the base
change of the target family, surjective on
each fiber by dimension. On the relative smooth
loci in source and target take its relative
Jacobian determinant. The relative equation of
divisors there has no possible vertical error.
Indeed all three terms have no component containing
a fiber, by generically full differential rank on
each fiber in characteristic zero and finiteness.
The families are flat of constant relative dimension,
so this excludes every vertical divisor. Restrict
to a chosen fiber at the generic points of its
divisors. Normality and finiteness put those points
in the smooth loci in question. This proves the
assertion, including when the orbit length is large.

\subsection{A bounded cover on a periodic fiber}
We record two elementary observations on torsors.
A connected finite \'etale cover of a torsor under
a split torus over an abelian variety is another
such torsor. In fact take the finite \'etale
Stein base of the cover on the abelian variety.
Analytically this just labels components over small
simply connected base balls trivializing the
torsor. It is an isogeny after choosing origins.
Over this base the covers of the torus fibers
correspond to a fixed sublattice, since the
transition functions downstairs are translations.
Their lifts are translations as well. To see
algebraicity one may lift the action of the covering
torus, using that the fundamental group of the
product is the product of fundamental groups.
On the torus factor its image lies in the
subgroup of the cover by the choice of sublattice,
and on the other factor the lift at the identity
is given. The analytic lift is a component of a
finite \'etale algebraic pullback mapping with
degree one, hence is algebraic. It is an action
by uniqueness and is simply transitive on the
geometric fibers. The statements about the finite
base also follow by normalizing the abelian
variety in the relative constant field, using
the indicated local descriptions.

An isomorphism in codimension one between two such
torsors extends to an isomorphism. It induces an
affine isomorphism of the bases, since a rational
map from a torus to an abelian variety is constant,
and rational maps between abelian varieties are
morphisms. On the generic torus it is monomial
times a translation. Over any base chart the
multipliers in the two trivializations have neither
zeros nor poles at codimension one points after
the line bundle transitions are taken into account.
Indeed the isomorphism is defined with values in
the torsor at the generic point over each prime.
They therefore extend by normality. The same
argument for a dominant finite map on the opens
in codimension one gives a monomial map with
invertible multipliers in compatible frames
when the map of abelian bases is an isogeny up
to translation.

Fix a good periodic fiber and denote the denominator of the
coefficient $1-1/b(D)$ at a prime outside $D_\infty$ by $b(D)$,
taking $b(D)=1$ off the boundary. Proposition~\ref{prop:opentorsor}
gives a finite cover of the complement of the log canonical
centers by a torus torsor, with index $b(D)$ at every prime over
$D$. The codimension-one centers are exactly the components of
$D_\infty$. Thus away from $D_\infty$ this gives the required
cover of the smooth locus in codimension one.

The Galois closure is unramified over the torsor
at every prime. Indeed tame inertia is cyclic and
acts on the sheets with all cycle lengths equal to the
same index. Its order in the Galois closure is the least
common multiple of these lengths, hence just that index. By purity
it gives a finite \'etale cover of the whole
torsor by normalization. It is itself a torsor
by the preceding observations, and the deck group
acts on it. Its linear action on the abelian
base and its action on the character lattice give
an integral representation in dimension at most
$2m$, using first homology of the abelian variety.
The kernel acts by translations on the abelian
base and commutes with the torus action. An
element fixing the base pointwise is a constant
torus translation, by projectivity of that base.
Thus the kernel acts freely and the quotient
is again a torus torsor over an abelian variety.
Indeed first divide by the finite group of pure
torus translations, then descend the resulting
torsor through the finite subgroup of translations
on the abelian base.

It follows that one can take a Galois cover of
degree at most
\[
                      N=|\mathrm{GL}_{2m}(\mathbb F_3)|
\]
with exactly the required indices and a torsor
in codimension one off the integral boundary.
Here we have used injectivity modulo three on
finite integral matrix groups. For example, the
binomial expansion of a matrix congruent to the
identity with exact order of congruence $j\ge1$
gives order of congruence $j+1$ on cubing, and
$j$ on raising to a prime other than three.

\subsection{The same cover in the family}
Take the fundamental group of the smooth locus
minus the support of $\Delta$, imposing the
relations that a meridian around a prime of
finite weight $b$ has $b$th power one. Use no
relation at infinite weight. We use this group
only through finite quotients. On a common
base open its finite covering data with these
relations are locally constant. Indeed take a
resolution compactifying the smooth open with
simple normal crossings boundary, spreading
the resolution with its boundary strata smooth
over the base after shrinking. The proper
smooth pair is locally topologically trivial,
by lifting base vector fields tangent to the
strata and integrating on a compact piece.
Small meridians at general points of the
designated divisors are preserved up to
conjugacy and permutation of like components.
One may omit further sets of codimension at
least two on the smooth locus. Finite covers
here are algebraic by the Riemann existence
theorem. Equivalently one can embed a field of
definition at a very general complex parameter
and use invariance of finite \'etale covers
under algebraically closed extension in
characteristic zero.

Use the intersection of all subgroups of index
at most $N$. It has finite index by finite
generation. Write $V\to X$ for the normalization
in this connected Galois cover on the geometric
generic fiber. Spread it over a finite base
extension. The cover of the indicated open stays
finite \'etale and connected on a smaller base
open. Local topological triviality identifies
it with the cover given by the same intersection
on each fiber. In particular on all the periodic
fibers there it dominates the bounded cover above,
and has exactly the specified indices at finite weights. The
upper bound on each index comes from the meridian relation and
the matching lower bound from domination. Periodic points of
the base are dense by \cite[Theorem~5.1]{Fak}, as are their
full inverse images under the finite base change. The same
indices therefore hold generically. On a good periodic fiber,
off the inverse of $D_\infty$, the smooth open of $V$
is a torus torsor in codimension one. Indeed
the additional map to the bounded cover is
\'etale in codimension one there, hence extends
to a finite \'etale cover of its torsor by
purity. All comparisons through this paragraph
are made over opens containing the codimension
one points away from the integral boundary.

The map $f$ lifts to a finite map
$v:V\to\sigma V$. On the complements used to
define the groups first remove also the inverse
image of the excluded locus in the target.
A meridian at a source prime maps to the
corresponding meridian raised to the local index.
By \eqref{eq:rlog}, the relations in the source
therefore map to relations in the target, including
meridians filled in at primes of weight one.
The other omissions are in codimension at least
two. Thus the inverse image of every subgroup
in the target of index at most $N$ is a subgroup
of the source of index at most $N$, giving the
lift. One can apply this to the profinite groups
by pullback of finite covers. Normalization gives
the finite morphism, and any two lifts differ by
a target deck transformation. The reduced
boundaries over $D_\infty$ pull back to one
another on supports and the lifted map is
unramified at all primes off them.

\subsection{The Albanese variety and the units}

Here are details passing from the periodic fibers
to $V$. Write $V^\circ$ for its smooth locus
off the integral boundary. We can include in
the omitted set any fixed subsets of codimension
at least two. Use a smooth projective model $R$
of $V$ isomorphic over $V^\circ$ with complement
a divisor with simple normal crossings, and the
Albanese map of $R$. Spread over a finite base
cover, choosing origins and splitting the
boundary components. Write $A$ for the Albanese
variety. The Albanese maps and varieties spread
to those of the fibers on an open, by the
relative Picard variety for a smooth projective
family, or by the map on integral first homology
in a smooth family. At the periodic base points
just used, the Albanese is the abelian base of
the torsor, since the fiber field of the latter
is purely transcendental. The open in its smooth
model is identified, in codimension one, with
that torsor over the Albanese. In particular
the Albanese map is dominant with geometrically
integral generic fiber. This holds generically
too, by spreading the image and the geometric
components of the generic fiber. In this
argument and below we may shrink any of the
spreads and choose periodic points of the
original base with lifts in the remaining open.

We use one of two pieces of data on the cover $V$.
If $\dim A>0$, use the Albanese group of the smooth model.
Pullback by $v$ on first cohomology is an isomorphism over
$\QQ$, by dominance, generic finiteness and equality of
Betti numbers. Equivalently $v$ induces an isogeny
$A\to\sigma A$, using the Albanese of a graph resolution.

Suppose instead that $\dim A=0$. Use the lattice
\[
           \Lambda=\mathcal O(V^\circ)^*/\bar K^* .
\]
This lattice has rank $m$ and representatives of a basis
generate $\bar K(V)$ over $\bar K$. To verify this, consider
the group of divisors on $R$ supported on $R\setminus V^\circ$.
Its subgroup of principal divisors identifies with $\Lambda$.
In the smooth projective family with the boundary components
marked this subgroup is constant on an open. Indeed
$H^1(\mathcal O)=0$ on the fibers, so the exponential sequence
identifies the subgroup with the kernel of the integral first
Chern class map, including torsion. This map is locally constant
in the integral cohomology local system. The same kernel
computes the geometric generic subgroup, for instance by using
a complex point generic over a countable field of definition
and base change of global sections of a line bundle and its
inverse.

Over the good periodic points the open is a torus in codimension
one. Its units modulo constants are therefore the full character
lattice, of rank $m$. Take functions for a basis on the geometric
generic fiber and spread their divisors and graphs over a finite
base extension. On shrinking, their divisors give the same basis
on each good periodic fiber, so the functions give a birational
map to the torus there. Dominance and generic degree are constant
on a base open. Indeed one may use the graph in a projective
compactification, preserving geometric integrality and the dense
domain, and compute the degree over the target by intersecting
with $m$ hyperplanes. The functions thus generate the geometric
generic field. The pullback $v^*$ carries $\sigma\Lambda$ to
$\Lambda$, since $v$ is finite and the reduced boundary is
preserved by inverse image. Its matrix is invertible over $\QQ$
by dominance.

\subsection{Removing the translations}

To descend the cover with a choice of coordinates we need to
eliminate automorphisms invisible on those coordinates. In the
first case let $H$ be the kernel of the linear action of the
deck group of $V/X$ on the Albanese variety. In the second take
the kernel on $\Lambda$. Set $V_0=V/H$. This is a Galois cover
of $X$ whose deck group acts faithfully on the corresponding
data for $V_0$.

In fact in the first case $H$ acts by translations on the
Albanese torsor. Dividing the Albanese by that finite translation
group gives a dominant rational map from $V_0$ to an abelian
variety isogenous to $A$. The induced homomorphism from $A$
onto the Albanese of a smooth model of $V_0$ is therefore an
isogeny, since the composite is an isogeny. It intertwines
the actions, proving faithfulness on the quotient. In the
second case $H$ acts by translations in the coordinates of
the units. The new unit lattice is the finite-index sublattice
of characters trivial on those translations. Indeed a rational
function from the quotient is a unit off the boundary in
codimension one precisely when its pullback is. The invariant
field is generated by this sublattice, by the isogeny of split
tori with the indicated kernel. This again gives faithfulness.

The lift $v$ induces a finite map $v_0:V_0\to\sigma V_0$.
For each deck transformation $\delta$ we have
$v\delta=\delta' v$ with $\delta'$ a target deck transformation.
The two linear actions are intertwined by the isogeny or by
the full rank map of lattices. This takes the source kernel
into the target kernel. Both the characteristic cover and the
kernel are intrinsic under conjugation over $K$, so the
isomorphism class of $V_0\to X$ is invariant under
$\operatorname{Gal}(\bar K/K)$.

\subsection{The period map and descent}

In the first case the Albanese group $A_0$ of a smooth
model of $V_0$ is isomorphic over $\bar K$ to an abelian
variety defined over $k$. We give the argument before descent,
since the lift does not yet live over the base. On the smooth
model use the alternating form on first cohomology
\[
                 (u,w)=\int u\wedge w\wedge L^{m-1}
\]
where $L$ is pulled back from a polarization on $Y$. This
polarizes the weight-one Hodge structure, up to choice of
sign, by strict positivity on holomorphic forms on the open
where a representative of $L$ is positive definite. In a
smooth proper family over a finite base extension the pairing
is constant in flat coordinates. On simply connected charts
the period map to Siegel space thus gives a smooth semipositive
form by pulling back the invariant Hermitian metric.

This form descends to a dense open of $P$. Indeed pass to a
common finite extension on which the conjugates of the cover
are identified over $X$. The graph resolutions of the resulting
birational maps of smooth models give identifications of first
cohomology preserving the pairing, flat after spreading the
graphs as smooth families. Thus the forms agree over the
different sheets of the base extension on an \'etale open.
For the map $v_0$ the same argument gives a similitude of
ratio $d$. On the graph resolution the target $L$ pulls back
to $d$ times the source $L$ and the degree over the target is
$d^m$. The projection formula gives the ratio $d^m/d^{m-1}$.
A positive similitude acts isometrically on Siegel space, by
division by the square root of the ratio. Thus for the descended
form $\omega$ we have $(g^i)^*\omega=\omega$ whenever both
endpoints are in the open, first on a dense open for each
$i$ and then by continuity.

For a positive-dimensional base choose an inverse branch $\tau$
of some $g^i$ carrying a coordinate ball strictly inside itself
with Lipschitz constant at most $1/2$
(Lemma~\ref{lem:returns}). On this ball $\tau^*\omega=\omega$.
Since $\omega$ is bounded on the compact image of the closed
ball, $\omega=(\tau^j)^*\omega\to0$ there. Thus the
period map is constant with flat markings on the universal
cover, by holomorphic continuation. The marked lattice and
complex structure determine the abelian variety. This implies
the asserted geometric constancy, since the isomorphisms to
a fixed fiber are parametrized by a countable union of schemes
of finite type, by taking graphs. One such scheme dominates
the base, as a complex open is not a countable union of proper
closed algebraic subsets. The point base case is immediate.

Mark $V_0\to X$ in the first case by an identification of
$A_0$ with the constant group, in the second by a basis of
its unit lattice. Use the corresponding $\sigma$-marking
on the target of $v_0$. In these markings the linear map
induced by $v_0$ is constant, by rigidity of homomorphisms
between constant abelian varieties in the first case and by
integrality in the second. It is invertible over $\QQ$ in the
isogeny category or on rational character spaces respectively.

These data have a finite orbit
of isomorphism classes over $K$. An automorphism
of the marked cover over $X$ is the identity,
by faithfulness. Hence the cover with its
markings descends to the finite extension $K'$
fixed by the stabilizer of its marked isomorphism
class. Indeed uniqueness supplies the descent
cocycle, which is effective for a finite cover
by descent of its finite algebra.

We check $\sigma K'\subset K'$ and descent
of $v_0$. Let $\gamma$ fix $K'$. The targets
$\gamma\sigma V_0$ and $\sigma V_0$ are isomorphic
as unmarked covers of $\sigma X$, since $\gamma$
fixes $\sigma K$. Identify them for the moment.
The resulting lift from $\gamma(v_0)$ and the
original $v_0$ differ by a deck transformation.
Thus we can and do choose the target identification
making the two lifts equal. It preserves the
markings. In fact the linear maps of $v_0$ in
the source and target markings are defined over
$k$ on the Albanese or integral on characters in the second case.
They are unchanged under $\gamma$ and are invertible
up to isogeny, so equality after composition forces
equality of the markings. This proves that
$\gamma$ fixes the marked target class, as
required. The identification is the unique
one in the descent of that target. Thus the
lift itself descends. This argument uses no
rational point of the Albanese torsor.

Normalize $P$ in $K'$ and normalize the new
total space in the field of the descended cover.
Both normalizations have finite equivariant
maps to the original systems. For the total
space take the main component of the base
change before normalizing, using geometric
integrality. Regularity of each lifted map
follows from integral closure and finiteness
over the original variety. The polarizations
pull back. Denote the new spaces again by
$Y,P$.
A finite cover of a graph here can equally be realized on
function fields as a finite equivariant cover of the initial
source by normalization.

In the first case take the rational Albanese map of $Y$ with
induced polarized isogeny after translation, by
\cite[Corollary~1.4]{MZpolar}. Its weight is $d$ by the
pairing on first cohomology. The map of the generic fiber to
this total Albanese induces a homomorphism from the constant
$A_0$ with finite kernel. Indeed, take a zero-cycle of positive
degree $l$ on the smooth generic model over the new field.
Sending the variable point to the class of $l$ times the
point minus the cycle gives a rational map of $Y$ to the
constant $A_0$, inducing multiplication by $l$ on the generic
Albanese. It factors through the total Albanese. The image
$B$ of $A_0$ is a constant abelian subvariety, stable under
the total isogeny by equivariance and rigidity. Its orthogonal
complement for the polarization is also stable by the
similitude identity. Thus projection onto $B$ up to isogeny
is equivariant, by composing with an inverse up to isogeny
of the addition map. On the generic fiber the resulting map
to $B$ is dominant since its Albanese map is dominant. This
gives (a) of Theorem~\ref{intro:rlog}.

In the second case choose functions $t_i$ for the marked
basis over $K'$. They descend up to rescaling by Hilbert 90,
since conjugation changes a representative by a constant.
They generate $k(Y)$ over $K'$ by geometric generation and
integrality. The map is monomial times base functions.
The $m$ generators are algebraically independent by dimension.
Lemma~\ref{lem:scalarexponents} therefore gives $t_i\mapsto
c_it_i^d$ after a return, with $d$ the new weight and
$c_i\in K'^*$. It remains to realize these multipliers on
line bundles.

\subsection{The line bundles in case (b)}
\begin{lemma}\label{lem:twoends}
Let $(R,f)\dashrightarrow(P,g)$ be a
dominant equivariant rational map of normal
polarized systems of weight $d$ and suppose
\[
        k(R)=k(P)(t),\qquad f^*t=c\,t^d,
                         \qquad c\in k(P)^*,
\]
where $t$ is transcendental. On a polarized
birational model of $P$ there is a line
bundle $L$ with an isomorphism
$L^{\otimes d}\to g^* L$ whose multiplier
in a rational frame is $c^e$ for some
positive integer $e$.
\end{lemma}
\begin{proof}
Use the normalized graph to make the
projection regular, with the induced
polarized map. The generic fiber is a
normal projective rational curve, hence
$\PP^1_{k(P)}$ with coordinate $t$. The
two points $0,\infty$ give equivariant
rational sections. Take the normalization
of their joint graph over $P$, a polarized
birational model by the product map.
On this model write $L_0,L_\infty$ for
the pullbacks by the two sections of an
ample polarization $A$ on the graph over
$P$. Each comes with the identification
$g^*L_j\to L_j^{\otimes d}$ induced by
$f^* A\to A^{\otimes d}$.

Choose an identification of $A$ on the generic
fiber with $\mathcal O(e)$, $e>0$. Write
$t=x_1/x_0$. In the frames obtained by
evaluating $x_0^e$ at zero and $x_1^e$
at infinity the two identifications have
multipliers $a$ and $ac^e$ for one
$a\in k(P)^*$. Indeed the two pulled back
sections have ratio $c^e t^{de}$ and the
first has its entire zero divisor at infinity.
Thus for $L=L_0\otimes L_\infty^{-1}$
the inverse identification has multiplier
$c^e$, as required.
\end{proof}

Apply Lemma~\ref{lem:twoends} to $k(P')(t_i)$ for each $i$, using the
polarized Chow model of this relatively algebraically closed
subfield from Section~\ref{sec:chowlift}. Use a common normalized
graph for the new base models. In the resulting frames the
powers $t_i^{e_i}$ give a generically finite rational map
over this base to the completed product of the lines, with the
specified dynamics. The sum of the hyperplane classes plus
a sufficiently large multiple of the base polarization
polarizes this product, as in Section~\ref{sec:explicitQ}.

Finally all the stated conclusions descend from $\CC$ by
spreading over an algebraically closed field of definition of
finite transcendence degree, using a closed point of the spread
where the finite covers, dominance, the generic degrees, rational
inverses, polarizations and equivariance equations persist.
This proves Theorem~\ref{intro:rlog}.
\hfill$\square$

\section{Periodic valuations and a model of klt type}
Theorem~\ref{thm:kltmodel} requires a single return that lifts to
the extractions over all maximal centers of discrepancy zero.
Lemma~\ref{lem:extract} gives such a lift for a periodic
divisorial valuation. We will show that a common return fixes
even the nondiscrete valuations in the zero set.

Let $\mathcal Z$ be the zero set of $b$ from
Proposition~\ref{prop:traceboundary}, let $\Delta$ be its space
of nonzero rays and put $l=\dim X$.

\begin{theorem}\label{intro:seed}
Some positive power of $U=f_*/d$ fixes $\mathcal Z$ pointwise.
\end{theorem}

The proof proceeds by induction on $l$. Near a periodic
divisorial valuation, restriction to the divisor gives an
action in dimension $l-1$. We first show that one periodic
ray suffices. To find such a ray we use the topology of the
dual complexes of the approximating boundaries.

\subsection{Restriction at a periodic prime}\label{sec:seed}
By Proposition~\ref{prop:traceboundary}, $U$ acts isometrically
on $\mathcal Z$. On any log resolution of a finite approximation
retaining $\mathcal Z$, all its valuations are monomial.
The weights are bounded on compact slices by continuity of
Cartier divisor values. We use a model over $X$ when computing
the section norm.

\subsubsection{Connectedness}
In the construction of Proposition~\ref{prop:traceboundary},
choose a sequence of rational boundaries whose errors in the
degree norm on the fixed resolution tend to zero.
Let $\Theta_j$ be the mean of the first $j$ boundaries
on $X$. Each $(X,\Theta_j)$ is log Calabi--Yau.
Write $\Delta_j$ for its rays of zero log discrepancy.
These compact sets are nested and
\begin{equation}\label{eq:nestedlc}
                        \Delta=\bigcap_j\Delta_j.
\end{equation}
In fact every approximation retains all the zeros
of $b$. The zero set of an average of nonnegative
discrepancies is the intersection of the individual
zero sets. At each fixed valuation in the first set
the discrepancies of the approximations converge to
$b$ by the degree bound.

We explain the topology in \eqref{eq:nestedlc}.
Normalize on a smooth resolution by the sum of
weights in the cones for the first pair. Equivalently
use a fixed positive homogeneous continuous norm on
these cones. The resulting compact spaces embed in
the space of valuations with the pointwise topology.
For any of the pairs, take a dlt modification.
Its dual complex parametrizes the rays in question. In fact,
over the generic points of the strata use monomial
valuations on the components of coefficient one.
Every valuation of zero discrepancy is obtained this
way. On a resolution it is monomial in components of
zero discrepancy, hence its center on the dlt model
is a log canonical center (take a rational interior
weight on the same cone). At the generic point of
this center the dlt pair has normal crossings and
one applies monomial retraction there. These
parametrizations are homeomorphisms by continuity
on each simplex and compactness.

By \cite[\S16]{KX} a disconnected $\Delta_j$ consists
of two points. Thus $\Delta$ is connected or has at
most two points, by nested compactness. In the latter
case a return fixes every valuation in $\mathcal Z$,
since $U$ preserves the norm. In particular this
holds for curves, where there are only finitely many
rays to begin with.

\subsubsection{Coordinates and rational weights}

On a fixed log resolution of the first pair take the finite
complex of closed monomial cones for its zero discrepancies.
Choose as coordinates $\Phi$ values of finitely many sections
of powers of $L$ separating these valuations. To do so, first
distinguish their possible centers on the resolution. There are
only finitely many, and the value of the ideal of each closed
stratum is positive precisely for centers on it. Each is
tested by finitely many rational functions, by twisting to
generate. For each stratum include also local equations of the
components there, to read the weights. Write these rational
functions as ratios of sections. On a cone, section values
are concave and rational piecewise linear by the monomial
minimum in a frame at the smallest center. Only finitely many
coordinatewise minimal exponents occur. The same holds for
$\Phi\circ U^a$ for each $a$, by using pullbacks.

On each cone the valuations fixed by $U^a$ form a finite union
of rational polyhedral cones. Here one must check that the
image valuation is itself monomial. Work first in the relative
interior of a face. Write $v$ for its valuation, $x_i$ for
the component equations and take a smooth affine chart of the
resolution containing the generic center, missing the other
components, with the given intersection irreducible there.
Choose a rational top form $\Omega$ regular and nowhere zero
there. Require $w=U^a v$ to be nonnegative on generators of
the affine ring, and impose
\[
        w(x_i)=v(x_i),\qquad
        A_\Omega(w)=\sum_i v(x_i).
\]
These are finite rational piecewise linear conditions in
the weights, by \eqref{eq:topjac}. They hold if $w=v$.
Conversely $w$ has center in the chart and equality in the
monomial retraction inequality there, so $w=v$ by
\cite[Corollary~5.4]{JM}. Taking closures gives the assertion,
since the fixed set is closed. Thus a fixed ray can be
approximated by fixed divisorial rays inside any rational
polyhedral cell containing it. All these valuations belong
to $\mathcal Z$ by Proposition~\ref{prop:traceboundary}, since
each finite orbit consists of monomial valuations on a common
model with bounded weights.

\subsubsection{The transverse valuation}
Suppose some ray in $\Delta$ represented by
$w=\operatorname{ord}_E$ is periodic. Use a return
fixing $w$, with the same notation for the weight.
Work on the extraction $\pi_E:X_E\to X$ of
Lemma~\ref{lem:extract}. On this model $f^*E=dE$.
Write $h$ for the induced morphism of the
normalization $E^\nu$. It is polarized with weight
$d$ by restriction and finite pullback.
Assume Theorem~\ref{intro:seed} in dimension $l-1$, applied to
$h$. We claim that some power of $U$
is the identity near $w$ in $\mathcal Z$.
Take a smooth resolution $M$ over the extraction
carrying the strict transform $D$ of $E$, resolving
also the first pair of \eqref{eq:nestedlc} and the
pullback of $E$. In the monomial complex on $M$, every
closed cone meeting a sufficiently small neighborhood of $w$
contains the ray through $w$. Use the normalization
$v(E)=1$, invariant by $U$. A valuation in this slice
is specified by weights $a_D$ close to one and small
weights on the other components forming a stratum
with $D$. The latter weights at this same stratum on
$D$ give a monomial valuation $\eta_v$ of $k(D)=k(E^\nu)$.
We recover the stratum and the transverse weights from
the center of $\eta_v$ on $D$ and the values of local
equations there. The linear equation $v(E)=1$ then
determines $a_D$. The trivial transverse
valuation gives $w$.

For a rational function $P$ of order zero at $D$,
\begin{equation}\label{eq:transverseplace}
                         v(P)=\eta_v(P|_D)
\end{equation}
sufficiently close to $w$ depending on $P$. Use a
fraction regular in numerator and denominator at
the stratum, cancelling the common power of the
equation of $D$. Terms of positive order in that
equation cannot attain the minimum for small enough
transverse weights. This proves the formula on each
of the finitely many cones.

The neighborhood in \eqref{eq:transverseplace} may shrink as
$P$ varies. To identify the transverse action on the entire
residue field, we first move along a segment toward $w$.
Choose section coordinates $\Phi$ separating the cones, as
above. Subdivide
so that $\Phi$ and $\Phi\circ U$ are both linear
on each cone. For the second list use pullbacks
of the sections. All these subdivisions are finite
and rational. Near $w$, if $v_t$ has the weights of
$(1-t)w+t v$, $0\le t\le1$, then $v_t\in\mathcal Z$
by convexity and
\[
                 \Phi(Uv_t)=(1-t)\Phi(w)+t\Phi(Uv).
\]
The segment on the right is also the image under
$\Phi$ of the segment in weights from $w$ to $Uv$,
since all nearby closed cells needed contain $w$.
By injectivity $\eta_{Uv_t}=t\eta_{Uv}$ and similarly
$\eta_{v_t}=t\eta_v$. Apply \eqref{eq:transverseplace}
at these two points for $P,f^*P$ as $t$ tends to
zero. The residue of the latter is $h^*(P|_D)$.
Dividing by $t$ gives
\[
                              \eta_{Uv}=h_*\eta_v/d.
\]
Every nonzero residue is represented by such a $P$.

Take the neighborhood in this slice to be a small
open ball in the section norm distance from $w$,
so it is invariant in both directions. The transverse
orbits are monomial with bounded weights on the
smooth model $D$ over $E^\nu$ with the fixed induced normal
crossing divisor. Thus they belong to the corresponding
zero set for $h$ by Proposition~\ref{prop:traceboundary}.
The induction hypothesis gives a common period for the
transverse valuations. Since $v$ is determined by $\eta_v$ on
our slice, the same period works on the whole neighborhood.
Homogeneity proves the claim on the cone.

\subsubsection{Extending the period}
Use the section coordinates $\Phi$ and a finite rational
subdivision on which they are linear. Intersect the cells
with $\mathcal Z$, retaining maximal intersections
under inclusion. These are finitely many closed
convex cones meeting along faces. On any one of
them, say $C$, if $U^k$ fixes a nonempty relatively
open set, then it fixes all of $C$. Indeed each
coordinate of
\[
                       \Phi(U^{jk}v)-\Phi(v)
\]
is concave on $C$, since $\Phi$ is linear there and the
first term is evaluated on pullbacks of sections. It vanishes
on the given open set and so is nonpositive on $C$. Indeed, if
it were positive at $v$, concavity along a segment from an
interior point of that open set to $v$ would give positive
values in the open set.

At a fixed point in the relative interior of $C$, choose a
ball in $\mathcal Z$ contained in that relative interior.
Such a ball exists because the finitely many other maximal
cones meet $C$ only along proper faces. The isometry $U^k$
preserves the ball. Each coordinate is therefore nonincreasing
along the $U^k$-orbit of every point of the ball. These orbits
are recurrent by compactness on bounded slices, so the
coordinates are constant. Since $\Phi$ separates points,
$U^k$ fixes the ball. Its fixed set in the relative interior
is thus open and closed. Connectedness and continuity give
the assertion.

Start with any periodic ray and choose a periodic
divisorial approximation inside a cell containing it.
The transverse argument gives a fixed neighborhood
for a further return, so this whole maximal cone
is fixed. Whenever it meets another maximal cone
in a nonzero ray, use the approximation at that
ray in the common face and repeat. The graph of
maximal cones joined by nonzero intersections is
connected when $\Delta$ is connected, by finiteness
and closedness on the compact slice. Taking a common
multiple proves the following implication.
\begin{prop}\label{prop:seed}
Suppose Theorem~\ref{intro:seed} holds for normal polarized
varieties of dimension $l-1$. Then it holds for $X$ of
dimension $l$ if $\Delta$ contains a periodic ray or is empty.
\end{prop}

\subsection{A periodic ray in arbitrary dimension}\label{sec:seedall}
We prove Theorem~\ref{intro:seed} by induction on
$n=\dim X$. In view of Proposition~\ref{prop:seed}
assume that $\Delta$ is nonempty and contains no
periodic ray. In particular it is connected. The
argument will produce a factor over which all ramification
is vertical and to which every valuation in $\mathcal Z$
restricts trivially.

\subsubsection{Stabilization of the dual complexes}
In \eqref{eq:nestedlc} we have
\begin{equation}\label{eq:stabledelta}
                 \Delta_j=\Delta\quad (j\gg1),
              \qquad \widetilde H^*(\Delta,\QQ)\ne0 .
\end{equation}
On the first complex the intersection of $\Delta$ with each
simplex is closed and convex by the proof of
Proposition~\ref{prop:traceboundary}. At any point use
sufficiently small neighborhoods meeting
only the simplices through that point, and contract
linearly to it in those simplices. Thus $\Delta$ is
compact and locally contractible, hence a
Euclidean neighborhood retract by the neighborhood
retract theorem for finite-dimensional locally
contractible compacta. The Lefschetz fixed point
theorem applied to $U$ on the rays shows that some
$H^i(\Delta,\QQ)$, $i>0$, is nonzero. Otherwise
the Lefschetz number would be one. A neighborhood
retraction inside the first complex restricts to a
retraction $\Delta_j\to\Delta$ for all large $j$ by
nested compactness.

Thus $H^i(\Delta_j,\QQ)\ne0$ for every such $j$,
and the restriction from $\Delta_j$ to $\Delta_{j+1}$
in degree $i$ is nonzero. By \cite[Theorem~2]{KX}
the dimension of each complex is $i$ if it has dimension at
least two, and this is immediate in dimension one. We recall why
a proper closed subset cannot carry this top class.
In the dlt description the complex is pure, each
codimension one face belongs to at most two facets,
and the facets are connected through codimension
one faces. By adjunction on strata and
\cite[\S\S15--16]{KX}, a link of
dimension zero has at most two points, and a
positive-dimensional link is connected. Induction
on links gives the asserted connectivity of facets.
For dimension one use the same argument at vertices.
Subdivision preserves these properties. In a nonzero top
cycle, cancellation along a common face forces both adjacent
coefficients to be nonzero if either is. Thus every top
simplex occurs. If $\Delta_{j+1}$ were a proper closed subset
of $\Delta_j$, after subdivision it would miss the interior
of some top simplex. The subcomplex obtained by deleting this
interior has zero top homology, hence zero top cohomology
over $\QQ$. Restriction to $\Delta_{j+1}$ would factor through
this zero group. This proves \eqref{eq:stabledelta}.

Fix $\Theta=\Theta_j$ for such a $j$. No component
of $\Theta$ has coefficient one, since rays with
center a prime divisor of $X$ are permuted. Take a $\QQ$-factorial dlt modification extracting
only log canonical places, and apply
\cite[Theorem~49]{KX}. On the resulting crepant model
the coefficient one part fully supports a relatively
ample divisor over a base $Z$, every log canonical
center dominates $Z$, and every newly extracted
prime has coefficient one. Take the Stein base if
necessary. Use one more $\QQ$-factorial dlt modification
extracting only log canonical places. Denote the result
by $(M,B)$ and its projection by $q:M\to Z$.

Every prime of $M$ exceptional over $X$ has coefficient
one in $B$, and every log canonical center dominates $Z$,
since its image on the preceding model is a log canonical
center. The pullback of the relatively ample divisor
has support exactly $\lfloor B\rfloor$. Indeed the preceding
model is klt off its coefficient one part, so every divisor
extracted in the last step lies over this support.

We need $B$ to be reduced on the generic fiber, as in
\cite[Corollary~23]{KX}. Here is the vanishing argument
in the present situation. Write $(V,B_V)$ for the geometric
generic pair, $D=\lfloor B_V\rfloor$ and $m=\dim V$.
Its dual complex has nonzero $H^i$ with rational
coefficients. Over $k(Z)$ the strata give exactly the
complex of $(M,B)$ by dominance, and this complex is the
quotient of the geometric one by a finite Galois action.
Rational cohomology of the quotient injects upstairs
by averaging after subdivision \cite[\S\S27--30]{KX}.
Consequently $H^i(D,\mathcal O_D)\ne0$ by
\cite[Lemma~25 and the proof of Theorem~59]{KX}.
Indeed on a thrifty resolution the strict transform
of $D$ has simple normal crossings with the same dual
complex, and its structure sheaf pushes forward to
$\mathcal O_D$ with zero higher direct images. These assertions may be checked
over $\CC$ by a field of definition.

Let $H$ be the nef and big rational divisor on $V$
obtained by the pullback above, with support $D$.
As in the proof of \cite[Proposition~31]{KX}, vanishing
with the klt boundaries $B_V-\epsilon H$ and
$D-\epsilon H$ for small positive $\epsilon$ gives
\[
  H^j(V,\mathcal O_V)=0\quad(j>0),\qquad
  H^j(V,\mathcal O_V(-D))=0\quad(j<m).
\]
Since $i>0$, the restriction sequence identifies
$H^i(D,\mathcal O_D)$ with $H^{i+1}(V,\mathcal O_V(-D))$.
Thus $i=m-1$ and the latter group is nonzero. By duality
$K_V+D$ has a nonzero section. Since $K_V+D\sim_\QQ-(B_V-D)$,
effectivity forces $B_V=D$.

\subsubsection{Ratios of anticanonical sections}
The morphism $q:M\to Z$ need not respect $f$. We use it
to construct an invariant subfield of $k(Z)$ instead.
Write $K=\operatorname{div}_X\Omega$ as before and
$K+\Theta=m_0^{-1}\operatorname{div}a_0$. For
$m$ divisible by $m_0$ take the space of functions
$a$ satisfying
\begin{equation}\label{eq:sectionfield}
         \operatorname{div}_X a\ge mK,\qquad
         v(a)\ge m A_\Omega(v)\quad(v\in\mathcal Z).
\end{equation}
The powers of $a_0$ satisfy the inequalities, with
equality in the second. For any nonzero such $a$,
put $h=a/a_0^{m/m_0}$. On $M$ we have
\[
                         B+\tfrac1m\operatorname{div}_M h
                                \ge\lfloor B\rfloor .
\]
Indeed at each component of the floor the valuation
is in $\mathcal Z$ by \eqref{eq:stabledelta}, and all
remaining prime orders are on $X$. As $B$ is reduced
on the projective generic fiber, $h$ is regular
there and hence belongs to $k(Z)$. Every $v\in
\mathcal Z$ is trivial on $k(Z)$ by dominance of
its center.

Let $F$ be the relative algebraic closure in $k(X)$
of the field generated by all ratios of nonzero
sections of the same degree in \eqref{eq:sectionfield}.
Thus every $v\in\mathcal Z$ is trivial on $F$ and
$\operatorname{trdeg}_k F<n$. We claim that
\[
                              f^*F\subset F.
\]
For any $a$ as in \eqref{eq:sectionfield} the function
$\operatorname{Nm}_f(aJ^m)$ satisfies the same
conditions in degree $m\deg f$, where $J=f^*\Omega/\Omega$.
Indeed the first inequality uses
$\operatorname{div}J=f^*K+R-K$.
For the second use the norm formula on extensions
of $v$, all in $\mathcal Z$, and
$A_\Omega(f_*w)=A_\Omega(w)+w(J)$.
Apply this to $a+tb$ with two sections of degree
$m$ and $t$ constant, dividing by the norm for $b$.
Interpolation gives all coefficients of the norm
polynomial of $a/b+t$ in $F$. Pulling this polynomial back
by $f$ shows that $a/b$ is algebraic over $f^*F$. Hence the
relative algebraic closure of $f^*F$ contains $F$. Both have
the same transcendence degree, and $F$ is relatively
algebraically closed in $k(X)$, so they coincide.

In fact $R$ is vertical over $F$. Write a subscript $h$
for the part of a divisor horizontal over $F$, in the
sense of Section~\ref{sec:branchab}. The function
$\operatorname{Nm}_f(a_0J^{m_0})/a_0^{\deg f}$ belongs to
$F$ and its divisor is
$m_0\deg(f)(P(\Theta+R)-\Theta)$. Hence
\[
                  \Theta_h=P(\Theta_h+R_h).
\]
The support of $\Theta_h$, if nonempty, consists of
preperiodic primes, being a finite forward invariant
set. Take a periodic prime $D$ in it, and any
prime $D'$ mapping to $D$ by a return $f^e$
fixing $D$. Choose a positive rational $c$ with
$P^e(D'-cD)=0$ as divisors. Recall from the proof of
Proposition~\ref{prop:traceboundary} that $P$ is invertible
on the image of $\operatorname{Pic}^0(\widetilde X)_\QQ$ in
$\mathrm{Cl}(X)_\QQ$ for a resolution $\widetilde X\to X$. On the finite-dimensional quotient it is surjective
by $P f^*=1$, hence invertible. Thus $P$ is injective on
$\mathrm{Cl}(X)_\QQ$.
Hence $D'-cD$ is rationally principal. For a function
$h$ giving a principal multiple, $\operatorname{Nm}_{f^e}h$
is constant. Since each valuation of $\mathcal Z$
has a unique inverse valuation, the norm formula
and invariance imply $v(h)=0$ throughout $\mathcal Z$.
Thus one may replace $\Theta$ by
$\Theta+\epsilon(D'-cD)$ in \eqref{eq:sectionfield}
for small positive rational $\epsilon$, after clearing
denominators. A positive power of $h$ is therefore in
$F$. Since $D,D'$ are horizontal, this forces $D'=D$.
The totally invariant prime so obtained gives a
periodic ray, a contradiction.
Consequently $\Theta_h=0$ and then $R_h=0$. In particular
$H_f$ is vertical over $F$, since a horizontal prime of
weight greater than one requires a horizontal ramification
prime on an inverse path.

\subsubsection{An abelian factor over the field of ratios}

Realize $F$ by a polarized system $T$ as in
Section~\ref{sec:chowlift}, allowing a point. We show that
after a return of weight $q$ a finite equivariant cover $X'$
of $X$ dominates $T\times A$ equivariantly and generically
finitely by a rational map, where $A$ is an abelian variety
with a polarized isogeny of the same weight.

Indeed choose such a dominant map with $\dim A$ maximal,
starting with the point, and without requiring generic
finiteness. Take the relative algebraic closure of the
product field on $X'$. The residual divisor is vertical over
this field, by Lemma~\ref{lem:finitecore} applied first over
$F$. If the relative dimension is positive, apply
Theorem~\ref{intro:rlog}. Alternative (a) supplies another
independent abelian factor, contradicting maximality. In
(b) one has a variable $t$ with pullback $c t^q$, where
$c$ comes from the base. On the normalized graph over that
base some prime of $\operatorname{div}t$ is horizontal, by
nonconstancy on the projective generic fiber. All such primes
are permuted, with no other inverse primes. On a return the
order at any of them is multiplied by the return weight.
Restriction through a finite field extension takes a
divisorial valuation to a positive multiple of a divisorial
valuation. We have obtained a periodic divisorial ray on
$X$. After normalization its orbit is finite, so it lies in
$\mathcal Z$ by Proposition~\ref{prop:traceboundary}. This
contradiction proves generic finiteness.

Choose a nonzero divisorial $v\in\mathcal Z$, which exists
by \eqref{eq:stabledelta}. Take its inverse valuations $v_{-j}$
under the normalized action of the return, so that
$(f^{e j})_* v_{-j}=q^j v$ with $q=d^e$. They have bounded
weights on a fixed monomial complex. Extend $v_{-j}$
arbitrarily to a valuation $w_{-j}$ on $X'$ and restrict it
to $k(T\times A)$, obtaining $u_{-j}$. It is nonzero,
divisorial up to scaling, and trivial on $F$.

Let $\omega$ be the product of a rational top form on $T$
and an invariant volume form on $A$. Then
$A_\omega(u_{-j})$ is bounded independently of $j$.
Indeed $A_\Omega(v_{-j})$ is bounded by compactness on the
monomial complex, using a resolution also of the divisor of
the form. Pull both differentials to $k(X')$. By
\eqref{eq:topjac} the discrepancies in question differ by
the $w_{-j}$-value of a single rational function. The latter
values are bounded by the Newton polygon of that function
over $k(X)$, since the values of all its nonzero coefficients
are bounded.

Write $h$ for the product map. The valuation
$q^{-j}(h^j)_*u_{-j}$ belongs to a fixed finite list of
restrictions to the product of extensions of $v$, by
equivariance. Each has strictly positive $A_\omega$ since
its center dominates $T$ and $\omega$ is regular and
nonvanishing over a dense smooth open of $T$. On the other
hand $(h^j)^*\omega/\omega$ belongs to $F^*$. Thus
\[
       A_\omega\big(q^{-j}(h^j)_*u_{-j}\big)
                    =q^{-j}A_\omega(u_{-j})\longrightarrow0 .
\]
This contradiction gives a periodic ray. Proposition~\ref{prop:seed}
completes the induction for Theorem~\ref{intro:seed}.
\hfill$\square$

\subsection{An equivariant model of klt type}\label{sec:klt}

\begin{proof}[Proof of Theorem~\ref{thm:kltmodel}]
The set $S$ of proper centers of valuations in $\mathcal Z$,
viewed as their union in $X$, is closed. There are finitely
many centers since they come from strata of a fixed resolution.
For $j$ large enough, every log canonical center of the pair
$(X,\Theta_j)$ in \eqref{eq:nestedlc} is contained in $S$.
Indeed each is a center of the first pair. If a given center
occurs indefinitely, pass to a limit of its rays in the nested
compact spaces. The limiting center contains the original one,
by continuity of ideal values. It is the center of a nonzero
valuation in $\mathcal Z$.

For each maximal center in $S$, Theorem~\ref{intro:seed} and
the rational weight argument of Section~\ref{sec:seed} give a
periodic divisorial ray with that center, taking the weights
in the same relative interior. Use a common return. Let
$\tau:X_0\to X$ be the normalization of the main component
of the fiber product over $X$ of the corresponding extractions
$\pi_E:X_E\to X$ from Lemma~\ref{lem:extract}. The product
polarization gives a polarized lift. For $l_E$ as in
\eqref{eq:idealratio}, the sum $P_0$ of the pullbacks of
$l_EE$ is effective Cartier with support $\tau^{-1}S$, and
the lift pulls it back to its multiple by the weight.
If $S$ is empty take the identity and $P_0=0$.

Every exceptional prime on $X_0$ gives a periodic divisorial
valuation by the permutation argument in Section~\ref{sec:branchab}
and hence belongs to $\mathcal Z$. Therefore the crepant
transform $B_0$ of $\Theta_j$ is effective with coefficient
one at each such prime and along every component of $P_0$.
Indeed a component which is not exceptional maps to a prime
of $S$ and that prime is the center of its own order in
$\mathcal Z$. Every zero discrepancy center on $X_0$ lies in
$\supp P_0$. Thus $\supp\lfloor B_0\rfloor=\supp P_0$, and
$(X_0,B_0-\epsilon P_0)$ is klt for all sufficiently small
positive rational $\epsilon$, by computing on a log resolution.
This proves the first assertion, and gives the partially dlt
condition of \cite[Definition~2.5]{MYY} for this crepant pair.
For a boundary satisfying \eqref{eq:invariant} we have seen
in Section~\ref{sec:logatlas} that its zero discrepancies give
exactly $\mathcal Z$. We can therefore use this boundary in
place of $\Theta_j$ throughout the construction.
\end{proof}

\section{Line bundles over a relative Mori fiber space}
\label{sec:lineMori}

We work in characteristic zero. Suppose
$Y\dashrightarrow Z$ has geometrically
integral generic fiber of dimension $a>0$
and that conditions (i) and (ii) preceding
Theorem~\ref{intro:stepgain} hold. We allow
a point as $Z$. All the systems are normal
projective and polarized of the same weight.
Over $Y$ consider a product of $l$ completed
line bundles $N_i$ with their power maps,
using isomorphisms $f^*N_i\simeq N_i^d$,
where $f$ acts on $Y$. Completion adds the
infinity section to each line. We also
allow $l=0$.

On the Mori fiber space the relative Picard number is one.
This lets us descend all but at most one of the line bundles
to $Z$. In Section~\ref{sec:induction} we adjoin the descended
coordinates to both $k(Y)$ and $k(Z)$. We first verify that
this operation preserves relative primitivity, even after
passing to finite equivariant covers.

Let $w=(w_1,\ldots,w_j)$ be algebraically independent over
$k(Y)$ and extend pullback by
\[
                     w_i\longmapsto c_i w_i^d,
                              \qquad c_i\in k(Z)^* .
\]

\begin{lemma}\label{lem:powervariables}
If $Y\dashrightarrow Z$ satisfies condition \textup{(ii)} of
Section~\ref{sec:induction}, so does the extension
$k(Y)(w)/k(Z)(w)$ with these maps.
\end{lemma}

\begin{proof}
Write $K=k(Y)$, $K_0=k(Z)$. Suppose that
in a finite extension $E/K(w)$ with a lift
of a return there is an invariant field
$M\supset K_0(w)$ with
$\operatorname{trdeg}_{M}E=b$, $0<b<a$.
On the smooth open of the cover the tangent
spaces along $M$ give $b$-planes in the
vertical tangent spaces of $Y/Z$ by finite
projection, with the $w_i$ held constant.
They are taken to one another by the
differential of $f$ on these spaces, writing
$f$ for the return. Indeed the lift and
the induced map on $M$ are generically
finite and separable. Use rational frames
from $Y$.

At general $(y,w)$ the distinct planes form
a finite set of fixed cardinality. For every
$n$ its image under the invertible vertical
differential of $f^n$ is the entire set at
the image point, by this cardinality. The
differential is independent of $w$. Replacing
$w$ by any translate by $d^n$-th roots of
unity leaves the image point unchanged,
where $d$ now denotes the return weight.
Thus the unordered set is independent of $w$,
by density of these translations in the torus.
Formally use the rational map to the symmetric
power of the Grassmannian. Its coordinate
functions are invariant by the indicated
translations and therefore belong to $K$.

The plane at the generic point of $E$ thus
has coefficients algebraic over $K$.
Let $K'$ be the relative algebraic closure
of $K$ in $E$. It is finite over $K$ and
preserved by the lift. The plane defines
a space of $K_0$-derivations on $K'$,
using separability. Let $I$ be the subfield
annihilated by these derivations. It contains
$K_0$ and is preserved by the pullback, by
the differential identity for the planes.
The independence of the $b$ derivations
gives $\operatorname{trdeg}_I K'\ge b$.

Extend the derivations by zero on $w$, then
uniquely to $E$. On $K'(w)$ the common
constants are $I(w)$. Indeed use a reduced
fraction with one denominator coefficient
normalized to one. Differentiation shows
that the derivative of the denominator is
a multiple of it, hence zero by the degrees
and normalization. All numerator coefficients
are constants as well. In the finite extension
the constants are algebraic over $I(w)$,
by differentiating monic minimal polynomials.
They contain $M$ by the definition of the
plane. We obtain $\operatorname{trdeg}_I K'
\le b$, hence equality. Normalizing $Y$
in $K'$ gives a finite equivariant cover
by integral closure, and $I$ contradicts
the original hypothesis.
\end{proof}

\begin{prop}\label{prop:lineMori}
After a return, polarized birational changes
of $Y,Z$ and generically finite equivariant
comparisons on the completed lines, one can
take $Y\to Z$ to be a Mori fiber space.
The bundles are then all pulled back from
$Z$, with their specified power maps, with
at most one exception. In the exceptional
case the last bundle is relatively anti-ample
and no prime on $Y$ dominating $Z$ is totally
invariant under any return.
\end{prop}

\begin{proof}
First take the normalized graph of the
projection and pull back the lines. The
hypotheses on the fields and on $H_f$ are
unchanged. For the latter use the strict
transforms at nonexceptional primes and
the vanishing of the residual coefficients
at the exceptional ones as in Section~\ref{sec:branchab}.
Apply Theorem~\ref{thm:kltmodel} and take a projective small
$\QQ$-factorialization carrying a lift of a return
\cite[Theorem~1.2]{MYY}, \cite[Theorem~A1.1]{CZ}.
The lift is quasi-polarized by pullback, hence polarized by
\cite[Proposition~1.1]{MZpolar}. The resulting $Y$ is
$\QQ$-factorial klt since the transform of the klt pair
under a small modification is crepant, and we may remove
the effective boundary. Pull back the bundles again.
We still have a morphism to $Z$.
There is a horizontal ramification prime,
since at a horizontal residual
prime $D$ either $e_f(D)>1$ or $b_f(D)>1$, and in the
latter case some edge on an inverse path is ramified. For the
ample polarization $L$ and the class of
a general fiber $Y_t$ we thus have
\[
       (1-d) K_Y\cdot L^{a-1}\cdot Y_t
                   = R_f\cdot L^{a-1}\cdot Y_t>0 .
\]
Indeed the $L$-degree in the general fiber
is multiplied by $d$ under pullback of a
divisor, by the degree $d^a$ on fibers.
In particular $K_Y$ is not pseudo-effective
over $Z$.

Use a relative minimal model program with
scaling ending in a Mori fiber space over
$Z$, by \cite[Corollary~1.3.2]{BCHM}. This
finite program is equivariant for an iterate
by \cite[Theorem~1.1(2)]{MZsemi}. Indeed
for a relative ray with contraction $h$,
any divisor $D$ killing the ray has
$\epsilon A\pm D$ relatively ample for $h$
for every rational $\epsilon>0$ and ample
$A$. Adding a large pullback of an ample
divisor of the projective target makes
these ample. Letting $\epsilon$ tend to
zero shows that $D$ kills the absolute
face cut out by this pullback. Thus the
ray is extremal also in the absolute cone.
The contractions and flips are those of
these rays. All induced maps are polarized
of the indicated weight by
\cite[Theorem~1.3]{MZpolar}. The target of
the last contraction is birational to $Z$,
since its function field is intermediate,
it has smaller dimension than $Y$, and
$k(Z)$ is relatively algebraically closed.
Use this target as $Z$ from now on.

Carry each line forward as a Weil divisor
class by strict transform or pushforward,
taking a multiple to make it Cartier.
In rational frames the isomorphism giving
the power map is an identity of divisors
up to a specified rational function. This
identity pushes forward with the same
function. For a divisorial contraction
the generic points of the target divisors
and of their inverse primes are in the
isomorphism open, since the endomorphisms
are finite. A flip is an isomorphism in
codimension one. Hence the bundle changes
keep the rational power maps, taking powers
of the vectors with the Cartier multiples.
All completed products so obtained are
polarized. Add a sufficiently ample pullback
of the polarization of the base to the
sum of the tautological classes, which
are themselves multiplied by $d$.
The horizontal residual hypothesis continues
to hold by the graph argument above.

For a relatively numerically trivial line
bundle $N$, a multiple comes from $Z$.
In fact the relative base point free
theorem \cite[Theorem~3.3]{KM98} applies
since $-K_Y$ is relatively ample. The
resulting morphism over $Z$ contracts
every curve on each fiber, so it factors
through $Z$ by connected fibers and
normality. The power isomorphism descends
also, by $\pi_*\mathcal O_Y=\mathcal O_Z$.

Since $\rho(Y/Z)=1$, the image of the homomorphism
\[
  \ZZ^l\longrightarrow N^1(Y/Z)_\QQ,\qquad
  u\longmapsto\Big[\bigotimes_{i=1}^l N_i^{u_i}\Big]
\]
is either zero or infinite cyclic. Its kernel is saturated.
Extend a basis of the kernel to an integral basis of $\ZZ^l$
and use the corresponding monomials as the new torus
coordinates. The preceding argument applies to every bundle
from the kernel. Invert the
last vector if necessary to make its bundle
relatively anti-ample when its class is
nonzero. If a horizontal prime $E$ is totally
invariant under some return, take that
return. Its class is relatively positive
by intersection on a general fiber and
$f^*E=dE$ by the same degree comparison.
A Cartier multiple has the power map
preserving its canonical section in the
sense that this section at $fy$ is the image
of the $d$th tensor power of the section at $y$. Tensor a power of
the last line by the multiple of $E$ that
cancels its relative class, multiplying
its vector by this section. This gives
a generically finite equivariant comparison
and allows descent of the last bundle as
well. All the comparisons are defined on
dense opens, and their normalized graphs
are polarized by the product polarizations.
\end{proof}

\proofpart{Vertical jets and normal coordinates}

\section{Rigidity of vertical jets}
Let $\pi:Y\dashrightarrow Z$ be a factor as in conditions
(i) and (ii) of Section~\ref{sec:induction}. A nonzero
coefficient of $H_f$ gives two inverse paths to the same
divisor with different ramification indices. Comparing their
jets will rule out invariant geometric structures along the
fibers. We first have to pass from a holomorphic section on
one box to a rational section on $Y$.

\subsection{Analytic continuation of a section in vertical frames}
\label{sec:jetgroup}
We use the notation of Section~\ref{sec:primitiveflat} for
$m=\dim Y$, the equilibrium probability $\mu$, its support $J$
and the finite projection $p:Y\to\PP^m$. We take frames on the
smooth submersion locus of $\pi$.
\begin{theorem}\label{intro:jetgroup}
Let $f:Y\to Y$ be polarized on a normal complex
projective variety, and $\pi:Y\dashrightarrow Z$
a rational factor with geometrically integral
generic fiber of dimension $a>0$, allowing a point
as base. Suppose some prime of $H_f$ dominates
$Z$. On every normal finite equivariant cover of
every return suppose there is no invariant field
between $\CC(Z)$ and the function field of the
cover of transcendence degree strictly between
$\dim Z$ and $\dim Y$.

For $r\ge1$ let $G_r$ be the group of invertible
$r$-jets at $0$ of coordinate changes fixing $0$
in $\CC^a$. A frame of order $r$ at $y$ is the
$r$-jet of a local isomorphism from $(\CC^a,0)$
to the fiber germ at $y$.
Let $V$ be a finite-dimensional algebraic representation of
$G_r$. On a coordinate box meeting $J$, consider a holomorphic
section of the associated $\PP(V)$-bundle. Suppose every
unramified branch of an iterate between points of $J$ in the
box preserves the section as a germ. Then the section has a
constant value in every frame, and that value is fixed by
$G_r$.
\end{theorem}

The vertical jet is taken with the base coordinates fixed.
It acts on frames by composition on the left. For a rational
factor we use a branch only where the maps in the diagram are
defined and the vertical jet is invertible. It suffices that the
identity hold almost everywhere on each unramified return to
the box. On a connected branch domain meeting $J$ the failure
of a holomorphic identity would confine its equality set to a
proper analytic subset, which has $\mu$-measure zero.

\begin{lemma}\label{lem:reltransport}
The section in Theorem~\ref{intro:jetgroup} extends
to a rational section invariant by a return.
\end{lemma}
\begin{proof}
\heading{Continuation to ordinary points}
Choose a ball $V_0$ inside the box meeting $J$ and a compact
$K\subset V_0$ of positive measure. Use Lemma~\ref{lem:arcs}
with $\epsilon$ small enough that both lifts stay in $V_0$.
Take rational frames on
a dense open, using relative \'etale coordinates
with the value at the point subtracted. Transport
by the matrix of the induced rational map on
vertical jets, followed by the representation.
The formulas are rational because the coefficients
of a truncated inverse are polynomial in the
Taylor coefficients and the inverse of the
Jacobian determinant. Use meromorphic projective
coordinates for the resulting germs. On the arcs
in this construction one can avoid the images
of the exceptional loci of the chosen charts.

For a sheet $\sigma$ of $f^n$ with values in $V_0$,
transport the section from $\sigma w$ to $w$ using
this jet. The germ at the starting center is
the original one, since the unramified inverse
points of a point of $J$ also belong to $J$ by
balance. The common inverse sheet gives independence
of continuation by uniqueness along each arc.
These are consistent ambient germs. For a
small change of an ordinary endpoint the
chain of inverse charts still works along
nearby arcs on the varying curves. Indeed
the curves form a smooth proper family
near each good line, with the center fixed
and with the endpoints varying locally.
Within the chain one can perturb the paths
to avoid all the countably many forbidden
points on each good curve. Use short paths
on the local $p$-chart to recover the initial
germs near a center. For $m>1$ the omitted directions at
$p(y_*)$ sweep out at most countably many proper algebraic
cones in $\PP^m$. Choose a second center whose projection
lies outside their union. Every hypersurface cone for this
second choice contains its vertex, so the common
omissions lift to sets of codimension at
least two. The same argument gives agreement
on overlaps by density. In dimension one
use arcs on the one curve directly.

\heading{Continuation across a branch divisor}
Use the projective coordinate ratios in a rational frame.
If an omitted prime $E$ is not totally invariant under any
return, Lemma~\ref{lem:branchminimum} gives infinitely many
inverse primes. We can choose one outside all forward branch
divisors, as required by Lemma~\ref{lem:arcs}(2). Indeed among
these infinitely
many inverse primes just finitely many are
in forward orbits of ramification primes.
In each such orbit we need consider only
the path to the first visit to $E$ and any
cycle then formed. Thus the ratios have
meromorphic continuations in root coordinates
at general points of $E$. This holds off a
countable union of proper algebraic subsets
of $E$, since the exceptional cones at a
general center contain no $p(E)$ as a
component. On the punctured root chart
these continuations agree with the preceding
ratios where both are defined. Indeed one
can connect the open sets of definition
away from the countable analytic omissions,
by perturbing paths. Thus they descend
meromorphically to the ordinary chart by
invariance under the roots of unity.

This treats any extra omitted prime not among forward
branch divisors as well, by using the path of length zero.
Even if a frame degenerates along the prime, both the
matrix and its inverse are meromorphic there.

\heading{Removal of the exceptional sets}
Suppose a meromorphic function is defined off a relatively
closed set in a ball contained in a countable
union of algebraic sets of codimension at least
two. Through a missing point take a general
coordinate disc meeting none of these sets
except at the center. One can use linear
coordinates from a local \'etale algebraic
chart. The projections of the excluded sets
to the parameter space of parallel discs
have measure zero.

Choose the disc so that the function is
holomorphic near some point of it, then
choose a circle around its center avoiding
poles and indeterminacies. In a product of
a thin annulus about the circle and a small
transverse ball the function is holomorphic.
For almost all parameters the functions on
the annulus extend meromorphically to the
disc. The same conclusion on the product
holds even if this happens just for a set
of parameters of positive measure. Here is
a proof. The requirement that a polynomial
of degree at most $N$ in the disc variable,
not identically zero, clears the negative
Laurent coefficients is the vanishing of
all full minors of a matrix with $N+1$
columns, holomorphic in the parameters.
Some fixed $N$ works on a set of positive
measure, so all those minors vanish
identically. A nonzero kernel vector over
the meromorphic function field, after
clearing finitely many denominators, gives
a holomorphic polynomial multiplier locally.
The nonnegative Laurent terms of the product
extend holomorphically to the disc by Cauchy's
formula. Dividing proves the assertion.
The same argument propagates meromorphic
extension across a connected smooth divisor
from any nonempty open piece of it, by taking
the transverse discs to that divisor.

We have meromorphic coordinates on $Y_{\rm reg}$ outside
the primes totally invariant under returns. They agree
with the original section and are invariant under a return.
Indeed an unramified return
between points of $J$ in the original ball
exists by recurrence outside the exceptional
sets. The identity of meromorphic sections
on the ball extends wherever both sides are
defined. The omitted primes are a finite list
by Lemma~\ref{lem:branchminimum}.

\heading{Extension at a totally invariant prime}
Take a return preserving the section
and having $E$ totally invariant. At a smooth
point of $E$ in the smooth locus of $Y$
which is periodic and repelling on $E$,
take a further return $F$ fixing the point.
We may avoid the other omitted divisors.
The count below supplies such points.
Use local coordinates $(x,z)$ in which
$E=(x=0)$ and
\[
                  F(x,z)=(x^q a(x,z),G(x,z)),
       \qquad a(0,0)\ne0,\qquad q>1 .
\]

Here $q$ is the weight of $F$ by taking
degrees in $F^*E=qE$ at divisorial points.
The derivative $D_z G(0,0)$ has contracting
inverse in a suitable norm. Shrink so that
$F$ is unramified off $E$ in the chart, by
its displayed form and that invertibility.

In rational frames the representing matrix $M$ of
the vertical jet of $F$, after scalar multiplication,
can be taken holomorphic in the box and invertible off
$E$. To see this, for the return preserving $E$ avoid
the other divisorial zeros and poles of the matrix and
its inverse, at every point in the orbit of the selected
periodic point. At such a point both matrices are
meromorphic with poles supported on $E$. The same holds
for the composition giving $F$, since $E$ is totally
invariant. Multiply the resulting matrix by a power of $x$.

To justify the choice of periodic point, write $q_0$ for the
weight of the return preserving $E$. On the normalization of
$E$, of dimension $s>0$, Lemma~\ref{lem:returns} gives at least
$c q_0^{ns}$ distinct repelling fixed points of its $n$th
power along a subsequence. Each contracting inverse branch
has a fixed point in its own image. On a fixed proper closed
set there are only $O(q_0^{n(s-1)})$
fixed points of the $n$th power. Intersect its
restricted graph with the diagonal by B\'ezout,
using the sum of the two polarizations. The
fixed locus is finite by polarization. Thus
at most $O(n q_0^{n(s-1)})$ of the fixed points visit the
excluded set, since the map permutes the fixed points of its
$n$th power. Include the complement of the isomorphism locus
of the normalization among the exclusions. If $s=0$, the
prime itself is a fixed point.

In the rational frame let $h$ be a reduced
holomorphic vector representing the projective
coordinates on the punctured product
$0<|x|<R$, $\|z\|<R'$. Such a vector exists.
Clear the poles of the meromorphic ratios by
the maximum polar divisor, which is principal
since this product is Stein and has zero
second integral cohomology. The vector has
no common divisorial zeros. Invariance gives
\begin{equation}\label{eq:puncstation}
       h(F(x,z))=u(x,z)\,M(x,z)h(x,z)
\end{equation}
wherever source and target are in the punctured
chart. The meromorphic scalar $u$ has neither
zeros nor poles there, since the matrix
is invertible and both vectors are reduced.

Solve near the fixed point
\[
  F(S(w,z))=(w^q,z),\qquad
                S(w,z)=(w\exp b(w,z),\,g(w,z))
\]
by choosing a root of the unit and using the
inverse function theorem. On a small closed
product $|w|\le r_0$, $\|z\|\le R_0$,
$g$ takes values in the interior of the
$z$-ball, by the contraction at $w=0$ and
a choice of $r_0$ after $R_0$. Take both
this product and its image strictly inside
the original chart. Choose $B$ with
$B/q+\sup|b|\le B$. For $0<r<1$ sufficiently
small that $r e^{B/q}<r_0$ set
\[
  S_0(w,z)=(w,z),\qquad
  S_n(w,z)=(w\exp b_n(w,z),g_n(w,z)),
  \qquad |w|\le r,\quad \|z\|\le R_0 .
\]

Use $b_0=0$, $g_0=z$ and define successively
\[
 S_{n+1}(w,z)=S\big(w\exp(b_n(w^q,z)/q),g_n(w^q,z)\big).
\]
Then $|b_n|\le B$, and
\[
              F(S_{n+1}(w,z))=S_n(w^q,z),
       \qquad F^n(S_n(w,z))=(w^{q^n},z).
\]

Write $M_\rho$ for circular mean in $w$ at
radius $\rho$. For $j\ge1$ the means
\[
                    M_\rho \log|u(S_j(w,z))|
\]
are affine functions of $\log\rho$ since
the functions inside the log are holomorphic
units on the punctured disc. At two fixed
radii strictly between zero and $r$ these
means are bounded uniformly in $j,z$.
Indeed at each radius the pairs
$(S_j(w,z),F S_j(w,z))$ lie in a fixed
compact subset of the pair of punctured
charts, since both first coordinates are
bounded away from zero by the bound on $b_i$.
Thus the means in question are bounded in
absolute value by $C(1+|\log\rho|)$.

Iterate \eqref{eq:puncstation}, starting
at $S_n(w,z)$ with $w$ on a circle of
fixed radius $\rho_0\in(0,r)$. The starting
vector has bounded norm there. The representing
matrices are bounded above, and for step $i$
the scalar mean is taken at radius $\rho_0^{q^i}$
with index $n-i$. Consequently
\begin{equation}\label{eq:puncgrowth}
          M_{\rho_0^{q^n}}\log\|h(w,z)\|
                \le C'+C'n+C'\sum_{i=0}^{n-1}q^i
                \le C''q^n.
\end{equation}
Convexity in the logarithmic radius gives
the upper bound $O(1+|\log\rho|)$ at all
smaller radii.

For general $z$ fix a component $h_i$ not identically zero
on the disc. Its mean $M_\rho\log|h_i|$ has the upper bound
of \eqref{eq:puncgrowth} at the indicated radii and an affine
lower bound in $\log\rho$ by convexity. The slopes are
therefore bounded near zero. By Jensen's formula on annuli,
each zero increases the slope by its multiplicity, so there
are only finitely many zeros near zero. On a smaller punctured
disc the ratios are holomorphic, and
\[
 \log^+ |h_j/h_i|\le \log\|h\|-\log|h_i|
\]
bounds their circular means by $O(1+|\log\rho|)$.
The submean inequality on discs of radius
$|w|/2$ centered at $w$ gives the same
pointwise bound for the positive logarithm,
by integrating the circle bounds over the
surrounding annulus. Thus the ratios are
meromorphic at zero. The Laurent argument
above extends the ratios in the product,
then along the whole smooth open of $E$ away
from the other omitted primes. This open
is connected by irreducibility.

Finally fill the intersections and singular
sets of these primes in $Y_{\rm reg}$ by the
codimension two argument. Meromorphic
functions extend across the singular set
of the normal variety, equivalently one
takes the closure of each graph in
$Y\times\PP^1$ by Remmert--Stein, since
the omitted product has dimension at most
$m-1$. The ratios are rational by Chow's
theorem.
Thus the section is rational and invariant by a return.
\end{proof}

\subsection{The group of vertical jets}\label{sec:jetfull}

Keep the hypotheses of Theorem~\ref{intro:jetgroup}.
\subsubsection{Vertical foliations}

Put $a=\dim Y-\dim Z>0$, $m=\dim Y$, and let $L$ be a very ample polarization
on $Y$. Fix a horizontal prime of $H_f$.
Its inverse primes are horizontal too,
as the map on the base field is finite. There
are infinitely many, because a prime with
finite inverse orbit has residual coefficient
zero. Among the ramification divisors of the
iterates there are therefore infinitely many
horizontal primes. Indeed a positive residual
coefficient at $A$ implies either $e_f(A)>1$
or $b_f(A)>1$. In the latter case all but
finitely many inverse sources give ramified
paths. These facts persist under passing to
returns, by the iterate invariance of $b_f$
and additivity of the residual divisor with
pullbacks.

We need a relative form of the Darboux--Jouanolou argument
for invariant hypersurfaces (see \cite{CMS} for Pfaff systems).
For a rational distribution $\mathcal E$ write $K$ for its
field of rational first integrals, the functions annihilated
by all rational sections of $\mathcal E$. A prime is horizontal
over $K$ if its order is trivial on $K^*$. The argument applies
also to the horizontal distributions in
Section~\ref{sec:horizontalfield}.

\begin{lemma}\label{lem:tangentprimes}
Only finitely many primes tangent to $\mathcal E$ are horizontal
over $K$. If $\mathcal E$ is invariant by a return and is tangent
to all but finitely many horizontal ramification primes of
iterates over $Z$, then each component of $H_f$ horizontal over
$Z$ is vertical over $K$.
\end{lemma}
\begin{proof}
Pass to a resolution, taking strict transforms and the saturated
transform of $\mathcal E$. From an infinite set of tangent primes
horizontal over $K$ one obtains infinitely many closed rational
one-forms with independent residue divisors supported on those
primes. Indeed the map from their free abelian group to integral
second cohomology has kernel of infinite rank. For a divisor
in the kernel its line bundle lies in $\operatorname{Pic}^0$.
In unitary flat frames the logarithmic differentials of the
rational section glue to the required form.

Restriction to $\mathcal E$ is regular in codimension one by
tangency, hence takes values in the finite-dimensional space of
global sections of the dual. Its kernel on the complex span of
the forms is infinite-dimensional. Choose $\omega_1,\ldots,\omega_b$
in this kernel forming a basis of its span over the function
field. For any other element $\omega=\sum_i a_i\omega_i$ of
the kernel and any rational section $v$ of $\mathcal E$,
\[
                      0=\iota_v d\omega=\sum_i v(a_i)\omega_i .
\]
Thus $a_i\in K$. Horizontal poles can occur only among the
poles of this finite basis, contradicting independence of
residues. No bracket condition on $\mathcal E$ was used.

For the second assertion take a return preserving $\mathcal E$.
Its pullback preserves $K$, which is finite over its image.
If a component of $H_f$ were horizontal over both fields,
it would still occur for this return by \eqref{eq:reschain}.
All its inverse primes under the return would remain horizontal
over both fields. Infinitely many of them ramify for some iterate
by the preceding argument. This contradicts the first assertion.
\end{proof}

\begin{lemma}\label{lem:relnofo}
There is no singular algebraic foliation on $Y$ invariant
by a return and tangent to the general fibers of $\pi$,
of rank strictly between $0$ and $a$.
\end{lemma}
\begin{proof}
Suppose such a saturated foliation $\mathcal F\subset T_Y$ is invariant by a return,
again denoted by $f$, of weight again written
$d$. The field of rational first integrals of
$\mathcal F$ contains $\CC(Z)$, is invariant
under pullback and has transcendence degree
less than $m$. Thus it equals $\CC(Z)$ by the
field hypothesis and relative algebraic
closedness. This also holds for any nonzero
invariant subfoliation tangent to these fibers.

Use slopes for $L^{m-1}$. Under finite pullback by $f$
the $L$-degree of a sheaf, calculated at the divisorial
points, is multiplied by $d$ by the projection formula.
The map
$\mathcal F\to f^*\mathcal F$ off codimension
two gives $\deg\mathcal F\ge0$ by determinants.
Let $Q$ be the last Harder--Narasimhan quotient, of slope
$b$. The composite $\mathcal F\to f^*\mathcal F\to f^*Q$
is generically surjective. Its image has slope at least $b$
as a torsion-free quotient of $\mathcal F$, and at most $db$
as a full-rank subsheaf of $f^*Q$. Hence $b\ge0$. If
$\deg\mathcal F>0$, the positive part of the filtration is
nonzero and has positive minimum slope. It is preserved by
the differential, since the remaining quotient, if present,
is semistable of slope zero also after pullback.
For this use of semistability one can take
the finite normal Galois closure over the
target and use the pulled back ample
polarization. A destabilizing subsheaf on the
source would give one there by pullback and
saturation. The maximal destabilizing
subsheaf upstairs is invariant by uniqueness,
so its generic vector subspace descends by
Galois descent. Saturate on the target.
Pullback is saturated at the divisorial
points, since the quotient is free there.
The slope inequality therefore descends by
the degree formula, a contradiction.

On a resolution $\tau:\widetilde
Y\to Y$ take the saturated transforms of the
foliations or distributions in the tangent
bundle. Slopes of these and of their saturated
subobjects and torsion free quotients for
$(\tau^*L)^{m-1}$ agree with the corresponding
slopes downstairs. Indeed saturation of a
generic subspace agrees off the exceptional
set and exceptional divisors have degree zero.
This is a movable curve class. The bracket
of the positive part modulo that part takes
values in the remaining quotient and vanishes
by \cite[Theorem~2.9]{CampPaun}, as the
minimum slope of the tensor square of the
positive part is positive.
By \cite[Theorem~1.1]{CampPaun} this invariant
subfoliation has algebraic leaves. Their
closures vary in a family of dimension at
least $m-\operatorname{rank}\mathcal F>\dim Z$,
giving strictly more rational first integrals
than allowed.

Suppose $\deg\mathcal F=0$. The determinant
of the differential on $\mathcal F$ has no
divisor of zeros, also for all iterates.
Thus $\mathcal F$ is tangent to the infinitely
many horizontal ramification primes. At a ramification
prime of any iterate the foliation is tangent to the image
divisor there, since the differential maps into its tangent
space and is onto the foliation. It is tangent also to the
source prime. In local coordinates $x=t^e$ the normal component
of the field downstairs is divisible by $x$, so every field
upstairs has normal component divisible by $t$. The pushforward
along the map is a holomorphic combination of the target frame
pulled back, and its normal component is $e t^{e-1}v(t)$.

Lemma~\ref{lem:tangentprimes} now makes every horizontal
component of $H_f$ vertical over the field of first integrals.
That field is $\CC(Z)$, a contradiction.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:jetgroup}]
By Lemma~\ref{lem:reltransport} we have a rational section
invariant under the jets of a return. Denote this return
again by $f$.
On a dense open the values in the chosen frame
are in one $G_r$-orbit. In fact almost every
orbit for the equilibrium measure is Zariski
dense and misses all the exceptional algebraic
sets at every time, by mixing as in
Section~\ref{sec:primitiveflat}. The preimage
of the orbit of the initial value is constructible
and contains this dense orbit. Fix such a value
and let $G\subset G_r$ denote its stabilizer.

Frames giving this value form a $G$-torsor
over the open, and admit local holomorphic
sections since the orbit map is a submersion.
Call such frames adapted. The jets of $f$
take adapted frames to adapted frames wherever
defined and invertible on this open. Write
$G_1'$ for the image of $G$ in
$\operatorname{GL}(V)$, $V=\CC^a$. It is a
closed algebraic subgroup, since the image is
a constructible subgroup.

\subsubsection{A projection in the Lie algebra}
Let $A$ be a horizontal prime of positive
residual coefficient, $E=fA$. Then
\[
                     b_f(E)< e_f(A)b_f(A)<\infty.
\]
Both integers occur as indices of inverse
paths to $E$ beginning outside all forward
branch divisors. For the first choose an
index-minimizing path after discarding the
finitely many forward branch primes in the
inverse orbit, as well as the exceptional
sources in \eqref{eq:branchminimum}. For
the second do this at $A$ and append the
step to $E$. Write $e_1<e_2$ for the two
indices. Both paths may be taken to start
on horizontal primes and away from any
prescribed finite list of primes.
Take their sources meeting the open of adapted frames. Near a general point of the
target prime use coordinates $(u,w,z)$, with
$z$ on the base and the prime given by $u=0$.
In compatible coordinates at the two sources
the two forward maps are
\[
                   (s_i,w,z)\longmapsto (s_i^{e_i},w,z).
\]
Indeed pull back $w$ and the base coordinates,
which are unramified in the base directions at
general points of the horizontal primes. Take
an $e_i$th root of a unit in the remaining
coordinate. The coordinate $z$ on each source
thus uses the corresponding iterate on the base.

For each local determination of the transition
from source two to source one, it is the map
\[
                 h(s,w)=(s^\lambda,w),\qquad
                         \lambda=e_2/e_1>1
\]
on the vertical coordinates. Its jet, expressed
in any two holomorphic adapted frames at the
sources, belongs to $G$ off the ramification
locus. The two iterates give the same image of
the rational section at a general target, and
the membership extends by closedness. Fix $w,z$
general and let $s$ tend to zero on a sector.

If $B_i$ is the linear part of the frame on
source $i$, then
\[
     M(s)=B_1(s^\lambda)^{-1}
                  \operatorname{diag}(\lambda s^{\lambda-1},1,\ldots,1)
                                 B_2(s)\in G_1'.
\]
Consequently its Lie algebra contains
\begin{equation}\label{eq:rankonejet}
      \lim_{s\to0} M(s)^{-1}s M'(s)
       =(\lambda-1)B_2(0)^{-1}
                  \operatorname{diag}(1,0,\ldots,0) B_2(0).
\end{equation}
The contribution from differentiating the
first matrix is $O(|s|^\lambda |s|^{1-\lambda})$,
and the last matrix contributes $O(|s|)$.
In particular the Lie algebra contains a
rank one projection. This argument works for
\emph{any} rational projective tensor data
preserved by a return, including finite lists
of subspaces and maps. For lists one takes
the simultaneous stabilizer and adapted frames,
using the same argument with a product of
parameter spaces and its locally closed orbit. For a
linear map $B$ on graded pieces we record $[B:1]$ in
the projectivization of the space of maps plus the
trivial line. The stabilizer then preserves the map
itself, including its scalar.

\subsubsection{The connected linear group}

We claim $(G_1')^\circ$ acts irreducibly.
Suppose there is a nonzero proper stable
subspace. Its $G_1'$-orbit is finite. The
corresponding finite collection of subspaces
of the vertical tangent bundle is algebraic
and invariant as a collection. Indeed it is
the image of the adapted frames applied to
the chosen finite list. Take a periodic
component of this finite collection and
normalize $Y$ in its field. The resulting
finite cover carries a polarized lift of a
return, since the map on subspaces is bijective
over general points and the lift extends by
integral closure. On it we have a proper
nonzero invariant rational vertical distribution
$\mathcal E$.

Take as base field on the cover the relative
algebraic closure of $\CC(Z)$, using its
polarized model. The horizontal residual
hypothesis persists by Lemma~\ref{lem:finitecore},
since verticality is unchanged by algebraic
extension of the base field. Relative primitivity
still holds on the cover, so we may use
Lemma~\ref{lem:relnofo} on this cover. In
particular $\mathcal E$ generates the entire
vertical tangent bundle by brackets on a dense
open. Its Lie closure is an invariant rational
foliation.

Use the filtration
\[
    E_1=\mathcal E,\qquad
    E_{i+1}=E_i+[\mathcal E,E_i]
\]
at general points. The bracket maps
$E_1\otimes(E_i/E_{i-1})\to E_{i+1}/E_i$
are well defined and surjective, with $E_0=0$.
The flag and these tensors are preserved by
the linear differential on the cover, since
brackets commute with local isomorphisms.
Apply \eqref{eq:rankonejet} on the cover to
the stabilizer of these data. A rank one
projection there is semisimple with a single
weight one and the remaining weights zero.
Its action on the associated graded is generated
by its action on $E_1$ by the surjective maps.
Thus the weight one must occur on $E_1$.
Consequently the weight one line is in the
kernel of the first bracket pairing in the
sense that it brackets trivially with all of
$E_1$ modulo $E_1$.

The kernel of this pairing is a nonzero
invariant distribution contained in $\mathcal E$.
It is integrable. Its local sections $v$ are
exactly the sections of $\mathcal E$ such that
$[v,\mathcal E]\subset\mathcal E$, which are
closed under bracket by Jacobi. This contradicts
Lemma~\ref{lem:relnofo}, proving the claim.

Write the projection of \eqref{eq:rankonejet}
after rescaling as $P=v\alpha$, $\alpha(v)=1$.
For $g$ in an open of $(G_1')^\circ$ we have
$\alpha(gv)\alpha(g^{-1}v)\ne0$. The Lie
algebra contains $gPg^{-1}$ and hence its two
off-diagonal blocks for $P$ separately, by
taking polynomials in $\operatorname{ad}P$.
Adjoining multiples of $P$, we obtain
\[
                    (gv)\alpha,\qquad v(\alpha g^{-1}).
\]
By irreducibility on the space and its dual
these span all columns and rows of these types.
Their brackets, together with $P$, span
$\operatorname{End}(V)$. Therefore
$G_1'=\operatorname{GL}(V)$.

\subsubsection{Nonlinear terms}

Lift the Euler field $\sum_i x_i\partial_i$
to the Lie algebra of $G$, using smoothness
of the surjection onto the linear group in
characteristic zero. Conjugate by a jet tangent
to the identity so that the lift is the Euler
field. This is done successively in degrees
$j=2,\ldots,r$ since its bracket on homogeneous
fields of degree $j$ acts up to sign by $j-1$.
Use the corresponding constant change of adapted
frames. The Lie algebra is now graded by degree
and contains all linear fields, so the group
contains the linear group.

Suppose $r\ge2$. For a jet $b$ write
$Q(b)=(Db)^{-1}D^2 b$ at its origin.
The $Q(b)$ for $b\in G$ lie in the degree
two part of the Lie algebra, identifying a
quadratic field with its Hessian. Indeed
remove the linear factor and conjugate the
remaining jet by scalar changes, obtaining
a curve through the identity with just that
quadratic field as its first derivative.

In the two adapted frames of the transition
$h$, the tensor $Q$ of the resulting jet is,
up to linear change by $B_2$, of the form
\begin{equation}\label{eq:quadraticjet}
             Q(h)+R+D^{-1}S(D\,\cdot,D\,\cdot),
                \quad D=\operatorname{diag}(\lambda
                           s^{\lambda-1},1,\dots,1)
\end{equation}
with $R,S$ bounded bilinear maps. This follows
by differentiating the composition of the
second frame, $h$ and the inverse of the first
frame twice. For the tensor $U$ in
\eqref{eq:quadraticjet},
\[
           U^1_{11}=(\lambda-1)/s+O(1),\qquad
           U^i_{1i}=O(1)\quad(i>1).
\]
The trace is therefore nonzero. If $a>1$,
this tensor also fails the identity
$U^1_{11}=2U^2_{12}$ of tensors of the form
$U(v,w)=\alpha(v)w+\alpha(w)v$.

We include the linear algebra showing that
these properties generate every quadratic
field. For $a=1$ this is immediate. For
$a>1$ the degree two subspace is invariant
under linear changes. If a quadratic field
$B$ always takes values parallel to the
argument, $B(x)=\ell(x)x$ for a linear form,
by divisibility of each component. Thus in
some basis a field in the subspace has a
nonzero coefficient at $x_1^2\partial_2$.

Taking the corresponding weight for the
diagonal torus isolates this monomial.
Its conjugates $\ell(x)^2 v$ with $\ell(v)=0$
span the trace kernel. Indeed a linear form
on the space of fields annihilating them
gives, on testing $\ell(x)^2 v$, a quadratic
map of $\ell$ to a covector parallel to
$\ell$. These maps have dimension $a$ by
the same divisibility argument, and testing
on squares is injective by polarization.
The trace kernel thus has precisely the
claimed span. The nonzero trace supplies
the remaining quotient since the dual
representation is irreducible.

For $a>1$ the quadratic fields generate all
higher homogeneous fields, up to the truncation.
Take a monomial $x^\alpha\partial_i$
of degree at least three. The bracket of
$x_j^2\partial_j$ with
$x^{\alpha-e_j}\partial_i$, for $\alpha_j>0$,
has coefficient $\alpha_j-1-2\delta_{ij}$
on this monomial and no other term. It remains
to treat $\alpha_i=0$ or $3$ with all other
exponents at most one. If $\alpha_i=0$, take
two occurring indices $j,l$ and bracket
$x_jx_l\partial_j$ with $x^{\alpha-e_l}\partial_i$.
If $\alpha_i=3$ and another index $j$ occurs,
use $x_ix_j\partial_i$ and $x^{\alpha-e_j}\partial_i$.
Finally for $j\ne i$,
\[
 [x_i^2\partial_j,x_ix_j\partial_i]
       =x_i^3\partial_i-2x_i^2x_j\partial_j,
\]
and the last term has already been obtained.
This proves the induction.

For $a=1$ and $r\ge3$ use the Schwarzian
\[
       \mathcal S b=b'''/b'-\tfrac32(b''/b')^2 .
\]
Its composition rule is
$\mathcal S(bc)=(\mathcal S b\circ c)(c')^2+
\mathcal S c$. For the transition $h$ its
value is $(1-\lambda^2)/(2s^2)$. In adapted
coordinates this is multiplied by the square
of a unit and changed by a bounded term, since
$h'$ stays bounded. Thus some element of
$G$ has nonzero Schwarzian. Remove the
linear and quadratic terms using the linear
group and the flow of $x^2\partial_x$, which
are fractional linear and have zero Schwarzian.
The remaining jet has a nonzero cubic term,
so the graded Lie algebra contains
$x^3\partial_x$ by scalar conjugation, taking
the first nonzero coefficient of the curve
at the identity. Brackets with $x^2\partial_x$
give every higher degree. We have proved
$G=G_r$ in all cases by connectedness of $G_r$.
The original projective value is fixed by
$G_r$ and hence constant in every frame. This
proves the theorem.
\end{proof}

\section{Normal coordinates and conditional probabilities}
\subsection{Holomorphic charts along inverse paths}
\label{sec:pastflag}

The normal coordinates depend on a choice of inverse orbit.
At one point different inverse orbits can therefore give
different coordinates. We will need to compare them both at a
fixed point and along a fixed inverse orbit as the point varies.
For this purpose we give the construction of the normal form,
following Berteloot, Dupont and Molino \cite{BDM}, and keep
track of the changes of chart on a normal variety.

Let $X$ be a normal complex projective variety of dimension
$m$ with polarized endomorphism $f$ of weight $d$. Work on
the natural extension of $(X,f,\mu)$,
writing $a=(x_j)_{j\in\mathbb Z}$, $f x_j=x_{j+1}$,
and $Sa=(x_{j+1})_j$. The projection to $x_0$
has uniform conditional probabilities on
each finite set of inverse paths almost
everywhere by balance. We use the invariant
probability $\widehat\mu$ on this extension.
All histories under consideration have
regular unramified entries.
A positive bound depending on a history $a$ is tempered
if the absolute value of its logarithm at $S^j a$ is
$o(|j|)$ in both directions.

\subsubsection{The original coordinates}\label{sec:vertframe}

Use a finite linear projection $p:X\to\PP^m$ and take
unitary affine coordinates centered at the images of the
successive points. The radii for these charts and the
domains of $f$ and its chosen local inverse can be taken
tempered, with tempered bounds for the changes of
infinitesimal metric, for the maps and their derivatives,
and for each fixed finite list of rational frames on
dense opens. Here and below a tempered upper bound
for a quantity need only control its positive logarithm.

Indeed for any fixed proper algebraic set the logarithm
of its distance is integrable for $\mu$. On a resolution
one can use the log moduli of local defining functions
of a divisor containing its inverse image, by the
\L ojasiewicz inequality. These are integrable against
products of currents with continuous potentials by the
Chern--Levine--Nirenberg inequality. Now the sheets of
$p$ and $pf$ are defined on balls of radius comparable
to the distance to the excluded branch values and
images of bad loci. The maxima over their fibers of
the derivative norms, and the costs of the frame changes,
are bounded by a fixed reciprocal power of this distance.
Take the maxima on complements of tubes and use the
polynomial growth bound for one-variable semialgebraic
functions. Integrating along segments gives bounds in
the chosen charts on smaller balls, still with radii
bounded below by a positive power times a constant.
Use Cauchy estimates for higher derivatives. This applies
also to the rational maps of a fixed diagram at the
successive points. Borel--Cantelli now gives tempered
bounds and the stated log integrability gives the hypotheses
of the multiplicative ergodic theorem. The natural extension
is mixing, as follows first on functions of finite windows
from mixing on $X$, then by approximation.

All exponents of $Df$ are at least $\tfrac12\log d$.
Indeed the norm of the inverse derivative from time
zero to time $-n$ has a constant almost sure exponential
rate. By \eqref{eq:flatshrink}, over almost every center a
fixed positive fraction of inverse paths satisfy the bound
$C d^{-n/2}$ for each large $n$, with $C$ independent of $n$.
A larger rate would force these fractions to tend to zero by
conditional almost sure convergence. This also bounds the
exponents of the vertical tangent bundle of a rational factor.

\heading{The normal form}
Give coordinates the weights of the corresponding
Oseledets summands, the distinct positive
exponents $\chi_1<\cdots<\chi_l$, repeated
with their complex multiplicities. The weight
of a monomial is the sum with multiplicities.
In centered holomorphic coordinates $\Phi_a$
at $x_0$, depending measurably on $a$, the maps
\begin{equation}\label{eq:reschart}
                   L_a=\Phi_{Sa} f \Phi_a^{-1}
\end{equation}
are polynomial automorphisms with all terms
of weight equal to the output weight. Their
linear parts preserve the weight blocks.
The coordinate changes in both directions
are bounded on balls of tempered radii by
tempered bounds. The coefficients of $L_a$
and its inverse are tempered in the same
sense of upper bounds. A composition over $n$
steps starting at $a$ has coefficients in
block $b$ bounded by $\exp(nb+o(|n|))$,
where $b$ is the weight and negative time
uses inverses. These estimates hold also
for the action on finite Taylor polynomials
graded by weight, with $b$ now the weight of
the monomial.

\subsubsection{Normalization}

Use measurable bases in the Oseledets spaces,
orthonormal within each in the background
metric. The frame costs are tempered by the
multiplicative ergodic theorem. For products
from this frame at time zero to time $j$
on each block the norms and least singular
values are $e^{jb+o(|j|)}$. In particular for
any $\delta>0$ the estimates for intervals
starting at time $k$ and ending at time $j$
are bounded above and below by
\[
              C_\delta^{\pm1}
               \exp\big((j-k)b\pm\delta(|j|+|k|)\big),
\]
using the two products from time zero.
The maps and their local inverses have
tempered analytic estimates on tempered
balls by the algebraic log distance estimates
of Section~\ref{sec:vertframe}. This applies
to Taylor bounds in any fixed finite degree.

Remove terms of unequal weight successively
by homogeneous coordinate changes from
degree two through degree $N$. In a component
of input weight $c$ and output weight $b$ the
equation for the correction has the form
\[
                 U_{Sa}=M_a U_a+R_a .
\]
Here $M_a$ is the action by the linear output
and inverse linear inputs and $R_a$ is tempered.
The interval estimate just given applies to
$M$ with weight $b-c$, changing $\delta$ by
a bounded factor depending on the degree.
For $b<c$ sum the past inhomogeneous terms
transported to the current time. For $b>c$
sum the negatives of the future terms with
inverse transport. The sums converge and
are tempered, since a term at distance $j$
from time $k$ is bounded by
$C_\delta\exp(-|b-c|j+\delta(j+|k|))$
for arbitrarily small $\delta$. These
changes have local inverses with the same
kind of bounds by the inverse function theorem
on smaller tempered balls.

Take $N$ larger than $\chi_l/\chi_1$. The
remaining Taylor polynomials $L_a$ of degree
$N$ are triangular by weight blocks with
invertible diagonal, hence have polynomial
inverses of the same weight type. On monomials
of a fixed weight the action is block triangular
by degree with diagonal given by tensor products
of the linear blocks restricted to symmetric
tensors. Products satisfy the same interval
estimate with this weight, including the
inverse bound. To verify it, expand by the
strict changes of degree. There are only
boundedly many strict changes in a term,
each having tempered cost at its time, and
polynomially many choices of those times.
Decreasing the initial $\delta$ gives the
asserted estimate.

In these coordinates let $g_{a,j}$ be the
actual inverse to time $-j$, and $P_{a,j}$
the product of the $L$'s forward from time
$-j$ to zero. On a tempered ball we have
\[
              \|g_{a,j}(z)\|
                 \le C(a)e^{(-\chi_1+\epsilon)j}\|z\|
\]
with $C$ tempered, for any fixed small
$\epsilon>0$. Indeed write the error from
the linear product as the sum of the one-step
quadratic errors followed by linear tails.
At starting time $k$ use the interval estimate
for the tails. With an inductive bound
$2C_\delta e^{2\delta|k|} e^{(-\chi_1+\epsilon)j}
\|z\|$, the term from step $i$ for $1\le i\le j$
is bounded, after division by
$e^{(-\chi_1+\epsilon)j}$, by
\[
 C'_\delta e^{O(\delta)|k|}\|z\|^2
          e^{(-\chi_1+2\epsilon+O(\delta))i}
          e^{(-\epsilon+\delta)j}.
\]
Use $\delta$ sufficiently small. A radius
bounded below by $c_\delta e^{-O(\delta)|k|}$
therefore suffices, including for the
one-step domains. Equivalently take the
intrinsic bounds obtained by suprema with
exponential slack, which are measurable
and tempered by these estimates for every
sufficiently small $\delta$.

The maps $P_{a,j} g_{a,j}$ converge normally.
The difference of consecutive terms is bounded
by
\[
    C'(a)\|z\|^{N+1}
       \exp\Big(j\big(\chi_l+\epsilon
                       -(N+1)(\chi_1-\epsilon)\big)\Big),
\]
using Taylor agreement and the coefficient
bound on the outer polynomial. The constant
is tempered and we choose $\epsilon$ small
enough for summability. The limit is tangent
to the identity and the shift of the products
gives the conjugacy \eqref{eq:reschart}.
The same bounds and Cauchy's inequalities give
tempered radii for its local inverse. This
finishes the construction.

\subsubsection{Changes of chart along a common past}

We call a polynomial map \emph{triangular by weights} if the
weight of each monomial is at most the weight of its output
coordinate and the diagonal blocks of its linear part are
invertible. We allow translations. Such a map is invertible
by solving for successive blocks, starting with the smallest
weight. They form a group. Keeping just the terms of exact
output weight gives a homomorphism, since a strict inequality
persists under substitution.

Continue the inverse paths from $a$ on a
sufficiently small fixed ball, using
\eqref{eq:reschart}. This is possible because
the weighted inverse products contract
exponentially and the chart radii are tempered.
Suppose another typical history $a'$ is obtained
by taking a point of this ball with this same
choice of inverses. Then $\Phi_{a'}\Phi_a^{-1}$
near the new point is triangular by weights.
Indeed at time $-n$ the two centers are
exponentially close, and the derivatives of
the change there to each fixed order are
bounded by $e^{o(n)}$. At time zero compute
the Taylor series of the change by first
applying the weighted inverse product from
$a$, then this change at time $-n$, then the
weighted forward product to $a'$.

In output weight $b$ the coefficient at
the new center of a monomial of weight $c$
is bounded by $e^{(b-c)n+o(n)}$. Derivatives
of the first product at any bounded argument
have the same bounds as its coefficients,
and in composing the Taylor series the sum
of the input weights is $c$. Thus every term
with $c>b$ vanishes. The invertible diagonal
now follows from the invertible derivative.

The same conclusion applies along exponentially
asymptotic past paths when the chart at $a$
needs extension. For all large $n$ go back
from $x'_0$ along the second path to time
$-n$, apply $\Phi_{S^{-n}a}$ there and return
in coordinates by $P_{a,n}$. This gives a
well-defined germ at $x'_0$, independent of
large $n$, by conjugacy on the tempered
domains. Its change to $\Phi_{a'}$ satisfies
the same polynomial assertion. To see this
one can use the converse order of change,
from $\Phi_{a'}$ to the extended chart,
in the preceding estimate. For any three
such paths the polynomial identifications
compose. Indeed take one common sufficiently
early time. In its tempered boxes the three
centers are exponentially close. The coordinate
changes there agree on overlaps, hence their
polynomials compose by holomorphic uniqueness,
and conjugation by the three weighted products
preserves the identity. In this verification
the chart comparison at the early time can
also be obtained directly by continuing still
farther back. The centers stay in the common
domains at every earlier time by exponential
closeness.

\subsubsection{The two quotients}

For $b\ge1$ let $V_b(x)$ be the dual of
the space of Taylor polynomials at $x$
through order $b$ modulo constants. Equivalently
use point derivatives through that order
annihilating constants. A germ of local
isomorphism acts by pushforward of the
derivatives. In particular $V_1(x)=T_xX$.
The matrices and their inverses have integrable
positive log norms in rational frames by the
same bounds as for the derivative. In a chart
$\Phi_a$ the coordinate derivatives at zero
are grouped by the weights of their monomials.
The interval estimates prove that these groups
give the Oseledets splitting. Write
\[
     E_{\le c}(x_0),\ E_{<c}(x_0),\qquad
     F_{\ge c}(a),\ F_{>c}(a)
\]
for the corresponding sums of spaces. The
first two are determined by forward growth,
so depend on $x_0$ alone. The last two use
backward growth. On the intersection of
$E_{\le c}$ with $F_{\ge c}$ the projection
to either quotient
\begin{equation}\label{eq:twograded}
            E_{\le c}/E_{<c},\qquad
            F_{\ge c}/F_{>c}
\end{equation}
is an isomorphism. All the subspaces and
these identifications respect dynamics.
On each quotient all exponents equal $c$.

In the extended chart of a fixed reference
path each pair $F_{\ge c},F_{>c}$ at the other
centers is given by the same lists of
coordinate derivatives, taken at the new
center. Indeed a triangular change carries
an input derivative of weight $w$ to
derivatives of weights at least $w$ by the
chain rule.

The induced action on the quotient uses
only terms of exact weight. It is independent
of the center in the chart, since recentering
is a translation. This gives coherent
identifications on the second quotient
along exponentially asymptotic past paths.
They commute with the dynamics by
\eqref{eq:reschart}. All constructions are
measurable, using limits of Taylor coefficients
and evaluations on the open sets of convergence.

\subsection{Conditional probabilities on a Lyapunov quotient}
\label{sec:pastentropy}
The two quotients in \eqref{eq:twograded} describe the same
weight space in two ways. We will show that an invariant
probability on its projectivization can be read from the
present point in the first quotient and from the past in
the second. We use the following entropy argument in the
spirit of Ledrappier and Avila--Viana \cite{AVinv}.

\begin{lemma}\label{lem:pastentropy}
Let $\mathcal P$ be a countable partition of finite entropy in
an invertible probability system $(\Omega,S)$,
generating with all its translates. Call its
names at times $j\le0$ the past. Suppose a
measurable invertible cocycle on a fixed
compact projective space has its step from
time $-1$ to time zero determined by the past.
Suppose also that forward products from time
zero to time $j$ have Lipschitz constants
$K_j$ with
\begin{equation}\label{eq:lipslow}
      \frac1j\log^+K_j
                                     \longrightarrow0
                      \quad\text{in probability}.
\end{equation}
Then for every invariant probability over
the given base the conditional probabilities
on the projective space given the base point
are determined by the past.

\end{lemma}

\begin{proof}
Let $Y_j$ and $u_j$ be the name and the
fiber value at time $j$ and $\mathcal H_j$
all names through time $j$. We show that
$u_0$ gives no information about $Y_1$
conditional on $\mathcal H_0$. Otherwise
there would be a finite partition of the
fiber with null boundary for its marginal
such that the cell $Z_0$ of $u_0$ gives
positive conditional mutual information
$\beta$ with $Y_1$. Indeed such partitions
generate and we can approximate conditional
probabilities of the individual names.
Write $Z_j$ for the same quantization at
time $j$.

Quantize $u_0$ now to precision $e^{-\epsilon N}$
using a variable $W_N$ of entropy at most
$C\epsilon N+O(1)$, possible by finite
dimension. Given $\mathcal H_j$ and $W_N$
we can predict $Z_j$ for $0\le j<N$ with
mean error probability tending to zero.
Use the cocycle on the representative of
$W_N$, known through step $j$ from these
names. Except where $K_j>e^{\epsilon N/2}$
the error in the projective space is at most
$e^{-\epsilon N/2}$. The mean exceptional
probability tends to zero by
\eqref{eq:lipslow} and Ces\`aro averaging,
and the boundary neighborhoods have probability
tending to zero by stationarity.

Thus $\sum_{j<N}H(Z_j\mid\mathcal H_j,W_N)=o(N)$,
by recording whether the prediction is wrong
and the true cell in case of error. The
chain rule gives
\[
\begin{split}
 H(W_N)&\ge I(W_N;Y_1,\ldots,Y_N\mid\mathcal H_0)\\
       &=\sum_{j=0}^{N-1} I(W_N;Y_{j+1}\mid\mathcal H_j)
                       \ge N\beta-o(N).
\end{split}
\]
Indeed the $j$th summand is at least
\[
 I(Z_j;Y_{j+1}\mid\mathcal H_j)-H(Z_j\mid\mathcal H_j,W_N)
   =\beta-H(Z_j\mid\mathcal H_j,W_N)
\]
by the chain rule and stationarity. Choosing $C\epsilon<\beta$
contradicts the upper bound for $H(W_N)$. Thus $u_j$ and
$Y_{j+1}$ are conditionally independent given $\mathcal H_j$.
Since $u_0$ and $u_j$ determine each other given $\mathcal H_j$
for $j\ge0$, iteration gives the same independence for $u_0$
and the entire future given the past. Generation proves the claim.
\end{proof}

\subsubsection{Names of inverse paths}

Replace $f$ by a fixed positive power $g$
and $S$ by the corresponding shift, for the
choice of a partition. We use the same
natural extension by filling in the intermediate
times. A partition $\mathcal P$ of $X$ can
be chosen with the following properties,
with names read at these spaced times.
\begin{enumerate}[label=(\alph*)]
\item The names at nonnegative times determine
$x_0$ almost surely.
\item Points of one past atom have exponentially
asymptotic past paths almost surely.
\item Near almost every history the past atom
contains every nearby point following its local
inverse paths, and in this neighborhood the
conditional measure on the atom projects to
a constant positive multiple of $\mu$.
\end{enumerate}
The partition has finite entropy. We give
details, particularly for the measure in (c).

Use a chordal distance from an embedding and
the induced infinitesimal norm. By the
strictly negative largest inverse exponent
and the subadditive ergodic theorem choose
$g$ so that
\[
                \int\log\big(2\|(Dg_x)^{-1}\|\big)\,d\mu(x)<0 .
\]
Partition so that $g$ is injective on each
cell and for two points $x,x'$ of the same
cell
\[
           \operatorname{dist}(x,x')\le
              2\|(Dg_x)^{-1}\|\operatorname{dist}(gx,gx').
\]
For each regular unramified point the estimate
holds locally by differentiability. The
admissible radii are bounded below by a
constant times a positive power of distance
to a fixed proper algebraic exceptional set
by the semialgebraic inequality of
Section~\ref{sec:vertframe}. This uses the
semialgebraic description of pairs of points
and of the induced operator norm.

Take dyadic distance bands and, in each
band of index $n$, a grid of mesh
$c\,2^{-Kn}$ in a fixed bounded Euclidean
embedding for the chordal distance, with
$K$ sufficiently large. The band index has
finite mean by log integrability, hence
finite entropy by comparison with a geometric
distribution. The logarithm of the number
of cells in the band is $O(n+1)$, giving
finite total entropy. We can arrange that
minus the log distance to the complement
of one's cell has integrable positive part.
Shift the dyadic levels by one common uniform
fraction of a level on the log scale and
translate each grid uniformly modulo its
mesh. For each point the additional expected
logarithmic cost beyond $O(n+1)$ is bounded,
since the probability of being within a
fraction $t$ of a boundary in the normalized
grid or band is $O(t)$. Fubini gives the
choice.

Multiplying the distance bounds and using
ergodicity in each direction gives (a) and
(b). Exponential approach at intermediate
times follows from Lipschitz continuity of
the fixed intervening maps. For (c) the
distances to the cell complements at negative
times decrease at most subexponentially
almost surely by Borel--Cantelli. The
exponentially contracting inverse paths
therefore keep the same names on a small
ball. For a finite past word ending at time
zero the law of $x_0$ is $\mu$ restricted
to its set of possible endpoints and
normalized. In fact injectivity gives at
most one path with this word ending at any
given point, and each such path has the
same probability by balance. For a fixed
infinite word the sets decrease and for
almost every word their intersection has
positive measure by the ball just obtained.
Taking the martingale limit proves (c).
In particular the countable partition read
in both directions generates.

\subsubsection{A probability in the two frames}

Take any invariant probability on the
projectivization of either quotient in
\eqref{eq:twograded} above $\widehat\mu$,
identifying the two quotients as there.
Such probabilities exist. In a measurable
frame take averages of images of a probability
over the base and use weak star compactness
on the dual of $L^1$ of continuous fiber
tests. The pullback preserves this space
isometrically, and a positive limit inducing
the given base gives conditional probabilities,
by representing its values on a countable
dense set of continuous fiber tests.

In the first quotient use a measurable
orthonormal frame depending only on $x_0$.
Apply Lemma~\ref{lem:pastentropy} with time reversed.
The past for this application consists of
the original nonnegative names, which are
equivalent to $x_0$ by (a). The step from
time one to zero is known. In the second
quotient use one frame per past atom,
transported by the coherent identifications
of Section~\ref{sec:pastflag}. For example
choose a typical reference history in almost
every past atom measurably and transport its
coordinate basis. A measurable choice up to
completion follows also by sampling from the
conditional probabilities with an extra uniform
variable and fixing that variable by Fubini.
The step from time $-1$ to zero is known
from the past since it determines both past
atoms, and the identifications commute with
dynamics.

In both applications \eqref{eq:lipslow} holds.
Indeed in the original frames both extreme
singular values have the same exponential
rate, so the condition numbers have zero
exponent, and these bound the projective
Lipschitz constants up to a fixed factor.
A fixed measurable change of frame costs
$o(j)$ in logarithm in probability at time
$j$ by stationarity. Thus the conditional
law in the first quotient is a probability
$\nu_x$ depending only on the point, equivariant
under the induced forward map. For a probability
invariant under $f$ on the extension this
equivariance holds for $f$ itself by uniqueness
of disintegration over the invertible base.
In the second quotient the law is constant
in our frame along almost every past atom.

\heading{The comparison on a box}
On some coordinate ball meeting $J$ there are fixed weighted
holomorphic coordinates with the following property.
Let $F_{\ge c},F_{>c}$ denote the coordinate
derivative spaces of the indicated weights
at the variable point. For almost all $x$
in the ball the two flags are transverse and
the identification \eqref{eq:twograded} takes
a fixed probability on the projective space
of the coordinate quotient to $\nu_x$. Indeed
use (c) with a typical reference path on an
atom where the conclusion holds conditionally,
and its chart $\Phi_a$. The change to this
reference frame is constant on the quotient
along the atom. The same assertion holds for
the chart composed with any inverse germ to
the ball, almost everywhere on the domain
of that germ. This follows by equivariance
in the first quotient and balance, using the
given iterate, and by the chain rule on the
second flag.

\begin{lemma}\label{lem:weightsplit}
Suppose an invertible linear cocycle over a probability
preserving system preserves a measurable splitting into
finitely many weight spaces. On each space of weight $b$,
suppose both extreme singular values of the $n$-step product
are $\exp(nb+o(n))$ almost surely. For any invariant
probability on the corresponding Grassmannian bundle
projecting to the given probability, almost every subspace
is the sum of its intersections with the weight spaces.
\end{lemma}
\begin{proof}
In the exterior power use total weights, adding the weights
of the factors. The same estimates hold in each total weight
space in the direct sum metric. If a Pl\"ucker vector had
nonzero components of two different weights on a set of
positive measure, on a smaller set of positive measure their
norm ratio would be bounded above and below by positive
constants. Iteration sends the ratio to zero or infinity, in
contradiction with recurrence. Thus the Pl\"ucker line is
fixed by every dilation acting by $e^{tb}$ in weight $b$.
The subspace is invariant under these dilations and hence
splits by weights.
\end{proof}

\section{The vertical Lyapunov spectrum}
\subsection{Real coordinates on different fibers}
\label{sec:relreal}

Work under the hypotheses of
Theorem~\ref{intro:jetgroup}, with relative
dimension $a$. Use its smooth submersion open
and coordinates $(t,v)$, with $t$ on $Z$.
Write $\mu_t$ for the conditional probability
of \eqref{eq:spandis} and $J_t$ for its support
on the fiber. The formula there applies on
the normalized graph. We use the fiber
restriction of the Green current $T$ on $Y$.
Indeed one can add the pullback of the base
polarization to get an ample polarization
on the graph, which does not change this
restriction. For almost every $t$ the
probability is $T_t^a$ divided by the fiber
degree. Each unramified sheet of $f^n$ from
one such fiber to its image scales these
probabilities by $d^{an}$. The exceptional
sets in this discussion can be discarded
at all iterates and on all the inverse
branches at once.

By real coordinates on the fibers in a
box we mean holomorphic coordinates in $v$
depending measurably on $t$, real on $J_t$
there, for a set of $t$ accounting for
positive measure in the box. We can shrink
and use uniform bounds on the charts and
inverses on this set, by restricting it
further. If this holds, the real structure
exists as a germ at almost every point by
ergodicity and local transport. It is unique
as an antiholomorphic involution fixing the
local conditional support. In fact that
support determines holomorphic germs by
the zero mass of proper analytic sets.
We call this the real case and use
$\mathbb F=\R$ in it. Otherwise use
$\mathbb F=\CC$.

\begin{theorem}\label{thm:verticalexponents}
Under the hypotheses of Theorem~\ref{intro:jetgroup}, the vertical
Lyapunov exponents are simple. If $\tau$ is the smallest one, then
\[
               (\dim_\R\mathbb F)\,\tau>\log d .
\]
Thus $\tau>\frac12\log d$ in the complex case and $\tau>\log d$
in the real case.
\end{theorem}

The proof has two uses for the density of inverse jets. A repeated
exponent would give an invariant probability on a projective
space of positive dimension. Equality in the lower bound would
give a norm on a line preserved up to a fixed scalar. Both lead
to real algebraic restrictions on the derivatives of inverse
branches. We must allow the coordinates on the target fibers to
vary independently. To control these changes we differentiate a
putative polynomial equation along a single source fiber. Its
successive derivatives give more independent equations than
there are coefficients in a change of coordinates.

\subsubsection{The charts on the fibers}

We denote a history for the total map by
$\mathbf x$ and its projection by $\mathbf t$.
The charts of Section~\ref{sec:pastflag}
on both spaces can be taken with the first
coordinates on the total space exactly the
normal coordinates on the base. In fact the
map of charts representing the projection
has tempered bounds on its Taylor coefficients
of each fixed order, by the algebraic distance
estimates and the chart bounds. Transporting
it from the remote past excludes terms of
negative weight and transporting from the
remote future excludes terms of positive
weight, by the interval estimates there.
In this calculation a coefficient in any
weight difference transforms with the
corresponding exponential bound. More
explicitly for the past comparison the
coefficient of input weight $c$ and output
weight $b$ is bounded by $e^{(b-c)n+o(n)}$
by substitution and the ordinary degree
filtration, as the map at the earlier time
fixes zero. The future comparison reverses
the sign. Thus the projection is a weight
zero polynomial submersion. Complete it by
linear coordinates on the kernels of its
diagonal blocks. This change and its inverse
are tempered since the least nonzero singular
values have tempered reciprocals in the
submersion charts. The charts have the stated
form. The same construction works for flags
of projections.

Use the vertical part of a fixed such
chart $\psi$ on a small product box. The
changes along common past paths are still
triangular by weights on restriction to
each fiber, with the vertical weights, since
substituting the base coordinates cannot
increase the weight in the vertical variables.
Use the vertical coordinates only in the
changes between histories at one center.
The argument of Section~\ref{sec:pastflag}
for the two flags and for the quotients
then applies to vertical jets.

\subsubsection{Inverse jets in holomorphic coordinates}\label{sec:framevalues}

Let $\psi$ denote the vertical part of any holomorphic
submersion chart on a box meeting $J$. At almost every
point $x$ with respect to $\mu$, as $h$ runs over the
unramified inverse germs of iterates from $x$ into the box,
the centered vertical jets
\[
                  J_r(\psi h)(x),\qquad r\ge1,
\]
are complex Zariski dense in each group $G_r$. Here
$J_r$ lists Taylor coefficients in the vertical variables
of orders one through $r$ in any fixed source coordinates.
As elsewhere we use only germs where the two maps on the
base are defined and locally invertible.

Indeed, for a fixed degree bound take the column of all
monomials in the jet coefficients through that degree,
including the constant. For one such column per available
branch, take the maximal rank of their span on support
points in submersion charts. A change of source coordinates
acts by an invertible linear substitution on the list of
Taylor coefficients, so this rank is intrinsic. Near a
point attaining the maximum use finitely many branches
giving a nonzero minor. They define a holomorphic subbundle.
Every additional column belongs to it as a germ at each
nearby support point of definition, by holomorphic uniqueness
applied to the enlarged minors.

For an inverse germ between two such points we can continue
by the maximizing branches at its endpoint. The action on
the columns is the invertible linear representation just
described, so the subbundle is identified as germs.
Theorem~\ref{intro:jetgroup} on its Pl\"ucker point now
implies invariance by all changes of the source frame.
Since the orbit of one invertible jet contains every
invertible jet, the span is full by linear independence
of the monomials. Almost every $x$ has an unramified inverse
in this open by Section~\ref{sec:primitiveflat}, so has the
same full span. Use all orders and degree bounds together.

\subsubsection{A measurable choice of a holomorphic germ}\label{sec:sepconditional}

\begin{lemma}\label{lem:vertgermtensor}

Let a measurable assignment at almost every
$x$ give a holomorphic germ on the fiber at
$x$ of a projective section in a representation
of the vertical jets of fixed order $r$.
Assume the germs are carried to one another
by $f$ almost everywhere. Then the value at
almost every center is fixed by the full
vertical jet group.
\end{lemma}

\begin{proof}
Use the vertical centered normal coordinates.
The series of each germ is equivariant for
the weight dilations almost surely, with
the natural action on the representation.
To verify this record its jet of order $n$
by the space of jets of local sections of
the corresponding line subbundle. This
determines the projective jet in a graph
chart. It is a subspace in the jets of
sections of the whole bundle, a representation
of centered changes through order $n+r$.
Under the normal products each weight of
this representation has its indicated
exponential rate. Indeed the products after
division by the dilations and their inverses
have subexponential coefficients. The
representation matrices are polynomial
in the jet entries and inverse determinants.
Apply Lemma~\ref{lem:weightsplit} to the resulting subspace
of jets. Its Pl\"ucker line is fixed by the weight dilations,
so the projective jet is equivariant under them. Taking all
$n$ gives the assertion on series.

In a projective coordinate of pure weight
nonzero at the center each other component
is consequently a polynomial, of weight
the difference of the two weights. Thus
the degrees are bounded by a fixed constant.
In the fixed past box of
Section~\ref{sec:relreal} the germs at
almost every point are therefore projective
rational functions in the vertical coordinates
of bounded degree. Indeed the chart comparison
is triangular polynomial, with its inverse
of bounded degree, and the bundle action is
rational of fixed degree. We use the past
with the box for this assertion, since the
assigned germs depend only on the point.

At a typical $x$ push the assigned germ
forward by every inverse germ into this box,
using countably many branch charts and
balance. These images have the bounded
description just obtained. The dimension
of the Zariski closure of their centered
$n$-jets is bounded independently of $n$,
by the bounded number of coefficients and
regular denominators in local projective
charts. On the other hand the inverse jets
through order $n+r$ are complex Zariski
dense by the preceding subsection. Thus the closure
contains the full orbit of the $n$-jet of
the assigned section.

If some infinitesimal substitution moves
the value, take constant $u$ and linear
$\ell$ such that the action of some
$u\ell^i$, $1\le i\le r$, is nonzero at
the center. Use centered coordinates $v$.
For $j>r$ the variation of the section by
$u\ell^j$ in an affine chart has the form
\[
            \sum_{i=0}^r \binom ji
                       \ell(v)^{j-i} L_i(v) ,
\]
by differentiating the centered substitution
at each point, including the change in the
point for $i=0$. Some $L_i(0)$ is nonzero.
Its order for all sufficiently large $j$
is exactly $j+\min_i(\operatorname{ord}_0 L_i-i)$.
After factoring out $\ell^{j-r}$ in the leading sum,
the coefficient of the highest binomial degree is nonzero. These variations
have distinct orders, giving unbounded
orbit dimension. This contradiction proves
the lemma by connectedness.
\end{proof}

\subsubsection{Equations on the conditional support}

By a separated equation on a fiber we mean
\begin{equation}\label{eq:seprel}
               F(z,w)=\sum_{\ell=1}^s a_\ell(z)b_\ell(w)=0
\end{equation}
with $a_\ell$ holomorphic on a coordinate ball of the
fiber, $b_\ell$ on its conjugate, and $s$ finite.
\begin{lemma}\label{lem:sepconditional}
In the complex case of
Section~\ref{sec:relreal}, for almost every
$t$ there are no nonzero separated equations
in two sets of fiber coordinates vanishing
on $(v,\bar v)$ for $v\in J_t$ locally at
any point of $J_t$ in the submersion open.
\end{lemma}

\begin{proof}
For $x=(t,v)$ put
\[
 q(x)=\dim_\CC\operatorname{span}
 \{d_zF(v,\bar v): F\text{ as in }\eqref{eq:seprel},\
           F(z,\bar z)=0\text{ on }J_t\text{ near }v\}.
\]
Only equations on the fiber through $x$ enter this definition.
This rank is measurable and invariant under local unramified
maps, hence constant almost everywhere. To justify
measurability take countable pairs of nested
rational boxes, fix the number of terms and
bounds for all holomorphic factors on the
larger box and lower bounds on a nonzero
minor at the point. On the smaller one
the allowed factors may be taken from a
compact metrizable family by Montel's theorem.
Vanishing on the support can be tested by
integrating the squared modulus against
$\mu_t$ with a cutoff positive on the inner
open. The conditions are measurable in the
point and continuous in the choices. Existence
can be tested by minimization on the compact
parameter space using a countable dense set,
and measurable choices obtained by successive
finite closed covers of decreasing diameter.
Exhausting the bounds gives the claim.
On almost every fiber no point of the support
has higher rank, since attainment persists
on a relative neighborhood.

Suppose the rank is $q$ with $0<q<a$.
On a typical fiber choose $q$ equations $F_1,\ldots,F_q$
of rank $q$ in $z$ at a support point. Work near the pair
there. Every further
relation at a support point nearby vanishes
on the germ
\[
                      F_1=\cdots=F_q=0.
\]
To see this, use a nonzero $q$-rowed minor
in $z$ and take the $a-q$ coordinate
derivatives along the free $z$ variables
at fixed $w$ on the fibers of $F=(F_i)$.
Multiplying these derivations by the minor
gives coefficients of the form
\eqref{eq:seprel}. Applying any of them
to a relation gives another one by
maximality of $q$. Thus every iterated
tangential derivative vanishes at the
support pairs. At fixed $w=\bar z_0$
for $z_0$ in the support this gives
vanishing on the whole local graph in
the free variables, by Taylor expansion
and continuation. In a product chart for
the free variables and $w$, holomorphic
uniqueness in $w$ gives the assertion.
This argument also applies when the further
relation is defined only near the particular
support pair.

In particular the germ is preserved by
$(z,w)\mapsto(\bar w,\bar z)$ by using
the conjugate equations with the variables
interchanged. The $w$ rank is $q$ as well.
For every return $h$ its complexification
$(h,\bar h)$ preserves these germs, by
applying the assertion to the pulled back
equations, where $\bar h(w)=\overline{h(\bar w)}$.

Thus for fixed $z$ vary $w$ on the smooth fiber
$F(z,w)=0$ and take the $n$-jets at $z$ of the
submanifolds $F(\,\cdot\,,w)=0$, using an independent
list $F$. Work on product charts over $z$ with
connected parameter discs containing the support pairs
in their interiors. The Zariski closures of these
families of jets have dimension bounded independently
of $n$. Every implicit derivative is rational in the
finitely many $b_\ell(w)$ appearing in the equations.

Take the span of each fixed power of the Pl\"ucker
points, representing the submanifold jets by their
ideals in the Taylor algebra modulo terms of order
$n+1$. This subspace determines the jet by writing
the smooth submanifold as a graph.

These spans are holomorphic subbundles
as germs at almost every center. Indeed
in implicit function coordinates take
the maximum rank in an open base box,
using a countable dense family of parameters
in the parameter disc. Failure of this
rank is in a proper analytic subset, and
shrinking parameter discs preserves the
span by continuation. Use countably many
such boxes on the fiber. The germs are
intrinsic by uniqueness, and measurable
using the preceding choices, implicit
derivatives and the countable rank test.
They are carried to one another by the
vertical dynamics since the underlying
two-variable germs are so carried.
Lemma~\ref{lem:vertgermtensor} on their
Pl\"ucker points now gives invariance by
the entire vertical jet group, for all the
powers and all $n$. Thus the Zariski closure, which is determined by
the spans of all powers, contains every jet of a
codimension $q$ graph through the point. The
$n$th order graphs already include all $q$-tuples
of polynomials without constant term in $a-q$
variables through degree $n$, contradicting the bound.

At rank $a$ the same calculation, now without
free variables, gives the graph of a holomorphic
map from $w$ to $z$ invariant under the conjugate
interchange. Thus we obtain a local antiholomorphic
involution fixing $J_t$. Take its real coordinates
by averaging linear functions with their conjugates
after this involution, selecting an invertible minor.
Both the equations and these coordinates can be chosen
measurably, by the preceding compact selection and
implicit functions. This gives the real case.
Rank zero proves the assertion by successive
differentiation in the first variables
and holomorphic uniqueness in the second.
\end{proof}

\subsubsection{Real coordinates along a history}

In the real case take the unique fiber involution at
a typical point, in the vertical variables of its centered
normal coordinates. It is antiholomorphic of weight zero.
Indeed take visits in both time directions to a positive
measure set of fiber charts on which the involution has
a common radius and uniform bounds. In centered coordinates
at these visits the Taylor coefficients of each fixed
order have subexponential bounds. The involutions are
conjugate by the vertical dynamics by uniqueness.
Comparing from the past and from the future, as for
the projection above, gives equality of input and output
weights on each nonzero term. Their coefficients along
the whole history have tempered bounds by the interval
estimates for the weight zero products.
A conjugate-linear involution on
a block can be made ordinary conjugation by
choosing a real basis of its fixed space.
One can make this change with tempered bounds.
Indeed its norm is tempered by transport on
the weight block. In a real orthonormal basis
of the fixed space the real and imaginary
parts of a vector are bounded by a constant
times one plus the norm of the involution
times the vector norm, using the two real
projections. This bounds the inverse frame.
After this change, for the involution $\iota$
replace $z$ by $(z+\overline{\iota(z)})/2$.
This is a weight zero change tangent to the identity
with tempered inverse, giving
centered charts real on the fiber support
as germs. Their vertical transitions along
the dynamics at the centers are real.

We need a corresponding choice in the
\emph{fixed} chart $\psi$ as the point varies
in its box. On almost every contributing
fiber there is a triangular polynomial change
$C_t$ in the vertical coordinates making
$C_t\psi$ real on $J_t$ throughout the box.
To see this take a typical point in the
fiber with the past of the box, where the
centered real chart just constructed exists.
This choice is possible by (c) in
Section~\ref{sec:pastentropy} and
\eqref{eq:spandis}. Take the polynomial
change to that centered chart, restricted
to the fiber. It is real on the required
support even beyond the original centered
domain.

Indeed use infinitely many backward visits
of this point to a set with a uniform real
radius in the centered charts. The inverse
of the whole fiber box then lies in the
earlier real domain by exponential contraction.
Apply the real vertical product back to time
zero. This gives the same coordinates by
the common past comparison, first near the
chosen point and then throughout the box by
the identity theorem. We can take all the
choices measurably by sampling a point in
the conditional probability and fixing the
extra uniform variable by Fubini.

For any two such real charts the intervening
local maps on the fibers at typical points
are real in these coordinates. Indeed this
holds on the conditional support, and then
on the real coordinate slice by holomorphic
uniqueness. On the same box in the complex
case use $C_t=1$.

\subsection{Changing the charts at the ends of inverse branches}
\label{sec:relvalues}

For a map $F$ on a fiber write $J_r F(v)$
for the coefficients of orders $1$ through
$r$ at $v$. The following observation will
also allow an arbitrary positive rescaling
depending on the length of the branch.

\begin{lemma}\label{lem:freechanges}
Suppose a countable collection of local
holomorphic maps $F$ between domains in
$\CC^a$ has Zariski dense lists $J_r F(v)$
for every $r\ge1$ at almost every $v$ for a
measure giving no mass to proper analytic
subsets locally. Only maps defined there are
used. Replace each $F$ by $C_F\circ F$ with
$C_F$ a polynomial automorphism of uniformly
bounded degree. The same conclusion holds.
\end{lemma}

\begin{proof}
We give a dimension estimate for equations
in the coefficients. At a fixed $v_0$ suppose
a map $U$ satisfies identically near it
\begin{equation}\label{eq:freechangeP}
                  P(v,J_r U(v),b)=0
\end{equation}
for some list of $k$ constants $b$, where
$P$ is holomorphic in $v$ and polynomial in
the other entries. Suppose a partial derivative
in the jet entries is nonzero at the given
values, and each such derivative zero there
vanishes identically along this solution. In
the space of lists through order $r+n$ the
conditions from the identity and its first
$n$ derivatives in one direction have rank
$n+1$ in the jet variables alone, at this
solution.

Indeed the linearization of the identity in
$U$ is a nonzero linear differential operator
of some order $s\ge1$ with symbol nonzero at
$v_0$. The order $j$ derivative of this
operator applied to the variation has order
$s+j$ there, with nonzero symbol obtained by
multiplication by the $j$th power of the
linear symbol of the chosen derivative.
These give independent equations. The
vanishing of the finite list of derivatives
in \eqref{eq:freechangeP}, with this rank
condition, is constructible on the jet and
parameter spaces. If $n+1>k$, projection to
the jets is contained in a proper algebraic
subset by the dimension bound. The same
applies after any finite number of choices
of the polynomial.

Suppose the conclusion of the lemma fails
for monomials through some degree in $J_r$.
On a set of positive measure choose a fixed
list of maps attaining the deficient rank,
on a single small ball with a fixed nonzero
minor. We obtain a polynomial $P(v,Y)$
nonzero at every $v$ there as a polynomial
in $Y$, vanishing on every available changed
jet on this set. This follows by solving
for an equation using the minor.
At almost every $v_0$ in the set the identities
hold as holomorphic germs for all the maps
defined there, and any vanishing partial
derivative in $Y$ of any order also vanishes
as a germ along the corresponding solution.
This uses only countably many zero sets.
For each map replace $P$ if necessary by a
partial derivative of it having zero value
but some first derivative nonzero. This is
a finite list of choices.

Use $U=C_F F$ in this estimate. The changes
of target charts cost at most the number
of coefficients of a polynomial map of the
degree bound. In fact center $F$ and $U$ at
their values at $v_0$, absorbing the two
translations in the coefficients of the
polynomial change. For fixed coefficients
with invertible linear part, composition
is invertible on the centered jets in every
order. Thus after allowing the coefficients
as parameters and choosing $n$ large, all
original jets lie in a proper algebraic
subset, a contradiction.
\end{proof}

\begin{lemma}\label{lem:relvalues}
Let $\psi$ be a fixed vertical chart as in
Section~\ref{sec:relreal}, with changes $C_t$.
At the source take any vertical coordinates, real
on the local conditional support in the real case.
For $c\in\mathbb F^*$, at almost every $x$ the centered jets of
\[
              c^n C_{\pi h x}\psi h
\]
on the fiber, for inverse germs $h$ of $f^n$ into the
box, are real Zariski dense in the invertible jets
over $\mathbb F$ in every order.

More generally fix almost any source fiber. Allow in
place of $c^n$ an arbitrary nonzero factor in $\mathbb F$ for each
branch chart, constant along this fiber. For each
order and degree bound it is impossible for the
evaluation of real polynomials in these jets to have
deficient rank at almost every point of a nonempty
relatively open piece of the conditional support.
\end{lemma}

\begin{proof}
Before the changes at the target and the scalar
multiplications, the assertion of complex Zariski
density holds for all orders at almost every point
of the fiber by Section~\ref{sec:framevalues}
and \eqref{eq:spandis}. On each connected small branch
domain in this fiber the target base point is constant.
Thus Lemma~\ref{lem:freechanges} gives complex
Zariski density also after the indicated changes,
almost everywhere on the fiber. This proves both
assertions in the real case.

In the complex case, real Zariski density requires control of
equations involving the conjugate jets as well. Suppose first
that for some allowed factors on the chosen fiber the rank is
deficient almost everywhere on a relatively open part of the
support. Write $U_h$ for the scaled map $\psi h$.
By continuity of each minor on its domain, all
full minors for the monomials in the jets and
their conjugates vanish on the open support piece.
Take a point of maximal rank on the piece and a
smaller ball there with a fixed nonzero minor. Use
its columns to obtain, by minors without division, a
nonzero polynomial in two jet lists with separated
coefficients, satisfying
\[
 P(v,\bar v,J_r U_h(v),\overline{J_r U_h(v)})=0
\]
on the support for each available germ. Here $v$
is in fixed holomorphic coordinates in the source
fiber. The coefficients are not all zero at any point
of the ball. Use a countable family of branch charts.

Choose $v_0$ in the support in this ball with complex
density in all orders, such that any vanishing partial
derivative of this equation in its first jet list $Y$,
of any order, for any available branch vanishes on
a relative neighborhood in the support for that branch.
Indeed the density conditions are countably many
relatively open dense conditions by the minors. Avoid
also the relative boundaries of the zero sets for the
indicated derivatives, using Baire's theorem. By
Lemma~\ref{lem:sepconditional} the vanishing identities
hold as germs in independent variables, hence also on
fixing the second variable at $\bar v_0$ and varying $v$.

Now $Y'=\overline{J_r U_h(v_0)}$ is just a
list of constants in \eqref{eq:freechangeP}.
The branches for which the polynomial at
$v_0$ is identically zero in $Y$ for this
list already have $J_r U_h(v_0)$ in a
proper complex algebraic set, by conjugating
the coefficient conditions. For the others
use the dimension estimate there, again
allowing a finite number of partial derivatives
of the polynomial. This contradicts complex
density in sufficiently high order.

Finally in the complex case, for the factors $c^n$, the
maximal evaluation rank on the total support is attained
almost everywhere. A
nonzero minor persists on a relatively open set, using
holomorphic coordinates on the total box. Almost every
point has an inverse visit to this set. Composition
at the source with a further inverse of length $i$ acts
on the jets by invertible substitution and multiplication
by $c^i$, preserving evaluation rank. If the maximum
were deficient, this would contradict the preceding
fiber assertion. Changing the source coordinates at a
fixed point preserves all these conclusions.
\end{proof}

\subsection{The vertical exponents}
\label{sec:relexponents}

\subsubsection{Coherence and simplicity}

On the vertical variables write $G^0$ for the group
of polynomial automorphisms having every monomial of
weight equal to its output weight. Write $N$ for the
identity plus terms of strictly smaller input weight,
including translations. The triangular changes of
Section~\ref{sec:pastflag} form $N G^0$. Use the
centered charts that are real on the central fiber in
the real case. Their weight zero changes on that fiber
extend to the total chart by the same polynomials in
the vertical variables, preserving the projection.

In the fixed past chart of Section~\ref{sec:relreal}
we may assume that all the vertical changes
$C_t$ have trivial weight zero part. To see
this, use the vertical point derivatives $V_b$
of Section~\ref{sec:pastflag}. The real
involution at a typical point induces a real
structure on each weight quotient. In fact
it has weight zero at the centered history.
These structures are equivariant, since they
come from conjugacy by the fiber involutions.
For a weight quotient $W$, record the graph
in $W\oplus\overline W$ of the corresponding
complex linear map $W\to\overline W$. Apply
Section~\ref{sec:pastentropy} to the Pl\"ucker
point of this graph. The two summands have
the same exponent and the coherent backward
identifications are the vertical ones and
their conjugates. Consequently in the chart
of a typical reference past the real structure
on each quotient is constant along the past
atom. It is ordinary conjugation since it
is so at the reference history. This applies
simultaneously to all $b$ and all the weight
quotients.

The change from this reference chart to
any of the typical centered real charts in
Section~\ref{sec:relreal} therefore has real
weight zero part. Indeed on each quotient
it acts by that part. Testing derivatives on
coordinate functions recovers every one
of its coefficients. Removing it from the
left gives the claimed choice $C_t\in N$.
Here and below $N$ and $G^0$ use only
the vertical coordinates and weights,
with general linear diagonal blocks until
simplicity has been proved. The map $C_t$
itself in the uncorrected chart may have
complex coefficients.

Suppose a vertical tangent exponent has multiplicity $r>1$.
In \eqref{eq:twograded} take the point derivatives of order
one and the quotient for this exponent. An invariant
probability on its projectivization exists by
Section~\ref{sec:pastentropy}. It gives a forward law
depending only on the point and a constant law in the past
chart. For the
latter we may use the real coordinates $C_t\psi$
on its fibers by the preceding argument. The
frames from the inverse germs of this box
are real Zariski dense in
$\mathrm{GL}_a(\mathbb F)$ by
Lemma~\ref{lem:relvalues} with $c=1$.
These are the inverse matrices of the
derivatives in that lemma. Use the frames
\begin{equation}\label{eq:pastframes}
              D_v\big(C_{\pi h x}\psi h\big)(x)^{-1}.
\end{equation}
The isomorphism on quotients in \eqref{eq:twograded}
is rational in this frame on the open of transversality,
by solving linear equations. In the real case the
forward flag is real in the source coordinates, as is
seen at any typical centered history at $x$. The
induced maps are thus real Zariski dense in
$\mathrm{GL}_r(\mathbb F)$. Indeed the rational map from
\eqref{eq:pastframes} onto quotient frames is dominant, since
one can change the frame on the second quotient freely.
By Section~\ref{sec:pastentropy}
they send the same probability to the same forward law.
For $r>1$ no such probability exists. Its
stabilizer would contain a real Zariski dense
subset of the projective group. If a proper
complex projective subspace has positive
mass, take the least such dimension. Distinct
subspaces of that dimension have intersections
of mass zero. The subspaces of maximal positive
mass in this dimension thus form a nonempty
finite set, preserved by the stabilizer.
Preserving this set is a proper real algebraic
condition, also for real matrices acting on
the complex space, by complex irreducibility
of the real general linear group and its
identity component. Otherwise the stabilizer
is compact in the projective group, by taking
a singular limit of normalized matrices and
using zero mass of its kernel. Indeed the
image measure under such a limit would be
supported in its proper projective image. It preserves a
positive definite Hermitian form up to scale,
again a proper real polynomial condition,
using its real part for real matrices.
This contradiction proves simplicity.

\subsubsection{A nonzero transverse measure}\label{sec:strictlyap}

Let $\tau$ be the smallest vertical exponent,
$s=\dim_\R\mathbb F$, and $R_t=T_t^{a-1}$.
For a scalar coordinate $u$ put
\[
          B(u)=
       \begin{cases}
          \ddc |u|^2 &\text{in the complex case},\\
          \ddc |\operatorname{Im}u| &\text{in the real case} .
       \end{cases}
\]
In both cases $B(cu)=c^s B(u)$ for $c>0$.

\begin{lemma}\label{lem:transreal}
In any system of fiber coordinates $u_1,\ldots,u_a$
about $x\in J_t$, chosen to be real on $J_t$ in the real case, some
$R_t\wedge B(u_i)$ is nonzero as a germ.
\end{lemma}
\begin{proof}
Put $R=R_t$ and $T=T_t$. If all products vanish in
the complex case, $R$ vanishes there by its trace,
contradicting $x\in J_t$.
In the real case suppose again that all products vanish.
Put $v_i=\operatorname{Im}u_i$.
On smaller boxes, for any fixed compact
$K$ we have
\begin{equation}\label{eq:realband}
       \int_{K\cap\{|v_i|\le\epsilon\}}
                dv_i\wedge d^c v_i\wedge R=O(\epsilon^2).
\end{equation}
Indeed take a smooth compactly supported
nonnegative cutoff $\phi$ at least one
on $K$ and consider the one-variable function
\[
               F(t)=\int \phi\,\ddc|v_i-t|\wedge R
                   =\int |v_i-t|\,\ddc\phi\wedge R .
\]

It is Lipschitz and zero at zero. Integrating
from $-2\epsilon$ to $2\epsilon$ proves
\eqref{eq:realband}, since $v_i$ is
pluriharmonic and the second derivative of
the integrated absolute value equals two
on the smaller band.

Let $\psi_\epsilon=\prod_i\psi(v_i/\epsilon)$
where $0\le\psi\le1$ is smooth, supported in
$(-1,1)$ and equal to one near zero. By
\eqref{eq:realband} and Cauchy--Schwarz for
the mixed terms the measures
$\ddc(\phi\psi_\epsilon)\wedge R$ have bounded
total variation. Also $\psi_\epsilon R\to0$
by the same estimate on each of its coordinate
traces. Writing $T=\ddc w$ locally gives
\[
      \int\phi\,T^a
        =\int\phi\psi_\epsilon\, T^a
        =\int w\,\ddc(\phi\psi_\epsilon)\wedge R
                    \longrightarrow0 .
\]
For the limit approximate the continuous $w$
uniformly by smooth functions and integrate
by parts. This contradicts the choice of
the support point.
\end{proof}
Let $u_{\mathbf x}$ be the first vertical
coordinate on the central fiber in the
centered normal chart. At almost every history
\begin{equation}\label{eq:reltransverse}
             R_t\wedge B(u_{\mathbf x})\ne0
                 \quad\text{as a germ at }x_0 .
\end{equation}

Indeed vanishing is invariant as an event
on histories since this coordinate changes
by a nonzero scalar, real in the real case.
If vanishing holds almost surely, use a
typical fixed past chart and the corrected
coordinates $C_t\psi$. For almost every
point of the box the first coordinate in
these corrected coordinates differs on the
fiber from the centered one at this point
by an affine change, real in the real case.
This follows by triangularity and simplicity
at the first weight. Thus the product
vanishes as a germ for the first corrected
coordinate at almost every point there.
At a typical point use all inverse germs to
the box. Pullback of the vanishing identities
to the fiber and Lemma~\ref{lem:relvalues}
give $a$ independent coordinates with vanishing
products, real on $J_t$ when appropriate.
This contradicts Lemma~\ref{lem:transreal}.

\subsubsection{The lower bound}

Use a generating partition as in
Section~\ref{sec:pastentropy}, using a power
of weight $D$ and writing $S$ temporarily
for the corresponding shift. For a history
$\mathbf x$ let $l_{\mathbf x}$ be the scalar
of the first vertical normal coordinate for
this step. In the cylinder argument we use
the expansion $e^{b(x)}$ of the slow vertical
line in a fixed metric for the step, where
$x=x_0$. The line depends only on the point.
The function $b$ is integrable with mean
$\tau'$, the smallest vertical exponent for
the power. We have
\begin{equation}\label{eq:relco}
   \log |l_{\mathbf x}|=b(x)+
                 q(S\mathbf x)-q(\mathbf x),
      \qquad
   q(\mathbf x)=\log|du_{\mathbf x}(e(x))|
\end{equation}
where $e(x)$ is any unit vector on the line.

On the fixed box of Section~\ref{sec:relreal}
take the fiberwise measure
\[
                \gamma_t=R_t\wedge\sum_i B(v_{t,i})
\]
on a relatively compact subbox extended by
zero. Use fixed local vertical coordinates
$v_t$ in the complex case and bounded real
fiber charts on the selected set of fibers
in the real case. Outside that set take zero
in the real case. Choose centers in the
interior of the subbox. We claim that on a
positive measure set of histories $K$, when
$\mathbf x,S^n\mathbf x\in K$ the forward
cylinder of their $n+1$ names at $x$ satisfies
\begin{equation}\label{eq:relcylinder}
       \gamma_t(\text{cylinder})\ \ge\
        c_0 D^{-n(a-1)}
           |l_{\mathbf x}\cdots l_{S^{n-1}\mathbf x}|^{-s}
\end{equation}
for all sufficiently large $n$, with $t=\pi x$.

Take a fixed small ball in centered vertical
coordinates at the later history. Its inverse
is in the cylinder by (c) of
Section~\ref{sec:pastentropy}. Use common
radii on a positive measure set, with bounded
$|q|$, uniform chart and inverse bounds,
and uniform convergence in the negative time
estimates for products at the later history.
On the ball take a compactly supported
nonnegative cutoff equal to one near zero.
By \eqref{eq:reltransverse} the integral of
the cutoff against that transverse measure
can be bounded below by a positive constant
on further restriction to a set of positive
measure. The data of the charts and the
potentials on this set can be taken in
compact families on smaller fixed domains.
For the continuous potentials this follows
also by choosing a single compactly contained
ambient chart and taking the uniform bounds
on the coordinate changes there.

Pull $\gamma_t$ back by the chosen inverse
on the ball and divide by the right hand
factors in \eqref{eq:relcylinder} apart
from $c_0$. The factor for $R_t$ is exact.
For the remaining sum use the functions
$v_{t,i}$ along the inverse, subtract their
center values, and multiply by
$l_{\mathbf x}\cdots l_{S^{n-1}\mathbf x}$.
In the real case the center values and
multipliers are real. The resulting tuple
differs uniformly by $o(1)$ from the first
coordinate at the later history times the
first column of the change to $v_t$ at the
earlier center. Indeed all other inverse
components have strictly faster exponential
decay by simplicity, and the quadratic
error at the earlier end is
$O(e^{-2n\tau'+o(n)})$ before multiplication.
The first column is bounded away from zero
and real when required. Uniform convergence
of the potentials on the ball and the cutoff
lower bound give \eqref{eq:relcylinder}.

On almost every starting fiber the nested
cylinder ratios $\gamma_t/\mu_t$ are bounded
at almost every starting point by the maximal
inequality. Indeed, among all the cylinders on that
fiber take the disjoint first ones for which the ratio
exceeds $A$. Their total conditional probability is at
most $\|\gamma_t\|/A$.
The conditional probability of the cylinder
is at most $D^{-an}$ by injectivity and
fiber balance. Write $M(x)$ for a finite upper bound on the
ratios. Comparing the two estimates gives
\[
 c_0 D^{-n(a-1)}\prod_{i=0}^{n-1}|l_{S^i\mathbf x}|^{-s}
                   \le M(x)D^{-an}.
\]
Take logarithms and use \eqref{eq:relco}. The two endpoint
values of $q$ are bounded on $K$, so the sums of $sb-\log D$
are bounded below along returns to $K$. Dividing by $n$ and
applying the ergodic theorem gives $s\tau'\ge\log D$.

\subsubsection{Excluding equality}

For equality, write $f_0$ for the power and
$A(x)=s b(x)-\log D$. The conclusion just obtained is
\begin{equation}\label{eq:sumlower}
          \sum_{i=0}^{n-1} A(f_0^i x)\ge -C(x)
                         \qquad(\mathbf x,S^n\mathbf x\in K)
\end{equation}
at almost every starting history in $K$, allowing a change
of constant for the finite initial times. At equality
$\int A\,d\mu=0$. The return sums
in \eqref{eq:sumlower} are then a
zero-mean real cocycle on the induced
system on $K$, by summing along the levels
of the return tower. The one-step induced
function $B$ is integrable by the same
argument with absolute values. If $S_K$
is the first return and $B_n$ its sums,
let $v=\inf_{n\ge0} B_n$, including $B_0=0$.

Then $v$ is finite and $B+v\circ S_K-v\ge0$.
The averages of this nonnegative function
tend to zero in probability by telescoping,
since $B$ has mean zero. By applying the
ergodic theorem to its bounded truncations
the function vanishes. Extend $v$ along the
return tower by subtracting successive sums.
We obtain
\begin{equation}\label{eq:lyapco}
              A(x_0)=v-v\circ S
\end{equation}
on the natural extension. In fact $v$ is
a measurable function of $x_0$ alone.
Couple two histories independently over
$x_0$. Their difference of $v$ values is
unchanged under simultaneous forward shifts.
After shifting their entries agree on every
fixed finite window for large times, and
their marginal probabilities are unchanged.
Approximation of $v$ in probability by
functions of finite windows proves the
claim. Writing $V(x)$ for this function, \eqref{eq:lyapco}
becomes $s b(x)-\log D=V(x)-V(f_0 x)$.

Take two histories sampled independently
over the same past atom. In the extended past
chart $\psi$ of the first one, at either
of their points put
\[
        M_\psi(x)=e^{-V(x)/s}|d_v\psi_1(e(x))|.
\]
Here $\psi_1$ denotes its first vertical
coordinate. The ratio of these two quantities
is unchanged on shifting both histories back
by $n$ and using the earlier chart of the
first one. Indeed the derivative of the
inverse on the unit line has norm
$D^{-n/s}\exp((V(x)-V(x_{-n}))/s)$ and
the first vertical coordinate changes on
fiber derivatives by the same scalar at the
two centers. The latter follows from the
polynomial extension in
Section~\ref{sec:pastflag}, since a weight zero
product has first vertical component a
constant scalar times that coordinate plus
terms depending only on the base.

The histories shifted back approach one
another in the product topology, and each
marginal stays the history law. By Lusin's
theorem their $V$ values, charts and unit
line data approach one another in probability
in local coordinates, with the charts on a
common domain outside sets of arbitrarily
small probability. The ratio at the earlier
points therefore tends to one in probability,
since the quantities are nonzero almost surely.
It was thus one initially. By coherent
comparison of the charts this proves constancy
almost everywhere in the past atom, using a
fixed typical reference chart. Correcting
this chart by $C_t\in N$ does not change the
first vertical differential.

Use a box of this chart on which the constant
is $m_0>0$. For almost every $x$ there and
every inverse germ $h$ of $f_0^n$ into that
box we obtain
\[
       \big|D^{n/s} d_v(C_{\pi h x}\psi h)_1(e(x))\big|
                        =m_0 e^{V(x)/s}.
\]
The right side is independent of the branch.
This is a proper real algebraic condition
on the first row, also for real rows on the
complexified space. Apply Lemma~\ref{lem:relvalues}
to $f_0$ with $c=D^{1/s}$ to obtain a contradiction.
This proves Theorem~\ref{thm:verticalexponents}.
\hfill$\square$

\subsection{An additional variable in a family of graphs}\label{sec:parameter}

The strict inequality lets us choose $s\beta>\log d$ with
$\beta<\tau$. On a small inverse image the extra parameter in
a family of graphs costs a factor $e^{-s n\beta}$. This makes
the resulting masses summable even after the factor $d^n$
from a pullback. We need a set of full conditional measure
that works for \emph{every} such family on a given fiber.

\begin{lemma}\label{lem:relparameter}
There is a Borel set $E\subset Y$ of full $\mu_Y$-measure
such that, for almost every $t_*$, the slice $E\cap Y_{t_*}$
has full conditional measure and satisfies the following
property. For every $p\ge0$ and every holomorphic immersion
$A(t,u)$ of a $(p+1)$-dimensional box into the submersion
locus on $Y_{t_*}$, the slice has mass zero for
\[
          A_*\big((A(t,\cdot)^*T)^p\,d\operatorname{Leb}_{\mathbb F}(t)\big).
\]
Here $t$ is one complex variable, $u$ is a list of $p$
complex variables and the Lebesgue measure is on the line
or plane specified by $\mathbb F$.
\end{lemma}
\begin{proof}

Write $g$ for the map on the base. Fix $\beta<\tau$ with
$s\beta>\log d$ and a countable basis of concentric product
boxes $U\Subset V$ in the submersion locus. For each $n$
and each unramified inverse sheet $\sigma$ of $f^n$ on $V$,
retain the slices $V_t$ for which $\sigma(V_t)$ lies in a
single fiber in the submersion locus and has diameter at most
$e^{-n\beta}$. Let $E_n(U,V)$ be the union of $\sigma(U_t)$
over these choices. This is Borel. There are finitely many
sheets, determined by their values at a point of $V$. On a
compact exhaustion of $V_t$ one can test containment in the
open locus by compactness, and constancy of $\pi\sigma$ and
the diameter bound on a countable dense set of coordinates.
Each sheet is a homeomorphism onto its image.

Set
\[
 E=\bigcup_{U\Subset V}\limsup_{n\to\infty}E_n(U,V).
\]
This choice is independent of the immersion. To see that it
has full measure, take a set of histories of positive measure
with uniform inverse domains on a fixed $V$ and centers in $U$.
In vertical coordinates the inverse polynomial products on
the slice through the center have diameter
$O(e^{-n\tau+o(n)})$. We can take the bound $e^{-n\beta}$
uniformly for large $n$ on a subset of positive measure,
shrinking the boxes first. Almost every history returns to
this set infinitely often by ergodicity. At each such time
$n$ the point at time zero belongs to $E_n(U,V)$. Disintegration
gives full conditional measure on almost every initial fiber.

Fix such a fiber $Y_{t_*}$ and a pair $U\Subset V$.
Every retained sheet contributing to this fiber comes from
the slice at $g^n t_*$. Its image is disjoint from those of
the other sheets by uniqueness of unramified inverses.

Cover the domain of $A$ by countably many relatively compact
boxes on which $A$ extends as an embedding to a larger box
and the inverse parameter $t$ is Lipschitz in the ambient
distance. Fix one such box, with room to enlarge it slightly
while retaining the Lipschitz bound. Let $\psi$ be a
nonnegative smooth cutoff supported in $V$ and equal to one
on $U$, restricted to the slice at $g^n t_*$. On the embedded
box the marking is
up to a fixed constant the measure
$T^p|_A\wedge B(t)$ on its image, with
$B$ as in Section~\ref{sec:strictlyap} for
the selected field. In the real case this
formula is slicing over the real axis, by
integration of the currents of $t=\tau$
over real $\tau$ and continuity of potentials.

For an inverse piece meeting the marking on
the smaller compact set, center $t$ at a
marked value $t_0$ on the piece, real in the
real case. On that piece inside a slightly
larger compact set the potential $|t-t_0|^2$
or $|\operatorname{Im}(t-t_0)|$ for $B(t)$
is bounded by $C e^{-s n\beta}$. Test with
$\psi\circ f^n$ on this sheet, extended by
zero. For large $n$ the sheet cannot meet the
boundary of the slightly larger embedded box
since that boundary is separated from the
smaller compact set. Thus integration by
parts bounds the mass on the smaller set
over $\sigma U$ by
\[
            C'e^{-s n\beta}
                 \int_{A\cap\sigma V} T^p\wedge (f^n)^*\omega ,
\]
working in the larger embedding and taking
$\omega$ from a projective embedding of $Y$.

Summing the integrals gives $O(d^n)$. Indeed
use an embedding from a multiple of the
polarization. The normalized pullbacks $d^{-n}(f^n)^*\omega$
have uniformly bounded local
potentials by the Green identity and the
bounded difference of the initial metrics.
One more integration by parts with a cutoff
on the domain of the embedding gives the
bound. On each compact piece the marking therefore assigns
to $E_n(U,V)$ mass at most
\[
                  C'' d^n e^{-s n\beta}.
\]
The series converges, so the limsup has zero mass. Taking
the countable unions over pieces and pairs proves the assertion.
\end{proof}

\section{Invariant germs in normal coordinates}
\subsection{Stationary germs in the fibers}\label{sec:stationjet}

We return to the invariant measures on germs constructed in
Proposition~\ref{intro:markedlimit}. Write $m=\dim Y-\dim Z$
for the fiber dimension in this section and $p$ for the
dimension of a germ. The following result rules out the case
where a marked graph cuts the fiber in intermediate dimension.

\begin{theorem}\label{intro:relativejetlaw}
Under the hypotheses of Theorem~\ref{intro:jetgroup}, let
$0<p<m$. There is no invariant probability on smooth complex
$p$-dimensional germs in the fibers of $\pi$ with point marginal
$\mu_Y$ that is approximable from below by local markings with
$T^p$.
\end{theorem}

Here the marking on each graph uses the restriction of $T$
to its fiber, as in Section~\ref{sec:graphic}. We first show
that an invariant law, even without the marking hypothesis,
is supported on coordinate planes in the normal chart of a
history. To use the density of inverse jets we must then show
that a plane of a given type determines the same germ for
almost every past at a point. The proof of this last assertion
in Sections~\ref{sec:graphproof}--\ref{sec:realtranslation}
also treats graphs that project isomorphically to a base germ.

From now on $a$ denotes a history in the total space $Y$,
with law $\widehat\mu$ over the equilibrium probability $\mu_Y$.
In the chart of $a$, $\Phi_a$ denotes the restriction
of the centered chart to that fiber and $\mu,T$ refer to
the conditional probability and the restricted current
on it. The identities of maps are in these coordinates
and the box is in this fiber, except when a total box
is specified. All typical histories are taken for
$\widehat\mu$.

By Theorem~\ref{thm:verticalexponents} we may order the vertical
exponents as $\chi_1<\cdots<\chi_m$. Give the
vector monomial $z^\alpha e_j$ weight
\[
                  \chi_j-\sum_i\alpha_i\chi_i.
\]
We use this convention for coordinate changes
and vector fields. For the dilation
$D_t z=(e^{t\chi_i}z_i)_i$, transport by $D_t$
multiplies this monomial by the exponential
of $t$ times its weight. Use the following
groups.
\begin{itemize}
\item $G^0$ consists of invertible polynomial
maps of weight zero, including the invertible
diagonal maps.
\item $N$ consists of the identity plus terms
of strictly positive weight, including
translations.
\item $N^-$ consists of germs at zero equal
to the identity plus terms of strictly negative
weight. When discussing finite jets we also
use the corresponding truncated group.
\end{itemize}
Positive terms in coordinate $j$ use only
earlier coordinates. The first two groups are
finite dimensional and $G^0$ normalizes the
other two. The group $N$ is unipotent, as
seen also from its faithful triangular action
on polynomials of weighted degree at most
$\chi_m$. Its Lie algebra $\mathfrak n$
consists of the positive weight fields. We
use the exponential and logarithm on unipotent
groups, which are mutually inverse polynomial
maps. The group $N G^0$ consists exactly of
the polynomial maps triangular by weights in
Section~\ref{sec:pastflag}. Throughout, a map
in such a group over $\R$ acts also on the
complexified coordinates.

For a sufficiently general germ $F$ at zero
there is a unique factorization
\begin{equation}\label{eq:ngfactor}
                        F=n r b,\qquad
              n\in N,\quad r\in G^0,\quad b\in N^- ,
\end{equation}
where juxtaposition denotes composition.

Remove the value by translation and factor
the linear part by ordinary lower, diagonal
and upper elimination. Remove those three
factors on the appropriate sides. At degree
$j\ge2$ the remaining terms separate by
sign of weight after subtracting the terms
already determined in smaller degrees. This
gives the factorization on the open of the
linear elimination, since after removing the
two polynomial factors the last germ is
holomorphic. In particular $n$ and $r$ are
rational in a jet of fixed finite order. We
write $[F]_+=n$.

Use $\Phi_a$ as in Section~\ref{sec:relreal}.
The map $L_a=\Phi_{Sa} f\Phi_a^{-1}$ on the
central fiber belongs to $G^0$, over $\mathbb F$.
For a fixed past chart $\psi$ on a total box,
on almost every contributing fiber use $C_t\psi$
from Section~\ref{sec:relexponents}. For two
histories following the same past in that box
and over the same $t$, all changes of charts
in the vertical variables are triangular by
weights over $\mathbb F$. In the real case this
follows from holomorphic uniqueness on the
conditional support. By part (c) of
Section~\ref{sec:pastentropy} and disintegration
over $t$, a typical past gives typical histories
over almost every point of the central fiber
locally for its conditional probability. In the
common product box the base inverses of all these
points are the same. This follows from the
submersion charts and local invertibility on the
base at every step.

\subsubsection{The action on each weight}

In addition to $V_b$ use $b$-jets of
holomorphic vector fields, including the
constant term, transported by pushforward.
This is a representation of invertible
$(b+1)$-jets at a point and has the indicated
weights of vector monomials. The groups of
equal weight are its Oseledets spaces in
$\Phi_a$ coordinates. Indeed substitution
and the derivative preserve the weight for
a map in $G^0$. The interval estimates, also
for inverses, give the exponential rate of
each block. This follows directly by dividing
the product maps by their weight dilations,
leaving subexponential bounds on the
coefficients in both directions. In this
representation too, a change in $N G^0$,
recentered at any point, takes a field of
weight $c$ to terms of weights at least $c$
and acts on the corresponding quotient by
its $G^0$ part. The derivative and the
substitution of the inverse both have this
property by addition of weights. A change
in $G^0 N^-$ at zero satisfies the reverse
inequality.

\begin{lemma}\label{lem:weightfixed}
For either representation, take an invariant
probability over the natural extension on
subspaces of a single weight block. In the
coordinates $\Phi_a$ it is almost surely
supported on subspaces fixed by $G^0$.
\end{lemma}
\begin{proof}
Identify the block with the two quotients in
\eqref{eq:twograded}, using the analogous
flags for the vector fields. The argument in
Section~\ref{sec:pastentropy} applies to both
representations on Grassmannians by taking
exterior powers. The coherent identifications
of the backward quotients follow from the
change of chart just checked. The corrections $C_t$ used above
act trivially on the backward quotients also
for fields. Thus in a fixed past chart $\psi$
on a total box, using the corrected vertical
coordinates on each fiber, there is a
constant probability on the backward quotient,
carried to the given law in the forward
quotient at almost every point. This holds
as well for $C_{\pi h x}\psi h$ for every inverse germ
$h$ to the box, with the same probability.

Fix a typical $x$ in the ball and use $\Phi_a$
at a history over $x$ to read the forward
quotient. The transported probabilities in
these coordinates are the images of the
constant probability by the $G^0$ factors of
\[
                     \Phi_a\circ(C_{\pi h x}\psi h)^{-1}
\]
with the source recentered. In fact if
the change is $b r n$ with $b\in N^-$,
$r\in G^0$ and $n\in N$ fixing zero, lift
a vector of the specified weight by
$n^{-1}$, which adds only higher weights.
Its image by $b r$ after cancellation has
only the specified or lower weights, and
projects to the image by $r$. This reverse
order of elimination is obtained by applying
\eqref{eq:ngfactor} to the inverse.

It suffices to use the finite jet open where
this factorization exists. By
Lemma~\ref{lem:relvalues} with $c=1$ the resulting
$r$ are real Zariski dense in $G^0(\mathbb F)$.
Indeed elimination is rational over the
ground field and its middle factor can be
prescribed arbitrarily. The stabilizer of the
constant probability therefore contains a
real Zariski dense subgroup, by taking
quotients of these elements.

On the exterior power the group $G^0$ acts
by triangular matrices with characters of the
diagonal torus on the diagonal. This follows
from ordinary degree filtration and then the
monomial basis. Outside a proper real algebraic
subset, distinct characters occurring here
have different absolute values. For each
such element in the stabilizer almost every
Pl\"ucker point is recurrent, hence an
eigenline. In fact the largest modulus present
in the vector dominates its iterates, and in
its generalized eigenspace the highest power
of the nilpotent part present dominates.
Use a countable real Zariski dense list of
these elements. The almost sure eigenline
condition extends to the entire group by
polynomial equations. In the real case the
real group is complex Zariski dense in its
complexification. This proves the claim
first over the ball, and then almost everywhere
by equivariance and ergodicity since all
$L_a$ belong to $G^0$.
\end{proof}

\subsubsection{Germs}

\begin{prop}\label{intro:stationjet}
Under the hypotheses of Theorem~\ref{intro:jetgroup}
take an invariant probability on smooth complex
$p$-dimensional submanifold germs contained
in fibers, projecting to $\mu_Y$. In its natural extension, in the normal
coordinates $\Phi_a$ of the point history,
almost every germ is a coordinate plane
$P_I$ on a subset $I$ of the exponents.
For each such subset of positive probability
there is no relation
\[
            \chi_j=\sum_{i\in I} k_i\chi_i,
        \qquad j\notin I,\qquad k_i\in\ZZ_{\ge0}.
\]
\end{prop}

We use the Borel structure from the Taylor jets as in
Section~\ref{sec:graphic}. Invariance under the forward map
does not determine the probability over each inverse branch.
For this reason we condition on the whole point history.

\begin{proof}[Proof of Proposition~\ref{intro:stationjet}]
For a germ take the image in $V_b$ of its point derivatives
through order $b$. For every $b$ Lemma~\ref{lem:weightsplit},
applied on the natural extension with the germs, shows that
this subspace splits by weights almost surely.

Apply Lemma~\ref{lem:weightfixed} to each
summand, conditioning on its dimension when
necessary. The projected point histories still
have law $\widehat\mu$ by ergodicity. The
subspace in $V_b$ is consequently fixed by
$G^0$. This holds for all $b$ at once.

The annihilators of these subspaces give the vanishing ideals
modulo successive powers of the maximal ideal and hence
determine the analytic germ, for instance by
writing it as a graph over its tangent space.
The full diagonal group preserves this germ.
Its tangent is therefore a coordinate plane
$P_I$, and changing the complementary
coordinates by diagonal scalars shows that
the graph functions vanish. A relation
as in the proposition would allow the
addition of the corresponding monomial in
component $j$ by an element of $G^0$,
contrary to invariance.

The subset $I$ is unchanged by the dynamics.
Conditional on the point history the
probabilities of the finitely many subsets
are constants, by ergodicity. We denote
these constants by $c_I$.
\end{proof}

We will also use two descriptions at a
variable point $z$ of the fiber box of $\Phi_a$.
For almost every $z$ the history over $z$
following the given inverse branches is
typical, in the sense of (c) in
Section~\ref{sec:pastentropy}. A change
between charts from two histories at the
same center belongs to $G^0 N^-$, since
the forward flags in all $V_b$ are identical.
Indeed test each point derivative on the
output coordinates as in the discussion of
real structures. For a fixed choice of
past the change at $z$ belongs instead to
$N G^0$ by Section~\ref{sec:pastflag}.
Consequently, for almost every $z$, there
is a unique $g(z)\in N$ with the following
property. It sends zero to the coordinates
of $z$ and carries the standard forward
flags to the actual ones in this chart.
It is the $N$ part of the change from the
normal chart at the history over $z$ to
the fixed chart. Uniqueness follows since
$N\cap G^0 N^-=\{1\}$. The flags through
any order greater than $\chi_m/\chi_1$
suffice.

The coordinate plane for that history is
thus read as $g(z)P_I$ in the fixed coordinates.
In any further holomorphic coordinates given
by a map $F$, the corresponding element is
\begin{equation}\label{eq:futureflagaction}
                           [F g(z)]_+
\end{equation}
where defined, by \eqref{eq:ngfactor}. In
particular for $F\in N G^0$ it is obtained
by multiplying $g(z)$ on the left by $F$ and
removing the $G^0$ factor on the right. The
same descriptions apply to normal charts
composed with unramified inverse germs, by
forward transport. The measurability statements
here and below can be taken on a common set
of full measure for countably many jets,
local branches and time shifts.

\subsection{A factor detected by horizontal germs}
\label{sec:horizontalfield}

Use $\pi:Y\dashrightarrow Z$ as in
Theorem~\ref{intro:jetgroup}, with a normal
polarized model of the base. Call a germ
horizontal if its tangent projects injectively
to $Z$. We will
construct one positive-dimensional factor $D$ with
the property that every invariant rational horizontal
distribution is tangent to its fibers. Here a rational
distribution is a subspace at the generic point and
horizontal means injectivity of its projection.
The same factor will work for all the laws of germs
in Proposition~\ref{prop:horizontalphase}.

\subsubsection{Vertical jets fixing the base}

Write $G_b^{\rm pr}$ for the group of centered
jets of order $b$ preserving the submersion,
with the induced change on the base allowed.
Restriction to the vertical fiber and projection
to the base are homomorphisms. Suppose a
rational projective section in a representation
of this group is invariant under $f$. The
stabilizer $G$ of its value in adapted frames
satisfies
\begin{equation}\label{eq:indepvertical}
   \ker(G\to G_b(Z))\longrightarrow G_b(\CC^m)
                       \quad\text{is surjective}.
\end{equation}
Here $G_b(Z)$ means the group of the centered
base jets in the chosen coordinates.

First the image of $G$ on vertical jets is
the whole group. To see this, project the adapted
frames to vertical frames. In a trivialization the
projected set at a general point is a translate of a
closed subgroup, invariant as a family under the
vertical jets of $f$. If the subgroup is proper,
choose on the vertical jet group a finite-dimensional
translation stable space of regular functions
containing $1$ and a nonzero equation of the subgroup.
Such a space exists by expanding the comultiplication
on the coordinate ring. Its subspace of equations of
the translate varies rationally in the point. For example
one may compute it in an adapted frame over an algebraic
extension of the function field and descend the unique
subspace. Its Pl\"ucker point in the vertical frames is
invariant under the return jets. By Theorem~\ref{intro:jetgroup}
the subspace is stable under all translations. All its
functions vanish somewhere in common, so they must all
vanish identically, a contradiction.

Project $G$ now to the pair consisting of the
vertical linear part and the full base jet.
In the calculation of \eqref{eq:rankonejet}
the second component has logarithmic derivative
times $s$ tending to zero. Indeed the base
change of the two-source map is the identity,
and the base jets of the adapted frames are
holomorphic and invertible through the source
points, evaluated at $s$ and $s^\lambda$.
Thus the Lie algebra of the image contains
a vertical rank one projection paired with
zero. By smoothness of algebraic group
surjections in characteristic zero, this
lifts to the Lie algebra of the kernel in
\eqref{eq:indepvertical}. Its image on
vertical jets is normal in the full group.
Its linear Lie algebra contains all rank
one projections by conjugation, hence all
matrices. Lift the Euler matrix in this
ideal. Its bracket with every homogeneous
field of degree $j>1$ has leading term
$\pm(j-1)$ times that field. Descending
from the highest degree proves that the
ideal is the full jet algebra. This proves
\eqref{eq:indepvertical} by connectedness.

\subsubsection{A common factor for the horizontal distributions}

\begin{lemma}\label{lem:horfield}
There is a rational factor $q:Y\dashrightarrow D$ with
$\dim D>0$ such that every invariant rational horizontal
distribution $\mathcal E$ satisfies
\[
                    \mathcal E\subseteq\ker dq
\]
at the generic point of $Y$. The factor can be chosen over
the geometric generic field before spreading out and taking
a generic complex realization.
\end{lemma}
\begin{proof}
Take a finite list of invariant horizontal distributions.
Their joint stabilizer in adapted frames satisfies
\eqref{eq:indepvertical}, by using the Segre embedding
of the product of the Pl\"ucker spaces. Its kernel on
the base fixes each distribution pointwise by
injectivity. The sum therefore contains no nonzero
vertical vector, since such a vector would be fixed
by the entire vertical linear group. Hence the sum is
horizontal. Taking a finite sum of maximum rank gives
an invariant rational horizontal distribution
$\mathcal E$ containing every other one. We include
the zero distribution among the choices.

The field $K$ of rational first integrals is
relatively algebraically closed by separability,
and stable by invariance. Except for finitely
many primes, every horizontal ramification
prime of any iterate is tangent to $\mathcal E$.
Indeed on the smooth open where projection is
injective on $\mathcal E$, at a general point
of such a prime the iterate has local form
$(s,w,t)\mapsto(s^e,w,t)$ with $t$ the base
coordinates, as in Section~\ref{sec:jetfull}.
The local transformations $s\mapsto\zeta s$,
$\zeta^e=1$, preserve the distribution by
invariance off the prime, hence also on it.
A vector with a nonzero normal component
would therefore put the normal line in the
distribution, impossible by injectivity.

By Lemma~\ref{lem:tangentprimes}, every component of $H_f$
horizontal over $Z$ is vertical over $K$. Such a component
exists, so $K$ has positive transcendence degree. Take a
polarized model $D$ of $K$ as in Section~\ref{sec:chowlift}.

For the assertion on fields of definition, first
make the construction over the algebraic closure
of a finitely generated field of definition, embedded
in $\CC$. Maximality of the distribution is preserved
on extension of algebraically closed constants. Indeed
an invariant horizontal distribution not contained
in it would be witnessed by a finite matrix of
rational functions, with the invariance equations
and the requisite nonvanishing minors. Specialize
its coefficients, keeping all these conditions.
This is impossible. The same specialization applied
to a nonconstant rational first integral, keeping
a nonzero differential, gives one over the smaller
field. Thus we can take a factor there and it retains
the required annihilation property at the complex
realization. The hypotheses pass between these fields by
Lemma~\ref{lem:realization}.
All these properties are unchanged on replacing
$Y$ by an equivariant birational model, by identifying
the tangent spaces at the generic point.
\end{proof}

\subsubsection{A test by polynomial graphs}

\begin{prop}\label{prop:horpoly}
Let a probability on horizontal smooth $p$-dimensional
germs, $p>0$, have point marginal $\mu_Y$ and be approximable
from below by local markings with continuous potentials as in
Section~\ref{sec:graphic}. Suppose there are a submersion
chart $\psi$ on a ball of positive $\mu_Y$-measure and an
integer $B$ with the following property. For almost every
marked germ, every unramified inverse branch of an iterate
taking its center into the ball sends the germ to a
polynomial graph of degree at most $B$ in $\psi$ over
some $p$ of the base coordinates. Include the identity for
centers in the ball. Then almost every marked germ projects
to a point of $D$.
\end{prop}

\begin{proof}
For a large order $b$ take the projective
Zariski closure $W_b$ of the indicated graph
jets at the origin in the Grassmannian of
truncated ideals, in Pl\"ucker coordinates.
We center by translation in $\psi$. The
dimension is at most a constant $C$ independent
of $b$, by parametrization by the polynomial
coefficients and the finite choice of
projected coordinates. Take homogeneous
equations in one sufficiently large degree
cutting out $W_b$, multiplying generators
by all necessary monomials.

At $x$ impose all pullbacks of these equations
by the inverse germs into the ball. They span
a subspace of a fixed finite dimensional
representation. At almost every $x$ this
subspace is rational in $x$ and invariant
under $f$. Here are details. Take a smaller
ball of positive measure where the maximum
evaluation rank on the support is given by
a fixed finite list of germs. On it the
span is holomorphic. Any further equation
there belongs to the span as germs by
holomorphic uniqueness. At a return between
support points of the smaller ball the
spans are identified by composition and
equal dimension. Apply the continuation argument of
Lemma~\ref{lem:reltransport} to the Pl\"ucker point of the
span. For projectable jets use rational frames given by
submersion coordinates. The matrices of transport and their
inverses are rational in these jets with the same divisorial
bounds as in that lemma. This gives a rational span. For
every sufficiently large $n$, mixing gives a return of length
$n$ to the smaller ball. The identity on the return domain
extends rationally, so the span is invariant under $f^n$.
Two consecutive values of $n$ give invariance under $f$.
Almost every point has
an inverse germ to the smaller ball and
the same maximum rank, so there the
rational span agrees with the actual one.

Take the common zero locus of this span,
retaining jets of smooth horizontal germs.
It contains the marked jets almost surely.
Its dimension is at most $C$ at a general
point since we can use any one inverse
germ to get the bound at almost every point,
and the loci are constructible. At a fixed
general point use the stabilizer $G$ of the
span, and let $G'$ be the identity component
of the kernel on base jets. By
\eqref{eq:indepvertical} its vertical jet
image is full, since the target is connected.
We show that $G'$ fixes the tangent of every
jet in our locus.

Let such a tangent be the graph of a map
$L:U\to\CC^m$ on a $p$-space in the base.
The orbit consists of jets with the same
projected base germ to order $b$.
In linear coordinates the action on the
slopes is $L\mapsto A L+B'|_U$, with all
$A\in\mathrm{GL}_m$ occurring. If this orbit
of slopes is nonconstant, its evaluations
at each general $u\in U$ are Zariski dense
in $\CC^m$. Indeed the connected affine
group acting at $u$ surjects onto
$\mathrm{GL}_m$. Its translations form
either the whole vector group or zero by
normality and irreducibility. In the latter
case a lift of a nonidentity scalar matrix
commutes with all elements. Its unique
fixed point is therefore fixed by the group,
and the action centered there is the full
linear action. This proves the claim.

Choose in advance $C+2$ increasing orders
starting at one, the last at most $b$, such
that for each consecutive pair $n,N$ the
dimension of the vertical jet group of order
$N$ exceeds that of the entire group of
order $n$ on $Y$. This is possible because
$C$ is fixed. For some such pair the
$G'$-orbit of the given jet has the same
dimension when projected to orders $n$
and $N$. The Lie algebra stabilizers are
therefore identical at these orders.
The same is true at every point of this
orbit. Thus a field in the Lie algebra of
$G'$ vanishing through order $n$ must
preserve every orbit jet through order $N$.
There is such a field nonzero through order
$N$ on the vertical fiber, by the dimension
inequality and surjectivity.

This field has zero base component. Write
the common projected base germ in coordinates
$u$ on $U$ and restrict the field to its
inverse image, a series in $u$ and the
vertical variables $v$ through order $N$.
Preserving a graph over that germ means
that the restricted field vanishes on the
graph to this order. Its first nonzero
homogeneous part must then vanish at
$(u,L'u)$ for every slope $L'$ in the orbit.
By the density just proved it vanishes
identically, contrary to the nonzero
restriction at $u=0$.

The span of all the indicated tangents is
still horizontal. Indeed $G'$ fixes each
tangent pointwise since it fixes the base.
A vertical vector in their span is fixed
by the full vertical linear group, hence
zero. Taking the span of this constructible
family gives an invariant rational
distribution on a dense open. One can
take a maximal independent list over the
algebraic closure of the function field
and descend its unique span.

By Lemma~\ref{lem:horfield} the differential
of the projection to $D$ annihilates the
marked tangents almost surely. On almost
every graph in each approximating marking
this forces constancy as a germ almost
everywhere, by holomorphic uniqueness
since the plaque measures charge no proper
analytic subsets. Taking the losses to
zero proves the proposition.
\end{proof}

\subsection{The graph over a prescribed base germ}
\label{sec:onegraph}

Keep the hypotheses on $\pi:Y\dashrightarrow Z$ and
the choice of $D$ in Section~\ref{sec:horizontalfield}.
Here $\mu$ is the equilibrium probability on $Y$. The
variable $a$ will again indicate a history. For the
relative dimension we use $\dim Y-\dim Z$ explicitly.

Let $K_0'$ be a compact metrizable abelian
group with a dense cyclic rotation $R$,
including the trivial group, and give it
Haar probability. We call its coordinate
$\kappa$. Use a further polarized rational
projection $\sigma:Z\dashrightarrow Q$,
possibly to a point. The centered normal
charts on $Y,Z,Q$ are adapted to both
projections as in Section~\ref{sec:relreal}.
We require that the charts on $Q$ depend
only on the present point and satisfy the
tempered estimates, weight zero dynamics
and triangular comparisons there. We may
use such prescribed charts by completing
the projected coordinates in that section.
Indeed their transition from normal
coordinates at the same center has weight
zero by the same past and future comparison.

The rotation records the change of the projected germ under
iteration. For instance, in Section~\ref{sec:phase} the
tangent plane on an abelian quotient moves under powers of a
unitary map. The closure of the cyclic group it generates
supplies $K_0'$.

\begin{prop}\label{prop:horizontalphase}
Let an invariant probability on points $x\in Y$, phases
$\kappa\in K_0'$ and smooth horizontal $p$-dimensional germs
at $x$, with $p>0$, project to the product of $\mu$ and Haar
probability. The action on the phase is $R$. Assume the
following.
\begin{enumerate}
\item Almost surely the germ projects to a prescribed smooth
germ in $Z$ depending measurably on $\pi x$ and $\kappa$.
This projected germ is the full local inverse image under
$\sigma$ of a smooth germ in $Q$.
\item The probability is approximable from below by local
markings with $\pi^*T_Z^p$, with $\kappa$ constant on each
graph and included in its label.
\end{enumerate}
Then almost every germ projects to a point of $D$.
\end{prop}

For full sections over $Z$ one takes the trivial rotation
and $Q$ a point. We prove uniqueness given the history below.
Proposition~\ref{prop:pastindependent} will then allow us to
apply Proposition~\ref{prop:horpoly}.

\subsubsection{Data of a single weight}

Use the product of the point history space
with the rotation, writing $a$ for a history
when the meaning is clear. The product is
ergodic since the point system is mixing.
The conditional probability argument of
Section~\ref{sec:pastentropy} works with
$\kappa$ known throughout. Indeed adjoin its
sigma field to every conditioning past in
that calculation. It is unchanged under
time shift, and the finite entropy name
estimates and the generation assertion with
this sigma field still apply. This works
also for the spaced partition used there. The full product need only be ergodic for
the original step.

We use the following consequence. An
equivariant datum consisting of a subspace
of one weight block, or an invariant law
on such subspaces, can be read in the forward
quotient from the present point and $\kappa$,
and in the backward quotient from the past
atom and $\kappa$. This follows just as in
Section~\ref{sec:pastentropy} for both the
point derivatives and vector field jets. In the latter
case the calculation in Section~\ref{sec:stationjet}
uses only the weight filtration and applies with repeated
weights, leaving the whole general linear group on each
diagonal block.
We may use a finite tuple of blocks jointly,
by taking the product of Grassmannians in
Pl\"ucker coordinates and the Segre embedding.
The tensor of exterior powers has only one
exponent. The same argument works over the
reals. Dimensions can be fixed on invariant
events and countably many orders treated
simultaneously.

Thus if we use charts of two histories at
the same center with the same $\kappa$,
the datum in their coordinates is identified
by the weight zero part of their transition
in $G^0N^-$. For two typical centers of
the same past atom, with $\kappa$ fixed, it
is identified by the weight zero part of
the transition in $NG^0$. Here we use all
coordinates, with blocks of equal weights,
and the subgroups of the indicated groups
preserving the projections where needed.

\subsubsection{Uniqueness over the history}

In the natural extension with the germs the
point histories and the rotation have product
law. This follows already from the marginal
at each negative time since the forward
points and the present rotation coordinate
are then determined. Conditional on this
product the germs in normal coordinates
are invariant under the weight dilations.
Indeed Lemma~\ref{lem:weightsplit} applies to their jet
subspaces, just as in Proposition~\ref{intro:stationjet}. In
particular they are polynomial graphs of
bounded degree over a choice of $p$ base
coordinates. To see this choose a subset of the given base
coordinates projecting
the tangent isomorphically, separately in
each weight. The graph functions are
homogeneous for positive weights. Their
projected germ $B$ is likewise homogeneous
and is fixed given the history and $\kappa$.
The conditional law on the homogeneous
graphs is identified under both changes of
history of the preceding subsection, using
the joint data of their jet subspaces.

We claim that the graph itself is fixed
almost surely given the history and $\kappa$.
Otherwise sample two graphs independently
given these data. On an invariant event of
positive probability they first differ as
sections over $B$ in some fixed ordinary
order $n$, with a nonzero difference in
a fixed vertical coordinate of weight $\chi$.
Indeed the homogeneous graphs agree at the
origin. At the first different order their
difference is a symmetric tensor on $T_0 B$
with values in the vertical tangent. Under
a change of weight zero it transforms by
the linear base map on $T_0 B$ and the
vertical linear part on the output, by
cancellation of all lower coefficients.
The output at weight $\chi$ is a single
line by Theorem~\ref{thm:verticalexponents}.
Normalize on this event. The base histories
with $\kappa$ retain their law by ergodicity.

Fix a typical past chart $\psi$ and a
typical $\kappa$, on a sufficiently small
box. The conditional law of this nonzero
tensor in the past frame is a fixed
probability $\nu$ on a vector space.
It is unchanged by correcting the vertical
coordinates by $C_t\in N$ when taking the
vertical linear quotient. At almost every
$x$ of the box compare the past frame
with all frames obtained from inverse
germs $h$ to the box. In the latter use
the fixed past at the target with phase
$R^{-l}\kappa$ for a branch of length $l$.
We may impose the almost everywhere
conditions for this countable list of
phases at once. Equivariance in the forward
quotient gives
\begin{equation}\label{eq:horprob}
            \nu=(s_h(x) B_h(\pi x))_*\nu_l .
\end{equation}
Here $\nu_l$ is the fixed tensor law in
the target past chart for that phase,
$B_h$ is the induced linear isomorphism on
the symmetric input tensors, and $s_h$ is
the scalar on the vertical output, with
the direction of transport chosen toward
the original past frame.

We justify the dependence of the factors.
At $x$ use a typical normal chart $\Phi$
to express the forward quotients. Transport
from the past frame of $\psi h$ to these
quotients uses the middle factor of
$\Phi(\psi h)^{-1}$, with the source
recentered, in the order $N^-G^0N$ as
in Lemma~\ref{lem:weightfixed}. Equivalently
use the inverse of the middle factor of
$\psi h\Phi^{-1}$ in the order $NG^0N^-$.
Divide by the corresponding transport
for the identity branch.

We can take $\Phi$ along the past of
$\psi$ at $x$. The projection of this
past depends only on $\pi x$ in the box,
since the projected inverse choices are
fixed there. The comparison on the base
therefore depends only on $\pi x$ and the
base branch, using the prescribed base
germ. On the vertical blocks the linear
elimination restricts to the elimination
of the vertical matrices, since all maps
preserve the projection and the factors
can be computed in the subgroup of block
maps preserving it. More explicitly solve
first on the base and the vertical kernel,
then solve the off-diagonal entries, or use
uniqueness of elimination applied to the
induced flags on the subspace and quotient.
Thus up to the common nonzero factor from
the identity branch, $s_h$ equals the inverse
of the pivot of weight $\chi$ in the centered
vertical derivative of $\psi h\Phi^{-1}$.
This pivot is the same with the vertical
correction $C_{\pi h x}$, by lower triangularity
with ones on the diagonal. All these pivots
are defined almost everywhere by transversality
of the two flags on the relevant histories.

Let $\operatorname{med}(\eta)$ denote the lower median of the norm for a
probability $\eta$ on the tensor space. For $t=\pi x$,
\eqref{eq:horprob} gives
\[
          |s_h(x)|=\frac{\operatorname{med}(\nu)}{\operatorname{med}((B_h(t))_*\nu_l)} .
\]
Both medians are positive and finite since neither law
charges zero. Thus $|s_h(x)|$ is constant along the source
fiber for each branch. Multiplying the corrected target frame
by this number makes the absolute value of its pivot at $x$
the same for all branches. If the pivot is the $j$th one
and $\Delta_j$ denotes the $j$th leading minor, with
$\Delta_0=1$, the rescaled matrices at $x$ therefore satisfy
\[
                |\Delta_j|^2=c(x)^2|\Delta_{j-1}|^2
\]
for a common $c(x)>0$. This is a proper real algebraic
condition of bounded degree, also after a fixed change of
source frame at $x$. On almost every contributing fiber
this contradicts the last assertion of
Lemma~\ref{lem:relvalues}. This proves uniqueness. We write
$P=P_{a,\kappa}$ for the resulting homogeneous
graph in centered coordinates.

\proofpart{Independence of the inverse orbit and rank growth}

\section{The conditional measure on polynomial graphs}\label{sec:graphproof}
\subsection{The dependence of the germ on the past}\label{sec:pastdependence}

Theorem~\ref{intro:relativejetlaw}
and Proposition~\ref{prop:horizontalphase} will follow from
the same statement. In both problems the history $a$ is a
history on $Y$ with marginal $\mu_Y$. Use the shift $S$
on histories, including the rotation when present.

\heading{Vertical germs}
Here $0<p<\dim Y-\dim Z$. Work in the restriction of the
normal chart $\Phi_a$ to the fiber at time zero and condition
on its base point. Put $m=\dim Y-\dim Z$ and let $\mu$ be
the conditional probability on this fiber. Take one of the
planes $P_I$ of positive conditional probability $c_I$ in
Proposition~\ref{intro:stationjet}. Set $P=P_I$,
$\lambda_C=(T|_C)^p$ for each smooth graph $C$, and take the
rotation and the projection to $Q$ to be trivial.

\heading{Horizontal germs}
Use the setting of Proposition~\ref{prop:horizontalphase}.
Here $m=\dim Y$, the chart $\Phi_a$ is on the total space,
$\mu=\mu_Y$, and $\lambda_C=(\pi^*T_Z|_C)^p$. The graph $P$
is the unique homogeneous graph in that chart given the
history and the rotation coordinate $\kappa$. We regard
this as a single type $I$ of probability $c_I=1$.
Its projection $B$ in the base chart is the full preimage
of its projection to $Q$. We write $P_I=P$ also in this
case when discussing the two settings together.

\begin{prop}\label{prop:pastindependent}
Under the assumptions of the respective statements,
fix a type of positive probability. Then the germ
$\Phi_a^{-1}P$ is determined almost surely by the present
point and $\kappa$.
\end{prop}

For a fixed past we will disintegrate $\mu$ along the
polynomial graphs. The measure on each graph is prescribed,
so a change of past can affect only the transverse measure.
We will show in Section~\ref{sec:orbitproof} that a
change moving the germ produces a continuous family of
translations of this transverse measure. In
Section~\ref{sec:realtranslation} the extra parameter will
contradict Lemma~\ref{lem:relparameter}. Once the germ is
independent of the past, the polynomial test rules out
vertical germs and Proposition~\ref{prop:horpoly} applies
to horizontal germs.

Use the groups $N,G^0,N^-$ of Section~\ref{sec:stationjet},
with $\chi_1\le\cdots\le\chi_m$ the exponents in the
chart in use. In the horizontal setting use block
elimination by equal weights and restrict to maps preserving
the projections, so that the $Z$ coordinates depend only on
$Z$ and the $Q$ coordinates only on $Q$. All eliminations
respect these conditions by uniqueness, or by solving first
on the quotient and then on the kernel at each weight and
degree. Use complex groups even when there are real coordinates
on the vertical fibers.

Two centered charts at the same point differ by $G^0 N^-$.
Two charts along a common past differ by $N G^0$. In both
cases the weight zero part identifies the two graphs $P$
and any equivariant subspaces of individual weight blocks of
vector field jets. For the vertical planes this follows from
Proposition~\ref{intro:stationjet} and Lemma~\ref{lem:weightfixed}.
For the horizontal graphs use Section~\ref{sec:onegraph}.
In a fixed past chart write $g(z)\in N$ for the positive part
of the change from the centered chart at $z$. This reads the
forward flags as in \eqref{eq:futureflagaction}. The graph
through $z$ for that past is $g(z)P$.

\subsection{Disintegration in the charts of inverse paths}
\label{sec:planecondition}

The approximation by markings concerns the original law
on germs. Conditioning on an inverse path could in principle
introduce a density varying along a graph. The next lemma
shows that the coefficient is constant on the whole part of
the graph in a smaller box, even if that part is disconnected.

\begin{lemma}\label{intro:planecondition}
In either setting of Proposition~\ref{prop:pastindependent},
in the chart of almost every history and phase, for each
type of positive probability we have
\begin{equation}\label{eq:planecondition}
           d\mu(z)\,\delta_{g(z)P_I}(dC)
                   =d\lambda_C(z)\,d\tau(C)
\end{equation}
on a smaller open box of the chart, with
graphs $C$ considered as whole polynomials.
The transverse measure $\tau$ is supported on graphs with
positive marking in the box. It is unique there. Indeed the
graph marginal of the joint measure on a box $B$ is
$\lambda_C(B)\,d\tau(C)$, so division by $\lambda_C(B)$
recovers $\tau$. Restricting to $\lambda_C(B)\ge 1/j$ for
$j=1,2,\ldots$ shows that $\tau$ is $\sigma$-finite.
\end{lemma}

\begin{proof}
Disintegrate the law $\eta$ over total point and phase
into probabilities $\eta_{y,\kappa}$. In the vertical case
disintegrate the approximations over the present base
point. In the horizontal case use the phase. In either case
each graph has a single parameter value for this projection.
Weight each graph by the mass of its marking, disintegrate
over the projected probability and divide by that mass
on graphs where it is positive. This again gives an integral
of markings. Exhaust by lower bounds on the mass to obtain
finite parameter measures. With a summable sequence of losses
the conditional approximations have summable losses almost
surely by Fubini.

Let $a$ be a typical point history, with inverse
branches $\sigma_n$ on a fixed ball $B$ at $x_0$.
In local coordinates use the conditional law
\begin{equation}\label{eq:finitelaw}
                d\mu(z)\,(f^n)_*\eta_{\sigma_n z,R^{-n}\kappa}
\end{equation}
on points and germs in $B$. The action is
by local isomorphisms. On the natural extension
of the system with the germs, conditioning on
the phase and the point history from $-n$ through zero
amounts to just this formula in the given
sheets, since these points are determined
by the one at $-n$. By martingale convergence
the conditional laws on germs converge weakly
in the jets at almost every history and phase to
\[
                        \sum_I c_I\delta_{g(z)P_I}
\]
in the chart of $a$. Here one can compactify
each finite jet space by the Grassmannian
of subspaces in $V_b$, and use a countable
set of tests on the product. By (c) in
Section~\ref{sec:pastentropy}, conditioning the past atom on
the present base in the vertical case, and by Fubini in the
phase, this convergence
holds for almost every $z$ on a sufficiently
small $B$ for almost every $a$. We work in
the $\Phi_a$ coordinates, shrinking $B$ to
a relatively compact polydisc.

Denote by $\mu_{-n}$ the point law at
the source. For vertical germs it is the law on the
fiber through $x_{-n}$, and for horizontal germs it is
the total equilibrium law. On the sheet over $B$ one has
\[
 (f^n)_*(\mu_{-n}|_{\sigma_n B})=d^{-mn}\mu|_B,\qquad
 (f^n)_*(\lambda_C|_{C\cap\sigma_n B})=
           d^{-pn}\lambda_{f^n(C\cap\sigma_n B)} .
\]
The first equality on fibers uses \eqref{eq:spanpush} and
the balance identity following it. The second uses
$(f^n)^*T=d^nT$, or the same identity on $Z$ pulled
back by $\pi$. To recover the point marginal on $B$ we
multiply the transported joint measure by $d^{mn}$. Each
graph already contributes $d^{-pn}$, leaving a factor
$d^{(m-p)n}$ on the parameter measure. With this factor a
source marking dominated by the source law gives a
submeasure of \eqref{eq:finitelaw}. We next establish the
extension of the graphs needed to pass to the limit.

\subsubsection*{Extension of a limiting graph}

Sample a history and phase with their product law. At
time $-n$ sample a germ from the conditional law at that
point and phase, by taking a second past independently and
choosing a type with probabilities $c_I$. In the chart
of the first past at $-n$ the sampled germ is $bP_I$ with
$b\in N^-$. Indeed the weight zero part of the transition
identifies the two graphs, and we may move it to the right
since it normalizes $N^-$. Here $P_I$ is in the coordinates
of the first past at time $-n$.
One can use a representative $b$ holomorphic
with locally bounded inverse by using the
actual transition and removing the weight
zero part on the right.

Choose approximating sums of markings with
summable losses. At the source one can record
also the marking or the unused part by
disintegrating this decomposition over the
germ and point. For each sum, outside a set
of arbitrarily small probability in the
marked part we have a fixed positive lower
bound for the margin inside its open box,
and for the radii in the source charts on
which the parametrization by $b$ agrees with
the given marked graph. We can take fixed
upper bounds for these charts on smaller
balls and for $b$ there. This follows by
exhaustion since the germs agree and the
charts are local isomorphisms. The distribution
at the source is independent of $n$, including
both pasts before the choice of a marking.
Use summable exceptional probabilities and
a deterministic subsequence of $n$ increasing
so fast that the logarithms of all these costs
are $o(n)$.

Write $P_n$ for the polynomial product to
time zero along the first past in its own
normal charts. The maps
\[
                         P_n b P_n^{-1}
\]
tend to the identity on each bounded set
with all derivatives for almost every such
sequence of samples along the subsequence.

In fact write $P_n=D_n R_n$ with $R_n$
and its inverse of subexponential coefficient
size by Section~\ref{sec:pastflag}. The
negative terms through any fixed order in
$R_n b R_n^{-1}$ are exponentially suppressed
by conjugation with $D_n$, and there are no
other terms besides the identity. For order
$k$ with $(k+1)\chi_1>\chi_m$ the remaining
tail is bounded on each fixed ball by
$\exp((\chi_m-(k+1)\chi_1)n+o(n))$, by
Cauchy's inequalities on balls of radii
$e^{-o(n)}$. Also $P_n^{-1}$ takes bounded
sets into the domains with the source margins
just imposed.

These assertions on samples hold conditionally
at almost every point history with errors
tending to zero in conditional probability,
by summability and disintegration. Thus for
almost every $a$ they hold for the histories
over almost all $z\in B$ following the given
branches. The chart at this latter history
is related to $\Phi_a$ by a fixed polynomial
$g(z)r(z)$ with $r(z)\in G^0$. Consequently
the transported graph of type $I$ converges
on bounded parameter sets to $g(z)P_I$.
Here and below an assertion of convergence
for the samples allows the exceptional
conditional probabilities tending to zero.

Use as parameters the coordinates indexed by $I$ for the
vertical plane. For the horizontal graph choose $p$ base
coordinates in the fixed chart projecting its tangent
isomorphically, weight by weight. In each case projection
of $P_I$ to the selected coordinates is a polynomial
isomorphism. This remains true after applying $g(z)$ since
the induced change of parameters consists of translations
and additions from lower weights. Precompose with the polynomial
inverse. On a disc strictly larger than the
projected box the projected parametrizations
tend to the identity, so over the projected
box and a fixed margin they admit inverse
graphs converging to this polynomial graph.
These graphs, wherever they meet $B$, belong
to the transported marking on its selected
sheet, even on different components of the
intersection with $B$.

Indeed the image of $B$ by $\sigma_n$ has
exponentially small diameter and lies in
the chart at the source of the sampled
history, whose radius is tempered. In that
chart the formula for $\sigma_n$ is
$P_n^{-1}(g(z)r(z))^{-1}$ on all of $B$,
by equality as germs and analytic continuation.
The same observation puts the inverse image
in the source marking box. The polynomials
used to extend parameters outside $B$ do
not require an extension of the ambient chart
at time zero.

\subsubsection*{Passing the marking to the limit}

Use an exhaustion by bounded closed sets of polynomial graphs
of type $I$. In the vertical case use all graphs over the
$I$ coordinates with complementary components of weighted
degree strictly smaller than the corresponding output weight.
In the horizontal case allow equality with the output
weight and use the selected base coordinates. These bounds
follow by triangular substitution.
Use compactly supported cutoffs
$0\le\theta\le1$ increasing to one in $B$.
Fix a coefficient bound $M$ and a lower
bound $b_0>0$ on $\int\theta\,d\lambda_C$.
For the finite markings retain all extended
graphs over a slightly larger projected box
which are within $\epsilon_n$ of the bounded
polynomial family and have this integral
at least $b_0$. Test the distance on a
closed polydisc with a margin to the projected
box. One can choose $\epsilon_n\downarrow0$
slowly along a further subsequence by the
conditional convergence above and integration
in $z$, for the fixed ball and bounds.

For each source graph count each distinct
extension only once, requiring membership
in the transported graph throughout its
intersection with $B$. Two such extensions
cannot give the same marked germ unless
identical. The count is measurable. For
example enumerate the local sheets over a
countable dense set of projection values
where they meet $B$ transversely, retaining
each analytic continuation once. The local
inverses are measurable by the implicit
function theorem on countably many charts
of uniqueness. Extension can be tested by
the Taylor series on chains of rational
polydiscs and agreement on overlaps.
Membership throughout $B$ can be checked
on a dense set of graph points there since
the inverse image stays in the open domain
of the original defining equations, when
the sheet is inside the original marking box.
We may require that $\sigma_n B$ lie in
that box by the preceding paragraph.

The counting measure integrated with the
scaled source weights has mass at most
$1/b_0$, since the joint marking is dominated
by \eqref{eq:finitelaw}. Take a weak limit
on smaller discs still containing the projected
box. It is carried by the indicated polynomial
graphs. Graph marking is continuous there
on compactly supported tests on points and
jets, by holomorphic convergence and local
uniform convergence of the pulled back
potentials, as in Section~\ref{sec:graphic}.
The resulting joint measure is thus bounded
above by the martingale limit, and can use
only its type $I$. In the vertical case this follows since
the successive ranks of projection of the tangent to the
first $j$ coordinates recover $I$. In the horizontal case
there is just one type. Conversely it dominates that type on the
strictly smaller range of coefficient sizes
$<M$ and plaque integrals $>b_0$, by retention
of the samples there and testing with
nonnegative continuous functions.

The center belongs to the support of the
plaque measure for $\eta$-almost every
germ, by the approximation assumption itself.
Thus the same holds for the conditional
graphs at almost every history, and in the
fixed chart at almost every $z$ as before. Increasing the
coefficient bound $M$ and decreasing $b_0$ to zero therefore
exhausts the type $I$ part. On each of the strict ranges the
limit marking agrees with this part by the two inequalities
above. The range is determined by the graph alone. Restrict
each of the resulting parameter measures to the graphs
entering the exhaustion at that step and add them. The
corresponding joint measure is
$c_I\,d\mu(z)\,\delta_{g(z)P_I}(dC)$. Division by $c_I$
gives \eqref{eq:planecondition}.
On overlaps the transverse measures are
identified by uniqueness on graphs with
positive mass. The polynomial label is
recovered measurably from the germ by its
Taylor coefficients, so the comparisons
on labeled measures follow from those
on germs.
\end{proof}

We shall freely restrict \eqref{eq:planecondition}
to smaller balls. One can choose the boxes
and transverse laws measurably in $a$. Use
a countable choice of radii in the charts
and divide the projected joint measure by
the mass of a fixed positive test on the
plaques where this is nonzero. One may
exhaust the box by such tests. Equality of
the measures is tested on a countable dense
list of compactly supported functions.

\subsection{Coordinate changes preserving a graph}
\label{sec:plaquegroup}

Fix a type with $c_I>0$ and abbreviate $P_I$ to $P$.
The history $a$ includes the phase $\kappa$ throughout the proof
of Proposition~\ref{prop:pastindependent}. The law on these
histories is ergodic. Write $L_a$ for the weight zero
polynomial from the chart of $a$ to the chart of $Sa$ induced
by $f$. Write $\delta_L$ for conjugation under a weight zero
polynomial $L$ and $\operatorname{Ad}_L$ for its action on fields.

\subsubsection{Centering at a marked point}

Condition on a past atom as in Section~\ref{sec:pastentropy}
and on the phase. In the vertical setting also condition on
the present base point. Near a typical center the histories
so obtained are parametrized by their present points with
law proportional to $\mu$. This follows from (c) there,
using also \eqref{eq:spandis} for the vertical setting.
The changes of the normal coordinates are triangular by
weights, as germs. We may use countably many
fixed charts on the atom, covering almost
all its centers. Indeed take a countable
subcover of the local boxes with the inverse
paths of the atom, using (c) there.

In these charts the local formula for $g$ and
\eqref{eq:planecondition} hold. In any one
of them, condition on a polynomial graph $C$
and then mark its points by $\lambda_C$.
At almost every marked $z$, the history is
typical, $g(z)P=C$, and $g(z)$ is a point of
support of the distribution of $g$ on the
graph. This last assertion is the full measure
property of the support on a separable metric
space. The value $g(z)$ itself records the
point by evaluation at zero.

Change to the normal coordinates centered
at this marked point. If the change from
the new chart to the old one is $g(z)r$,
$r\in G^0$, then the new values at other
points $z'$ are
\begin{equation}\label{eq:changealong}
                   r^{-1}g(z)^{-1}g(z')r.
\end{equation}
These assertions localize to germs of
neighborhoods. Thus for almost every history,
the origin with its chart is a typical marked
point in exactly this sense. In particular
$\lambda_P$ has the origin in its support,
and the image of $\lambda_P$ by $g$ has
the identity in its support. We may use the
same reasoning for countably many additional
full measure conditions on histories.
This use of conditional probabilities also
shows that changes of a measurable version
of the flags on a null set do not affect the
assertions at a typical marked point.

\subsubsection{The groups defined by the plaque and the ambient measure}

Let $H_a$ be the complex Zariski closure of the support
of the distribution of $g(z)$ under $\lambda_P$ on $P$
locally at the identity. Define $M_a$ in the same way
with $\mu$ on the whole box. Thus in each case we
restrict to successively smaller neighborhoods of $1$
in $N$ and take the eventual algebraic closure, which
exists by Noetherianity. By the preceding centering
and \eqref{eq:planecondition} we have
\begin{equation}\label{eq:centralH}
            1\in H_a\subset M_a,\qquad H_a P=P .
\end{equation}
Indeed the full measure assertion for $M_a$ on a fixed
past box can be used at a typical marked point by
conditioning first on the graph. For the inclusion of local
closures one uses countably many neighborhoods and a
countable base of open sets in $N$. The conditional support
of $g$ on a typical graph lies in the support for $\mu$ in
that box. Translation as in \eqref{eq:changealong} gives
the same inclusion after centering.
These sets are measurable in terms of equations
of each bounded degree. For instance take
kernels of Gram matrices of evaluations of
monomials on bounded neighborhoods, then
the increasing limit of the kernels.

In the algebra of polynomials on $N$ give
the coefficient coordinates the positive
weights of their vector monomials. The
spaces of bounded weighted degree are finite
dimensional, stable under left translations
and conjugation by $G^0$. This follows
by substitution or by writing the group
law as a polynomial homogeneous for the
dilations with nonnegative weights in its
two arguments.

We have
\[
                    H_{Sa}=L_a H_a L_a^{-1}.
\]
Indeed $L_a$ identifies the central graphs and scales the
marking by a constant. On $N$ it acts by conjugation. Thus the ranks of the
equation spaces in each bounded weighted
degree are constant almost surely. The
equation spaces split by weights by
Lemma~\ref{lem:weightsplit}.
On weighted homogeneous polynomials of
weight $w$ the transport of equations has
exponent $-w$, since dividing the products
of $L$'s by their dilations leaves subexponential
bounds in both directions. It follows that
$H_a$ is invariant under all the dilations.

For almost every marked $z$ sufficiently
close in $g$ value to the identity,
\eqref{eq:changealong} gives
\[
              g(z)r H_{a_z} r^{-1}\ \subset\ H_a ,
\]
where $a_z$ is the history following the
same inverse paths at $z$. Indeed a
neighborhood of $g(z)$ still lies in the
neighborhood giving the closure at the
identity. This inclusion is equality by
the just proved equality of ranks, since
both transformations preserve the spaces
of bounded weighted degree in both directions.
In particular $g(z)^{-1}H_a$ is homogeneous.
Writing $\delta_t$ for conjugation by $D_t$,
we obtain
\[
                g(z)\delta_t(g(z))^{-1}H_a=H_a .
\]
Let $t\to-\infty$. The left translation
stabilizer of $H_a$ is a closed algebraic
subgroup, as is seen by testing its equations
on all points of $H_a$, for translation
and inverse translation. It therefore
contains $g(z)$ and then $H_a$ itself.
Conversely it is contained in $H_a$ since
$1\in H_a$. This proves that $H_a$ is a
subgroup.

The same proof using all points in the box gives the
subgroup assertion for $M_a$. The Lie algebras of both
groups are graded and the spaces in each weight are
equivariant in the corresponding blocks of the vector
field jets. Use any truncation above $\chi_m/\chi_1$.
By Section~\ref{sec:pastdependence} the two groups are
therefore identified by the weight zero parts of both
types of transition. We use that a subgroup of a
unipotent algebraic group in characteristic zero is
determined by its Lie algebra if it is algebraic. Every
element belongs to its one-parameter subgroup in it,
by taking the Zariski closure of the integer powers.
Also $H_a(0)$ is Zariski dense in $P$. Indeed it contains
the points $z=g(z)(0)$ for a set of positive $\lambda_P$
mass by the definition of $H_a$, and this measure does
not charge proper analytic subsets. We omit the subscript
$a$ when working in one chart.

\subsubsection{The transverse space}

Write $\mathfrak h$ for the Lie algebra
of $H$ and use the space of left cosets
$M/H=\{nH:n\in M\}$ over $\CC$. Write $\mathfrak m$ for
the Lie algebra of $M$.
Choose a homogeneous linear complement of
$\mathfrak h$ in $\mathfrak m$ and take
exponentials of it to represent the cosets.
This is a polynomial section with polynomial
inverse on the quotient, by solving for
the two factors of an element in increasing
weight using the finite Campbell--Hausdorff
formula. Since $HP=P$, a label $rH$ determines the graph
$rP$. We do not yet know whether $H$ is the full stabilizer
of $P$ in $M$. For this reason we must show that almost
every point on a given graph has the same label.

In sufficiently small normal boxes $g(z)\in M$ for
$\mu$-almost every $z$, and we have
the refined formula
\begin{equation}\label{eq:labelH}
             d\mu(z)\,\delta_{g(z)H}(d\ell)
                    =d\lambda_{rP}(z)\,d\beta_a(\ell),
                       \qquad \ell=rH .
\end{equation}
We justify the extent of this formula.

Take two typical marked points of the same
graph in \eqref{eq:planecondition}, conditionally
independent given that graph. Move the pair
backward along the common inverse path.
Their present distance tends to zero
exponentially, and in the coordinates centered
at the first point the relative $N$ value
\eqref{eq:changealong} tends to the identity
as well. Indeed the change of this relative
value uses conjugation by the inverse weighted
product and all weights in $\mathfrak n$ are
positive. The formula holds for sufficiently
large backward times even if the second point
was initially outside the chart at the first.
Use the polynomial extension of the change
of chart along the common inverse paths in
Section~\ref{sec:pastflag}. At those earlier
times both points are in the chart at the
first, and the second is on $P$ there since
the chart comparison carries the given graph
to $P$.

The history at the first point visits in
negative time a set of positive measure on
which the boxes and the identity neighborhoods
used for $H$ have a common lower bound in
size. For almost every second point we can
use the defining almost everywhere statement
for $H$ at these visits, since the plaque
measures are transported by a constant on
each sheet, and there are countably many
times. The relative value therefore belongs
to $H$ at these times. Transporting back by the weight zero
maps in \eqref{eq:changealong} gives
$g(z)^{-1}g(z')\in H$ in the initial chart.
Thus the coset is almost surely constant
on each conditional graph, proving
\eqref{eq:labelH} once we have $g(z)\in M$. For this last
assertion use the same pair argument with the two points
sampled in the full box from $\mu$ and with $M$ in place
of $H$. Upon centering at the first point it gives the
desired assertion.

The measure $\beta_a$ is finite near $H$.
A nonnegative test supported on the box
and positive near zero has strictly positive
integral on $P$, and the integrals on nearby
polynomial graphs are continuous by continuity
of potentials. This gives the bound by
division. Also $H$ belongs to the support of
$\beta_a$ for almost every $a$, by centering
at a typical marked point as above.

We record two changes of coordinates in
\eqref{eq:labelH}. On changing from the chart at a second
point of the same past to the given one by $g(z)r$,
conjugate the label by $r$ and multiply on the left by
$g(z)$. For a weighted
product $L$ taking one history forward by
$n$ steps, on corresponding boxes the measure
in the new labels is
\begin{equation}\label{eq:betaprod}
                  d^{(m-p)n}(\operatorname{Ad}_L)_*\beta_a ,
\end{equation}
on labels with positive plaque mass there,
where $\operatorname{Ad}_L$ on cosets is
induced by conjugation. These formulas follow
by uniqueness in \eqref{eq:labelH} and the
two scaling identities for the measures.

More explicitly, if $V$ is a smaller open set, let
$q_V(\ell)=\lambda_{rP}(V)$, with the measure on the
whole graph $rP$ in the chart. The projection of the
joint law restricted to $V$ to the label space is
\[
                         q_V(\ell)\,d\beta_a(\ell).
\]
Where $q_V>0$ this recovers $\beta_a$ by division. The
mass in $q_V$ is taken on all of $rP\cap V$ by the
whole-graph assertion in Lemma~\ref{intro:planecondition}.

In particular, centering at a typical point of
a graph in this formula gives $g(z)H=H$ for
$\lambda_P$-almost every $z$ on the central graph
in a sufficiently small centered box. This follows
by applying \eqref{eq:changealong} to the conditional
statement on the original graph, before centering.

\subsection{Changes of past at a fixed point}\label{sec:twogroups}

\subsubsection{The negative group}

At a fixed center take a second history $a'$
with its conditional probability. Write
\begin{equation}\label{eq:pastk}
                \Phi_{a'}\Phi_a^{-1}=r k ,
                     \qquad r\in G^0,\quad k\in N^- .
\end{equation}
The factor $k$ acts trivially on $Q$, since
the projected charts there depend only on
the present point. For each order $j$, take the Zariski
closure $\Lambda_{a,j}$ of the support of the conditional
distribution of the $j$-jet of $k$. We show that these
closures are homogeneous algebraic subgroups. We write
$\Lambda_a$ for the resulting system under truncation.

To prove this, use the positive degrees on
the coefficient coordinates given by the
absolute values of their negative weights.
The equation spaces in each bounded degree
for this grading are carried into the
corresponding spaces at $a$ by pullback
from $Sa$ by $\delta_{L_a}$. Indeed the
conditional law at the next point includes
the histories coming from this inverse
choice, with positive weight. In the
transition formula the next negative part
is $L_a k L_a^{-1}$ since the other
factors have weight zero. Thus dimensions
give equality by stationarity, and
ergodicity makes them constant. Recurrence
on the equation spaces gives homogeneity
as for $M$. The identity belongs to the
closure, by sampling $a$ itself from the
conditional law and using the support of
that law on finite jets of charts.

For almost every pair in \eqref{eq:pastk}
we have at every order
\[
             \Lambda_{a'}=r(\Lambda_a k^{-1})r^{-1}.
\]
This follows by using a third history in the
two definitions. Thus $\Lambda_a k^{-1}$
is homogeneous. Dilating to zero as in the
proof of \eqref{eq:centralH} gives $k^{-1}$
in the right translation stabilizer of
$\Lambda_a$, first for almost every $k$
and then for the whole closure. This proves
the subgroup assertion. Truncations map
onto the lower groups since images of
algebraic groups are closed. In particular
their graded Lie algebras $\mathfrak l^-$
give unambiguous subspaces of polynomial
vector fields in each strictly negative
weight, by taking an order including all
the monomials of that weight. They consist
of fields inducing zero on $Q$. By
Section~\ref{sec:pastdependence} on vector field
jets these subspaces too are identified
by the weight zero parts of both kinds of
transitions.

\subsubsection{An analytic uniqueness assertion}

For the next calculation we need identities
of analytic germs on $M$. At almost every
history, if a holomorphic germ at $1$ vanishes
at $g(z)$ for almost every $z$ for $\mu$
with $g(z)$ sufficiently near $1$, then it
vanishes on $M$ as a germ.

In fact use exponential coordinates on
$\mathfrak m=\operatorname{Lie}M$ and
take the first nonzero weighted homogeneous
term, of weight $w$. Take recurrent visits
in forward time to charts where a finite
list of bounded values from the support
of $g$ on the full plaque determines all
polynomials of weight $w$ on that chart's
$\mathfrak m$, with a uniform bound on
the inverse evaluation norm. They may be
taken in the common domain of inverse paths,
with all the chosen values in the group.
Such sets of positive measure exist by the
definition of the Zariski closures and
exhaustion, since the dimension of each
graded space is constant. For instance use
bounded supports in the chart and a lower
bound on the smallest eigenvalue of the
Gram matrix in orthonormal polynomial
coordinates. Use the countably many
possible weights simultaneously.

At a visit of time $n$ pull the germ to
these later values by $\delta_{L}^{-1}$,
where $L$ is the product to this time.
The identities on $g$ hold almost everywhere
there and hence on the support for bounded
values strictly in the chosen domains, since
the inverse path takes the whole later box
into the initial one, with the labels
conjugated. The pulled back leading polynomial
has norm at least $e^{-wn+o(n)}$ by the
interval estimates in both directions.
All remaining terms have uniformly smaller
order, bounded by $O(e^{-(w+\epsilon)n})$
for some $\epsilon>0$. Indeed the weights
are locally finite and positive, and the
tail of sufficiently high ordinary degree
satisfies the bound by ordinary convergence
of the series and exponential contraction.
The evaluation bound gives a contradiction.
This proves the assertion for all such
germs at the typical history.

\subsubsection{Continuing inverse paths to a second point}

We use the following measure comparison both for pairs of histories
and for the sampling in Section~\ref{sec:middleplaque}. Write $\mu$
for the point probability in the chosen setting. In the vertical
case this means first choosing the base point with its equilibrium
law and then using the conditional probability on that fiber.

\begin{lemma}\label{lem:continuepaths}
Choose $y$ with law $\mu$ and, given $y$, choose $k$ independent
histories of $y$ for the total map. Choose $x$ independently with
the same point law, conditionally on the same base point in the
vertical case. Retain any measurable part of these samples with
weight between zero and one on which all inverse paths extend to
$x$ on a common connected ball about $y$. The ball may depend on
$y$ but is fixed before choosing the histories. The law of the
continued histories at $x$ is dominated by the original law of
$k$ histories. An independent phase may be kept fixed.
\end{lemma}
\begin{proof}
Put $D=d^{\dim Y}$. Given $y$, every prescribed tuple of
$k$ inverse paths of length $n$ has probability $D^{-nk}$ by
balance. We use the total dimension even when the two present
points lie in the same fiber, since we have left the earlier
base points free. Distinct paths remain distinct at $x$.
Indeed inverse branches agreeing there agree as germs and
hence throughout the connected ball. Thus for fixed $x,y$ the
retained integral of any nonnegative function of the continued
paths through time $-n$ is bounded by the sum over all tuples
at $x$ with weights $D^{-nk}$. Integrate in the two points
and then in the base and phase. This proves domination on
cylinders and hence on the history space by the monotone
class theorem.
\end{proof}

\subsubsection{Recentering a change of past}

For $k$ in \eqref{eq:pastk} compare
$\Phi_a$ and $k\Phi_a$, removing $r$ from
the second chart. At the center both charts
now have the same data $P,H,M,\Lambda$.
For almost every nearby point following
the two pasts, the two charts give
\eqref{eq:labelH} with these same data and their respective
functions $g$. For $m'=g(z)$ in the first chart we have the
factorization
\begin{equation}\label{eq:twofactor}
        k m'=m''r'k',\qquad m''\in M,\quad
            r'\in G^0,\quad k'\in\Lambda ,
\end{equation}
where $r'$ preserves $P$ and normalizes
$H,M,\Lambda$. Membership in $\Lambda$
means membership in every truncation.

Indeed at this point first change each chart
to the corresponding centered chart by
the common past comparison. In the first
chart the change from the centered chart
is $m'$ times a weight zero map, and in
the second it is $m''$ times such a map,
by \eqref{eq:futureflagaction}. Compare the
two centered charts using \eqref{eq:pastk}
there. The weight zero factors transport
all four data, giving the stated normalization
and membership by multiplication. These
statements hold for almost every pair at the
initial center and almost every nearby point.
Indeed apply Lemma~\ref{lem:continuepaths} with $k=2$ on each
ball of a countable basis contained in the common continuation
domain. The continued pair therefore avoids the exceptional
set for \eqref{eq:pastk} almost surely.

Analytic uniqueness at the identity makes
\eqref{eq:twofactor} an identity of germs
on $M$ at $1$ for almost every $k$. In fact
the factors are holomorphic in $m'$ there to
each required jet order and the group and
normalization conditions are algebraic at
each finite order. Taylor coefficients at
$1$ of these identities are rational in
finite jets of $k$, regular on the negative
group because the linear pivots at $1$ are
one. They therefore hold on $\Lambda$.
Differentiate at the identity of $\Lambda$
in a homogeneous Lie direction $Y$. At a
fixed $m'$ the linearization after left
translation by $(m')^{-1}$ is the splitting
of $\operatorname{Ad}_{(m')^{-1}}Y$ into
positive, zero and negative weights. Replacing $m'$ by
its inverse gives, for every $m'\in M$,
\begin{align}
   (\operatorname{Ad}_{m'}Y)_+ &\in\mathfrak m ,
          &(\operatorname{Ad}_{m'}Y)_- &\in\mathfrak l^- ,
                                                \label{eq:adjointsplit}\\
   (\operatorname{Ad}_{m'}Y)_0
       &\text{ preserves }P\text{ and normalizes }
                  H,M,\Lambda\text{ infinitesimally}.\nonumber
\end{align}
For each homogeneous $Y$ these expressions are polynomial
in $m'$ because $Y$ is a polynomial field. The identities of
germs therefore hold on the connected group $M$. All three
parts induce zero on $Q$ by projectability.

\section{Changing the inverse orbit}\label{sec:orbitproof}
\subsection{The displacement of a transverse label}
\label{sec:hordisplacement}

The quotient $M/H$ need not be a group. Right translation
by $b$ sends $rH$ to $rbH$ independently of the representative
$r$ when $b\in N_M(H)$. Thus the right action we can use is
that of $N_M(H)/H$. Denote by $\mathfrak d$ the image in its
Lie algebra of the normalizing fields inducing zero on $Q$.
Write $\pi_+$ for projection onto the positive part in
\eqref{eq:adjointsplit} followed by reduction modulo
$\mathfrak h$, and $\pi_w$ for the component of weight $w$
of this projection.

If every $Y\in\mathfrak l^-$ preserves $P$
infinitesimally, almost every change of
past at the same center takes one prescribed
graph to the other. Indeed each finite jet
of a graph is then preserved by the negative
group by exponentiation at that order.
Together with the identification by weight
zero this gives the assertion for analytic
germs and proves Proposition~\ref{prop:pastindependent}.
Suppose the contrary. By equivariance
and ergodicity we may assume that almost
surely some homogeneous $Y$ fails to
preserve $P$.

\subsubsection{The leading terms}
For $\delta>0$ put
\[
 V_\delta=\operatorname{span}_{\CC}
      \{\pi_+\operatorname{Ad}_h Y:
        h\in H,\ Y\in(\mathfrak l^-)_{-b},
                                     \ 0<b\le\delta\}.
\]
These spaces lie in $\mathfrak m/\mathfrak h$
and are homogeneous. Some $V_\delta$ is
nonzero. Indeed for a field as above its
value is transverse at some $h^{-1}(0)$
since these points are Zariski dense in $P$.
The transverse value of its pushforward
at zero survives projection.
The spaces are $H$-invariant. To see this, apply first
$\operatorname{Ad}_h$ and then $\operatorname{Ad}_{h'}$ to a
generator $Y$. In the first image the negative terms are
still in $\mathfrak l^-$ by \eqref{eq:adjointsplit}, with
absolute weights at most $\delta$. They therefore contribute
elements of $V_\delta$ in the second image. The weight zero
part normalizes $H$, so it contributes zero after projection,
as does every term in $\mathfrak h$. This gives invariance
by comparing with the single action of $h'h$.

Consider a change of past made $u$ steps before the present,
and observe the new label $v$ steps later. Transport to the
present contracts a term of weight $-\delta$ at exponential
rate $\delta$. After translation by $h\in H$, its component
of positive weight $w$ expands at rate $w$. The exponential
factor is thus $e^{wv-\delta u}$. To keep the largest of these
terms and make the others tend to zero we use the ratio
\begin{equation}\label{eq:thetaH}
          \theta=\max\{w/\delta:
            w,\delta>0,\quad (V_\delta)_w\ne0\}.
\end{equation}
The positive weights are bounded and the
negative weights are locally finite, bounded away from zero, so
$0<\theta<\infty$ and the maximum in \eqref{eq:thetaH}
is attained.
Let $\mathcal D$ be the finite set of pairs
attaining it. In each pair
\[
           (V_\delta)_w=
              \operatorname{span}
               \{\pi_w\operatorname{Ad}_hY:
                           h\in H,\ Y\in(\mathfrak l^-)_{-\delta}\}.
\]
These spaces are fixed pointwise by $H$,
since its action raises weights and $V_\delta$
has no higher component. Thus they are in
$\mathfrak d$. In fact being fixed modulo $\mathfrak h$
is equivalent to normalizing $H$ infinitesimally, and the
representatives in \eqref{eq:adjointsplit} induce zero on $Q$.
We will use the resulting right action of $N_M(H)/H$ on $M/H$.
The ratio $\theta$ and the set $\mathcal D$ are constant almost
surely by equivariance and ergodicity.

\subsubsection{Two lengths of orbit}

At a typical history let $A_u$ be the
normal polynomial product from time $-u$
to zero, and $B_v$ that from time zero to
$v$. On each fixed space
of weight $w$ the extreme singular values
of the action of $A_u$ are $e^{wu+o(u)}$,
and similarly for $B_v$. This applies to
the indicated subquotients too. Consider
the following polynomial in $h\in H$ with
values in linear maps of a finite list of
vector fields.
\begin{equation}\label{eq:Zuv}
 Z_{u,v}(h,Y)=-\sum_{(\delta,w)\in\mathcal D}
    \operatorname{Ad}_{B_v}\pi_w
        \operatorname{Ad}_h\operatorname{Ad}_{A_u}Y_{-\delta}.
\end{equation}
The inputs are the components of $Y$ in
$(\mathfrak l^-)_{-\delta}$ at time $-u$. The outputs lie in the
corresponding subspaces of $\mathfrak d$ at time $v$.
The polynomial variable $h$ belongs to the fixed middle group $H$. Choose
measurable orthonormal frames at both ends,
using quotient norms. We take limits on
compact sets of endpoints where the frames
and the finite lists of subspaces being
used are continuous. Quotient representatives
are exponentials of homogeneous orthogonal
complements. Use exponential coordinates on the fixed middle
group $H$ for the coefficients of $Z_{u,v}$. For each pair
$(\delta,w)$ their array has norm
$\exp(wv-\delta u+o(u+v))$ by the singular value bounds in
both directions applied to the nonzero map at the middle.

\begin{lemma}\label{lem:displace}
Suppose $u,v\to\infty$ with $u/v\to\theta$ and $Z_{u,v}\to Z$
and with converging endpoints in the indicated compact sets.
Take changes $k$ as in \eqref{eq:pastk} at time $-u$,
uniformly bounded on a common ball with converging jets through
the fixed order used below. Put $F=A_u k A_u^{-1}$.
For $r$ in the later $M$ and $h$ in the middle $H$,
uniformly on compact sets, we have
\begin{equation}\label{eq:displace}
  \delta_{B_v}\left([F\,\delta_{B_v}^{-1}(r) h]_+ H\right)
                \longrightarrow
                   r\,\exp Z(h,\log k)\,H .
\end{equation}
On the right use any representative of the
exponential in the normalizer. Here $\log k$ refers to
the limit of the graded components in \eqref{eq:Zuv}.
We take the limit in the later quotient, allowing $N/H$
for the comparison when the expression on the left is
taken on arbitrary inputs.
\end{lemma}

\begin{proof}
Use a large fixed $C$ with
$C\theta>\chi_m$, writing $\chi_m$ for the
largest weight on the tangent, and take as
$Y$ the sum of the components of $\log k$
of weights $-b$ with $b\le C$. The notation
permits repeated weights. These are polynomial
fields in $\mathfrak l^-$ by compatibility
of the truncations. Use the local flow
$\exp(sY)$ through $0\le s\le1$. The field
vanishes at zero and has bounded coefficients,
so the flow has uniform bounds on a common
smaller ball. The replacement of $k$ by its
time one map changes the conjugate by $A_u$
on bounded sets, through any fixed derivative
order, by at most $O(e^{-Cu+o(u)})$. Indeed
the negative jets agree through all absolute
weights at most $C$ by the weight grading of
the Lie products. Use a finite Taylor expansion
as in the proof of Lemma~\ref{intro:planecondition}. Terms
of any fixed negative weight $-b$ in the difference contract
by $e^{-bu+o(u)}$. After Taylor expansion through order $j$
the tail is $O(e^{(\chi_m-(j+1)\chi_1)u+o(u)})$. Take $j$
large enough to make this exponent less than $-C$.
This error still tends to zero after the
positive factor is read out and scaled by
$\delta_{B_v}$. The factor map is regular
with bounded derivatives near the unscaled
compact subsets of $M$. In homogeneous section coordinates
on $N/H$, scaling by $\delta_{B_v}$ is a polynomial map.
Its component of weight $w$ has coefficients
$O(e^{wv+o(v)})$ by removing the weight dilation. Its derivative
on unscaled compact sets thus costs at most $e^{\chi_m v+o(v)}$.

Put $F_s=A_u\exp(sY)A_u^{-1}$. Its velocity field
$W_s=\dot F_s\circ F_s^{-1}$ is
$\operatorname{Ad}_{A_u}Y$.
The positive factors of the path acting on
$\delta_{B_v}^{-1}(r)h$ stay in $M$.
Indeed their left translated velocity at
$m'\in M$ is the positive part of
$\operatorname{Ad}_{(m')^{-1}}W_s$,
which lies in $\mathfrak m$ by
\eqref{eq:adjointsplit}. The entire unscaled
path stays in the factorization domain by
convergence to the identity of the acting
flow.

Factor
\[
             [F_s\,\delta_{B_v}^{-1}(r)h]_+
                             = p_s h_s
\]
with $h_s\in H$, choosing $p_s$ so that
$R_s=\delta_{B_v}(p_s)$ is the fixed polynomial
representative of its coset. Work up to the
first exit of the scaled coset from a fixed
compact neighborhood. There $R_s$ is bounded,
so $p_s\to1$ uniformly by the positive
weights. Since the unscaled product converges
to $h$, we have $h_s\to h$ uniformly as well.
We compute the derivative
of its coset, translated on the left by
$R_s^{-1}$ to the tangent at the identity
coset. Before scaling this derivative is
\begin{equation}\label{eq:leftvelocity}
      \pi_+ W'_s-
       \pi_+\operatorname{Ad}_{h_s}
          \big(\operatorname{Ad}_{h_s^{-1}}W'_s\big)_{\le0},
       \qquad W'_s=\operatorname{Ad}_{p_s^{-1}}W_s .
\end{equation}
Indeed for a change $F_{s+ds} F_s^{-1}$
acting at $p_s h_s$ the left translated
infinitesimal of the $N$ part is the
positive part of
$\operatorname{Ad}_{h_s^{-1}}W'_s$, by
differentiating \eqref{eq:ngfactor}. Translate
back by $h_s$ before projection to the
quotient to obtain \eqref{eq:leftvelocity}.

After applying $\operatorname{Ad}_{B_v}$ to
\eqref{eq:leftvelocity}, the first term is
\[
       \pi_+\operatorname{Ad}_{R_s^{-1}}\operatorname{Ad}_{B_v} W_s .
\]
It tends to zero since $R_s$ stays bounded and all input
weights of $W_s$ are negative.
In the second term the nonpositive part is that of a
conjugate of $W_s$ by an element of $M$. By
\eqref{eq:adjointsplit} its zero part normalizes $H$ and
the negative terms are in $\mathfrak l^-$. A term with
input weight $-b$ can give at the middle
truncation only weights $-b'$ with
$0\le b'\le b$. The case $b'=0$ contributes
zero. Every positive output weight $w$
after projection satisfies
\[
                   w\le\theta b'\le\theta b .
\]
If either inequality is strict, the bound
$e^{wv-bu+o(u+v)}$ tends to zero. This uses
only a finite list of weights. In case of
both equalities the weight $-b$ component at
the middle truncation is unchanged by
$p_s^{-1}$ and $h_s^{-1}$. Thus the surviving
velocity is precisely $Z_{u,v}(h_s,Y)$
up to a vanishing error. Convergence of
the polynomials gives the constant limit
$Z(h,Y)$ uniformly.

Since this limit belongs to $\mathfrak d$, the induced
vector field on $M/H$ is the
infinitesimal of right multiplication by its
exponential. The solution starting at $rH$
stays in a compact set for $0\le s\le1$
when the starting data range over compact
sets. All quotient coordinates
and vector fields of right translation vary continuously
with the frames by polynomial multiplication and projection.
On a larger compact neighborhood the
bounds above are uniform. Continuous dependence,
or the integral inequality for the distance
to this limiting solution up to first exit,
therefore gives convergence on the whole
interval. This proves \eqref{eq:displace}.
\end{proof}

\subsection{Choice of the two return times}
\label{sec:twotimes}

\subsubsection{A local inequality at the later end}

At a typical history and phase call
$V\in\mathfrak d$ admissible if on some
neighborhood of $H$ the transverse law
of \eqref{eq:labelH} satisfies
\begin{equation}\label{eq:admtrans}
            (R_{\exp(tV)})_*\beta\ \le\ \beta
                         \quad (0\le t\le t_0)
\end{equation}
locally for some $t_0>0$, where $R$ with
a group subscript denotes right translation.
This means that tests are supported in a
smaller neighborhood with the translated
supports for the integrals contained in
the first. Only the germ of the measure
at the identity coset matters. The closed
conditions for fixed neighborhoods and
$t_0$ can be tested on countable dense
lists of functions and times. In measurable
frames the set is a countable union of
compact sets on bounded velocity balls,
using lower bounds for the domain margins.
Consequently its real span and the real
Lie algebra it generates are measurable,
by the compact selection argument in
Lemma~\ref{lem:sepconditional}. These
objects transform equivariantly under
$\delta_L$ by \eqref{eq:betaprod}, so their
dimensions are constant almost surely.

We will show that under the contrary assumption in
Section~\ref{sec:hordisplacement} this dimension is positive.
We first choose compact sets in the ergodic system of
histories with phase.

\subsubsection{Changes available at the earlier endpoint}

Fix the finite order needed in
Lemma~\ref{lem:displace}. At almost every
history $b$ we can choose finitely many
further coordinates of the form $k_i\Phi_b$
where $k_i\in N^-$, each giving
\eqref{eq:labelH} with $g$ computed from the forward flags
by \eqref{eq:futureflagaction}, such that the lists
\begin{equation}\label{eq:loglist}
                 \big((\log k_i)_{-\delta}\big)_{
                              (\delta,w)\in\mathcal D}
\end{equation}
span the direct sum of input spaces in \eqref{eq:Zuv}
over $\CC$. Take $k_i$ from \eqref{eq:pastk}. The chart
comparisons in Section~\ref{sec:twogroups} give the data
$P,H,M$ in these coordinates and the logarithms of the
available jets are Zariski dense in the Lie algebra of the
truncation of $\Lambda_b$. Projection onto the displayed
graded pieces is surjective. The choices may be made
measurably by using a countable independent sample of
histories at each center, fixing the auxiliary random
variables by Fubini and testing a nonzero minor.
Restricting to a compact set of positive measure we may
take a fixed number of choices with a common domain of
validity for \eqref{eq:labelH}, uniform analytic bounds,
continuous finite lists of jets and the spanning minor
bounded away from zero. Use countable exhaustion and
Lusin's theorem.

\subsubsection{The later endpoint}

Fix a compact set $K_1$ of histories of
measure greater than $3/4$ with the following
properties. We use one common relatively
compact box $U$ about zero in the normal
coordinates at histories $b\in K_1$, with
a margin. On a larger total box the inverse paths from $b$
are defined and contract exponentially with
uniform bounds. In the vertical case restrict $U$ to
the central fiber. Choose the box in the
domains of \eqref{eq:labelH} and of the
normal coordinate identities for all these
inverses. Require also that the action of
a forward product of length $l$ from $b$
on each output space in \eqref{eq:Zuv}
have least singular value at least
$c e^{c'l}$ for fixed $c,c'>0$ and every $l$.

In $U$ take a nonnegative smooth cutoff
$\psi_1$ supported compactly inside and
positive near zero. On a fixed relatively
compact neighborhood $O$ of $H$ in $M/H$ in the frames
of Section~\ref{sec:hordisplacement} require
\[
              \int\psi_1\, d\lambda_{\ell P}>c_1>0,
                          \qquad\ell\in\overline O ,
\]
using $\ell P=rP$ for $\ell=rH$ and measuring
in the current chart. We can do this by the
support and continuity properties in
Section~\ref{sec:plaquegroup}. Require continuity
on $K_1$ of the charts with their inverses
in local trivializations, of $P,H,M$, the frames and
quotient sections used in Lemma~\ref{lem:displace}, and
weak continuity of
\[
                     \psi_1(z)d\mu(z)\,\delta_{g(z)}
\]
in chart coordinates. These are measurable
data in separable metric spaces. The choice
of $K_1$ follows by the interval estimates,
exhaustion and Lusin's theorem. In particular
the displayed measures are uniformly tight,
and $\beta_b$ varies weakly on compactly
supported tests in $O$ by division by the
plaque integrals. We choose the histories
in $K_1$ so that every such $\beta_b$ has
$H$ in its support. Take $K_1$ inside the full measure
set where the Lie algebra dimension above is constant
and where the disintegration assertions hold. In the
vertical case require Lemma~\ref{lem:relparameter} on
the central fiber.

\subsubsection{Crossing a fixed size}

Choose a compact set $K_2$ of positive
measure as in the earlier endpoint construction,
with bounded frame changes and inverses on
the finitely many vector field jets used for
the inputs in \eqref{eq:Zuv}. For a typical
fixed middle history $a$ and large $v$, choose
$u=u(v)$ least nonnegative with $S^{-u}a\in K_2$
and
\[
                              \|Z_{u,v}\|\le1 .
\]
Then $u/v\to\theta$. Indeed for every pair
in $\mathcal D$ the corresponding coefficient
array, before the two products act, is a
fixed nonzero linear map into a space of
polynomial lists. Its input and output
changes give upper and lower norm bounds
of the form
\[
                       \exp(wv-\delta u+o(v+u)),
\]
by the two extreme singular value bounds.
The visits to $K_2$ have positive asymptotic
frequency, so consecutive visit times have
ratio tending to one. This proves the assertion
and also existence of the crossing.

Let $u'<u$ be the previous visit. At the
crossing
\[
         e^{-J(S^{-u}a)}\le\|Z_{u,v}\|\le1
\]
for a nonnegative function $J$ integrable
on $K_2$. Indeed the change of input from
$u'$ to $u$ is the action of the product
between successive visits. The logarithm
of the norm of its inverse on all indicated
weight spaces is bounded above by a constant
plus the sum in this excursion of the positive
log norms of the inverse action on vector
field jets in the original frames. Use an
order including all monomials in the input
spaces. Truncation at this order computes
the action on them exactly since the product
is of weight zero. The changes at the two
ends are bounded on $K_2$. Integrability
follows by the return tower and integrability
of the finite jet costs, as in
Section~\ref{sec:pastflag}.

For a given $u$ the number of indices $v$
with $S^v a\in K_1$ and $u(v)=u$ is at most
$C(1+J(S^{-u}a))$. In fact from the first
to the last such $v$ the output norms grow
by at least a fixed constant times the
exponential of $c'$ times their separation,
by the choice of $K_1$. Thus, except for a
set of $v$ of upper density less than $1/4$,
among the visits to $K_1$ we may require
$J(S^{-u}a)\le M$ for a sufficiently large
fixed $M$. To see this, sum the counting
bound up to $u\le 2\theta V$ for $v\le V$,
apart from bounded initial indices. Use
the ergodic theorem on
$\mathbf 1_{K_2\cap\{J>M\}}(1+J)$ and then
integrability. Consequently a set of $v$
of positive lower density has
\begin{equation}\label{eq:timegood}
 S^v a\in K_1,\quad S^{-u}a\in K_2,\qquad
               e^{-M}\le\|Z_{u,v}\|\le1 .
\end{equation}
This also leaves room for a sequence of
sampling errors whose averages tend to
zero along a subsequence of lengths.

\subsection{Sampling on the middle plaque}
\label{sec:middleplaque}

In this subsection $\mu_a$ denotes the local
measure in the chart $\Phi_a$ and
$\lambda_{a,C}$ the corresponding plaque
measure. Write $g_a$ for the function $g$ of
\eqref{eq:futureflagaction} in this chart. For a small compactly supported
nonnegative cutoff $\xi$ at the origin put
\[
  \omega_{a,\ell}=(g_a)_*(\xi\,\lambda_{a,\ell P}),
              \qquad \omega_a=\omega_{a,H}.
\]
For $\beta_a$-almost every $\ell$ the first
measure is supported on the coset $\ell$.
The second is defined at a typical center
as in Section~\ref{sec:plaquegroup}. We can
and do choose one Borel version of the forward
flags, using only forward iterates, and at a
centered history use their actual values at
the center.

\begin{lemma}\label{lem:sampleH}
We can choose a typical middle history $a$
and the cutoff $\xi$ equal to one on a
neighborhood of zero, with a sequence of
times as in \eqref{eq:timegood}, such that
\begin{equation}\label{eq:sampleH}
 \int_O d_{\rm BL}\big(\omega_{a,\delta_{B_v}^{-1}\ell},
                   \omega_a\big)\,d\beta_{S^v a}(\ell)
                                  \longrightarrow0 .
\end{equation}
Here $d_{\rm BL}$ is the bounded Lipschitz distance on finite
measures on $N$, truncated at one.
\end{lemma}

\begin{proof}
We give details since the functions $g_a$
are in general only measurable. Choose a
set $K_0$ of positive measure with common
domains for the charts at the middle time,
formula \eqref{eq:labelH} and the centered
plaque calculations. The closed support
of $\xi$ will be in the interior of the
common domains. For histories outside such
domains we always allow the bounded error
one.
For each $v$ take $a$ with its history and phase law, keeping
only $a\in K_0$
with $b=S^v a\in K_1$. At $b$ sample $x$
in the fixed later box with
$\psi_1(x)d\mu_b(x)$, taking $\psi_1\le1$.
Use the same inverse paths from $x$ as from
$b$ and shift back by $v$. Denote the
resulting history at the middle time by
$a'$, with the same phase as $a$. Its law is dominated by the original law by
Lemma~\ref{lem:continuepaths} with $k=1$ and invariance under
the shift.

For the common box just used, choose the sampling
box $\supp\psi_1$ sufficiently far inside the later
chart. The total charts on $K_1$ are uniformly
controlled with a margin, so at each fixed $y$ we can
use an ambient ball there containing all the smaller
sampling boxes and contained in each larger continuation
domain, independently of the retained history at $y$.
Use finitely many fixed ambient charts, choosing one
by the endpoint. Make this choice before fixing $\psi_1$
and $O$.

The distance between $a'$ and $a$ tends to
zero in the product topology by the uniform
inverse contractions, applied on each fixed
time window. For any measurable map on the
history space into a separable metric space
the values at $a$ and $a'$ thus approach
one another in probability by Lusin's
theorem and domination of both marginals.
Apply this first to membership in $K_0$
and to the charts and their inverses on
compact subboxes. Also apply it to the
finite measure recording
\[
                    (z,g_a(z)),\quad
                    \xi_0(z)\,d\lambda_{a,P}(z)
\]
with a larger cutoff $\xi_0$ equal to one
on a neighborhood of $\supp\xi$.
This is measurable by the construction
of the flags and integration of continuous
potentials.

Put $y=\Phi_a(x'_0)$ for the center $x'_0$
of $a'$. The transition $\Phi_a\Phi_{a'}^{-1}$
has the form $g_a(y)r'$ with $r'\in G^0$.
With probability tending to one it is
defined over the necessary boxes and tends
in probability to the identity, including
its coefficients, since this is a polynomial
of bounded degree. On the central graph
for $a'$ it takes the label values $g'$ to
$g_a(y)r' g'(r')^{-1}$ and the measures
are carried by the ordinary coordinate
change. Here $r'$ identifies the central graphs and the two
groups $H$, so the graph through $y$ has label $g_a(y)H$. Consequently the preceding convergence
gives
\[
              d_{\rm BL}(\omega_{a,g_a(y)H},\omega_a)
                                 \longrightarrow0
                               \quad\text{in probability}.
\]
For this step use the cutoff $\xi$ after
the transition, with $\xi_0=1$ on its
preimage near the central graph. Weak
convergence under the changing polynomial
maps follows first on compact sets of
values and then by tightness, or by Lusin
on the joint data just listed.

For the same samples
$g_a(y)H=\delta_{B_v}^{-1}(g_b(x)H)$,
where $x$ is read in the later chart. On
the labels in $O$ the sampling therefore
weights the integral in \eqref{eq:sampleH}
by the plaque integrals of $\psi_1$, bounded
below by $c_1$. It follows that the error
integral, extended by zero outside the two
compact-set conditions, tends to zero in
mean over $a$. Its Ces\`aro averages tend
to zero almost surely along a subsequence
of averaging lengths by taking summable
mean errors. Choose a typical $a\in K_0$
with this property. Let $\delta>0$ be less than the lower density of the
times in \eqref{eq:timegood}. Up to any sufficiently large
averaging length $V$ there are at least $\delta V$ such times.
The average error over them is bounded by $1/\delta$ times
the average over all times up to $V$, so along the chosen
lengths it tends to zero. We can therefore select an increasing
sequence of these times with error tending to zero.
\end{proof}

\subsection{Right translations of the transverse measure}
\label{sec:rightmove}

Choose $a,u,v$ as in Lemma~\ref{lem:sampleH}.
Pass to limits $b_*\in K_1$ of $b=S^v a$,
$c_*\in K_2$ of $c=S^{-u}a$, and
$Z_{u,v}\to Z\ne0$. This is possible by
\eqref{eq:timegood}. For the earlier endpoint
use the finite list $k_i$ there, with the
jets in \eqref{eq:loglist} tending to lists
$Y_i$ which span over $\CC$. Put
$\beta=\beta_{b_*}$ on $O$.

\begin{prop}\label{prop:rightmove}
For $\lambda_{a,P}$-almost every $z$ in
a neighborhood of zero and each of these
$i$, put $h=g_a(z)\in H$. Then
\begin{equation}\label{eq:rightmove}
                \int_O \varphi(\ell\exp Z(h,Y_i))
                                     \,d\beta(\ell)
                       \le \int_O\varphi(\ell)\,d\beta(\ell)
\end{equation}
for every nonnegative continuous test compactly
supported in $O$, extended by zero.
\end{prop}

\begin{proof}
Write $F=A_u k_i A_u^{-1}$, with $k_i$
at the current earlier endpoint. We have
the labeled formula both in the original
middle chart and in the coordinates obtained
by postcomposing it with $F$ on a common
box about zero. Indeed go back to the earlier
endpoint, use $k_i\Phi_c$, then apply $A_u$.
The first inverse takes the middle box into
the common domains for all large $u$ and
the final change identifies the earlier $P,H,M$ with
the middle ones. We may initially take $\xi$ supported
sufficiently far inside the middle box.
Use $g'= [F g_a]_+$ there. The local
ambient probability and its restrictions
are understood in the respective coordinates.

Take a nonnegative continuous $\zeta$ supported
where $\xi=1$, and consider
\begin{equation}\label{eq:anchorintegral}
      d^{(m-p)v}\int\zeta(z)
            \varphi\big(\delta_{B_v}(g'(z)H)\big)
                                           \,d\mu_a(z).
\end{equation}
In the second chart, let the middle transverse
measure be $\beta'_a$. Its image under
$\delta_{B_v}$ times $d^{(m-p)v}$ agrees on
$O$ with the transverse measure at the later
endpoint in the chart changed by
\[
                         \widetilde F=B_v F B_v^{-1}.
\]
Here and below the measures in the second
chart depend on $u,v$. The assertion follows
by restricting to the inverse image of the
later box and applying \eqref{eq:betaprod}.
In fact $\widetilde F$ tends to the identity
with all derivatives on compact sets, by
contraction of all negative terms as in
Lemma~\ref{lem:displace}, now for the
combined product. Thus the later plaque
integrals of the chosen test $\psi_1$ in
those coordinates remain bounded below on
$\overline O$ after decreasing $c_1$.

This later transverse measure converges
weakly on compactly supported tests in $O$
to $\beta$. To see this, mark by $\psi_1$
in the original later box and read the
new labels
\[
                  [\widetilde F g_b(x)]_+ H .
\]
On compact sets of $g_b$ these converge
uniformly to $g_b(x)H$ in the sense that
their distances tend uniformly to zero.
The uniform tightness imposed on $K_1$
gives the same weak limit on the labels
as before the change. Divide by the test
integrals on the changed plaques, which
converge uniformly on $\overline O$ by
continuity of potentials and of the charts
on $K_1$.

For the labels in the support of $\varphi$
the corresponding middle graphs in the second
coordinates tend uniformly as polynomials to
$P$ since $\delta_{B_v}^{-1}$ contracts $N$
on compact sets. The change $F$ itself tends
to the identity on the middle box. Thus
integrating $\zeta$ on these middle graphs,
in the original coordinates, gives convergence
to $\int\zeta\,d\lambda_{a,P}$ uniformly in
these labels. Disintegration in the second
coordinates now gives the limit of
\eqref{eq:anchorintegral} as
\begin{equation}\label{eq:anchorlimit}
               \int\zeta\,d\lambda_{a,P}\,
                              \int_O\varphi\,d\beta .
\end{equation}

Instead disintegrate in the original middle
chart. Keep only labels $\delta_{B_v}^{-1}\ell$
for $\ell\in O$, with a continuous weight
$0\le\gamma(\ell)\le1$ compactly supported
in $O$. Write $\ell=rH$ using our section.
On this middle graph write
\[
                      g_a(z)=\delta_{B_v}^{-1}(r)h,
                                      \qquad h\in H .
\]
After multiplication by the factor in
\eqref{eq:anchorintegral}, the measure for
$\ell$ is $\beta_b$ by \eqref{eq:betaprod}.
The joint measures of $\ell,h$, with the
weights $\gamma$ and $\xi$, converge to
\[
                        \gamma\,\beta\otimes\omega_a .
\]
First use $g_a(z)$ in place of $h$. For any bounded Lipschitz
test $q$ on $O\times N$ the error in replacing the conditional
measures by $\omega_a$ is at most
\[
 C_q\int_O d_{\rm BL}
   \big(\omega_{a,\delta_{B_v}^{-1}\ell},\omega_a\big)
                       \,d\beta_b(\ell).
\]
The constant absorbs the truncation of the distance, since the
masses are uniformly bounded by continuity of the integrals
of $\xi$ on a compact family of graphs. This bound tends to
zero by \eqref{eq:sampleH}. Now $\gamma\beta_b$ tends weakly
to $\gamma\beta$. Finally the left multiplier
$\delta_{B_v}^{-1}(r)^{-1}$ tends uniformly to the identity
on $\supp\gamma$, so tightness gives the same joint limit for $h$.

Since $z=g_a(z)(0)$, the remaining cutoff
$\zeta(z)$ tends to $\zeta(h(0))$ on these
compact sets. The factor $\xi$ does not
change this test. By \eqref{eq:displace} the
lower bound on \eqref{eq:anchorintegral}
therefore tends to
\[
    \int_P\zeta(z)\left(\int_O
           \gamma(\ell)\varphi(\ell\exp Z(g_a(z),Y_i))
                                \,d\beta(\ell)\right)
                          d\lambda_{a,P}(z).
\]
We used here the definition of $\omega_a$,
which records the actual flag value on the
central graph, including at points far from
continuity of that flag in the ambient space.
Compare with \eqref{eq:anchorlimit} and let
$\gamma$ increase to one. Since $\zeta$ is
arbitrary and we may use a countable dense
list for $\varphi$, this proves
\eqref{eq:rightmove}.
\end{proof}

\subsubsection{A continuous parameter}

We now pass from the individual translations in
Proposition~\ref{prop:rightmove} to a one-parameter family.
The limiting polynomial $Z$ is nonzero by the lower norm
bound and $Z(1,\cdot)=0$. Since the inputs $Y_i$ span
over $\CC$, some $Z(\cdot,Y_i)$ is nonzero on $H$.
Take $h_j\to1$ among the actual values on the central graph
with \eqref{eq:rightmove} and
$Z(h_j,Y_i)\ne0$, possible by the local
Zariski closure. Normalize these vectors
by their norms and pass to a limit $V$
of norm one. Write $\epsilon_j=\|Z(h_j,Y_i)\|$.
For any sufficiently small $t\ge0$ iterate \eqref{eq:rightmove}
$\lfloor t/\epsilon_j\rfloor$ times on tests supported in a
smaller fixed neighborhood of $H$ so that all intermediate
translated supports stay in $O$. Taking the limit proves
\eqref{eq:admtrans} for $V$ at $b_*$. Since $b_*\in K_1$,
the real Lie algebra generated by the admissible velocities
has positive dimension almost surely.

\section{The real directions of translation}
\label{sec:realtranslation}

Let $\mathfrak b$ be the real Lie algebra
generated by the admissible velocities at
a typical history and phase. Write $\mathfrak d$
as in Section~\ref{sec:hordisplacement}.

In the vertical case define $E(V)$ as the class of $V(0)$
modulo $T_0P$ in the tangent space of the fiber. We identify
this quotient with the complementary coordinate space.
In the horizontal case use the complex linear map
\begin{equation}\label{eq:evalvertical}
        E:\mathfrak d\longrightarrow
                        \ker d\pi_0,\qquad
        E(V)=V(0)-\big(d\pi_0|_{T_0P}\big)^{-1}
                                                d\pi_0 V(0).
\end{equation}
Use a lift with zero projection on $Q$.
The inverse is on $T_0 B$ and is defined
here since $B$ contains the whole fiber
of $\sigma$ through the origin. In both cases a change
of lift by $\mathfrak h$ has no effect.
The kernel consists exactly of the classes
whose flows preserve $P$. Indeed tangency
at zero implies tangency at every $h(0)$,
$h\in H$, since conjugation by $h$ changes
a normalizing field by an element of
$\mathfrak h$. This gives tangency everywhere
by Zariski density and hence preservation
by the flow.

\subsection{An open set of products}

We claim that $E$ is injective on
$\mathfrak b$. In the corresponding real
connected unipotent group there is an open
set of elements arbitrarily close to the
identity for which the local right translation
inequality holds on common neighborhoods.
To see this take finitely many admissible
velocities generating the Lie algebra.
Use products of their exponentials with
small positive times. For some word the
product map has full rank.

Indeed temporarily allow signed times.
The span of the conjugates of the generators
by such words contains the generators and
is closed under bracketing with them by
differentiation. Choose a basis of these
conjugates and multiply the corresponding
conjugated one-parameter groups, obtaining
full rank at zero in these parameters.
In the resulting word with all the individual
times free, a full rank minor is a nonzero
polynomial in exponential coordinates. It
is nonzero somewhere with all times positive
and arbitrarily small. This proves the open
set assertion by composition of
\eqref{eq:admtrans}, since the word has fixed
length. We can choose neighborhoods $O_0,O_1$
of the identity coset with all translated
images of $O_0$ inside $O_1$, all relevant
graphs of positive plaque mass and
$\beta(O_0)>0$.

Suppose $V\in\mathfrak b$ is nonzero and $E(V)=0$.
Choose $b$ and $b\exp(tV)$ in the open set with $t\ne0$.
The two images of $\ell=rH$ are distinct because the
right action of $N_M(H)/H$ on $M/H$ is free and the
exponential map is injective. Their graphs coincide, since
$\exp(tV)$ preserves $P$. Both translates of $\beta|_{O_0}$
are dominated by $\beta$ on $O_1$. Thus for almost every
$\ell\in O_0$, formula \eqref{eq:labelH} recovers both
image labels as $g(z)H$ for $\lambda_{rbP}$-almost every
$z$ on this same graph. Its plaque mass is positive. This
contradiction proves injectivity.

\subsection{Lines over the rotation}

Apply Lemma~\ref{lem:weightsplit} over $\R$ to
$\mathfrak b$. The singular value bounds are unchanged on
viewing the complex blocks as real spaces. The map $E$
preserves weights and intertwines the normal products with
their vertical linear parts. Hence the image of the largest
weight space in $\mathfrak b$ is nonzero and lies in a
single complex line by Theorem~\ref{thm:verticalexponents}.
The weight is constant almost surely by ergodicity.

In the complex case this image is the full
complex line. Otherwise it gives an equivariant
real line on a vertical weight quotient over
the history space with rotation. In measurable
complex frames write its doubled angle as
$\xi(a,\kappa)\in S^1$, so
\[
       \xi(Sa,R\kappa)=
         \frac{l_a}{\overline{l_a}}\xi(a,\kappa)
\]
where $l_a$ is the complex multiplier on
this vertical quotient. Write $R\kappa=r_0\kappa$. For a
character $\gamma$ of $K_0'$ put
\[
 c_\gamma(a)=\int_{K_0'}\xi(a,\kappa)\overline{\gamma(\kappa)}\,
 d\kappa .
\]
Changing variables gives
\[
 c_\gamma(Sa)=\overline{\gamma(r_0)}
                     \frac{l_a}{\overline{l_a}}\,c_\gamma(a).
\]
The characters form a countable orthonormal basis, so some
$c_\gamma$ is nonzero on a set of positive measure. Its
modulus is then a positive constant by ergodicity. Dividing
by that constant gives the doubled angle of a real line
depending only on the history, equivariant for the multiplier
$\zeta l_a$ with $\zeta^2=\overline{\gamma(r_0)}$.

Apply Section~\ref{sec:pastentropy} to this
real line for the twisted cocycle. Both real
exponents agree, and the constant twist
preserves coherence. Thus the line is constant
in a fixed past chart and identified in the
forward quotient for every inverse branch
back to it, with its twist. This forces the
vertical pivot of the derivative of
$\zeta^{-n}\psi h$ in the forward adapted
frame to lie in a fixed real
line at the given point. As in the proof of
\eqref{eq:horprob}, this is a proper real
algebraic condition of bounded degree,
after clearing leading minors. It contradicts
the last assertion of
Lemma~\ref{lem:relvalues}, which
allows complex changes of scale constant
on each branch. This proves the claim.

\subsection{A curve on a fixed fiber}

Assume $\mathfrak b\ne0$. Choose a nonzero
$V$ in its largest weight. In the complex
case take $V'$ in the same weight with
$E(V')=iE(V)$. The two classes commute,
since their bracket would have higher weight.
The definition of $E$ gives $V'-iV\in\ker E$, so the
flow of $V'-iV$ preserves $P$. It follows that
\[
             \exp(tV+sV')P=\exp((t+is)V)P
                        \qquad (t,s\in\R).
\]
The equality is on graphs, using lifts in
the normalizer. In the real case just take
$\exp(tV)P$. By the open set assertion we
can choose $b$ there such that all these
small changes after multiplication by $b$
are still in the open set. Thus at labels
$\ell=rH$ in $O_0$ the graphs
\[
                   r b\exp(uV)P,\qquad
                          |u|<\epsilon,\quad u\in\mathbb F
\]
give markings whose integral over the
initial labels and normalized Lebesgue
measure of $u$ is dominated by $\mu$ on
the box. This follows by using the right
translation inequalities for each parameter
in \eqref{eq:labelH}. The integral is
nonzero by the positive plaque masses.

For vertical germs and fixed $r$ the map
\[
                (u,z)\longmapsto r b\exp(uV)z,\qquad z\in P
\]
is a holomorphic immersion off a proper algebraic subset
in $z$, independently of $u$. In fact $V(0)$ is transverse
to $P$, and one can test transversality before applying
the automorphism $rb\exp(uV)$. In the real case extend
$u$ to a complex variable. On countably many small boxes
off this exceptional set the integral for each $r$ is
given by the measures of Lemma~\ref{lem:relparameter}.
The exceptional set has zero plaque mass. Thus the whole
integral gives zero mass to the fixed set of full $\mu$
measure on this fiber from that lemma, contradicting
domination.

For horizontal germs use the following observation.
Representatives of $b,V$ may be chosen
inducing the identity and zero, respectively,
on $Q$.

For each $r$ the base of these graphs is
fixed as $u$ varies. In fact $B$ is the full
inverse image of its $Q$ projection and
the maps are projectable. This holds on
the polynomial extensions in normal coordinates
as well. A saturated germ of the indicated
homogeneous graph is the product of the
projected graph with the free coordinates,
by the polynomial equations. Use the base
point $z$ of the moving section as the graph
parameter, locally. The value above $z$
depends holomorphically on $u$, using complex
continuation in the real case. Its derivative
is nonzero off a proper analytic subset.
At $u=0$ this follows from $E(V)\ne0$ at the
origin before applying $rb$, and at every
other $u$ by transport of the generating
field. On each graph the exceptional locus
has zero plaque mass. In these variables
the marking is exactly the restriction of
$T_Z^p$ on the fixed base graph times
Lebesgue measure of $u$. All these assertions
can be used on countably many subboxes of
the immersion domains with compact margins.

Let $\nu$ denote the resulting nonzero integral of markings.
Denote the Borel set of Lemma~\ref{lem:relparameter}
by $E_0$. By domination, $\nu$ gives full mass to $E_0$ and
zero mass to the inverse image of the exceptional set of base
points in that lemma.
Discard this inverse image before disintegrating the integral.
For each fixed good $z$, the moving section gives a holomorphic
immersion in the fiber above $z$. The lemma with $p=0$ says
that the set of parameters $u$ mapping into $E_0$ has Lebesgue
measure zero. Integrating first in $u$, then on the fixed
base graph and finally over the initial labels gives
$\nu(E_0)=0$ by Fubini, a contradiction.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:pastindependent}]
We have contradicted the existence of a nonzero admissible
velocity on a set of full measure. Thus the negative group
preserves $P$ almost surely, by the implication proved in
Sections~\ref{sec:hordisplacement}--\ref{sec:rightmove}.
Two independent pasts over the same point and phase therefore
give the same germ. This makes the conditional law a point
mass.
\end{proof}

\subsection{The polynomial test}

For a fixed type the germs now agree under the dynamics
with phase and hence along every unramified inverse branch
at almost every point and phase. Indeed use the balance
of the equilibrium measure and countably many branch charts.

\begin{proof}[Proof of Theorem~\ref{intro:relativejetlaw}]
Assume the vertical law exists. Choose a fixed typical total
past chart $\psi$ on a box as in Section~\ref{sec:relreal}.
For almost every point of this box the germ of the chosen
type is a polynomial graph of bounded degree on its fiber
in the coordinates of $\psi$. In fact use the past of
this chart conditionally on its past atom, then the common
past comparison in the fiber. The weight zero map preserves
the coordinate plane and the positive map gives a graph of
the required degree bound. The possible correction $C_t$
in these coordinates is also triangular by weights.

Consequently, for almost every source point $x$ all the
unramified inverse branches into this box take the same
germ at $x$ to polynomial graphs of a fixed degree bound.
Use centered target coordinates, translating the graph
and its parameters. The jets of these graphs lie in a
constructible family of dimension bounded independently
of the order, since their polynomial coefficients give a
fixed finite parametrization. But by Section~\ref{sec:framevalues}
the branch jets are complex Zariski dense in every order in
the vertical variables. Their action on a fixed smooth
$p$-germ has dense image among all smooth $p$-jets, by
straightening the germ in holomorphic coordinates. Already
the graphs over one coordinate $p$-plane have jet dimension
\[
                (m-p)\left(\binom{p+j}{p}-1\right)
\]
at order $j$. This tends to infinity since $0<p<m$.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:horizontalphase}]
Choose a typical fixed past chart. In this
chart almost every one of the germs, for
point and phase in the box, is a polynomial
graph of the uniform degree bound of
Section~\ref{sec:onegraph}. Indeed the past
of this chart can be used conditionally in
the box, and the germ now agrees for almost
every choice of past at the same point and
phase. The assertion holds for almost every
phase with this one chart by Fubini on past
atoms and phases. It therefore holds for
the images by all inverse germs to the box
at once, using the corresponding past phases.
Apply Proposition~\ref{prop:horpoly} after
forgetting the phase. This proves
Proposition~\ref{prop:horizontalphase}.
\end{proof}

\section{Rank growth over a relatively primitive factor}\label{sec:factorproof}
\subsection{The first alternative for the rank}\label{sec:relativegain}

We now prove the rank assertion of Theorem~\ref{intro:stepgain}.
In this section $a=\dim Y-\dim Z$. For a limiting marked
germ the difference $\rho(A)-\rho(A_Z)$ is the dimension
of its intersection with the fiber. First we exclude
intermediate dimensions. We will then use the projection
to $M$ to exclude horizontal germs.
\begin{theorem}\label{intro:rankstep}
Let $\pi:Y\dashrightarrow Z$ be a rational factor of the
geometric generic system of a complex family, with geometrically
integral generic fiber of dimension $a>0$. Suppose conditions
\textup{(i)} and \textup{(ii)} of Section~\ref{sec:induction}
hold. Let $A\subseteq Y$ have dense union of
forward images and let $A_Z$ be its late
projection. If the spread of $A$ has dense
preperiodic points, then
\[
                 \rho(A)-\rho(A_Z)\in\{0,a\}.
\]
\end{theorem}
\begin{proof}
Take the smooth open of the spread of $A$ as the new
base and mark the tautological point. Its orbit is
dense on the geometric generic fiber by Lemma~\ref{lem:late}.
Use the graph for the projection and a good advance there.
All ranks are preserved by Lemmas~\ref{lem:restrict}
and~\ref{lem:ratrank}. Apply Proposition~\ref{intro:markedlimit}.

Choose a countable field of definition for these data and a
complex parameter generic over it for which the conclusion of
Proposition~\ref{intro:markedlimit} holds. This is possible since
the marking measure $\alpha$ gives no mass to proper algebraic
subsets. By Lemma~\ref{lem:realization} the factor on this
complex fiber satisfies the hypotheses of
Theorem~\ref{intro:jetgroup}. Here we also use birational
invariance of the two conditions on passing to the graph
(Section~\ref{sec:branchab}).

Write $p=\rho(A)$ and $r=\rho(A_Z)$. The first assertion of
Proposition~\ref{intro:markedlimit} gives $0\le p-r\le a$
by the dimension of the vertical tangent space. If
$0<p-r<a$, the third assertion gives a probability
excluded by Theorem~\ref{intro:relativejetlaw}.
\end{proof}

\subsection{The projected graphs on the abelian factor}\label{sec:phase}

\begin{proof}[Proof of Theorem~\ref{intro:stepgain}]
Write $p=\rho(A)$ and $r=\rho(A_Z)$, and let $D$ be the
factor of Lemma~\ref{lem:horfield}. Take a good advance
and use a common normalized graph for the projections to
$Z,M,D$, using also the graph over $Z$ for $Z\dashrightarrow M$.
The hypotheses persist and the ranks are unchanged by
Lemma~\ref{lem:late}. The projected rank on $D$ is
positive by Lemma~\ref{lem:zero}, since its dimension is
positive and the projected mark has dense orbit.
By Theorem~\ref{intro:rankstep} it remains to exclude
$p=r$. Suppose this equality holds. In particular
$p>0$ by Lemma~\ref{lem:zero}.

Take the torsion coset $C=\zeta+B$ on $L$ and $s$
independent equations of \eqref{eq:qcharacter} for the
present projection $A_M$ to the product of $t$ completed
lines. The test meets $M^\circ$ by density of the
forward images. Absorb the powers in those equations
into their rows $u\in\ZZ^t$. By the hypothesis on $r$
and Proposition~\ref{prop:torichull},
\begin{equation}\label{eq:phasecount}
               p=r=\dim Z-\dim M+\dim C+t-s .
\end{equation}
Use Proposition~\ref{intro:markedlimit} with the
projections to $Z,D,M$ on the same test. Spread also
the coset and the finitely many equations, after
shrinking and finite changes of base. We may use
the rank $p$ both before and after spreading by
Corollary~\ref{intro:spreadnull}.

\heading{The phase of a graph}
On a simply connected parameter box trivialize the period
lattice of $L$ and use Betti coordinates $v$ as in
Section~\ref{sec:torusrank}. Let $W$ be the real subspace
corresponding to $B$ and $A_0$ the matrix of the isogeny
$\alpha$ on the lattice. The powers of $A_0$ act on
subspaces through the powers of $U=A_0/\sqrt d$. Write
$K_0'$ for the closure of the latter. It is a compact
abelian group, since on one abelian fiber $U$ is
unitary for a positive polarization metric. For every
$\kappa\in K_0'$ the space $\kappa W$ is complex on each
fiber, by passage to the limit.

On $M^\circ$ use $r_i=\log\|w_i\|$ and
$r_u=\sum_i u_i r_i$ as in Section~\ref{sec:torusrank}.
We have $F^*r_i=d r_i$ since the rigidified isomorphisms
preserve the normalized metrics by uniqueness of
translation invariant curvature and the normalization
at the origin. The character equations give $r_u=0$ on
the projected test. In fact, on $C$ the trivializing
section has constant norm one by the scalar power
equation. Thus on every graph of index $j$, after
projection to $M$, one has
\begin{equation}\label{eq:phaseeq}
              dv\in U^jW,\qquad r_u=0
                             \quad\text{for all chosen }u .
\end{equation}
The first assertion uses the full differential in the
family. Indeed $v$ lies initially in a translate of $W$
by a fixed rational vector, and transforms by $A_0$.

In Proposition~\ref{intro:markedlimit} keep the additional
mark $\kappa=U^j$ on the graph of index $j$. Use a parameter
box of positive measure with null boundary for the measure
of that proposition. The joint law of the center and $\kappa$ on
almost every fiber is therefore the product of the equilibrium
measure and Haar probability on $K_0'$, as required in
Proposition~\ref{prop:horizontalphase}.

Choose a complex realization generic over the countable
field as in Theorem~\ref{intro:rankstep}. By local
holomorphic convergence of the retained graphs, the
limiting germs project to germs satisfying
\eqref{eq:phaseeq} with $U^j$ replaced by $\kappa$.
For this passage one can restrict to compact subboxes
mapping into $M^\circ$. The conditions are closed in
the graph and phase, and all sufficiently late original
pieces satisfy them. On the limit the parameter is fixed.
The projection has image in $M^\circ$ at almost every
center by \eqref{eq:spandis}.

\heading{The centered germ on one fiber}
On this fixed complex fiber take $\Theta_i=2\partial r_i$.
Its exterior derivative $\Omega_i$ is pulled back from
a constant form of type $(1,1)$ in the abelian coordinates
by the curvature formula in Section~\ref{sec:torusrank}.
It satisfies $\alpha^*\Omega_i=d\Omega_i$ on the abelian
variety. For each row $u$ the sum $\Omega^u=\sum u_i\Omega_i$
restricts to zero on $W$, since its line bundle is trivial
on $C$. It therefore vanishes on $\kappa W$ for every
phase, by continuity.

Take centered linear abelian coordinates $z$ on the
universal cover. Write $\Gamma_i$ for the primitive of
$\Omega_i$ linear in $\bar z$ with differential in $dz$.
This is unique by the constant $(1,1)$ formula. Integrate
the closed $(1,0)$-form $\Theta_i-\Gamma_i$ to a centered
holomorphic coordinate $y_i$. It has derivative
$dw_i/w_i$ on its line in a holomorphic frame. The
centered map to the next chart is
\[
                       (z,y)\longmapsto(A_0 z, d y)
\]
by the pullback identities and uniqueness of the
primitives. A change of center translates $z$ and adds
an affine function of $z$ to $y$ since two primitives
differ by a constant form. These are the required
charts of Proposition~\ref{prop:horizontalphase} on
$Q=M$ with weights $\tfrac12\log d$ and $\log d$.
They have uniform domains and bounds at equilibrium
points on this fixed fiber. Indeed the invariant
probability is carried by $M^\circ$, and $F^*r_i=d r_i$
implies $r_i=0$ almost surely by recurrence. This unit
locus is compact.

On the projected germ $r_u=0$ implies $\sum u_i\Theta_i=0$
on its holomorphic parametrization. Since
$\sum u_i\Gamma_i$ restricts to zero on $\kappa W$,
the projection to $M$ lies in the germ
\begin{equation}\label{eq:phaseplane}
                 z\in\kappa W,\qquad
                 \sum_i u_i y_i=0
                        \quad\text{for all chosen }u.
\end{equation}
The plane in \eqref{eq:phaseplane} has complex dimension
$\dim C+t-s$, since $\kappa W$ has complex dimension
$\dim C$ and the $s$ rows are independent. At a submersion
point its inverse image on $Z$ is smooth of dimension
\[
             \dim Z-\dim M+\dim C+t-s=p
\]
by \eqref{eq:phasecount}. By Proposition~\ref{intro:markedlimit}(1)
the projected germ on $Z$ is smooth of the same dimension
because $r=p$. The inclusion is therefore an equality of
germs. This verifies the first hypothesis of
Proposition~\ref{prop:horizontalphase} with $Q=M$. The
second follows from Proposition~\ref{intro:markedlimit}(2)
with $(\pi^*T_Z)^p$. Hence almost every marked germ projects
to a point on $D$. Yet its projection to $D$ has rank
$\rho(A_D)>0$ by the simultaneous rank assertion in the same
proposition. This excludes $p=r$ and gives $p=r+a$.
\end{proof}

\section{Rank growth for line bundles}\label{sec:lineproof}
\subsection{A unit section on one fiber}
\label{sec:unitfiber}

The last step of the induction concerns the completion of a
relatively anti-ample line bundle $N$ over $Y'$. If the rank
did not increase on passing from $Y'$ to this completion, the
limiting graphs would give local sections of $N$ of norm one
on the conditional support in a fiber of $Y'\to Z'$. A twist
from the base is constant on that fiber. This reduces the
problem to the following statement for the dual of an ample
polarization.

\begin{theorem}\label{intro:unitfiber}
Under the hypotheses of Theorem~\ref{intro:jetgroup}
suppose $\pi:Y\to Z$ is a morphism and no
prime dominating $Z$ is totally invariant
under a return. Give an ample polarizing
line bundle $L$ on $Y$ its canonical metric.
At almost every $x$ for the equilibrium
probability there is no nonvanishing
holomorphic section of $L^{-1}$ near $x$
in the fiber $Y_t$, $t=\pi x$, of norm one
on the support of the conditional probability
there.
\end{theorem}
\begin{proof}
Write $m=\dim Y$, $a=\dim Y-\dim Z$,
$D=d^m$, $g$ for the map of $Z$, and
$\pi:Y\to Z$ for the projection. Work on
the good fibers $Y_t$. We use $J_t$ and
$\mu_t$ as in Section~\ref{sec:relreal}.
Take a power of $L$ to give a projective
embedding, raising the putative section to the
same power. Then $L^{-1}$ is the tautological
line, and we write $|v|$ for the ordinary
Euclidean norm of a vector in it. Use
$\|v\|$ for its canonical norm and $F$ for
the power map of the lines, so that
\[
                      \|Fv\|=\|v\|^d.
\]
The two norms play different roles in the
proof. The canonical one identifies the
germs on returns. The logarithm of the
Euclidean one is strictly plurisubharmonic
on every local nonvanishing holomorphic
section, by the Fubini--Study formula.

Suppose that on a positive measure set
of centers $x\in J_t$ there is a nonvanishing
holomorphic section $v$ of $L^{-1}$ on a
neighborhood in $Y_t$ with $\|v\|=1$ on
the part of $J_t$ there. The condition is
measurable. In local frames one can use
bounded sections and reciprocals on
countably many pairs of nested boxes and
test the equality by integrating against
$\mu_t$ with a cutoff, as in
Lemma~\ref{lem:sepconditional}.

In the complex case of Section~\ref{sec:relreal}
the real analytic germ
\[
                              \log |v|
\]
is independent of the choice of $v$ at
almost every such point. Indeed the ratio
$h$ of any two choices satisfies
$h\overline h=1$ on $J_t$ locally. By
Lemma~\ref{lem:sepconditional} it is constant
of modulus one.

In the real case let $\iota$ be the local
antiholomorphic involution fixing $J_t$
pointwise, unique by holomorphic uniqueness
on the support. Use the real analytic germ
\[
                \log |v(y)|+\log |v(\iota y)|.
\]
Here $h(y)\overline{h(\iota y)}=1$ on a
neighborhood by holomorphic uniqueness.
This proves independence also in this case.
Both germs are strictly plurisubharmonic.

Choose a measurable set $K$ of such source
points of measure $\beta>0$ on which the
necessary neighborhoods have a common size.
We include the domain of the composition
with $\iota$ in the real case. This can
be done in a fixed submersion box using
smaller boxes with margins. At a target
center $x\in J_t$ and for an inverse
branch $b$ of $f^n$ taking $x$ into $K$,
the section $F^nv(b(y))$ is a unit section
on the support as a germ at $x$. Indeed
the branch takes that support into the
corresponding conditional support, by
balance on the fibers. In the real case
$f^n\iota b$ is the involution as a germ
at $x$, since it fixes the local support.

Consequently the germ at $x$ of
\begin{equation}\label{eq:unittransport}
       \log |F^nv(b(y))|
        \quad\text{with the additional term}\quad
       \log |F^nv(\iota b(y))|
                     \quad\text{in the real case}
\end{equation}
is independent of all the choices, including
$n$. The formula continues along any arc
on which $b$ continues inside the specified
neighborhood in its source fiber. The first
term remains strictly plurisubharmonic on
unramified charts. The second stays
plurisubharmonic, since the vector in it
depends antiholomorphically on $y$ and
never vanishes.

\subsubsection{A complete curve in the target fiber}

Choose a typical $x\in K$ with $t=\pi x$. By the observation
after Lemma~\ref{lem:arcs}, a single subsequence gives the
required inverse averages of $\mathbf1_K$ at $x$ and all its
inverse points. We take general fibers at all inverse levels.
The equilibrium measure gives no mass to the countable union
of proper algebraic subsets excluded below.

In $Y_t$ take a general complete intersection
curve $C$ of $a-1$ members of $|L|$ through
$x$, using the fiber itself for $a=1$.
Use the Bertini argument of
Section~\ref{sec:primitiveflat}. The curve
is smooth and connected, and the full
inverse curves at all levels are smooth,
possibly disconnected. Indeed take first
a general fiber and general sections without
a center. On the fibers over the finitely
many inverse points at each level the
systems pulled back by the finite maps
are base point free. The excluded singular
sets and their images have codimension at
least two on general fibers. The point
incidence then gives the assertions through
a general center. We may likewise impose
transversality and avoid every prescribed
proper algebraic subset of each horizontal
prime involved in the branch calculations,
as well as its images on the target.

For a horizontal divisor $E$ set
\[
          \delta(E)=E\cdot L^{a-1}\cdot Y_t,
\]
with degree zero for vertical divisors.
By the projection formula
$\delta((f^j)_*E)=d^{(m-1)j}\delta(E)$.
Indeed the inverse of a general fiber
consists of $d^{j\dim Z}$ fibers and
$(f^j)^*L=d^jL$. The total $L$-degree of
the inverse curves at level $n$ is
$d^{(m-1)n}L^a\cdot Y_t$. The ramification
of their maps to $C$ coming from the
terms of index $j>M$ in the tower formula
is at most
\[
              D^n\sum_{j>M}d^{-j}\delta(R_f).
\]
Here one can compute all multiplicities at
smooth points by transversality to the
branch primes, since the base orbits avoid
the critical locus of $g$.

Remove from $C$ its intersections with
all forward branch divisors of $f$.
Call the remaining points ordinary.
For two simple arcs from $x$ to a common ordinary endpoint
apply Lemma~\ref{lem:arcs}(1) with $\epsilon$ smaller than
the uniform margin for the neighborhoods at points of $K$.
Both lifts lie in the same source fiber, since they meet and
each projects into a finite set. Thus one section near the
starting point of the first lift suffices for both arcs.

Using this inverse in \eqref{eq:unittransport}
shows that the continuations from $x$ by
the two arcs agree as germs at their endpoint.
On each arc any one of the available formulas
agrees with any other by real analytic
continuation from $x$. Thus we have consistent
germs on the ordinary set. They define a
function on an open neighborhood of that
set, since one may vary the endpoint a
little in a chain of inverse charts and
perturb the arc to miss countably many points.
Agreement on overlaps follows by density.

It remains to cross the removed points.
At any such point the prime $E$ through
it is horizontal. By hypothesis it is
not totally invariant under any return.
There is an inverse prime $A$ outside all
forward branch divisors, say $f^j A=E$,
by the inverse orbit argument in
Lemma~\ref{lem:reltransport}. Choose a path
of length $j$ through $A$ over the endpoint,
of index $e$, and a simple arc from $x$
to the endpoint, ordinary up to the last
point. Lemma~\ref{lem:arcs}(2) gives an inverse with image in a
single source neighborhood, unramified in the root coordinate.
Indeed the degree and the late ramification bounds just proved
are those required there, and the prescribed lift through $A$
avoids all further branch values at the endpoint.

Thus \eqref{eq:unittransport} extends
subharmonically as a real analytic function
in a root coordinate of order $e$. On the
punctured disc it agrees over ordinary
points with the function just constructed.
For instance one can end the arc close to
the last point and continue in the punctured
disc, perturbing away from the countable
omissions. Equivalently the two real
analytic functions agree near the lifted
arc and hence on the connected preimage
of the ordinary neighborhood in the
punctured root disc, which omits at most
countably many points. In particular the
root function is invariant under the roots
of unity and descends to a continuous
subharmonic function near the endpoint,
by removability for a bounded subharmonic
function. All these extensions agree by
density. This gives a subharmonic function
on the compact connected curve $C$, strictly
subharmonic near $x$. The maximum principle
gives a contradiction.
\end{proof}

\subsection{The rank of a completed power bundle}
\label{sec:powerrank}

\begin{proof}[Proof of Proposition~\ref{prop:powerrank}]
Put $r=\rho(A_{Z'})$. The hypothesis gives
$\rho(A_{Y'})=r+a$.

By Lemmas~\ref{lem:compare} and~\ref{lem:mixed}
for the projective line bundle $X\to Y'$,
\[
                     r+a\le p=\rho(A)\le r+a+1 .
\]
Suppose $p=r+a$.

\subsubsection*{Restricting the marked graphs}

Apply Proposition~\ref{intro:markedlimit} to the projections
of $X$ to $Y'$ and $Z'$ after spreading out over a number
field. Work on a complex fiber generic over a countable field
of definition on which the conclusions about markings hold.
Lemma~\ref{lem:realization} gives conditions (i) and (ii) for
$Y'\to Z'$ there. A horizontal prime totally invariant under
a return would be a component of its ramification divisor,
so its absence is also preserved under extension of constants.
Theorem~\ref{intro:unitfiber} therefore applies. Denote by $T$ and $S$ the
Green currents of ample polarizations on
$Y'$ and $Z'$ also used by pullback on $X$.

The germ projects with rank $p$ on $Y'$
and rank $r$ on $Z'$. We can take the
marking on each retained graph with
\begin{equation}\label{eq:unitmark}
                              T^a S^r
\end{equation}
up to a common positive scale. Indeed on
the original parameter space the top
product for these two projected marks
is nonzero by Lemma~\ref{lem:exchange}
applied on the projected test on $Y'$,
then by dominant pullback. Include this product
among those of Proposition~\ref{intro:markedlimit}(2),
taking the pullbacks from both systems as summands
of the polarization on $X$.

On the punctured line write $w$ for the
vector in $N$. Its canonical norm is one
almost everywhere for the equilibrium
measure of $X$, since its logarithm is
finite there and has distribution invariant
by multiplication by $d$. The equilibrium
measure projects to the equilibrium measure
on $Y'$, by the product calculation
\eqref{eq:spandis}. On a retained graph
at a typical marking we may thus use the
projected germ on $Y'$ as domain of a
nonvanishing holomorphic section of $N$.
Its projection to $Z'$ has constant local
rank $r$. In fact the rank bound holds
on the whole graph and we are at a point
of maximal rank. Since $p=r+a$, fixing the
image in $Z'$ leaves an open set in a
fiber of $Y'\to Z'$.

On such a graph write $V$ for a small open piece of the
projected germ in $Y'$, $B$ for its image in $Z'$, $\sigma$
for the section over $V$ and $V_z$ for the slice over $z\in B$.
The marking is dominated by the law on germs, so
$\|\sigma\|=1$ almost everywhere for \eqref{eq:unitmark}
on almost every retained graph. Slicing that product as in
Section~\ref{sec:rankstep} gives, for every nonnegative
compactly supported test $\chi$ on $V$,
\[
  \int_B\left(\int_{V_z}\chi\,\big|\log\|\sigma\|\big|\,
                       (T|_{V_z})^a\right)(S|_B)^r=0 .
\]
Using a countable exhaustion we obtain vanishing of the
inner integral on almost every slice. The projected point
law on $Z'$ is the equilibrium measure, so we can discard
the exceptional fibers for \eqref{eq:spandis} before taking
these slices. Since $V_z$ is open in its fiber, $(T|_{V_z})^a$
is a positive constant times the restricted conditional
probability. Continuity gives $\|\sigma\|=1$ on the support
of that probability in $V_z$.

Write $\pi:Y'\to Z'$ and choose an ample polarization $L_Z$
on $Z'$. For $k$ sufficiently large,
\[
                 L=N^\vee\otimes\pi^*L_Z^{\otimes k}
\]
is ample by relative ampleness of $N^\vee$. It is polarized,
and its canonical metric is the tensor product metric by
uniqueness. On $V_z$ tensor $\sigma$ with a fixed unit vector
in $(L_Z^{\otimes -k})_z$. This gives a holomorphic section
of $L^{-1}$ of norm one on the conditional support. Since
the approximating markings can be taken to have positive mass
and are dominated by the joint law, such a section exists for
a set of centers of positive equilibrium measure on $Y'$.
This contradicts Theorem~\ref{intro:unitfiber} and proves
$p=r+a+1$.
\end{proof}

\end{document}